\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\makeatletter
\def\@fpheader{\phantom{Prepared for submission to JHEP}}
\makeatother
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm,bm,booktabs,array,mathrsfs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{graphicx,xcolor}
\usepackage{aliascnt}
\usepackage{placeins}
\usepackage{needspace}
\usepackage[nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\crefname{equation}{eq.}{eqs.}
\Crefname{equation}{Eq.}{Eqs.}
\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{subsubsection}{section}{sections}
\Crefname{subsubsection}{Section}{Sections}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}
\crefname{subappendix}{appendix}{appendices}
\Crefname{subappendix}{Appendix}{Appendices}
\crefname{subsubappendix}{appendix}{appendices}
\Crefname{subsubappendix}{Appendix}{Appendices}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}

\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\cH}{\mathcal H}
\newcommand{\Id}{I}
\newcommand{\Kbar}{\overline K}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\erfc}{\operatorname{erfc}}

\newcommand{\ac}{\mathrm{ac}}
\newcommand{\pp}{\mathrm{pp}}
\newcommand{\scs}{\mathrm{sc}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\eff}{\mathrm{eff}}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\braket}{\langle}{\rangle}
\DeclarePairedDelimiter{\ket}{\lvert}{\rangle}
\DeclarePairedDelimiter{\bra}{\langle}{\rvert}

\hypersetup{
  pdftitle={Spectral Bounds and Late-Time Laws for Krylov Complexity},
  pdfauthor={Xichen Li},
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
}
\renewcommand{\afterTocRuleSpace}{\clearpage}

\title{Spectral Bounds and Late-Time Laws for~Krylov~Complexity}
\author[a,b]{Xichen Li}
\affiliation[a]{Institute of Theoretical Physics, Chinese Academy of Sciences, Beijing 100190, China}
\affiliation[b]{School of Physical Sciences, University of Chinese Academy of Sciences,
No. 19A Yuquan Road, Beijing 100049, China}
\emailAdd{lixichen@itp.ac.cn}

\abstract{Krylov complexity measures the mean site reached by an evolving quantum state or operator along the one-dimensional chain generated by orthogonalizing repeated actions of the time-evolution generator on an initial seed. We show that late-time Krylov dynamics is governed directly by the seed's spectral measure, namely its probability distribution over energies or transition frequencies, together with analytic continuation to complex time, without computing individual chain couplings. Recasting the probability beyond a given chain site as a best polynomial approximation error yields sharp universal growth bounds, quadratic in time \(t^2\) for lower-bounded state spectra and at most \(e^{2\pi|t|/\beta}\) at inverse temperature \(\beta\) for thermal operators, alongside two exact late-time wavepacket laws. For local excitations of the Minkowski vacuum and one-sided thermofield double states, the rescaled chain position \(\tau n_t/t^2\) converges in distribution to the excess energy above threshold: its cumulative profile isolates stable particles inside open scattering continua, turns unstable resonances into complex branch points, and identifies late-time Jackiw--Teitelboim disk complexity with the second moment of geodesic wormhole length. For thermal operators whose high-frequency tail matches the \(\mathfrak{sl}(2,\R)\) benchmark, the growth exponent \(2\pi/\beta\) is universal while the exponential prefactor is a Lorentzian-weighted geometric mean of the spectral density ratio, retaining algebraic \(1/(\beta\omega^2)\) sensitivity to high-frequency black-hole horizon absorption in global AdS\(_5\)--Schwarzschild. Finally, in the symmetric orbifold of \(N\) compact bosons, black-hole exponential growth emerges as \(N\to\infty\) above the Hawking--Page phase transition even though oscillator rephasing caps complexity polylogarithmically at every finite \(N\), including on dense frequency spectra.}

\begin{document}
\setcounter{tocdepth}{2}
\maketitle
\raggedbottom

\section{Introduction}\label{sec:intro}

Krylov complexity measures how far a quantum state or operator spreads within the Hilbert subspace generated by its own unitary time evolution \cite{Parker:2019,Balasubramanian:2022}. Starting from a normalized initial vector \(\ket{K_0}\), called the seed, repeatedly applying the generator \(H\) of time evolution and orthogonalizing the resulting sequence produces an ordered orthonormal basis \(\{\ket{K_n}\}_{n\ge0}\), the Krylov basis, through the Lanczos tridiagonalization algorithm. For state evolution \(H\) is the physical Hamiltonian, whereas for Heisenberg operator growth \(H\) is the commutator superoperator \([H_{\rm phys},\cdot]\). In either case \(H\) couples only adjacent basis elements \(\ket{K_n}\) and \(\ket{K_{n\pm1}}\), turning unitary evolution into a wavepacket moving along a semi-infinite one-dimensional tight-binding chain with on-site energies \(a_n\) and nearest-neighbor hopping amplitudes \(b_n\), known as the Lanczos coefficients. Writing \(n_t\) for the chain site observed at time \(t\), Krylov complexity is the mean position of this wavepacket:
\[
 \mathbb P(n_t=n)=|\psi_n(t)|^2
 =|\bra{K_n}e^{-\ii tH}\ket{K_0}|^2,\qquad K(t)=\mathbb E[n_t].
\]
Standard treatments infer late-time growth indirectly from the large-\(n\) asymptotic behavior of the Lanczos coefficients \((a_n,b_n)\). In interacting quantum field theories and gravitational backgrounds, however, high-order Lanczos coefficients are rarely accessible analytically. Even when their leading large-\(n\) slopes are known, those slopes obscure how concrete spectral structures such as particle mass thresholds, unstable resonances, black-hole potential barriers, and discrete finite-\(N\) level spacings shape the evolving wavepacket. The slopes alone do not even determine whether \(K(t)\) remains bounded.

In this paper we bypass the Lanczos recursion by working directly with the seed's spectral measure \(\mu\), defined as the probability distribution over eigenvalues of \(H\) obtained by expanding \(\ket{K_0}\) in eigenstates of \(H\). Because the first \(R\) Krylov vectors \(\ket{K_0},\dots,\ket{K_{R-1}}\) span all polynomial states \(P(H)\ket{K_0}\) of degree strictly below \(R\), the tail probability \(Q_R(t)\) that the wavepacket has reached site \(R\) or beyond equals the mean-square error of the best polynomial approximation to the phase \(e^{-\ii tE}\) weighted by \(\mu\):
\[
 Q_R(t)=\mathbb P(n_t\ge R)
 =\inf_{\deg P<R}\int|e^{-\ii tE}-P(E)|^2\,\dd\mu(E).
\]
Changing the physical system or seed alters \(\mu\) and rebuilds the entire Krylov basis, yet leaves the space of trial polynomials \(P(E)\) unchanged. This variational identity lets us compare complex systems directly against soluble reference chains while using analytic continuation to complex time \(z=x+\ii t\) to establish universal growth bounds. Because reaching site \(R\) requires at least \(R\) nearest-neighbor hops, the tail projection of the complex-time state vanishes to order \(z^R\) at \(z=0\), so the shape of the domain where \(e^{-zH}\ket{K_0}\) remains normalizable fixes universal speed limits: analyticity in a right half-plane, characteristic of state spectra bounded below by a ground state, forces quadratic growth \(K(t)=O(t^2)\), whereas analyticity in a vertical strip of width \(\beta/2\), characteristic of thermal operators at inverse temperature \(\beta\) that probe two-sided energy differences \(\omega=E_i-E_j\), enforces the exponential growth-rate bound \(\lambda_K\le 2\pi/\beta\) \cite{Parker:2019,Avdoshkin:2020,Dymarsky:2021,Avdoshkin:QFT}.

Once the overall growth envelope is scaled out, the rescaled Krylov wavepacket obeys exact late-time propagation laws. In an infinite-volume conformal field theory, hereafter CFT, applying a local primary operator \(\mathcal O(0)\) of scaling dimension \(\Delta\), meaning an operator whose Euclidean two-point correlation function decays as \(T^{-2\Delta}\), and damping by Euclidean time \(\tau/2\) prepares a state \(e^{-\tau H/2}\mathcal O(0)\ket{\Omega}\) with a gamma energy distribution and pure quadratic growth \(K_\tau(t)=2\Delta(t/\tau)^2\) \cite{Caputa:Modular,Caputa:Quenches,Caputa:ProperMomentum,Yafaev:Laguerre}. Moving away from a conformal fixed point to a general relativistic quantum field theory, hereafter QFT, in \((d+1)\)-dimensional Minkowski spacetime, we prove that for any local scalar excitation above lowest accessible energy threshold \(m\), the quadratically rescaled chain position converges in probability distribution to the excess energy above threshold:
\[
 \frac{\tau n_t}{t^2}\ \xrightarrow[|t|\to\infty]{\rm law}\ E-m,\qquad
 c_0:=\lim_{t\to0}\frac{K_\tau(t)}{t^2}=\operatorname{Var}_\tau(E),\qquad
 c_\infty:=\lim_{|t|\to\infty}\frac{K_\tau(t)}{t^2}=\frac{\langle E\rangle_\tau-m}{\tau}.
\]
Integrating over spatial momenta enforces a universal all-time lower bound \(K_\tau(t)\ge\frac{d}{2}(t/\tau)^2\) in spatial dimensions \(d\ge 2\) and traps \(K_\tau(t)/t^2\) strictly between its early-time energy variance \(c_0\) and late-time excess energy \(c_\infty\) whenever \(\mathcal O\) couples to a single particle mass. Crossing outside this interval diagnoses multiple mass scales and motivates examining the full wavepacket distribution.

The cumulative late-time profile \(F_\tau(x)=\lim_{|t|\to\infty}\mathbb P(\tau n_t/t^2\le x)\) functions as a particle and resonance spectrometer. In relativistic QFT, each stable particle of mass \(M>0\) contributes a sharp mass shell that imprints a nonanalytic threshold onset \((x-M+m)_+^{d/2}\) on \(F_\tau(x)\), whereas multiparticle scattering states form a continuous invariant-mass spectrum with softer threshold powers. We construct local finite differences of \(F_\tau(x)\) that isolate a stable particle's coupling strength even when its mass lies inside an already-open multiparticle continuum. When symmetry breaking permits the particle to decay with width \(\Gamma>0\), its real-mass delta function disappears and moves onto the second Riemann sheet, the analytic continuation of the momentum-space two-point function across the multiparticle branch cut, as a complex pole at squared mass \((M_R-\ii\Gamma/2)^2\). Real-axis finite differences then vanish at fine energy resolution, while analytic continuation of \(F_\tau\) reveals a complex branch point at \(x_R=M_R-m-\ii\Gamma/2\). We demonstrate both regimes in the two-dimensional magnetic Ising field theory \cite{Zamolodchikov:MagneticIsing,DelfinoSimonetti:MagneticIsing,DelfinoGrinzaMussardo:Decay}, tracking the fourth particle \(A_4\) from an integrable stable state embedded inside the two-particle continuum to a decaying resonance.

The same quadratic law governs the thermofield double, an entangled canonical purification of two identical boundary systems whose single-copy state is thermal at inverse temperature \(\beta\), under one-sided time evolution with \(\tau=\beta\). In two-dimensional Jackiw--Teitelboim dilaton gravity, hereafter JT gravity, on its leading Euclidean disk topology \cite{StanfordWitten:Schwarzian,Saad:JT,HarlowJafferis:JT,Basu:JTDisk}, the geodesic length \(\ell\) of the spatial wormhole connecting the two boundaries grows ballistically at speed proportional to \(\sqrt E\) so that \(\ell_t\propto\sqrt E|t|\), whereas the Krylov site scales linearly with energy as \(n_t\propto Et^2\). Consequently, late-time JT disk state complexity tracks the second moment of wormhole length, \(K_{\rm JT}(t)\sim\frac{C_{\rm Sch}}{2\beta}\langle\ell(t)^2\rangle_\beta\), where \(C_{\rm Sch}\) is the boundary gravitational coupling. This contrasts with the double-scaled Sachdev--Ye--Kitaev fermion model, hereafter DSSYK, where finite-temperature evolution is expanded in the chord-number basis generated by the infinite-temperature state. The mean chord number is proportional to the mean wormhole length \(\langle\ell(t)\rangle_\beta\) and grows at most linearly because the hopping amplitudes are bounded \cite{Heller:ChordLength,Chakraborty:LateMoments}. Relating the JT disk to the classical three-dimensional Ba\~nados--Teitelboim--Zanelli black hole, hereafter BTZ black hole, via a gamma-distribution convolution further determines the late-time complexity of the BTZ thermofield double \cite{Bhattacharya:BTZState} as \(K_{\rm B}(t)\sim(S_{\rm BH}/2)(t/\beta)^2\), half its initial curvature set by the Bekenstein--Hawking entropy \(S_{\rm BH}\).

Why does a thermal operator in the same BTZ black-hole geometry spread exponentially rather than quadratically? To define an inner product on thermal operators free of short-distance contact divergences, one uses the Wightman pairing, which separates the two operators by half the Euclidean thermal circle \(\beta/2\) and probes unbounded two-sided transition frequencies \(\omega=E_i-E_j\). Comparing the normalized thermal spectral density \(w(\omega)\) against the soluble \(\mathfrak{sl}(2,\R)\) reference density \(w_{\eta,\pi/\beta}(\omega)\propto|\Gamma(\tfrac{\eta}{2}+\tfrac{\ii\beta\omega}{2\pi})|^2\), we prove that whenever their ratio \(\varrho=w/w_{\eta,\pi/\beta}\) is bounded above and away from zero, the rescaled position \(e^{-2\pi|t|/\beta}n_t\) converges in distribution with late-time mean \(e^{-2\pi|t|/\beta}K(t)\to\mathcal A[\varrho]\). Because minimizing over polynomials of bounded degree imposes a one-sided cutoff in logarithmic chain position, \(\mathcal A[\varrho]\) evaluates a Lorentzian-weighted geometric mean of \(\varrho\) across all frequencies. This geometric mean produces two distinct holographic signatures. In compact BTZ on a spatial circle, winding geodesics strictly suppress operator complexity relative to the infinite line at every nonzero time. In our numerical examples for global AdS\(_5\)--Schwarzschild, radial potential barriers reflect low-frequency waves before they reach the event horizon, shifting normalized spectral weight toward higher frequencies and lifting \(\mathcal A_{\Delta,\ell}(r_h)\) above the conformal benchmark; moreover, while early-time growth \(c_0=b_1^2\) is exponentially insensitive to high frequencies, \(\log\mathcal A[\varrho]\) retains algebraic \(1/(\beta\omega^2)\) sensitivity to ultraviolet horizon absorption.

Finally, how does continuous black-hole exponential growth emerge from a finite-\(N\), finite-volume CFT whose thermal spectrum is pure point, meaning composed entirely of discrete eigenvalues with zero continuous density \cite{Bocchieri:1957,Barbon:2019,Balasubramanian:LateTimes,Avdoshkin:QFT,IizukaNishida:IPII,Anegawa:2024}? We first establish sharp criteria separating chain confinement from escape, showing that exponentially weighted discrete doublets can drive the time-averaged complexity to infinity even as the state returns in Hilbert-space norm. We also exhibit two chains in which subleading corrections confine the wavepacket without changing either Lanczos slope. For any \(0<r<1\), adding \(v(n+1)^r\) to \(a_n\) arrests quadratic growth in one chain, while adding \((-1)^n v n^r\) to \(b_n\) arrests exponential growth in the other, where \(a_n=0\). We then follow a local vertex operator across the Hawking--Page deconfinement transition, where the dominant gravitational saddle switches from thermal anti-de Sitter space to a black hole, in the symmetric product orbifold \(\operatorname{Sym}^N(\mathcal C_\Delta)\) formed by quotienting \(N\) copies of a compact boson on a circle of circumference \(L\) by copy permutations \cite{Belin:Orbifold}. As \(N\to\infty\), \(K_N(t)\) converges uniformly on compact time intervals to bounded thermal-AdS oscillations when \(\beta>L\) and to exponential compact-BTZ growth when \(\beta<L\). At every fixed finite \(N\), however, all oscillator excitations rephase at integer multiples of \(T_0=L\operatorname{lcm}(1,\dots,N)=L e^{N+o(N)}\), bounding complexity by \(K_N(t)\lesssim[\log(2+|t|/T_0)]^{1+\varepsilon}\) even when irrational \(\Delta\) makes the spectral lines dense on \(\R\), and keeping \(K_N(t)\) uniformly bounded forever for Lebesgue-almost-every \(\Delta\). Above the Hawking--Page transition, the exponential rate \(2\pi/\beta\) versus \(0\) therefore depends strictly on the order of the large-\(N\) and late-time limits.

\Cref{sec:framework} develops the polynomial variational principle and complex-time growth bounds. \Cref{sec:vacuum-physics} derives the quadratic wavepacket law for Minkowski vacuum excitations, embedded poles and resonances in magnetic Ising QFT, and holographic thermofield doubles. \Cref{sec:confinement} analyzes continuous escape, discrete level resolution, and confinement by subleading Lanczos terms. \Cref{sec:hawking-page} establishes the exponential thermal propagation law, its horizon absorption prefactor in BTZ and global AdS\(_5\)--Schwarzschild, and the non-commutativity of the large-\(N\) and late-time limits. We synthesize these findings and open directions in \cref{sec:discussion}, while full mathematical proofs are presented in the appendices.

\section{Spectral bounds on Krylov dynamics}\label{sec:framework}

Expressing Krylov tail probabilities as polynomial approximation errors in the seed's spectral measure separates universal kinematic speed limits from system-specific dynamics: complex-time analyticity fixes upper envelopes on chain spreading, while measure comparison transfers wavepacket bounds across distinct Hamiltonians without solving their Lanczos recursions.

\subsection{Spectral measures and polynomial approximation}\label{sec:energy-versus-frequency}

State evolution and operator growth share a common Hilbert-space geometry with different generators and inner products \cite{Parker:2019,Balasubramanian:2022,Muck:2022}. Given a normalized seed \(\ket{K_0}\), state complexity evolves \(\ket{K_0}\) under the physical Hamiltonian \(H\), whereas thermal operator complexity at inverse temperature \(\beta\) acts with the Liouvillian commutator superoperator \([H,\cdot]\) on the normalized operator seed \(\ket{K_0}=\mathcal O/\sqrt{(\mathcal O|\mathcal O)_\beta}\) equipped with the Wightman inner product \cite{Dymarsky:2021},
\begin{equation}\label{eq:wightman-pairing-framework}
 (A|B)_\beta=Z_\beta^{-1}\Tr\!\left(
 e^{-\beta H/2}A^\dagger e^{-\beta H/2}B\right),
 \qquad Z_\beta=\Tr e^{-\beta H},
\end{equation}
which splits the thermal density matrix symmetrically to regulate short-distance contact singularities. In both cases the return amplitude \(\psi_0(t)=\bra{K_0}e^{-\ii tH}\ket{K_0}=\int e^{-\ii tE}\dd\mu(E)\) is the Fourier transform of a probability measure \(\mu\) on \(\R\) whose moments \(\bra{K_0}H^k\ket{K_0}=\int E^k\dd\mu(E)\) are assumed finite to all orders. We also assume that polynomials are dense in \(L^2(\mu)\), as discussed in \cref{app:cyclic-measure}. The decisive physical contrast between states and thermal operators lies in the spectral support of \(\mu\). Expanding a state seed \(\ket{K_0}\) in energy eigenstates gives \(\dd\mu(E)=\sum_j|\braket{E_j|K_0}|^2\delta(E-E_j)\dd E\), which is bounded below whenever the Hamiltonian has a lowest energy state. A thermal operator can instead connect pairs of energy levels in both directions and sample unbounded two-sided transition frequencies \(\omega=E_i-E_j\):
\begin{equation}\label{eq:thermal-frequency-measure}
 \dd\mu_{\beta,\mathcal O}(\omega)=
 \frac{1}{Z_\beta(\mathcal O|\mathcal O)_\beta}
 \sum_{i,j}e^{-\beta(E_i+E_j)/2}|\bra{E_i}\mathcal O\ket{E_j}|^2
 \delta(\omega-E_i+E_j)\dd\omega.
\end{equation}
For connected correlators we take \(\mathcal O\mapsto\mathcal O-\langle\mathcal O\rangle_\beta\Id\) throughout. Equivalently, in terms of the connected Euclidean thermal correlator
\begin{equation}\label{eq:euclidean-thermal-definition}
 G_E(T)=Z_\beta^{-1}\Tr\!\left[e^{-(\beta-T)H}\mathcal O^\dagger e^{-TH}\mathcal O\right]
 \qquad 0<T<\beta,
\end{equation}
which remains well defined directly in infinite spatial volume where discrete traces give way to continuous correlation functions, the return amplitude is \(\psi_0(t)=G_E(\beta/2+\ii t)/G_E(\beta/2)\). When \(\mathcal O\) is Hermitian, exchanging \(i\) and \(j\) makes \(\mu_{\beta,\mathcal O}\) symmetric under \(\omega\mapsto-\omega\) and reflects \(G_E(\beta-T)=G_E(T)\).

Applying Gram--Schmidt orthogonalization to \(\{H^n\ket{K_0}\}_{n\ge0}\) produces the orthonormal Krylov basis \(\{\ket{K_n}\}\), in which \(H\) is represented by a tridiagonal Jacobi matrix \(J\ket{K_n}=b_n\ket{K_{n-1}}+a_n\ket{K_n}+b_{n+1}\ket{K_{n+1}}\) with \(b_0=0\) and positive hopping amplitudes \(b_n>0\), terminating at site \(D-1\) whenever \(\mu\) is supported on finitely many points \(D\). In the spectral space \(L^2(\mu)\), each basis vector \(\ket{K_n}=p_n(H)\ket{K_0}\) corresponds to the real degree-\(n\) orthonormal polynomial \(p_n(E)\) satisfying \(Ep_n(E)=b_{n+1}p_{n+1}(E)+a_np_n(E)+b_np_{n-1}(E)\), and the chain wavepacket \(\ket{\Phi(t)}=e^{-\ii tH}\ket{K_0}=\sum_{n\ge0}\psi_n(t)\ket{K_n}\) has site amplitudes \(\psi_n(t)=\int p_n(E)e^{-\ii tE}\dd\mu(E)\). Shifting \(H\) by a constant shifts every diagonal entry \(a_n\) equally without affecting \(b_n\) or \(|\psi_n(t)|^2\), while an even spectral measure forces \(a_n\equiv 0\) by parity, and complex conjugation \(\psi_n(-t)=\overline{\psi_n(t)}\) ensures \(K(-t)=K(t)\).

Denoting the chain position operator by \(\hat n\ket{K_n}=n\ket{K_n}\) and orthogonal projection onto the first \(R\) sites \(\mathcal K_R=\operatorname{span}\{\ket{K_0},\dots,H^{R-1}\ket{K_0}\}=\{P(H)\ket{K_0}:\deg P<R\}\) by \(P_R\), we can control \(K(t)=\bra{\Phi(t)}\hat n\ket{\Phi(t)}\) without constructing individual orthogonal polynomials \(p_n\). Because each site \(n\ge1\) belongs to precisely \(n\) tail regions \(\{n\ge R\}\) for \(R=1,\dots,n\), summing the tail probabilities recovers \(K(t)\), while Hilbert-space projection onto \(\mathcal K_R\) identifies each tail with an \(L^2(\mu)\) best polynomial approximation error:
\begin{align}
 Q_R(t)&=\norm{(\Id-P_R)e^{-\ii tH}\ket{K_0}}^2
        =\sum_{n\ge R}|\psi_n(t)|^2,\qquad
 K(t)=\sum_{R\ge1}Q_R(t),\label{eq:tails}\\
 Q_R(t)&=\inf_{\deg P<R}\int|e^{-\ii tE}-P(E)|^2\,\dd\mu(E).
 \label{eq:best-approximation}
\end{align}
Because two distinct seeds share the exact same trial polynomials \(P(E)\) in \eqref{eq:best-approximation} despite possessing different Krylov bases, integrating any pointwise measure bound before minimizing immediately yields the monotonic comparison principle
\begin{equation}\label{eq:comparison-principle}
 \dd\mu\ge c\,\dd\nu
 \quad\Longrightarrow\quad Q_R^\mu(t)\ge c\,Q_R^\nu(t),\qquad
 K_\mu(t)\ge c\,K_\nu(t).
\end{equation}
Likewise, when \(\mu=\int\nu_y\,\dd\lambda(y)\) is a convex mixture of component measures \(\nu_y\), allowing the trial polynomial to vary independently across components \(y\) can only lower the approximation error, establishing superadditivity across mixtures:
\begin{equation}\label{eq:mixture-principle}
 Q_R^\mu(t)\ge\int Q_R^{\nu_y}(t)\,\dd\lambda(y),\qquad
 K_\mu(t)\ge\int K_{\nu_y}(t)\,\dd\lambda(y).
\end{equation}
When a system possesses a discrete conserved charge with sector probabilities \(p_q\) and conditional spectral measures \(\mu_q\), \eqref{eq:mixture-principle} gives \(K_\mu(t)\ge\sum_q p_q K_{\mu_q}(t)\), proving the superadditivity conjectured for block-diagonal operators and symmetry-resolved states \cite{Caputa:BlockDiagonal,Caputa:SymmetryResolved}.

\subsection{Complex-time growth bounds}\label{sec:upper}\label{sec:gamma-sl2}

Continuing the evolving state to complex time \(z=x+\ii t\) connects high-energy spectral decay directly to real-time propagation speed along the Krylov chain, as illustrated in \cref{fig:domains}:
\begin{equation}\label{eq:norm-domain}
 \thickmuskip=2mu\relax
 F(z)=e^{-zH}\ket{K_0},\;
 \norm{F(z)}^2=M(\Re z):=\int e^{-2(\Re z)E}\,\dd\mu(E),\;
 I=\{x\in\R:M(x)<\infty\}.
\end{equation}
By H\"older's inequality \(M(x)\) is logarithmically convex, so \(I\) forms an interval containing \(0\) and \(F(z)\) is analytic in Hilbert-space norm across the vertical domain \(\Re z\in\operatorname{int}I\), as proved in \cref{app:vector-holomorphy}.

\begin{figure}[!htbp]
\centering
\begin{minipage}[t]{.32\linewidth}\centering
\makebox[\linewidth][l]{\normalfont\small (a)}\\[2pt]
\begin{tikzpicture}[x=.65cm,y=.65cm,font=\scriptsize]
\fill[blue!9] (-.85,-1.6) rectangle (2,1.8);
\draw[dashed,blue!70!black] (-.85,-1.6)--(-.85,1.8);
\draw[-{Latex}] (-2,-.6)--(2.1,-.6) node[right] {\(\Re z\)};
\draw[-{Latex}] (0,-1.6)--(0,1.9) node[above] {\(\Im z\)};
\draw[orange!90!black,very thick] (0,-1.4)--(0,1.6);
\fill (0,-.6) circle (1.5pt) node[below right] {\(0\)};
\fill[orange!90!black] (0,.75) circle (1.7pt) node[right] {\(\ii t\)};
\node[below left] at (-.85,-.6) {\(-\delta_*/2\)};
\end{tikzpicture}\\
{\scriptsize \(\supp\mu\subset[m,\infty),\quad B_\delta<\infty\)}\\[2pt]
\(\displaystyle K(t)=O(t^2)\)
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\makebox[\linewidth][l]{\normalfont\small (b)}\\[2pt]
\begin{tikzpicture}[x=.65cm,y=.65cm,font=\scriptsize]
\fill[blue!9] (-1,-1.6) rectangle (1.15,1.8);
\draw[dashed,blue!70!black] (-1,-1.6)--(-1,1.8);
\draw[dashed,blue!70!black] (1.15,-1.6)--(1.15,1.8);
\draw[-{Latex}] (-2,-.6)--(2.1,-.6) node[right] {\(\Re z\)};
\draw[-{Latex}] (0,-1.6)--(0,1.9) node[above] {\(\Im z\)};
\draw[orange!90!black,very thick] (0,-1.4)--(0,1.6);
\fill (0,-.6) circle (1.5pt) node[below right] {\(0\)};
\fill[orange!90!black] (0,.75) circle (1.7pt) node[right] {\(\ii t\)};
\node[below left] at (-1,-.6) {\(-s_+/2\)};
\node[below right] at (1.15,-.6) {\(s_-/2\)};
\end{tikzpicture}\\
\(\displaystyle \lambda_K\le\frac{2\pi}{s_++s_-}\)
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\makebox[\linewidth][l]{\normalfont\small (c)}\\[2pt]
\begin{tikzpicture}[x=.65cm,y=.65cm,font=\scriptsize]
\fill[blue!9] (-2,-1.6) rectangle (2,1.8);
\draw[-{Latex}] (-2,-.6)--(2.1,-.6) node[right] {\(\Re z\)};
\draw[-{Latex}] (0,-1.6)--(0,1.9) node[above] {\(\Im z\)};
\draw[orange!90!black,very thick] (0,-1.4)--(0,1.6);
\fill (0,-.6) circle (1.5pt) node[below right] {\(0\)};
\fill[orange!90!black] (0,.75) circle (1.7pt) node[right] {\(\ii t\)};
\node[blue!60!black] at (-1,.9) {\(\C\)};
\end{tikzpicture}\\
{\small \(\log[1+K(t)]=o(|t|)\)}
\end{minipage}
\caption{Complex-time norm domains, shaded in blue, and real-time evolution
\(z=\ii t\), drawn in orange. (a) Right half-plane: let
\(\delta_*=\sup\{\delta\ge0:B_\delta<\infty\}\). For \(0<\delta<\delta_*\),
\(B_\delta=\int e^{\delta(E-m)}\dd\mu(E)\) bounds the squared norm of the
shifted vector on \(\Re z>-\delta/2\). (b) Vertical strip: both moment radii are
finite and positive, and
\(\lambda_K=\limsup_{|t|\to\infty}|t|^{-1}\log[1+K(t)]\).
(c) Entire plane.}
\label{fig:domains}
\end{figure}

Why does analyticity in complex time limit propagation along the Krylov chain? Since \(H^k\ket{K_0}\in\mathcal K_R\) for \(k<R\), the tail vector \(F_R(z)=(\Id-P_R)F(z)\) has a zero of order at least \(R\) at the origin, \(F_R(z)=O(z^R)\). By complex-analytic rigidity, a vector-valued function pinned to order \(R\) at the origin cannot grow rapidly along the real-time axis \(z=\ii t\) without blowing up at nearby Euclidean times. Concretely, on any simply connected domain \(D\subsetneq\C\) containing \(0\) and \(\ii t\) where \(\norm{F(z)}^2\le B\), choosing a conformal map \(\varphi\) from \(D\) onto the open unit disk \(\D\) with \(\varphi(0)=0\) and applying the vector Schwarz lemma in \cref{app:conformal-bounds} yields \(\norm{F_R(\ii t)}^2\le B\,q(t)^R\) with \(q(t)=|\varphi(\ii t)|^2<1\). Summing the tails via \eqref{eq:tails} gives the master conformal bound
\begin{equation}\label{eq:conformal-bound}
 Q_R(t)\le\min\{1,B\,q(t)^R\},\qquad
 K(t)\le B\,\frac{q(t)}{1-q(t)}.
\end{equation}
The boundary geometry of \(D\) controls how rapidly \(q(t)\) approaches unity at late times. A single Euclidean boundary, forming a right half-plane, gives the algebraic approach \(1-q(t)\sim\delta^2/t^2\) and places the wavepacket front at \(R_{\rm front}=O(t^2)\). Two parallel Euclidean boundaries, forming a vertical strip of width \(W\), squeeze the conformal map exponentially toward the unit circle and push the front to \(R_{\rm front}=O(e^{\pi|t|/W})\).

\paragraph{Lower-bounded state spectra.}
When \(\supp\mu\subset[m,\infty)\) and the exponential moment \(B_\delta:=\int e^{\delta(E-m)}\dd\mu(E)\) is finite for some \(\delta>0\), shifting \(H\to H-m\) bounds \(\norm{F(z)}^2\le B_\delta\) throughout the half-plane \(\Re z>-\delta/2\). Applying \eqref{eq:conformal-bound} with the disk map \(\varphi(z)=z/(z+\delta)\), for which \(q(t)/(1-q(t))=t^2/\delta^2\), establishes an all-time quadratic speed limit:\footnote{The same quadratic bound governs non-Hermitian massive fermion fields at chemical potential \(\mu_{\rm chem}\) \cite{He:2026}, whose transition frequencies \(\omega=\mu_{\rm chem}-\mathbf p^2/(2M)\) are bounded above so that \(E=\mu_{\rm chem}-\omega\ge0\). Whereas double-commutator estimates bound the acceleration \(K''(t)\) via operator norms \cite{Chakraborty:2026}, \eqref{eq:quadratic-bound} requires only a single exponential moment above threshold.}
\begin{equation}\label{eq:quadratic-bound}
 K(t)\le\frac{B_\delta}{\delta^2}\,t^2,\qquad t\in\R.
\end{equation}
This \(t^2\) scaling is sharp: it is saturated by the gamma distribution \(\dd\mu_\tau(E)\propto E^{\eta-1}e^{-\tau E}\dd E\) on \(E>0\) with parameters \(\eta,\tau>0\), realized by Euclidean preparation of a local CFT primary of scaling dimension \(\Delta=\eta/2\) \cite{Caputa:Modular,Caputa:Quenches}, whose generalized Laguerre polynomials yield the exact recurrence and complexity derived in \cref{app:gamma-calculation}:
\begin{equation}\label{eq:gamma-complexity}
 a_n=\frac{2n+\eta}{\tau},\qquad
 b_n=\frac{\sqrt{n(n+\eta-1)}}{\tau},\qquad
 K_\tau(t)=\eta\,\frac{t^2}{\tau^2}.
\end{equation}

\paragraph{Two-sided spectra and the thermal strip.}
When \(\mu\) extends in both frequency directions with finite exponential-moment radii \(s_\pm=\sup\{s\ge0:\int e^{\pm sE}\dd\mu(E)<\infty\}>0\), the norm domain is the open strip \(-s_+/2<\Re z<s_-/2\) of total width \((s_++s_-)/2\). Equalizing the two boundary norms via a constant spectral shift and mapping interior substrips onto \(\D\), as carried out in \cref{app:strip-map}, bounds the asymptotic exponential growth exponent by
\begin{equation}\label{eq:rate-bound}
 \lambda_K:=\limsup_{|t|\to\infty}
 \frac{\log[1+K(t)]}{|t|}
 \le\frac{2\pi}{s_++s_-},
\end{equation}
which vanishes whenever either frequency tail decays faster than any exponential. For a thermal operator in the Wightman pairing \eqref{eq:wightman-pairing-framework}, real displacements \(x=\Re z\) shift the Euclidean separation in \eqref{eq:euclidean-thermal-definition} according to \(M(x)=G_E(\beta/2+2x)/G_E(\beta/2)\). Finiteness of \(G_E(T)\) across \(0<T<\beta\) guarantees holomorphy throughout \(|\Re z|<\beta/4\), immediately yielding the universal thermal rate bound \cite{Parker:2019,Avdoshkin:2020,Dymarsky:2021,Avdoshkin:QFT}
\begin{equation}\label{eq:thermal-rate}
 s_\pm\ge\frac{\beta}{2}\quad\Longrightarrow\quad
 \lambda_K\le\frac{2\pi}{\beta}.
\end{equation}
Although \(2\pi/\beta\) numerically coincides with the Lyapunov chaos bound on four-point out-of-time-order correlators \cite{Maldacena:2016}, \eqref{eq:thermal-rate} depends solely on thermal strip analyticity of the two-point function and is saturated even in free or integrable CFTs \cite{Dymarsky:2021,Avdoshkin:QFT}. Furthermore, whenever a Hermitian operator obeys a short-distance power-law bound \(G_E(T)=O(T^{-p})\) with \(p>0\) as \(T\downarrow 0\), thermal reflection \(G_E(\beta-T)=G_E(T)\) controls both boundaries of the strip; factoring out the boundary singularity on the unit disk in \cref{app:strip-map} upgrades \eqref{eq:thermal-rate} to global all-time complexity and tail estimates,
\begin{align}
 G_E(T)=O(T^{-p})\quad\text{as }T\downarrow0
 &\quad\Longrightarrow\quad
 K(t)\le 2^{p+1}B_p\sinh^2(\pi t/\beta),
 \label{eq:thermal-power-edge}\\
 Q_R(t)&\le 2^pB_p\big(1-e^{-2\pi|t|/\beta}\big)^{2R},\qquad R\ge1,
 \label{eq:thermal-edge-tail}
\end{align}
where \(B_p=\sup_{0<T<\beta}\sin^p(\pi T/\beta)G_E(T)/G_E(\beta/2)\).

The strip bound \eqref{eq:rate-bound} is saturated by a lowest-weight representation vector of weight \(\eta/2>0\) evolved under the \(\mathfrak{sl}(2,\R)\) Lie-algebra generator \(H=\alpha(\mathsf K_++\mathsf K_-)\) with \(\alpha>0\) \cite{Muck:2022,Caputa:Geometry}, whose Meixner--Pollaczek orthogonal polynomials give
\begin{align}
 a_n&=0,\qquad b_n=\alpha\sqrt{n(n+\eta-1)},
 \label{eq:sl2-recurrence}\\
 w_{\eta,\alpha}(E)&=\frac{2^{\eta-2}}{\pi\alpha\Gamma(\eta)}
 \left|\Gamma\!\left(\frac\eta2+\frac{\ii E}{2\alpha}\right)\right|^2,
 \label{eq:sl2-density}\\
 K(t)&=\eta\sinh^2(\alpha t).
 \label{eq:sl2-complexity}
\end{align}
Setting \(\alpha=\pi/\beta\), this reference measure \(\dd\nu_{\eta,\alpha}(E)=w_{\eta,\alpha}(E)\dd E\) has return amplitude \(\sech^\eta(\pi t/\beta)\) and serves as our benchmark for black-hole operator growth in \cref{sec:hawking-page}. Shifting the Euclidean operator separation away from the Wightman midpoint \(\beta/2\) to \(\tau\in(0,\beta)\) tilts the frequency weight by \(e^{(\beta/2-\tau)E}\) and deforms the complexity smoothly to \(\eta\sinh^2(\pi t/\beta)/\sin^2(\pi\tau/\beta)\), which reduces back to the quadratic Laguerre law \eqref{eq:gamma-complexity} as \(\beta\to\infty\) sends the right strip boundary to infinity, as shown in \cref{app:tilt-calculation}. Finally, when \(I=\R\) so \(F(z)\) is entire across the whole complex plane as in panel c of \cref{fig:domains}, optimizing the strip width against norm growth yields subexponential bounds, including \(K(t)\le C_O e^{2\sqrt{\pi J_{\rm loc}|t|}}\) for single-site operators at infinite temperature in open nearest-neighbor spin chains with coupling bound \(J_{\rm loc}\), power-law envelopes for super-exponentially decaying spectral densities proportional to \(e^{-|E|^a}\) with \(a>1\), and the finite-bandwidth speed limit \(K(t)\le\Lambda|t|\) \cite{Parker:2019,Avdoshkin:2020,Anegawa:SYK}, as shown in \cref{app:envelope-growth,app:bandwidth-proof,app:locality,app:entire}. On general bounded-degree interaction graphs the locality estimate gives a strip of analyticity and hence an exponential bound.

\section{Quadratic propagation in field theory and gravity}\label{sec:vacuum-physics}

Upper bounds on \(K(t)\) constrain the mean chain position but do not locate where the wavepacket is concentrated. By letting the cutoff site \(R\) in \eqref{eq:best-approximation} move quadratically with time as \(R=\lfloor vt^2\rfloor\), we now show that for continuous lower-bounded spectra prepared by Euclidean damping, the late-time Krylov wavepacket acts as a direct energy-to-position spectrometer that resolves stable particle masses, unstable resonances, and gravitational wormhole length fluctuations.

\subsection{The quadratic propagation law}\label{sec:quadratic-law}

Consider a spectral measure beginning at threshold \(m\) with an absolutely continuous excess-energy distribution \(\dd\mu(m+x)=w(x)\dd x\) on \(x\ge0\). In quantum states prepared by Euclidean time evolution through scale \(\tau>0\), \(w(x)\) carries an exponential damping factor \(e^{-\tau x}\) multiplying an underlying density of states that may grow or decay subexponentially and display algebraic singularities at particle thresholds. Specifically, assume that for every \(\delta>0\) there exists a constant \(c_\delta>0\) such that
\begin{align}
 B_r&:=\int_0^\infty e^{rx}w(x)\,\dd x<\infty
                         &&0<r<\tau,\label{eq:ray-upper-input}\\
 w(x)&\ge c_\delta\,e^{-(\tau+\delta)x}
                  &&\text{for almost every } x>\delta.
                  \label{eq:ray-lower-input}
\end{align}
Here convergence in distribution of rescaled random positions \(X_t\) to a limiting random variable \(X\), written \(X_t\xrightarrow{\rm law}X\), means that \(\mathbb P(X_t\le x)\to\mathbb P(X\le x)\) at every continuity point \(x\) of the cumulative distribution of \(X\). Under \cref{eq:ray-upper-input,eq:ray-lower-input}, the rescaled Krylov position \(\tau n_t/t^2\) converges in distribution, together with all positive moments, directly to the excess energy above threshold:
\begin{align}
 \frac{\tau n_t}{t^2}\ &\xrightarrow[|t|\to\infty]{\rm law}\ E-m,
 \qquad E\sim\mu,
 \label{eq:vacuum-ray-law}\\
 \lim_{|t|\to\infty}\frac{K(t)}{t^2}
 &=\frac{\langle E\rangle_\mu-m}{\tau}.
 \label{eq:ray-mean-general}
\end{align}

The physical mechanism driving \eqref{eq:vacuum-ray-law} is transparent on the reference Laguerre chain \eqref{eq:gamma-complexity}, where \(a_n\simeq 2n/\tau\) and \(b_n\simeq n/\tau\) at large site index \(n\) \cite{Yafaev:Laguerre}. Alternating the signs of odd sites via \(\psi_n\mapsto(-1)^n\psi_n\) cancels the diagonal term against the two adjacent hoppings since \(a_n-b_n-b_{n+1}=O(1/(\tau n))\), leaving a gapless continuum dispersion relation \(x=E-m\simeq(n/\tau)k^2\) for slowly varying wavepackets of local quasimomentum \(k\). A narrow wavepacket carrying excess energy \(x\) therefore accelerates down the chain at semiclassical group velocity \(\dot n=\partial x/\partial k=2\sqrt{nx/\tau}\), which integrates from rest at the origin directly to \(n(t)=(x/\tau)t^2\). Remarkably, \eqref{eq:vacuum-ray-law} demonstrates that this exact linear mapping between excess energy \(E-m\) and rescaled chain site \(\tau n_t/t^2\) survives arbitrary subexponential spectral deformations without computing the perturbed Lanczos coefficients: in the variational problem \eqref{eq:best-approximation}, the upper moment bound \eqref{eq:ray-upper-input} allows Laguerre trial polynomials of degree \(R=\lfloor vt^2\rfloor\) to capture all spectral weight below \(E=m+\tau v\), while the lower density bound \eqref{eq:ray-lower-input} forces all weight above \(m+\tau v\) to leave \(\mathcal K_R\) at late times, and the half-plane conformal bound \eqref{eq:conformal-bound} exponentially suppresses far tails \(R\gg t^2\), as proved in \cref{app:quadratic-proof}.

Whenever \(\dd\mu_\tau(E)=e^{-\tau E}\dd\nu(E)/C(\tau)\) is prepared from an unnormalized positive spectral measure \(\nu\) with Euclidean two-point function \(C(T)=\int e^{-TE}\dd\nu(E)\), early-time and late-time quadratic growth measure two distinct logarithmic derivatives of \(C(\tau)\), while shifted Euclidean correlators \(C(\tau+s)\) determine the full limiting wavepacket through its Laplace transform:
\begin{gather}
 \begin{aligned}
 c_0&:=\lim_{t\to0}\frac{K_\tau(t)}{t^2}
     =\operatorname{Var}_\tau(E)=\partial_\tau^2\log C(\tau),\\
 c_\infty&:=\lim_{|t|\to\infty}\frac{K_\tau(t)}{t^2}
     =\frac{\langle E\rangle_\tau-m}{\tau}
     =\frac{-\partial_\tau\log C(\tau)-m}{\tau},
 \end{aligned}
 \label{eq:vacuum-two-coefficients}\\
 \lim_{|t|\to\infty}\sum_{n\ge0}|\psi_n(t)|^2 e^{-s\tau n/t^2}
 =e^{sm}\frac{C(\tau+s)}{C(\tau)},\qquad s\ge0.
 \label{eq:vacuum-packet-transform}
\end{gather}
Notably, the short-time curvature \(c_0=b_1^2\) is still encoded in the late-time wavepacket: taking two derivatives of the logarithm of the Laplace transform in \eqref{eq:vacuum-packet-transform} at \(s=0\) shows that \(c_0\) reappears as the spatial spread \(\lim_{|t|\to\infty}\tau^2\operatorname{Var}(n_t)/t^4\) of the rescaled distribution.

\subsection{Local vacuum excitations and the mass spectrum}\label{sec:local-scalar}

We now apply this propagation law to a local excitation of a Poincar\'e-invariant QFT in \((d+1)\)-dimensional Minkowski spacetime with \(d\ge1\) spatial dimensions, where inserting an operator at a single spatial point excites all spatial momenta \(\mathbf p\) and turns even an isolated particle mass into a continuous energy spectrum. For a vacuum-subtracted Hermitian scalar operator \(\mathcal O(0)\) whose connected zero-separation Euclidean correlator satisfies \(0<C(T)<\infty\) for all \(T>0\), Euclidean damping for duration \(\tau/2\) prepares the normalized state\footnote{Every nonzero positive tempered two-point spectral measure supported in the forward light cone satisfies \(0<C(T)<\infty\), excluding infrared-divergent cases such as an undifferentiated massless scalar in \(1+1\) dimensions. As shown in \cref{app:local-fields,app:vacuum-thermal}, the state \eqref{eq:vacuum-preparation} generates the exact same Krylov chain as the operator \(\mathcal O\) evolved in the Euclidean-regulated vacuum inner product \(\bra{\Omega}A^\dagger e^{-\tau H}B\ket{\Omega}\).}
\begin{equation}\label{eq:vacuum-preparation}
 \ket{\Psi_\tau}=\frac{e^{-\tau H/2}\mathcal O(0)\ket{\Omega}}
                         {\sqrt{C(\tau)}},\qquad
 \dd\mu_\tau(E)=\frac{e^{-\tau E}\,\dd\nu(E)}{C(\tau)},\qquad
 C(T)=\int e^{-TE}\,\dd\nu(E).
\end{equation}
By Lorentz invariance, the K\"all\'en--Lehmann spectral representation \cite{Kallen:1952,Lehmann:1954} decomposes the two-point correlator into a positive measure \(\rho_{\rm KL}(\dd s)\) over squared invariant masses \(s=E^2-\mathbf p^2\ge0\). Integrating over spatial momenta on each mass shell of area proportional to \((E^2-s)^{(d-2)/2}\) yields the local energy density
\begin{equation}\label{eq:vacuum-kl-density}
 \frac{\dd\nu}{\dd E}=\frac{|S^{d-1}|}{2(2\pi)^d}
        \int_{[0,E^2)}(E^2-s)^{(d-2)/2}\,\rho_{\rm KL}(\dd s),
 \qquad E>0,
\end{equation}
where \(|S^{d-1}|=2\pi^{d/2}/\Gamma(d/2)\) is the unit sphere area. Let \(m=\inf\supp\nu\), extracted from \(C(T)\) via \(m=-\lim_{T\to\infty}T^{-1}\log C(T)\), denote the lowest invariant mass coupled to \(\mathcal O\), which need not equal the lightest mass in the theory if symmetries forbid that coupling. Because \(B_r=e^{-rm}C(\tau-r)/C(\tau)<\infty\) for every \(0<r<\tau\) and the momentum phase-space kernel \((E^2-s)^{(d-2)/2}\) supplies an algebraic lower bound above \(m\), both hypotheses \cref{eq:ray-upper-input,eq:ray-lower-input} hold automatically across free and strongly coupled QFTs alike.

In \(2+1\) dimensions where \(d=2\), the phase-space exponent \((d-2)/2\) vanishes, so every mass shell contributes a constant energy density above its rest mass \(M=\sqrt s\). Consequently, the prepared energy \(E\) decomposes into the sum of two statistically independent random variables, the invariant mass \(M\) and an exponentially distributed spatial kinetic energy \(Y\):
\begin{align}
 E&=M+Y,\qquad Y\sim\operatorname{Exp}(\tau),\qquad
 \dd\lambda_\tau(M)=\frac{e^{-\tau M}\,\rho_M(\dd M)}{\int e^{-\tau M'}\,\rho_M(\dd M')},
 \label{eq:vacuum-independent-mass}\\
 c_0-\tau^{-2}&=\operatorname{Var}_{\lambda_\tau}(M),\qquad
 c_\infty-\tau^{-2}=\frac{\langle M\rangle_{\lambda_\tau}-m}{\tau},
 \label{eq:vacuum-mass-contrast}
\end{align}
where \(\rho_M\) denotes the invariant-mass measure obtained from \(\rho_{\rm KL}\) under \(M=\sqrt s\). Spatial momentum integration contributes \(\tau^{-2}\) equally to early and late growth, while the remainder isolates the variance of the prepared mass spectrum at short times and its mean excess mass above threshold at late times.

\paragraph{Universal kinetic floor and single-mass-shell sandwich.}
In every spatial dimension \(d\ge 2\), the relativistic shell energy distribution factors as a probability convolution \(\mu_\tau=\sigma_\tau*\operatorname{Gamma}(d/2,\tau)\) with an effective mass measure \(\sigma_\tau\) supported on \([m,\infty)\), as shown in \cref{app:threshold-mixtures}. Because univariate polynomials in a sum \(E_1+E_2\) form a restricted subset of bivariate polynomials of the same total degree, Krylov complexity is superadditive under probability convolution \cite{Murugan:Superadditivity}, enforcing an all-time kinetic lower bound across all local scalar QFT excitations in \(d\ge 2\):
\begin{equation}\label{eq:vacuum-gamma-floor}
 K_\tau(t)\ge K_{\sigma_\tau}(t)+\frac d2\left(\frac t\tau\right)^2
 \ge\frac d2\left(\frac t\tau\right)^2,\qquad t\in\R.
\end{equation}
The prefactor \(d/2\) is saturated in the nonrelativistic heavy-mass limit \(m\tau\to\infty\), and at \(d=2\) equality holds at any nonzero time if and only if \(\rho_{\rm KL}\) is supported on a single mass. In \(d=1\), by contrast, the inverse-square-root phase space sends \(\tau^2c_\infty\to 0\) as \(m\tau\downarrow 0\), so no mass-independent floor exists, as verified in \cref{app:qft-quadratic}.

When \(\mathcal O\) couples to a single massive particle shell of mass \(m>0\), the ordering between \(c_0\) and \(c_\infty\) reverses across \(d=2\), and the full finite-time ratio \(K_\tau(t)/t^2\) stays strictly trapped between its early-time and late-time limits at every \(t\ne0\), as proved in \cref{app:bessel-sandwich}:
\begin{subequations}\label{eq:single-shell-endpoint-bounds}
\begin{align}
 d=1:     &\qquad c_0<K_\tau(t)/t^2<c_\infty,\\
 d=2:     &\qquad K_\tau(t)/t^2=c_0=c_\infty=1/\tau^2,\\
 d\ge3:   &\qquad c_\infty<K_\tau(t)/t^2<c_0,
 \label{eq:vacuum-bessel-sandwich}
\end{align}
\end{subequations}
while a single massless shell in \(d>1\) obeys \(K_\tau(t)=(d-1)(t/\tau)^2\) identically. Any excursion of \(K_\tau(t)/t^2\) outside the interval bounded by \(c_0\) and \(c_\infty\) therefore rules out a single mass shell. Can a probe coupled to multiple thresholds cross both endpoints during a single evolution? Yes: in \(2+1\) dimensions, the composite operator \(\mathcal O={:}\phi_1^2{:}+g\,{:}\phi_2^2{:}\) built from two independent free scalars of masses \(m_1<m_2\) mixes two pair-production continua with \(\operatorname{Gamma}(2,\tau)\) excess-energy laws starting at thresholds \(2m_1\) and \(2m_2\). Choosing \(h=2\tau(m_2-m_1)=2\log g\) prepares both channels with equal probability \(1/2\), giving \(\tau^2c_0=2+h^2/4\) and \(\tau^2c_\infty=2+h/2\); as shown in \cref{fig:vacuum-coefficients}, \(K_\tau(t)/t^2\) rises above \(c_0\) at early times before dropping below \(c_\infty\), and the same double crossing can occur for a linear superposition of two stable one-particle poles, as checked in \cref{app:vacuum-numerics}. Thus \(K_\tau(t)\) diagnoses multiple mass scales, but resolving stable particles from multiparticle continua requires the full wavepacket profile.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.98\linewidth]{figures/vacuum-coefficients.pdf}
 \caption{Rescaled complexity \(\tau^2K_\tau(t)/t^2\) compared against the shaded band between \(\tau^2c_0\) and \(\tau^2c_\infty\). (a) A single massive shell in \(3+1\) dimensions at \(m\tau=1\) remains strictly inside the endpoint band in accordance with \eqref{eq:vacuum-bessel-sandwich}. (b) Two pair-production channels in \(2+1\) dimensions at \(h=9/4\) rise above \(c_0\) at short times and dip below \(c_\infty\) near \(t=2\tau\); numerical validation is detailed in \cref{app:vacuum-numerics}.}
 \label{fig:vacuum-coefficients}
\end{figure}

\paragraph{Cumulative wavepacket profile and threshold sensitivity.}
To separate discrete particle poles from scattering continua we examine the cumulative position distribution of the rescaled wavepacket:
\begin{equation}\label{eq:packet-cdf}
 F_{\tau,t}(x)=\mathbb P\!\left(\frac{\tau n_t}{t^2}\le x\right),\qquad
 F_\tau(x)=\lim_{|t|\to\infty}F_{\tau,t}(x)=\mu_\tau([m,m+x])
 \qquad x\ge0,
\end{equation}
with \(F_\tau(x)=0\) for \(x<0\). Just above a positive threshold \(m>0\), restricting the lightest mass shell to \(E-m\le x\) admits spatial momenta \(|\mathbf p|\le\sqrt{2mx+x^2}\) occupying phase-space volume proportional to \(x^{d/2}\), so \(\lim_{x\downarrow0}x^{-d/2}F_\tau(x)>0\) holds if and only if \(\rho_{\rm KL}\) carries a discrete particle pole at \(s=m^2\), whereas a massless pole at \(m=0\) in \(d>1\) scales as \(x^{d-1}\). In \(2+1\) dimensions, two stable particles of masses \(m<M\) separated by \(\delta M=M-m\) with prepared weights \(\epsilon\) and \(1-\epsilon\) generate an explicit piecewise-smooth profile with a discontinuous slope jump of \(\tau(1-\epsilon)\) at \(x=\delta M\),
\begin{equation}\label{eq:two-pole-cdf}
 F_\tau(x)=\epsilon(1-e^{-\tau x})
   +(1-\epsilon)\bigl(1-e^{-\tau(x-\delta M)_+}\bigr),
 \qquad x\ge0,
\end{equation}
where \(y_+=\max(y,0)\). This linear threshold onset contrasts with the quadratic \((\tau x)^2/4\) onset of two pair-production channels and sharpens progressively out of the finite-time Krylov amplitudes as \(|t|/\tau\) increases, as shown in \cref{fig:vacuum-cdf}.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.96\linewidth]{figures/vacuum-cdf.pdf}
 \caption{Emergence of a heavier particle threshold in \(2+1\) dimensions for two equal-weight mass poles separated by \(\tau\delta M=9/4\). (a) Finite-time cumulative probabilities \(F_{\tau,t}(x)\) at \(u=|t|/\tau=16,128,512\) approaching the asymptotic profile \eqref{eq:two-pole-cdf}, drawn dashed. (b) Detail around the second threshold \(\tau x=9/4\), marked dotted, showing the sharpening slope discontinuity; computational details appear in \cref{app:vacuum-numerics}.}
 \label{fig:vacuum-cdf}
\end{figure}

Although the initial slope \(F_\tau'(0^+)=\tau\epsilon\) vanishes with the light pole's weight, even an arbitrarily weakly coupled light state with \(0<\epsilon\ll 1\) shifts the late-time slope \(c_\infty\) by a finite amount because it lowers the true threshold from \(M\) to \(m\). Increasing the Euclidean preparation time from \(\tau\) to \(T\) suppresses the heavier mass relative to the lighter one as \(e^{-(T-\tau)\delta M}\), so the contribution of the mass splitting to the energy variance peaks at the crossover scale \(T_*\) where both states carry equal weight:
\begin{align}
 T_*&=\tau+\frac{1}{\delta M}\log\frac{1-\epsilon}{\epsilon},\qquad
 c_0(T)-\frac{1}{T^2}
     =\frac{(\delta M)^2}{4\cosh^2[\delta M(T-T_*)/2]},
 \label{eq:light-shell-crossover}\\
 \tau c_\infty(\tau)&=\langle E\rangle_\tau-m
                    =\int_\tau^\infty c_0(T)\,\dd T.
 \label{eq:vacuum-integrated-variance}
\end{align}
As \(\epsilon\downarrow 0\), \(K_\tau(t)\) converges to \((t/\tau)^2\) uniformly on every bounded time interval and \(T_*\) recedes to infinity, yet the area under the variance peak \eqref{eq:light-shell-crossover} tends to \(\delta M\), shifting \(c_\infty\to\tau^{-2}+\delta M/\tau\).

\FloatBarrier
\subsection{Particle poles, thresholds and resonances}\label{sec:packet-poles}

Does a particle threshold singularity in \(F_\tau(x)\) remain detectable when embedded inside an already-open multiparticle scattering continuum, and what replaces it once symmetry breaking allows the particle to decay? Differentiating \eqref{eq:packet-cdf} via \eqref{eq:vacuum-kl-density} expresses the asymptotic Krylov probability density at \(E=m+x\) as an integral transform of \(\rho_{\rm KL}\):
\begin{equation}\label{eq:packet-mass-transform}
 F_\tau'(x)=\frac{b_d e^{-\tau E}}{C(\tau)}
 \int_{[0,E^2)}(E^2-s)^{\kappa-1}\rho_{\rm KL}(\dd s),
 \qquad \kappa=\frac d2,\quad b_d=\frac{|S^{d-1}|}{2(2\pi)^d}.
\end{equation}
Any state of invariant mass \(M>0\) begins contributing at \(x_M=M-m\), corresponding to Krylov site \(n\simeq(M-m)t^2/\tau\). Just above \(x_M\), at \(x=x_M+h\) with \(h\downarrow0\), a stable particle pole \(Z_M\delta(s-M^2)\) of residue \(Z_M=\rho_{\rm KL}(\{M^2\})>0\) contributes the phase-space power \(F_{\tau,\rm pole}(x_M+h)\sim[b_d e^{-\tau M}(2M)^{\kappa-1}Z_M/(\kappa C(\tau))]h^\kappa\). By contrast, a new multiparticle scattering channel opening at mass \(M\) with continuous spectral density \(r_{\rm new}(s)\sim c(s-M^2)^\eta\) and \(\eta>-1\) requires an additional integration over excess invariant mass, softening its onset by \(\eta+1\) powers of \(h\):
\begin{equation}\label{eq:packet-onset}
 F_{\tau,\rm new}(x_M+h)\sim B_{M,\eta}\,h^{\kappa+\eta+1},
 \qquad h\downarrow0.
\end{equation}

\paragraph{Universal finite-difference pole extraction and second-sheet resonances.}
Although \(\rho_{\rm KL}\) admits specialized global integral inversions in \(d=1\) and \(d=2\), derived in \cref{app:packet-singularities}, a single local finite difference of integer order \(k>\kappa\) isolates an embedded particle pole in every spatial dimension \(d\) using only one evaluation point above \(x_M\):
\begin{align}
 \Delta_h^k F_\tau(x)&=\sum_{j=0}^k(-1)^j\binom{k}{j}
 F_\tau\big(x+(1-j)h\big),\qquad h>0,
 \label{eq:packet-difference}\\
 \lim_{h\downarrow0}\frac{\Delta_h^k F_\tau(x_M)}{h^\kappa}
 &=\frac{b_d e^{-\tau M}(2M)^{\kappa-1}}{\kappa}
   \frac{Z_M}{C(\tau)}.
 \label{eq:packet-atom}
\end{align}
Because smooth contributions from lighter continuum states cancel to \(O(h^k)\) across the stencil while states heavier than \(M\) vanish at every point except \(x_M+h\), \eqref{eq:packet-atom} filters out any open background continuum; when \(Z_M=0\), taking \(k>\kappa+\eta+1\) similarly isolates the continuum threshold onset \eqref{eq:packet-onset} against a \(C^k\) background. The late-time limit \(|t|\to\infty\) must be taken before sending \(h\downarrow 0\), because dividing by \(h^\kappa\) magnifies finite-time wavepacket discretization errors, as quantified in \cref{app:packet-singularities}.

When an unstable particle acquires a finite decay rate \(\Gamma>0\), its delta function vanishes from the real-axis measure \(\rho_{\rm KL}\), so the limit \eqref{eq:packet-atom} drops identically to zero. Instead, analytically continuing the momentum-space two-point propagator \(D(p^2)=\int_0^\infty\rho_{\rm KL}(\dd s)/(p^2-s)\) across its continuum branch cut onto the second Riemann sheet exposes an isolated simple resonance pole at complex squared mass \(s_R=(M_R-\ii\Gamma/2)^2\), where \(M_R\) is the resonance mass. Because the discontinuity across the cut satisfies \(D_{\rm II}-D_{\rm I}=-2\pi\ii r^{\rm an}\), the analytically continued spectral density \(r^{\rm an}(s)\) inherits a simple pole at \(s_R\) \cite{Zwicky:2016}. Continuing the upper endpoint \((m+x)^2\) in \eqref{eq:packet-mass-transform} onto this sheet without another singularity pinching the integration contour brings the endpoint onto \(s_R\) at complex rescaled position \(x_R=M_R-m-\ii\Gamma/2\). Integrating the endpoint kernel \([(m+x)^2-s]^{\kappa-1}/(s-s_R)\) once with respect to \(x\) transforms the simple resonance pole into a dimension-dependent complex branch point at \(z=x-x_R=0\), as proved in \cref{app:packet-singularities} and checked in an explicit soluble model in \cref{app:boundary-check}:
\begin{equation}\label{eq:packet-resonance}
 F_\tau^{\rm an}(x_R+z)=H(z)+A(z)
 \begin{cases}
 z^\kappa,&d\ \text{odd},\\[1mm]
 z^\kappa\log(z/\Lambda),&d\ \text{even},
 \end{cases}
\end{equation}
where \(H(z)\) and \(A(z)\) are analytic near \(0\) with \(A(0)\ne0\) and \(\Lambda>0\) is a reference energy scale. Spatial momentum integration changes the branch-point character between square-root singularities in odd spatial dimensions and logarithmic singularities in even spatial dimensions, while fixing the complex location \(x_R=M_R-m-\ii\Gamma/2\) universally.

\paragraph{Embedded pole and narrow-width resonance in \(E_8\) magnetic Ising QFT.}
The two-dimensional critical Ising CFT perturbed by a longitudinal magnetic field \(H_{\rm mag}\) coupled to the spin operator \(\sigma\), with action \(S=S_{\rm Ising\ CFT}-H_{\rm mag}\int\dd^2y\,\sigma(y)\), provides a nonperturbative interacting testbed for both regimes. This \((1+1)\)-dimensional massive QFT is integrable and contains eight stable particles \(A_1,\dots,A_8\) ordered by mass according to the root system of the exceptional Lie algebra \(E_8\) \cite{Zamolodchikov:MagneticIsing}.\footnote{Finite-time oscillations of \(K(t)\) following quantum quenches have also been used to extract meson masses in lattice Ising chains \cite{Jiang:Confinement,Jiang:Mesons}.} Probing the vacuum with the Ising energy density operator \(\varepsilon\) sets the lowest threshold to \(m=m_1\). Higher-spin conserved charges forbid the decay \(A_4\to A_1A_1\) even though \(A_4\) lies well above the two-particle pair threshold and just below the \(A_1A_2\) threshold, \(2m_1<m_4\simeq 2.40487\,m_1<m_1+m_2\simeq 2.61803\,m_1\). Evaluating the conditional wavepacket profile \(\widehat F_\tau\) on the energy interval \(2.22<(m_1+x)/m_1<2.85\), which lies below \(m_5\simeq 2.9563\,m_1\) and has unnormalized interval weight \(D\), from the exact one-particle matrix elements \(f_j=\bra{0}\varepsilon\ket{A_j}\) and two-particle form factors \(f_{ab}\) \cite{DelfinoSimonetti:MagneticIsing} as detailed in \cref{app:packet-singularities}, the second difference \(\Delta_h^2\widehat F_\tau\) cleanly separates the embedded \(A_4\) pole from the \(A_1A_2\) scattering threshold corresponding to \(\eta=-1/2\) in \eqref{eq:packet-onset}:
\begin{equation}\label{eq:ising-onsets}
 \Delta_h^2\widehat F_\tau(m_4-m_1)\sim
 \frac{e^{-\tau m_4}|f_4|^2}{\pi D}\sqrt{\frac{2h}{m_4}},\qquad
 \Delta_h^2\widehat F_\tau(m_2)\sim
 \frac{e^{-\tau(m_1+m_2)}|f_{12}(0)|^2}{2\pi D\sqrt{m_1m_2}}\,h.
\end{equation}
As shown in \cref{fig:e8-embedded-pole}, although the opening of the \(A_1A_2\) channel is barely discernible by eye in \(\widehat F_\tau(x)\), \(\Delta_h^2\widehat F_\tau\) sharply resolves its linear \(O(h)\) scaling from the \(O(\sqrt h)\) onset of the embedded \(A_4\) particle.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.96\linewidth]{figures/e8-krylov.pdf}
 \caption{Embedded stable pole versus two-particle scattering threshold for the Ising energy operator \(\varepsilon\) at \(\tau m_1=1\). (a) Conditional late-time cumulative distribution \(\widehat F_\tau\) across \(2.22<(m_1+x)/m_1<2.85\). (b) Second differences \(\Delta_h^2\widehat F_\tau\) at the embedded \(A_4\) mass pole, marked by circles scaling as \(\sqrt h\), and at the \(A_1A_2\) threshold, marked by squares scaling linearly in \(h\), compared against the exact form-factor asymptotics \eqref{eq:ising-onsets} drawn dashed.}
 \label{fig:e8-embedded-pole}
\end{figure}

Detuning the temperature away from criticality adds \(-\lambda\int\dd^2y\,\varepsilon(y)\) to the action, breaking integrability and permitting \(A_4\to A_1A_1\) with half-width \(\gamma=\Gamma_4/2\) given in form-factor perturbation theory by \(2M_4(\lambda)\gamma\simeq 173.747\,\lambda^2\) \cite{DelfinoGrinzaMussardo:Decay}. On the analytically continued second sheet, the \(A_4\) onset moves to the complex square-root branch point \(x_4=x_c-\ii\gamma\) of \eqref{eq:packet-resonance} centered at \(x_c=M_4(\lambda)-m_1(\lambda)\). In the local Breit--Wigner limit \eqref{eq:ising-narrow-input}, with \(C_\lambda(\tau)\to C_0(\tau)\), the delta function at \(m_4\) broadens into a Lorentzian proportional to \(\gamma/[(M-M_4(\lambda))^2+\gamma^2]\). Convolving this Lorentzian peak with the \((1+1)\)-dimensional square-root phase-space onset rounds the profile on the width scale \(x-x_c=\gamma v\) into a universal scaling function, proved in \cref{app:packet-singularities} with \(B_4=e^{-\tau m_4}|f_4|^2\sqrt{2/m_4}/[\pi C_0(\tau)]\):
\begin{align}
 \lim_{\lambda\to0}
 \frac{F_{\tau,\lambda}(x_c+\gamma v)-F_{\tau,\lambda}(x_c)}
 {B_4\sqrt{\gamma}}
 &=\mathcal P(v):=\Re\sqrt{v+\ii}-\frac{1}{\sqrt2},
 \label{eq:ising-rounded}\\
 \lim_{\lambda\to0}
 \frac{\Delta_{y\gamma}^2F_{\tau,\lambda}(x_c)}
 {B_4\sqrt{y\gamma}}
 &=\mathcal D(y):=
 \frac{\sqrt{1+\sqrt{1+y^2}}-\sqrt2}{\sqrt y},\qquad y=\frac{h}{\gamma}>0.
 \label{eq:ising-resolution}
\end{align}
\Cref{fig:ising-width} displays the resulting resolution crossover: coarse energy windows \(h\gg\gamma\), where \(y\gg1\) and \(\mathcal D(y)\to 1\), recover the full residue of the parent stable particle, whereas windows narrower than the decay width, \(h\ll\gamma\), resolve a smooth continuum density with \(\mathcal D(y)\sim y^{3/2}/(4\sqrt2)\to 0\).

\begin{figure}[!htbp]
 \centering
\begin{tikzpicture}
 \pgfplotsset{lineplot/.style={
   width=.454\linewidth,height=.303\linewidth,
   tick label style={font=\footnotesize},label style={font=\small},
   clip=false,axis lines*=left,axis line style={line width=.45pt},
   tick align=outside,minor tick num=0,
   legend style={draw=none,font=\footnotesize,fill=none,
                 at={(.02,.98)},anchor=north west},
   legend cell align=left}}
 \begin{axis}[lineplot,name=leftpanel,
   xmin=-4,xmax=4,ymin=-.65,ymax=2.14,
   xtick={-4,-2,0,2,4},ytick={-.5,0,.5,1,1.5,2},
   xlabel={\(v=(x-x_c)/\gamma\)},ylabel={\(\mathcal P(v)\)}]
 \node[anchor=south west,inner sep=1pt] at (rel axis cs:0,1.025) {(a)};
 \addplot[black!75,densely dashed,thick,domain=-4:4,samples=201] {sqrt(max(x,0))};
 \addlegendentry{stable pole}
 \addplot[blue!60!black,very thick,domain=-4:4,samples=101] {sqrt((sqrt(1+x*x)+x)/2)-sqrt(0.5)};
 \addlegendentry{resonance}
 \end{axis}
 \begin{semilogxaxis}[lineplot,at={($(leftpanel.east)+(.128\linewidth,0)$)},anchor=west,
    xmin=.01,xmax=10000,ymin=0,ymax=1.065,
    xtick={.01,1,100,10000},ytick={0,.25,.5,.75,1},
    xlabel={\(y=h/\gamma\)},ylabel={\(\mathcal D(y)\)}]
 \node[anchor=south west,inner sep=1pt] at (rel axis cs:0,1.025) {(b)};
 \addplot[black!75,densely dashed,thick] coordinates {(.01,1) (10000,1)};
 \addplot[blue!60!black,very thick,domain=-2:4,samples=101,variable=\t]
 ({10^\t},{(sqrt(1+sqrt(1+10^(2*\t)))-sqrt(2))/sqrt(10^\t)});
 \end{semilogxaxis}
\end{tikzpicture}
 \caption{Narrow-width crossover of the decaying \(A_4\) resonance. (a) Rounded real-axis profile \(\mathcal P(v)\) from \eqref{eq:ising-rounded} compared with the sharp integrable onset \(\sqrt{v_+}\) drawn dashed. (b) Normalized second-difference response \(\mathcal D(y)\) from \eqref{eq:ising-resolution} as a function of \(y=h/\gamma\), crossing over from the stable-particle plateau \(\mathcal D\to1\) at coarse resolution \(h\gg\gamma\) to smooth-continuum suppression \(\mathcal D\propto(h/\gamma)^{3/2}\) at fine resolution \(h\ll\gamma\).}
 \label{fig:ising-width}
\end{figure}

\FloatBarrier
\subsection{Thermofield doubles in JT gravity and BTZ}\label{sec:tfd-gravity}

Evolving the canonical thermofield double state \(\ket{\mathrm{TFD}_\beta}=Z(\beta)^{-1/2}\sum_j e^{-\beta E_j/2}\ket{E_j}_L\ket{E_j}_R\) of a doubled quantum system by total boundary time \(t=t_L+t_R\) produces the exact same Euclidean-damped state propagation problem at preparation scale \(\tau=\beta\):
\begin{equation}\label{eq:tfd-return}
 \psi_0(t)=\frac{Z(\beta+\ii t)}{Z(\beta)}
 =\int e^{-\ii tE}\,\dd\mu_\beta(E),\qquad
 \dd\mu_\beta(E)=\frac{e^{-\beta E}}{Z(\beta)}\,\dd\rho(E),
\end{equation}
where \(\rho\) is the single-boundary density of states.

\paragraph{Wormhole length fluctuations on the JT disk.}
In two-dimensional JT gravity at leading disk topology, cutting the Euclidean thermal disk in half prepares the gravitational thermofield double known as the Hartle--Hawking state. Boundary time-reparametrization fluctuations governed by the Schwarzian action with coupling \(C_{\rm Sch}>0\) fix the continuous density of states above \(m=0\) to \(\rho_{\rm disk}(E)\propto\sinh(2\pi\sqrt{2C_{\rm Sch}E})\) and the partition function to \(Z_{\rm disk}(\beta)\propto\beta^{-3/2}e^{2\pi^2C_{\rm Sch}/\beta}\) \cite{StanfordWitten:Schwarzian,Saad:JT}. Because \(\rho_{\rm disk}(E)\) grows subexponentially in \(E\), the Boltzmann factor \(e^{-\beta E}\) ensures that \cref{eq:ray-upper-input,eq:ray-lower-input} hold with \(\tau=\beta\), rigorously confirming the quadratic scaling anticipated from finite-time series and numerical fits \cite{Balasubramanian:2022,Basu:JTDisk} and identifying the early-time and late-time slopes with the heat capacity \(C_V\) and mean thermal energy:
\begin{equation}\label{eq:jt-disk-endpoints}
 \beta^2 c_0=C_V=\frac32+\frac{4\pi^2 C_{\rm Sch}}{\beta},\qquad
 \beta^2 c_\infty=\beta\langle E\rangle_\beta=\frac32+\frac{2\pi^2 C_{\rm Sch}}{\beta}.
\end{equation}
The one-loop fluctuation prefactor \(\beta^{-3/2}\) contributes \(3/2\) equally to both dimensionless slopes, leaving a purely classical decrease \(\beta^2(c_0-c_\infty)=S_{\rm cl}(\beta)-S_{\rm cl}(2\beta)=\frac12[S_{\rm cl}(\beta)-S_0]\) governed by the semiclassical black-hole entropy \(S_{\rm cl}(\beta)=S_0+4\pi^2C_{\rm Sch}/\beta\).

In the bulk spatial geometry, the one-sided Hamiltonian \(H_L=(p_\ell^2+e^{-\ell})/(2C_{\rm Sch})\) governs the renormalized geodesic length \(\ell\) of the wormhole joining the left and right boundaries \cite{HarlowJafferis:JT,PeningtonWitten:JT}. Once the wavepacket moves into the asymptotic region \(\ell\gg1\) where the exponential potential \(e^{-\ell}\) vanishes, an energy eigencomponent \(E\) travels ballistically at speed \(\dot\ell=\sqrt{2E/C_{\rm Sch}}\), whereas \eqref{eq:vacuum-ray-law} drives the Krylov chain position quadratically with slope \(E/\beta\), as proved in \cref{app:jt-length}:
\begin{align}
 \frac{\ell_t}{|t|}\xrightarrow{\rm law}\sqrt{\frac{2E}{C_{\rm Sch}}},
 \qquad
 \frac{\beta n_t}{t^2}&\xrightarrow{\rm law} E,
 \qquad E\sim\mu_\beta\quad\text{as }|t|\to\infty,
 \label{eq:jt-two-profiles}\\
 K_{\rm JT}(t)\sim\frac{C_{\rm Sch}}{2\beta}\langle\ell(t)^2\rangle_\beta
 &\sim\left(\frac{2\pi^2 C_{\rm Sch}}{\beta^3}+\frac{3}{2\beta^2}\right)t^2.
 \label{eq:jt-length-complexity}
\end{align}
Because geodesic length scales with \(\sqrt E|t|\) while chain site scales with \(Et^2\), Hartle--Hawking state complexity is locked to the second moment \(\langle\ell(t)^2\rangle_\beta\) of wormhole length, including its \(O(t^2)\) quantum length variance, rather than to the first moment \(\langle\ell(t)\rangle_\beta\) found in DSSYK \cite{Heller:ChordLength,Chakraborty:LateMoments}. In DSSYK, the chord-number basis is generated by the infinite-temperature state, and the bounded Lanczos hopping amplitudes imply at most linear growth of the mean chord number, \(\langle n_t\rangle_\beta=O(|t|)\). By contrast, the JT disk constructs its Krylov basis directly from the finite-temperature Hartle--Hawking state whose unbounded hoppings grow linearly as \(b_n\propto n/\beta\).

\paragraph{The classical BTZ thermofield double.}
For a two-dimensional CFT of central charge \(c\) on a circle of circumference \(L\) in its high-temperature black-hole regime \(\beta<L\), the classical nonrotating BTZ saddle gives partition function \(Z_{\rm B}(\beta)=e^{a/\beta}\) with \(a=\pi cL/6\) and Bekenstein--Hawking entropy \(S_{\rm BH}=2a/\beta\) \cite{Bhattacharya:BTZState}. Expanding \(Z_{\rm B}(\beta+\ii t)/Z_{\rm B}(\beta)\) reveals a zero-energy atom \(e^{-S_{\rm BH}/2}\delta_0\) at the threshold of the continuum, so the canonical measure \(\mu_{\rm B}\) is not absolutely continuous as assumed in \cref{sec:quadratic-law}. Matching \(2\pi^2 C_{\rm Sch}=a\), however, connects \(\mu_{\rm B}\) directly to the JT disk measure \(\mu_{\rm JT}\) through a Poisson-weighted mixture of gamma distributions \(G_j=\operatorname{Gamma}(j,\beta)\), with \(G_0=\delta_0\), and probability convolution with \(G_{3/2}\):
\begin{align}
 \mu_{\rm B}&=e^{-a/\beta}\sum_{j=0}^\infty\frac{(a/\beta)^j}{j!}G_j,\qquad
 \mu_{\rm JT}=\mu_{\rm B}*G_{3/2},
 \label{eq:btz-state-measure}\\
 \frac{a}{\beta}\left(\frac t\beta\right)^2&<K_{\rm B}(t)
 \le K_{\rm JT}(t)-\frac32\left(\frac t\beta\right)^2,\qquad t\ne0.
 \label{eq:btz-state-squeeze}
\end{align}
The mixture bound \eqref{eq:mixture-principle} with \(K_{G_j}(t)=j(t/\beta)^2\) is strict for \(t\ne0\) because the return amplitudes of the components differ (\cref{app:threshold-mixtures}). The upper bound follows from convolution superadditivity \eqref{eq:convolution-bound}. By \eqref{eq:jt-disk-endpoints}, both bounds have the same leading coefficient. The corresponding tail comparison \eqref{eq:btz-mixture-tail} gives the full limiting distribution:
\begin{align}
 \lim_{t\to0}\frac{K_{\rm B}(t)}{(t/\beta)^2}&=S_{\rm BH},\qquad
 \lim_{|t|\to\infty}\frac{K_{\rm B}(t)}{(t/\beta)^2}=\frac{S_{\rm BH}}{2},
 \label{eq:btz-state-endpoints}\\
 \frac{\beta n_t}{t^2}&\xrightarrow[|t|\to\infty]{\rm law} E,\qquad
 E\sim\mu_{\rm B},\qquad \mathbb P(E=0)=e^{-S_{\rm BH}/2}.
 \label{eq:btz-state-law}
\end{align}
In the classical BTZ saddle, weight \(1-e^{-S_{\rm BH}/2}\) escapes quadratically while weight \(e^{-S_{\rm BH}/2}\) remains near the rescaled origin. Yet any exact finite-volume CFT partition function is a discrete sum over quantized energy levels rather than a continuous saddle integral, raising a fundamental question: when does a discrete energy spectrum genuinely trap the Krylov wavepacket?

\section{Confinement and escape on the Krylov chain}\label{sec:confinement}

Replacing a semiclassical continuum by discrete energy levels, or inspecting the leading large-\(n\) slopes of the Lanczos sequence \((a_n,b_n)\), is frequently assumed to settle whether Krylov complexity remains confined, meaning uniformly bounded for all time as \(\sup_t K(t)<\infty\), or grows without bound. Before turning to thermal deconfinement, we establish the sharp spectral and chain-potential mechanisms that govern escape versus confinement.

\subsection{Continuous escape versus discrete level resolution}\label{sec:continuous}\label{sec:discrete}

Any spectral probability measure decomposes uniquely into a pure-point part and a continuous part, \(\mu=\mu_{\pp}+\mu_{\rm cont}\), where \(\mu_{\pp}=\sum_j w_j\delta_{E_j}\) sums over countable eigenvalues \(E_j\) with normalized Krylov eigenvectors \(u_j\) satisfying \(\braket{K_n|u_j}=\sqrt{w_j}\,p_n(E_j)\), while \(\mu_{\rm cont}\) assigns zero weight to every single point and carries total continuous weight \(c=\mu_{\rm cont}(\R)=1-\sum_j w_j\). Time-averaging any fixed tail probability \(Q_R(t)\) via Wiener's theorem eliminates all off-diagonal energy differences, as proved in \cref{app:projection-average} \cite{Teschl:QM}:
\begin{equation}\label{eq:tail-average-main}
 \lim_{T\to\infty}\frac1T\int_0^T Q_R(t)\,\dd t
 =c+\sum_j w_j\norm{(\Id-P_R)u_j}^2\ge c.
\end{equation}
Because \(K(t)\ge R\,Q_R(t)\) holds for arbitrarily large \(R\), any nonzero continuous weight \(c>0\) forces the infinite-time average \(\Kbar(T):=T^{-1}\int_0^T K(t)\dd t\) to diverge to \(+\infty\); confinement \(\sup_t K(t)<\infty\) is therefore impossible unless \(\mu\) is pure point with \(c=0\). When the absolutely continuous component \(\dd\mu_{\ac}(E)=w(E)\dd E\), the portion of \(\mu_{\rm cont}\) possessing an integrable density with respect to \(\dd E\), carries positive weight \(a=\mu_{\ac}(\R)>0\), the absolutely continuous part of each fixed-site amplitude vanishes at late times by the Riemann--Lebesgue lemma, while Last's quantum-transport estimate \cite{Last:1996} forces at least linear time-averaged growth \(\Kbar(T)\gtrsim T\), as detailed in \cref{app:ac-escape}:
\begin{equation}\label{eq:ac-pointwise}
 \liminf_{|t|\to\infty}Q_R(t)\ge a\quad\text{at fixed }R,\qquad
 \lim_{|t|\to\infty}K(t)=+\infty.
\end{equation}

Crucially, the converse fails: a pure-point spectrum with \(c=0\) does not guarantee confinement, even when the seed measure has a positive exponential moment and the Gibbs trace is finite at every positive temperature. In the polynomial variational problem \eqref{eq:best-approximation}, separating two nearby eigenvalues \(E_j\) and \(E_j+\epsilon_j\) once their relative phase reaches \(e^{-\ii\epsilon_j t}=-1\) requires trial polynomials to vary by an amount of order unity across an interval of width \(\epsilon_j\). Grouping integer energies \(j\ge0\) with exponentially decaying weights \(v_j=\frac38\,4^{-j}\) into super-exponentially close doublets of splitting \(\epsilon_j=(2R_j)^{-2R_j}\) with \(R_j=16^{j+1}\), analyzed in \cref{app:doublet}, prevents any normalized polynomial of degree below \(R_j\) from varying across \(\epsilon_j\) and forces at least half of the doublet's dephased probability beyond site \(R_j\):
\begin{equation}\label{eq:doublet-divergence}
 \lim_{T\to\infty}\frac1T\int_0^T Q_{R_j}(t)\,\dd t\ge\frac{v_j}{2},\qquad
 \liminf_{T\to\infty}\Kbar(T)\ge\frac{R_j v_j}{2}=3\cdot 4^j\xrightarrow[j\to\infty]{}+\infty.
\end{equation}
Evaluated along the beat sequence \(t_j=\pi/\epsilon_j\), every lower doublet returns in phase with the seed so that \(\norm{\ket{\Phi(t_j)}-\ket{K_0}}^2\le 2\cdot 4^{-j}\to 0\), yet the \(j\)-th doublet simultaneously drives \(K(t_j)\ge 6\cdot 4^j\to\infty\). Hilbert-space norm recurrence thus coexists with unbounded Krylov complexity, providing a chain realization of the distinction between pure-point spectrum and dynamical localization \cite{delRio:1995,delRio:1996} and anticipating the doublet growth found for exceptional irrational dimensions in symmetric orbifold CFTs in \cref{sec:large-N-late-times}.

For a pure-point measure \(\mu=\sum_j w_j\delta_{E_j}\), we obtain a sufficient condition for confinement on an infinite chain by comparing the seed weights \(w_j\) with the mean Krylov positions \(\ell_j\) of the individual eigenstates \(u_j\), extending the spectral-resolution approach of finite-dimensional studies \cite{Balasubramanian:LateTimes,Lucas:2026}:
\begin{align}
 \ell_j&:=\sum_{n\ge0}n|\braket{K_n|u_j}|^2
 =\sum_{R\ge1}\norm{(\Id-P_R)u_j}^2,\qquad
 S:=\sum_j\sqrt{w_j\ell_j},
 \label{eq:weighted-criterion}\\
 \sqrt{K(t)}&\le\sum_j\sqrt{w_j}\,\norm{\hat n^{1/2}u_j}=S.
 \label{eq:uniform-s}
\end{align}
Whenever \(S<\infty\), \(K(t)\) is uniformly bounded and almost periodic in time, that is, for each \(\varepsilon>0\), every sufficiently long interval contains a shift \(s\) with \(\sup_t|K(t+s)-K(t)|<\varepsilon\); in particular, \(K(t)\) returns arbitrarily close to zero at arbitrarily late times and fluctuates around the diagonal time average \(K_{\diag}=\lim_{T\to\infty}\Kbar(T)=\sum_j w_j\ell_j\), as proved in \cref{app:weighted-proof,app:plateau-proof}. Filtering single eigenstates over finite time windows while bounding \(Q_R(t)\) exponentially via \eqref{eq:conformal-bound} shows that a uniform minimum level spacing together with a two-sided exponential moment guarantees \(S<\infty\):
\begin{equation}\label{eq:separated-criterion}
 \inf_{j\ne k}|E_j-E_k|>0,\qquad
 \sum_j w_j e^{s|E_j|}<\infty\quad\text{for some }s>0
 \quad\Longrightarrow\quad S<\infty.
\end{equation}
The discrete normal-mode towers of thermal AdS satisfy \eqref{eq:separated-criterion} directly, while generalizations allowing subexponentially or super-exponentially shrinking level spacings are established in \cref{app:discrete-boundedness,app:bilateral}.

\subsection{Finite-volume crossover and fragility of Lanczos slopes}\label{sec:finite-cft}\label{sec:benchmarks}

A two-dimensional CFT primary of scaling dimension \(\Delta=\eta/2\) prepared at Euclidean scale \(\tau\) on a spatial circle of circumference \(L\) illustrates how a uniform spectral gap \(\Delta E=2\pi/L\) arrests infinite-volume quadratic growth \cite{Caputa:Modular,Caputa:Quenches}. Its quantized energies \(E_j=(\Delta+j)(2\pi/L)\) satisfy \eqref{eq:separated-criterion}, and the associated Meixner orthogonal polynomials yield exact periodic complexity \(K_L(t)=2\Delta\sin^2(\pi t/L)/\sinh^2(\pi\tau/L)\), reviewed in \cref{app:cylinder}. Dividing by the infinite-line growth \(2\Delta(t/\tau)^2\) gives the finite-volume crossover ratio
\begin{equation}\label{eq:cylinder-limit}
 \frac{K_L(t)}{2\Delta(t/\tau)^2}
 =\left[\frac{\sin(\pi t/L)}{\pi t/L}\,
        \frac{\pi\tau/L}{\sinh(\pi\tau/L)}\right]^2,\qquad t\ne0.
\end{equation}
At fixed \(\tau\), the circle follows the infinite-line quadratic law throughout \(|t|\ll L\) before rephasing at multiples of the light-crossing period \(L\) from peak height \(\sim 2\Delta(L/\pi\tau)^2\); in the joint limit \(L,|t|\to\infty\) at fixed ratio \(|t|/L\to u\), \(\tau n_t/t^2\) converges in distribution to \([(\sin\pi u)/(\pi u)]^2 E\) with \(E\sim\operatorname{Gamma}(2\Delta,\tau)\).

How is this finite-volume arrest encoded in the Lanczos sequence, and how reliably do large-\(n\) Lanczos slopes predict confinement? Applying the staggered phase transformation \(U\ket{K_n}=(-1)^n\ket{K_n}\) leaves site probabilities and \(K(t)\) invariant while splitting the expectation value of \(UJU^\dagger\) into a nonnegative discrete kinetic energy plus an effective on-site potential \(V_n\):
\begin{equation}\label{eq:kinetic-potential}
 \braket{u,UJU^\dagger u}
 =\sum_{n\ge0}b_{n+1}|u_{n+1}-u_n|^2
  +\sum_{n\ge0}V_n|u_n|^2,
 \qquad V_n=a_n-b_n-b_{n+1}.
\end{equation}
Whenever \(V_n\to+\infty\) as \(n\to\infty\), energy conservation traps low-energy states and forces a purely discrete spectrum \cite{Cojuhari:2007}, whereas \(V_n\to-\infty\) with \(b_n=O(n)\) renders the spectrum unbounded below, as shown in \cref{app:jacobi-slopes}. For \(b_n=O(n)\), the stronger condition \(V_n\ge v(n+1)^r-C\) with \(v>0\) and \(0<r\le1\) guarantees that \(K(t)\) is uniformly bounded and almost periodic. On the CFT circle, the diagonal slope \(a_n\sim(2\pi/L)\coth(\pi\tau/L)\,n\) strictly exceeds twice the hopping slope \(2b_n\sim(2\pi/L)\operatorname{csch}(\pi\tau/L)\,n\), creating a linear confining ramp \(V_n/n\to(2\pi/L)\tanh[\pi\tau/(2L)]\sim\pi^2\tau/L^2\) that flattens out only as \(L\to\infty\).

More strikingly, when the leading linear slopes match via \(a_n\sim 2\alpha n\) and \(b_n\sim\alpha n\), subleading terms in \(n\) completely decide whether the wavepacket escapes or stays confined. Expanding \(a_n=2\alpha n+A_r n^r+o(n^r)\) and \(b_n=\alpha n+B_r n^r+o(n^r)\) for \(0<r<1\) gives \(V_n=(A_r-2B_r)n^r+o(n^r)\), so any lower-bounded generator carrying continuous spectral weight must satisfy the cancellation condition at the order considered:
\begin{equation}\label{eq:subleading-cancellation}
 J\ge m\Id,\qquad \mu_{\rm cont}(\R)>0
 \quad\Longrightarrow\quad A_r=2B_r.
\end{equation}
This identity explains why the subleading \(O(\sqrt n)\) terms in \(a_n\) and \(2b_n\) found for the JT gravity disk \cite{Basu:JTDisk} cancel identically inside \(V_n\). 

Now fix \(0<r<1\) and consider the chain with \(b_n=\alpha n\) and
\(a_n=\alpha(2n+1)+v(n+1)^r\), where \(\alpha>0\). At \(v=0\),
\eqref{eq:gamma-complexity} gives \(K_0(t)=\alpha^2t^2\). For every
\(v>0\), \(K_v(t)\) is uniformly bounded and almost periodic, with
\(\sup_t K_v(t)\le 2(\alpha/v)^2+(1+\sqrt2)\alpha/v\) at \(r=1/2\) (\cref{app:jacobi-confinement}). 

For Hermitian thermal operators, reflection symmetry of the frequency
measure fixes \(a_n=0\). We can instead stagger the hopping,
\(b_n=\alpha n+(-1)^n v n^r\), with \(0<r<1\) and \(0\le v<\alpha\).
The unstaggered chain has \(K_0(t)=\sinh^2(\alpha t)\) by
\eqref{eq:sl2-complexity} at \(\eta=1\). Here too, \(K_v(t)\) is uniformly
bounded and almost periodic for every \(0<v<\alpha\), with
\(\sup_t K_v(t)\le(\alpha/v)^2\) at \(r=1/2\).

In both examples a growing effective potential confines the wavepacket.
The correction to \(a_n\) gives \(V_n=v(n+1)^r\) directly in
\eqref{eq:kinetic-potential}. With staggered hopping, the alternating
terms nearly cancel in \(V_n=-\alpha(2n+1)+O(n^{r-1})\). The confining
potential emerges upon squaring \(J\): on both the even and the odd
Krylov chains, \(J^2\) has an effective potential
\(W_n\sim 4v^2n^{2r}\) (\cref{app:staggered-hopping}).

\section{Thermal operator growth and deconfinement}\label{sec:hawking-page}

Whereas a local vacuum excitation on a circle can spread indefinitely only by sending the circumference \(L\to\infty\), a thermal operator in holographic CFTs undergoes a sharp dynamical transition at fixed spatial volume across the Hawking--Page phase transition, where the dominant bulk saddle switches from a thermal gas in anti-de Sitter space to an absorbing black hole \cite{HawkingPage1983,Witten1998,Avdoshkin:QFT,IizukaNishida:IPII,Anegawa:2024}. We first derive the late-time exponential wavepacket law and its algebraic sensitivity to high-frequency horizon absorption, and then apply it to \(\operatorname{Sym}^N\) compact-boson orbifolds in AdS\(_3\)/CFT\(_2\) and scalar wave absorption in global AdS\(_5\)--Schwarzschild, closing with the non-commutativity of the large-\(N\) and late-time limits.

\subsection{Exponential spreading, the late-time prefactor and UV sensitivity}\label{sec:thermal-spreading}\label{sec:thermal-prefactor}

For any thermal operator whose connected Euclidean two-point function \(G_E(T)\) in \eqref{eq:euclidean-thermal-definition} is finite on \(0<T<\beta\), the Wightman frequency measure \(\mu_{\beta,\mathcal O}\) in \eqref{eq:thermal-frequency-measure} has finite two-sided exponential moments \(\int e^{s|\omega|}\dd\mu_{\beta,\mathcal O}\le[G_E(\beta/2-s)+G_E(\beta/2+s)]/G_E(\beta/2)<\infty\) for all \(0<s<\beta/2\) and obeys \(\lambda_K\le 2\pi/\beta\) on both sides of the transition. Below the Hawking--Page temperature, thermal AdS supports discrete normal-mode towers at paired frequencies \(\pm\Omega_j\) with \(\Omega_j>0\) and residues \(c_j\),
\begin{equation}\label{eq:hp-thermal-towers}
 \mu_{\rm A}=\sum_{j\ge0} w_j(\delta_{\Omega_j}+\delta_{-\Omega_j}),\qquad
 w_j=\frac{c_j}{\mathcal Z_{\rm A}\,2\sinh(\beta\Omega_j/2)},\qquad
 2\sum_{j\ge0} w_j=1.
\end{equation}
Whenever distinct normal-mode frequencies maintain a uniform positive gap, \eqref{eq:separated-criterion} confines \(K(t)\) to bounded, almost periodic motion.

Above the transition, horizon absorption turns the spectrum into a continuous frequency density \(w(\omega)\) across the entire real axis. With no lower spectral edge from which to measure excess energy, we compare \(w(\omega)\) against the soluble \(\mathfrak{sl}(2,\R)\) Meixner--Pollaczek density \(w_{\eta,\alpha}(\omega)\) in \eqref{eq:sl2-density} at \(\alpha=\pi/\beta\), choosing \(\eta>0\) to match the high-frequency power-law tail \(w_{\eta,\alpha}(\omega)\propto|\omega|^{\eta-1}e^{-\beta|\omega|/2}\). Defining the spectral density ratio \(\varrho(\omega)=w(\omega)/w_{\eta,\alpha}(\omega)\), the comparison principle \eqref{eq:comparison-principle} traps \(K_\mu(t)\) at all times whenever \(\varrho\) is bounded above and away from zero:
\begin{equation}\label{eq:hp-general-comparison}
 0<c\le\varrho(\omega)\le C<\infty\quad\text{almost everywhere}
 \quad\Longrightarrow\quad
 c\eta\sinh^2(\alpha t)\le K_\mu(t)\le C\eta\sinh^2(\alpha t).
\end{equation}
Letting the polynomial cutoff scale exponentially with time as \(R=\lfloor y e^{2\alpha|t|}\rfloor+1\) for \(y>0\) shows that the entire rescaled wavepacket \(e^{-2\alpha|t|}n_t\) converges in distribution, together with all positive moments of order \(s>0\), on the universal thermal scale \(e^{2\alpha|t|}=e^{2\pi|t|/\beta}\):
\begin{align}
 e^{-2\alpha|t|}n_t&\xrightarrow[|t|\to\infty]{\rm law} Y_\varrho,\qquad
 \mathbb E[Y_\varrho]=\mathcal A[\varrho],
 \label{eq:mp-position-law}\\
 \lim_{|t|\to\infty}e^{-2\alpha|t|}K_\mu(t)
 &=\mathcal A[\varrho]\in\big[\tfrac14 c\eta,\tfrac14 C\eta\big],
 \label{eq:mp-growth-limit}\\
 \mathbb E[Y_\varrho^s]&=\frac{\Gamma(\eta+s)}{4^s\Gamma(\eta)}
   \int_\R w_{\eta+s,\alpha}(\omega)
     \exp\!\big[(P_{s\alpha}*\log\varrho)(\omega)\big]\,\dd\omega,
 \qquad s>0,
 \label{eq:mp-mellin-law}
\end{align}
where \((P_a*\log\varrho)(\omega)=\int_\R a\log\varrho(\omega')\,\dd\omega'/\{\pi[(\omega-\omega')^2+a^2]\}\) denotes the Poisson Lorentzian average of \(\log\varrho\) of half-width \(a\), and at \(\varrho\equiv 1\) the rescaled variable \(4Y_1\) follows a unit-rate gamma distribution of shape \(\eta\). Evaluating \eqref{eq:mp-mellin-law} at \(s=1\) yields the exact late-time prefactor of exponential complexity growth:
\begin{equation}\label{eq:hp-poisson-prefactor}
 \mathcal A[\varrho]=\frac{\eta}{4}\int_\R w_{\eta+1,\alpha}(\omega)
       \exp\!\big[(P_\alpha*\log\varrho)(\omega)\big]\,\dd\omega.
\end{equation}

Why does a geometric mean \(\exp(P_\alpha*\log\varrho)\) rather than a linear average govern late-time thermal growth? For an even density, the short-time curvature \(c_0=K''(0)/2=b_1^2=\int\omega^2 w(\omega)\dd\omega\) takes an arithmetic frequency average weighted directly by \(w(\omega)\) and is therefore dominated by thermal frequencies \(|\omega|\sim\beta^{-1}\). At late times, however, projecting onto polynomials of degree below \(y e^{2\alpha|t|}\) imposes a sharp one-sided spatial cutoff in the logarithmic position coordinate \(q=\log y\). Absorbing the weight ratio \(\varrho\) without leaking probability across that one-sided cutoff requires factoring \(\varrho\) into an outer analytic multiplier, meaning a zero-free complex-analytic function in the upper half-plane whose squared modulus on the real axis equals \(\varrho\), as carried out in \cref{app:hp-growth-coefficient}. Computing the mean position shifts the conjugate frequency into the upper half-plane by \(\ii\alpha\), where the logarithm of the squared modulus of the outer factor is the Poisson integral of \(\log\varrho\). Because forming the ratio \(\varrho=w/w_{\eta,\alpha}\) cancels the exponential Boltzmann suppression \(e^{-\beta|\omega|/2}\), perturbing the normalized density around narrow frequency bands \(\pm\Omega\) via \(w_\epsilon\propto e^{\epsilon h(\omega)}w(\omega)\) exposes a dramatic contrast between early-time and late-time ultraviolet sensitivity, derived in \cref{app:hp-growth-coefficient}:
\begin{equation}\label{eq:thermal-log-response}
 \begin{aligned}
 \partial_\epsilon\log c_0(\epsilon)\big|_0
   &=\int_\R h(\omega)\bigl(\omega^2/c_0-1\bigr)w(\omega)\,\dd\omega,\\
 \partial_\epsilon\log\mathcal A[\varrho_\epsilon]\big|_0
   &=\int_\R h(\omega)D_\varrho(\omega)\,\dd\omega,
 \qquad D_\varrho(\omega)=(P_\alpha*q_\varrho)(\omega)-w(\omega)
 \sim\frac{1}{\beta\omega^2}\quad\text{as }|\omega|\to\infty,
 \end{aligned}
\end{equation}
where \(q_\varrho=(\eta/4\mathcal A[\varrho])w_{\eta+1,\alpha}\exp(P_\alpha*\log\varrho)\). Whereas the initial curvature \(c_0\) is exponentially blind to high-frequency physics due to \(w(\omega)\propto e^{-\beta|\omega|/2}\), the late-time prefactor \(\log\mathcal A[\varrho]\) retains heavy-tailed algebraic sensitivity decaying only as \(1/(\beta\omega^2)\).

\subsection{Thermal AdS and compact BTZ from a symmetric orbifold}\label{sec:hp-btz}

In three-dimensional holographic duality on a boundary torus of spatial circumference \(L=2\pi R\) and Euclidean thermal period \(\beta\), exchanging the spatial and thermal cycles maps the thermal-AdS propagator to the nonrotating compact-BTZ black-hole propagator \cite{Kraus:Thermal}, and symmetric product orbifold CFTs reproduce both gravitational image sums at large central charge \cite{Belin:Orbifold}. To watch black-hole growth emerge microscopically from discrete finite-\(N\) lines, consider the symmetric orbifold \(\operatorname{Sym}^N(\mathcal C_\Delta)=\mathcal C_\Delta^{\otimes N}/S_N\) of central charge \(c=N\), built by taking \(N\) copies of a \(c=1\) compact free boson \(\mathcal C_\Delta\) and identifying configurations related by copy permutations in \(S_N\). Tuning the compactification radius of the boson so that unit-momentum vertex operators \(V_\pm\) carry scaling dimension \(\Delta>0\), we probe the thermal state with the permutation-symmetric Hermitian scalar \(O_N=(2N)^{-1/2}\sum_{i=1}^N(V_{+,i}+V_{-,i})\), whose Euclidean correlator \(G_{E,N}(\tau,x)=\langle O_N(\tau,x)O_N(0,0)\rangle_\beta\) fixes the return amplitude and exact pure-point thermal measure
\begin{equation}\label{eq:orbifold-trace}
 C_N(t)=\frac{G_{E,N}(\beta/2+\ii t,0)}{G_{E,N}(\beta/2,0)},\qquad
 \mu_N=\frac{\sum_{a,b}e^{-\beta(E_a+E_b)/2}
          |\bra{b}O_N\ket{a}|^2\,\delta_{E_b-E_a}}
          {Z_N G_{E,N}(\beta/2,0)}.
\end{equation}
In the orbifold theory, boundary conditions around the spatial circle are labeled by twisted sectors in which traversing distance \(L\) permutes the \(N\) boson copies; decomposing that permutation into disjoint cycles of length \(l\in\{1,\dots,N\}\) sews \(l\) copies together into a single boson on a circle of length \(lL\). Because \(O_N\) acts on one cycle of length \(l\) at a time, shifting its quantized momentum charge \(p\mapsto p\pm 1\) at fixed winding while changing harmonic oscillator occupation numbers by integers \(k\in\mathbb Z\), the atoms of \(\mu_N\) lie at the frequencies derived in \cref{app:orbifold-lines}:
\begin{equation}\label{eq:orbifold-atoms}
 \omega=\frac{(2p+1)\Delta+k}{lR},\qquad
 p,k\in\mathbb Z,\quad 1\le l\le N,
\end{equation}
every one of which carries strictly positive thermal weight at finite \(\beta\). When \(\Delta=a/q\) is rational in lowest terms, all spectral lines rephase simultaneously at the exact first-return time
\begin{equation}\label{eq:orbifold-first-return}
 T_N=\min\{t>0:K_N(t)=0\}=
 \begin{cases}
 qL/\gcd(q,2),&N=1,\\
 qL\,\operatorname{lcm}(1,\ldots,N),&N\ge2,
 \end{cases}
\end{equation}
which grows exponentially as \(T_N=qL e^{N+o(N)}\) by the prime number theorem, whereas for irrational \(\Delta\) the frequencies \eqref{eq:orbifold-atoms} form a dense subset of \(\R\) and never rephase exactly. Because the frequency locations \eqref{eq:orbifold-atoms} do not depend on temperature, the Hawking--Page transition as \(N\to\infty\) is driven entirely by a collective reorganization of thermal weights across these lines.

\paragraph{Large-\(N\) emergence of thermal AdS and compact BTZ.}
In Euclidean time, summing over permutation sectors rewrites \(G_{E,N}(\tau,x)\) as a sum over connected \(n\)-sheeted covering tori \cite{Belin:Orbifold}. At large \(N\) away from \(\beta=L\), the partition sum is dominated by covering tori that keep the shorter torus cycle \(a=\min(L,\beta)\) unstretched, maximizing the negative ground-state Casimir vacuum energy \(-\pi/(6a)\) while unwrapping the longer cycle \(n\) times. As proved in \cref{app:orbifold-covers}, this yields leading \(1/N\) convergence \(G_{E,N}(\tau,x)=G_{\rm images}(\tau,x)+N^{-1}G_1(\tau,x)+O(e^{-cN})\) to the two semiclassical method-of-images correlators:
\begin{equation}\label{eq:orbifold-images}
 G_{\rm images}(\tau,x)=
 \begin{cases}
 \displaystyle\sum_{j\in\mathbb Z}
 \left|\frac{\pi/L}{\sin[\pi(x+\ii(\tau+j\beta))/L]}\right|^{2\Delta},
 &\beta>L,\\[8pt]
 \displaystyle\sum_{j\in\mathbb Z}
 \left|\frac{\pi/\beta}{\sinh[\pi(x+jL+\ii\tau)/\beta]}\right|^{2\Delta},
 &\beta<L.
 \end{cases}
\end{equation}
Uniform holomorphy near \(\tau=\beta/2\) transfers this correlator expansion directly to weak convergence of the spectral measures and uniform convergence of \(K_N(t)\) on every bounded time interval, established in \cref{app:thermal-limits}:
\begin{equation}\label{eq:orbifold-K}
 (\mu_N,K_N(t))\xrightarrow{N\to\infty}
 \begin{cases}
  (\mu_{\rm A},K_{\rm A}(t)),&\beta>L,\\
  (\mu_{{\rm BTZ},R},K_{{\rm BTZ},R}(t)),&\beta<L.
 \end{cases}
\end{equation}
This agreement holds at the level of two-point thermal probes due to modular covering dominance, even though the free symmetric orbifold is not dual to semiclassical Einstein gravity for higher-point interactions.

In the low-temperature phase \(\beta>L\), \(G_{\rm images}\) expands into the discrete thermal-AdS tower \eqref{eq:hp-thermal-towers} with uniformly separated normal-mode frequencies
\begin{equation}\label{eq:hp-circle-lines}
 \Omega_j=\frac{\Delta+j}{R},\qquad
 c_j=\frac{(2\Delta)_j}{j!},\qquad
 \inf_{\substack{\omega,\omega'\in\supp\mu_{\rm A}\\ \omega\ne\omega'}}
 |\omega-\omega'|=\frac{\min\{1,2\Delta\}}{R}>0.
\end{equation}
By \eqref{eq:separated-criterion}, \(K_{\rm A}(t)\) is uniformly bounded and almost periodic; after \(k\) spatial round trips around the circle, \(K_{\rm A}(kL)\) is proportional to \(\sin^2(2\pi k\Delta)\), vanishing periodically for rational \(\Delta\) and making arbitrarily close quasiperiodic returns for irrational \(\Delta\), as shown in \cref{app:hp-images}.

In the high-temperature phase \(\beta<L\), continuing \(\tau=\beta/2+\ii t\) gives the compact-BTZ spatial winding image sum \cite{KeskiVakkuri1999,Avdoshkin:QFT}:
\begin{equation}\label{eq:hp-btz-images}
 g_\beta(t,x)=\left[
 \cosh\!\frac{\pi(t+x)}{\beta}\,
 \cosh\!\frac{\pi(t-x)}{\beta}\right]^{-\Delta},\qquad
 C_{\rm BTZ}(t)=\frac{\sum_{j\in\mathbb Z}g_\beta(t,jL)}
                       {\sum_{j\in\mathbb Z}g_\beta(0,jL)}.
\end{equation}
The zero-winding term \(g_\beta(t,0)=\sech^{2\Delta}(\pi t/\beta)\) is the thermal two-point function on the infinite line, whose spectral measure \(\mu_{\rm line}=\nu_{2\Delta,\pi/\beta}\) yields exact complexity \(K_{\rm line}(t)=2\Delta\sinh^2(\pi t/\beta)\). Compactifying space quantizes spatial momentum to \(\ell/R\) while leaving frequency \(\omega\) continuous; bounding the logarithmic derivative of the chiral Gamma-function kernel across momentum cells of width \(1/R\) traps the density ratio \(\dd\mu_{{\rm BTZ},R}/\dd\mu_{\rm line}\) uniformly between \(e^{-\kappa_G/R}\) and \(e^{\kappa_G/R}\), while inserting the optimal infinite-line polynomials as trial polynomials on the circle reveals that every pair of spatial winding images \(\pm jL\) strictly lowers Krylov complexity at all nonzero times, as proved in \cref{app:hp-images}:
\begin{equation}\label{eq:hp-btz-comparison}
 e^{-\kappa_G/R}K_{\rm line}(t)\le K_{{\rm BTZ},R}(t)<K_{\rm line}(t),\qquad
 K_{\rm line}(t)=2\Delta\sinh^2(\pi t/\beta),\qquad t\ne0.
\end{equation}
Combining \eqref{eq:hp-btz-comparison} with \eqref{eq:mp-growth-limit} proves the \(2\pi/\beta\) exponential growth rate observed numerically in \cite{Avdoshkin:QFT}. The bound \eqref{eq:btz-prefactor-reduction} gives strict finite-size suppression of the prefactor, \(0<\mathcal A_{\rm BTZ}<\mathcal A_{\rm line}=\Delta/2\). On a large circle \(L\gg\beta\), both the initial curvature reduction \(d_0=1-b_{1,{\rm BTZ}}^2/b_{1,{\rm line}}^2\) and the late-time prefactor reduction \(d_\infty=1-\mathcal A_{\rm BTZ}/\mathcal A_{\rm line}\) decay exponentially with the Wightman spatial correlation length \(\xi=\beta/(2\pi\Delta)\), and \(d_0\) bounds the relative suppression across all nonzero times:
\begin{align}
 d_0&\sim 2^{2\Delta+1}e^{-L/\xi},\qquad
 \frac{d_\infty}{d_0}\xrightarrow[L/\beta\to\infty]{}
 \frac{\Gamma(\Delta+1/2)}{\sqrt\pi\,\Gamma(\Delta+1)},
 \label{eq:hp-btz-winding-prefactor}\\
 &\sup_{t\ne0}\left(1-\frac{K_{{\rm BTZ},R}(t)}{K_{\rm line}(t)}\right)=d_0
 \qquad\text{for sufficiently large }L/\beta.
 \label{eq:hp-btz-line-limit}
\end{align}

\Cref{fig:hp-btz-comparison} illustrates the sharpness of this transition at \(\Delta=\sqrt2\). At \(\beta/L=1.05\), the thermal-AdS complexity oscillates quasiperiodically, reaching \(K_{\rm A}(L/2)\simeq2.893\) and returning to \(K_{\rm A}(6L)\simeq0.0095\). At \(\beta/L=0.95\), the compact-BTZ complexity already reaches \(K_{{\rm BTZ},R}(L)\simeq525\). Its relative suppression compared with the infinite-line result is bounded by \(d_0\simeq0.122\%\) and approaches \(d_\infty\simeq0.0533\%\) at late times. Since every discrete thermal-AdS mode satisfies \(\cos(L\omega)=\cos(2\pi\Delta)\) whereas the continuous BTZ spectrum spreads \(\cos(L\omega)\) across a continuum, the two phases can be distinguished at large \(N\) from just two return-amplitude measurements at \(t=L\) and \(t=2L\), without fitting late-time growth or knowing \(\Delta\):
\begin{equation}\label{eq:orbifold-variance}
 \mathcal V_N:=\operatorname{Var}_{\mu_N}[\cos(L\omega)]
 =\frac{1+C_N(2L)}{2}-C_N(L)^2
 \xrightarrow[N\to\infty]{}
 \begin{cases}
  0,&\beta>L,\\
  \operatorname{Var}_{\mu_{{\rm BTZ},R}}[\cos(L\omega)]>0,&\beta<L.
 \end{cases}
\end{equation}

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.98\linewidth]{figures/thermal-ads-btz.pdf}
 \caption{Large-\(N\) operator complexity across the Hawking--Page transition at \(\Delta=\sqrt2\). (a) Confined quasiperiodic motion in thermal AdS at \(\beta/L=1.05\), with spatial round trips \(t=kL\) marked by circles. (b) Exponential growth in compact BTZ at \(\beta/L=0.95\), drawn as a solid curve, tracking the infinite-line solution marked by circles. (c) Relative finite-size suppression \(1-K_{{\rm BTZ},R}(t)/K_{\rm line}(t)\) at \(\beta/L=0.95,0.75,0.50\) from top to bottom, bounded globally by its short-time limit \(d_0\) by the criterion \eqref{eq:btz-curvature-test}.}
 \label{fig:hp-btz-comparison}
\end{figure}

\subsection{Scalar absorption in global AdS\texorpdfstring{\(_5\)}{5}--Schwarzschild}\label{sec:hp-ads5}

In four-dimensional holographic CFTs on the unit three-sphere \(S^3\) in units where \(L_{\rm AdS}=1\), the dominant bulk geometry switches at horizon radius \(r_h=1\), corresponding to \(\beta_{\rm HP}=2\pi/3\), from thermal AdS\(_5\) to the global AdS\(_5\)--Schwarzschild black hole \cite{Witten1998} with metric \(ds^2=-f(r)dt^2+f(r)^{-1}dr^2+r^2d\Omega_3^2\), blackening function \(f(r)=1+r^2-r_h^2(1+r_h^2)/r^2\), and inverse temperature \(\beta=2\pi r_h/(1+2r_h^2)\); Heun-equation correlators and WKB spectral models in this background were studied in \cite{Dodelson2022,Anegawa:2024}. Consider a minimally coupled bulk scalar field of squared mass \(m_{\rm bulk}^2=\Delta(\Delta-4)\) dual to a boundary primary of scaling dimension \(\Delta>2\), projected onto a spherical harmonic \(Y_\ell\) satisfying \(-\nabla^2_{S^3}Y_\ell=\ell(\ell+2)Y_\ell\). In thermal AdS\(_5\), the normal modes \(\Omega_j=\Delta+\ell+2j\) have uniform spacing \(2\), so \eqref{eq:separated-criterion} again guarantees bounded, almost periodic complexity.

In the black-hole geometry, introducing the radial tortoise coordinate \(r_*(r)=\int_r^\infty\dd r'/f(r')\), which maps the asymptotic AdS boundary to \(r_*=0\) and stretches the event horizon to \(r_*\to\infty\) so radial waves oscillate as \(e^{\pm\ii\omega r_*}\) near the horizon, reduces \(\Phi=e^{-\ii\omega t}Y_\ell r^{-3/2}\psi_{\omega\ell}(r_*)\) to one-dimensional potential scattering. Normalizing \(\psi_{\omega\ell}\) to a unit-amplitude ingoing wave at the horizon defines the asymptotic boundary source coefficient \(S_\ell(\omega)\). A unit boundary source therefore delivers horizon amplitude \(1/S_\ell(\omega)\) and an ingoing Klein--Gordon flux proportional to \(\omega/|S_\ell(\omega)|^2\), commonly termed the greybody absorption spectrum because curved-spacetime potential barriers partially reflect thermal radiation. Via the holographic real-time prescription \cite{SonStarinets2002}, this absorbed flux fixes the normalized Wightman spectral density:
\begin{align}
 \psi_{\omega\ell}(r_*)&\sim e^{\ii\omega r_*}\quad\text{as }r_*\to\infty,\qquad
 S_\ell(\omega):=\lim_{r_*\downarrow0}r_*^{\Delta-5/2}\psi_{\omega\ell}(r_*),
 \label{eq:hp-ads5-source}\\
 w_\ell(\omega)&=\frac{1}{\mathcal Z_\ell}
 \frac{\omega}{2\sinh(\beta\omega/2)\,|S_\ell(\omega)|^2},
 \qquad \int_\R w_\ell(\omega)\,\dd\omega=1.
 \label{eq:hp-ads5-density}
\end{align}
At high frequencies \(|\omega|\gg 1\), modes pass directly over the bulk barrier and match onto near-boundary Bessel functions with \(|S_\ell(\omega)|\propto|\omega|^{5/2-\Delta}\), yielding \(w_\ell(\omega)\propto|\omega|^{2\Delta-4}e^{-\beta|\omega|/2}\) and fixing the \(\mathfrak{sl}(2,\R)\) reference parameter in \eqref{eq:sl2-density} to \(\eta=2\Delta-3\) at \(\alpha=\pi/\beta\). Flux conservation and positivity of the static radial equation keep \(0<|S_\ell(\omega)|<\infty\) across all real \(\omega\) and rule out any zero-frequency delta-function atom, as proved in \cref{app:hp-absorption}, so \(\varrho_\ell(\omega)=w_\ell(\omega)/w_{2\Delta-3,\pi/\beta}(\omega)\) is uniformly bounded above and away from zero. Applying \eqref{eq:mp-growth-limit} determines the exact late-time exponential growth of every spherical harmonic:
\begin{equation}\label{eq:hp-ads5-asymptotic}
 K_{\Delta,\ell}(t)
   =\mathcal A_{\Delta,\ell}(r_h)e^{2\pi|t|/\beta}
          +o\big(e^{2\pi|t|/\beta}\big),\qquad
 0<\mathcal A_{\Delta,\ell}(r_h)=\mathcal A[\varrho_\ell]<\infty.
\end{equation}

\Cref{fig:hp-ads5-absorption} plots the zero-normalized absorption ratio \(\mathcal R(\omega)=\varrho_0(\omega)/\varrho_0(0)\) for the marginal zero-angular-momentum harmonic \(\Delta=4,\ell=0\), where \(\eta=5\), the conformal reference prefactor is \(\eta/4=5/4\), and the high-frequency plateau reaches \(\mathcal R(\infty)=(9\pi^2/16)(\alpha/r_h)^3\). Notice the physical reversal relative to compact BTZ: whereas spatial winding in BTZ reduces \(\mathcal A_{\rm BTZ}\) below \(\Delta/2\), in global AdS\(_5\)--Schwarzschild we find \(\mathcal A_{4,0}(1.2)\simeq 1.62\) and \(\mathcal A_{4,0}(2)\simeq 1.59\), both strictly larger than the conformal reference value \(5/4\), alongside short-time curvature \(c_0/\alpha^2\simeq 9.63>5\) at \(r_h=2\). Physically, the bulk radial gravitational barrier reflects low-frequency waves back toward the boundary and suppresses infrared horizon absorption, causing \(\mathcal R(\omega)\) to rise sharply from \(1\) at \(\omega=0\) to its ultraviolet plateau in \cref{fig:hp-ads5-absorption}. In both numerical examples, this suppression shifts the normalized spectral weight toward higher frequencies, lifting both \(c_0\) and \(\mathcal A_{\Delta,\ell}(r_h)\) above the barrier-free \(\mathfrak{sl}(2,\R)\) benchmark while keeping \(\log\mathcal A_{\Delta,\ell}\) algebraically sensitive to high-frequency horizon absorption through \eqref{eq:thermal-log-response}.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.66\linewidth]{figures/ads5-absorption.pdf}
 \caption{Zero-normalized greybody spectral ratio \(\mathcal R(\omega)=[w_{\rm BH}(\omega)/w_{\rm BH}(0)]/[w_{\rm ref}(\omega)/w_{\rm ref}(0)]\) for an \(\ell=0\), \(\Delta=4\) scalar in global AdS\(_5\)--Schwarzschild at horizon radii \(r_h=1.2\) and \(r_h=2\). Radial barrier reflection suppresses low-frequency horizon absorption relative to the analytic high-frequency limits \((9\pi^2/16)(\alpha/r_h)^3\) drawn dashed, shifting normalized spectral weight to higher frequencies and lifting \(\mathcal A_{4,0}(r_h)>5/4\).}
 \label{fig:hp-ads5-absorption}
\end{figure}

A local scalar operator inserted at a single point on \(S^3\) decomposes into a convex mixture \(\mu_{\rm loc}=\sum_{\ell\ge0}p_\ell\mu_\ell\) over all angular harmonics \(\ell\). While thermal AdS\(_5\) remains confined on \(\{\pm(\Delta+j)\}\), in the black-hole phase combining the \(\ell=0\) mixture lower bound \eqref{eq:mixture-principle} with the short-distance singularity \(G_E(T)\sim C_{\mathcal O}T^{-2\Delta}\) in \eqref{eq:thermal-power-edge} traps local black-hole complexity globally on the \(e^{2\pi|t|/\beta}\) scale, as shown in \cref{app:hp-absorption}:
\begin{equation}\label{eq:local-black-hole-envelope}
 c\,\sinh^2(\pi t/\beta)\le\sum_{\ell\ge0}p_\ell K_{\Delta,\ell}(t)
 \le K_{\rm loc}(t)\le C\,\sinh^2(\pi t/\beta),\qquad 0<c\le C<\infty.
\end{equation}

\subsection{Large \texorpdfstring{\(N\)}{N} and late times}\label{sec:large-N-late-times}

When the large-\(N\) limit is taken before the late-time limit, yielding the limiting orbifold image sums on \(S^1\) or the classical gravitational saddles on \(S^3\), the exponential growth rate \(\lambda_K\) serves as a sharp dynamical order parameter for deconfinement:
\begin{equation}\label{eq:hp-diagnostic}
 \lambda_K=\lim_{t\to\infty}\frac{\log[1+K(t)]}{t}
 =\begin{cases}
 0,&\text{thermal AdS},\\
 2\pi/\beta,&\text{black hole}.
 \end{cases}
\end{equation}
What happens if we instead hold \(N\) fixed and finite, either at finite copy number \(N\) in \(\operatorname{Sym}^N(\mathcal C_\Delta)\) on \(S^1\) or at finite gauge rank \(N\) in \(SU(N)\) \(\mathcal N=4\) super Yang--Mills theory on \(S^3\), and evolve to arbitrarily late times? Whenever the finite-volume partition function \(Z_\beta\) is finite, \(\mu_N\) is pure point, so truncating to finitely many spectral lines keeps the tail probability uniformly small at large site index \(J\), \(\lim_{J\to\infty}\sup_t Q_{J,N}(t)=0\). For probes with \(G_E(s)=O(s^{-p})\) as \(s\downarrow0\) for some \(p>0\), combining this uniform norm tightness with \eqref{eq:thermal-edge-tail} forces the \(e^{2\pi t/\beta}\) prefactor to vanish at every finite \(N\), as proved in \cref{app:thermal-limits}:
\begin{equation}\label{eq:finite-rank-prefactor}
 \mu_N=(\mu_N)_{\pp}
 \quad\Longrightarrow\quad\lim_{J\to\infty}\sup_{t\in\R}Q_{J,N}(t)=0
 \quad\overset{\eqref{eq:thermal-edge-tail}}{\Longrightarrow}\quad\lim_{t\to\infty}e^{-2\pi t/\beta}K_N(t)=0.
\end{equation}

While \eqref{eq:finite-rank-prefactor} eliminates a positive \(e^{2\pi t/\beta}\) prefactor, it does not rule out slower exponential or power-law growth when the discrete spectral lines are dense on \(\R\). In \(\operatorname{Sym}^N(\mathcal C_\Delta)\) we can go much further by exploiting exact oscillator rephasing. Define the common cycle period \(T_0=LM_N\) with \(M_N=\operatorname{lcm}(1,\dots,N)=e^{N+o(N)}\). Even when irrational \(\Delta\) makes the frequencies \eqref{eq:orbifold-atoms} dense on \(\R\), advancing time by \(T_0\) eliminates every oscillator integer \(k\) from \(e^{-\ii\omega T_0}=e^{-2\pi\ii\Delta h}\) and groups all transitions solely by the integer momentum-cycle index \(h=(2p+1)M_N/l\in\mathbb Z\), whose thermal weights decay as a Gaussian in \(h\). Interpolating late-time phases \(t=mT_0+s\) back to \(O(\sqrt{\log J})\) multiples of \(T_0\) and applying \eqref{eq:thermal-edge-tail} caps Krylov complexity polylogarithmically for every \(\Delta>0\) and every finite \(N\), as proved in \cref{app:orb-log}:
\begin{equation}\label{eq:orb-log-bound}
 K_N(t)\le C_{N,\varepsilon}
 \big[\log(2+|t|/T_0)\big]^{1+\varepsilon},\qquad t\in\R,\quad\varepsilon>0.
\end{equation}
Notice the hierarchy of scales: finite-\(N\) Euclidean correlators deviate from the semiclassical image sums by \(O(1/N)\) corrections, whereas the oscillator rephasing scale \(T_0\) setting the time unit in \eqref{eq:orb-log-bound} is exponential in the central charge \(c=N\).

Beneath the logarithmic ceiling \eqref{eq:orb-log-bound}, whether \(K_N(t)\) stays uniformly bounded forever or drifts upward depends on how closely integer multiples of \(\Delta\) approach integers. Whenever \(\Delta\) is rational as in \eqref{eq:orbifold-first-return}, or satisfies a Diophantine condition meaning that \(q\Delta\) stays separated from the integers by at least an inverse power of \(|q|\),
\begin{equation}\label{eq:orb-diophantine}
 \operatorname{dist}(q\Delta,\mathbb Z)\ge c\,|q|^{-\nu}
 \quad\text{for all }q\in\mathbb Z\setminus\{0\},\qquad c,\nu>0,
\end{equation}
uniform lower bounds on phase separations upgrade \eqref{eq:orb-log-bound} to \(\sup_t K_N(t)<\infty\) and almost periodicity, as shown in \cref{app:orb-log}. Because Diophantine numbers have full Lebesgue measure on the real line and include quadratic irrationals such as \(\Delta=\sqrt2\) in \cref{fig:hp-btz-comparison}, almost every compact-boson symmetric orbifold has uniformly bounded complexity for all time at finite \(N\) despite possessing a dense thermal frequency spectrum. Conversely, when \(\Delta\) is a Liouville-type irrational admitting super-exponentially close rational approximations \(0<|q\Delta-a|<\exp[-\exp(q^3)]\) for infinitely many positive integers \(q,a\), ultra-close untwisted doublets \(\Delta/R\) and \([\Delta+2(q\Delta-a)]/R\) trigger the doublet mechanism of \eqref{eq:doublet-divergence} and drive \(\Kbar_N(T)\to\infty\) underneath the \((\log t)^{1+\varepsilon}\) bound.

For the symmetric orbifold at \(\beta<L\), the two limits of the finite-time growth rate \(\lambda_N(t)=t^{-1}\log[1+K_N(t)]\) do not commute:
\begin{equation}\label{eq:orbifold-order}
 \lim_{t\to\infty}\lim_{N\to\infty}\lambda_N(t)=\frac{2\pi}{\beta},
 \qquad
 \lim_{N\to\infty}\lim_{t\to\infty}\lambda_N(t)=0,
\end{equation}
with \(e^{-2\pi t/\beta}K_N(t)\) likewise converging to \(\mathcal A_{\rm BTZ}>0\) versus \(0\) in the two orders of limits, whereas below the transition at \(\beta>L\) both orders yield zero.

\section{Discussion}\label{sec:discussion}

Formulating Krylov complexity as a best polynomial approximation problem in the seed's spectral measure shifts the focus from asymptotic Lanczos slopes to physical correlation functions and spectra. Once complex-time holomorphy fixes the kinematic growth scale, quadratic on a half-plane and exponential on a thermal strip, the rescaled late-time wavepacket retains detailed dynamical structure.

First, for lower-bounded state evolutions governed by \(\tau n_t/t^2\to E-m\), the rescaled Krylov chain acts as a real-time spectrometer for relativistic QFTs and holographic thermofield doubles. While the early-time and late-time slopes \((c_0,c_\infty)\) diagnose departures from a single mass shell and lock JT disk spread complexity to the second moment \(\langle\ell(t)^2\rangle_\beta\) of geodesic wormhole length, \(c_\infty\) is nonperturbatively sensitive to arbitrarily weakly coupled light states that lower the threshold \(m\). The cumulative profile \(F_\tau(x)\) overcomes that sensitivity: local finite differences \(\Delta_h^k F_\tau\) extract the normalized residue \(Z_M/C(\tau)\) of a stable particle embedded in an open scattering continuum and track its narrow-width crossover into a decaying resonance as the energy resolution \(h\) crosses \(\Gamma\). Upon analytic continuation as in \eqref{eq:packet-resonance}, the second-sheet pole appears as a complex branch point at \(x_R=M_R-m-\ii\Gamma/2\).

Second, contrasting the BTZ thermofield double state, where \(K_{\rm B}(t)\sim\frac12 S_{\rm BH}(t/\beta)^2\), with a thermal operator in the same BTZ black hole, where \(K_{{\rm BTZ},R}(t)\sim\mathcal A_{\rm BTZ}e^{2\pi|t|/\beta}\), clarifies why exponential Krylov growth diagnoses two-sided continuous thermal transition spectra rather than state energy growth. Within the universal \(2\pi/\beta\) operator class, the Lorentzian geometric-mean prefactor \(\mathcal A[\varrho]\) probes bulk horizon propagation: spatial winding strictly suppresses \(\mathcal A_{\rm BTZ}<\Delta/2\) on a circle, whereas in the global AdS\(_5\)--Schwarzschild examples studied numerically, radial barrier reflection suppresses low-frequency absorption, shifts normalized Wightman probability to higher frequencies, and lifts \(\mathcal A_{\Delta,\ell}(r_h)\) above the conformal benchmark while retaining algebraic \(1/(\beta\omega^2)\) sensitivity to high-frequency horizon absorption. Determining whether the full local \(S^3\) sum \eqref{eq:local-black-hole-envelope} over infinitely many spherical harmonics \(\ell\) admits a limiting rescaled distribution \(e^{-2\pi|t|/\beta}n_t\) remains an open analytic problem.

Third, a pure-point spectrum guarantees recurrence of the state in norm, yet super-exponentially close doublets can make the time average of \(K(t)\) diverge. Even with both leading Lanczos slopes fixed, a subleading correction to \(a_n\) can arrest quadratic growth, while a subleading alternation in \(b_n\) can arrest exponential growth.

Finally, the non-commuting limits \eqref{eq:orbifold-order} in \(\operatorname{Sym}^N(\mathcal C_\Delta)\) point to two concrete questions for finite-\(N\) holography. Within the symmetric orbifold, \(K_N(t)\) converges uniformly on bounded time intervals to compact BTZ when \(\beta<L\) yet is bounded globally by \([\log(2+|t|/T_0)]^{1+\varepsilon}\) on the exponential cycle scale \(T_0\) and stays uniformly bounded for almost all \(\Delta\); establishing how the departure time \(t_*(N)\) at which \(K_N(t)\) peels away from the semiclassical BTZ curve scales with central charge \(c=N\) remains open. More broadly, \(\operatorname{Sym}^N(\mathcal C_\Delta)\) owes its logarithmic ceiling to integrable oscillator rephasing, whereas chaotic holographic gauge theories such as strongly coupled \(SU(N)\) \(\mathcal N=4\) super Yang--Mills on \(S^3\) still obey \(e^{-2\pi t/\beta}K_N(t)\to 0\) by \eqref{eq:finite-rank-prefactor} but feature exponentially dense random-matrix level spacings \(\Delta E\sim e^{-S_{\rm BH}}\) rather than harmonic oscillator ladders. Determining how long exponential black-hole growth persists before saturating on a chaotic finite-\(N\) microstate plateau is a natural next target for the polynomial variational method.

\section*{Data and code availability}
The source distribution includes the data and scripts for the figures.
The vacuum calculations are in \texttt{anc/vacuum\_physics/},
the BTZ image sums in \texttt{anc/btz\_physics/}, and the radial
absorption calculation in \texttt{anc/ads5\_physics/}.

The script \texttt{anc/generate\_staggered\_hopping.py} reproduces
\cref{fig:staggered-hopping}.

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\crefalias{section}{appendix}
\crefalias{subsection}{subappendix}
\crefalias{subsubsection}{subsubappendix}
\section{Spectral foundations and escape estimates}\label{app:spectral}

\subsection{Cyclic representation and completeness}
\label{app:cyclic-measure}
Let \(H\) be self-adjoint and \(\Psi=\ket{K_0}\) a unit vector.
For a Borel set \(B\subset\R\), write \(P_H(B)\) for the corresponding
spectral projection. The spectral measure of \(\Psi\) is the
probability measure
\[
 \mu(B)=\braket{\Psi,P_H(B)\Psi}=\norm{P_H(B)\Psi}^2.
\]
The cyclic spectral theorem identifies
\[
 \mathcal H_\Psi
 =\overline{\operatorname{span}\{P_H(B)\Psi:B\text{ Borel}\}}
 \simeq L^2(\mu),
\]
with \(\Psi\) represented by \(1\) and \(H\) by multiplication by \(E\)
\cite{Teschl:QM,Teschl:Jacobi}. In this representation
\[
 \langle f|g\rangle=\int \overline{f(E)}g(E)\,\dd\mu(E),\qquad
 f\in L^2(\mu)\quad\Longleftrightarrow\quad
 \int |f(E)|^2\,\dd\mu(E)<\infty .
\]
All polynomial vectors \(P(H)\Psi\)
are well defined precisely under the moment condition
\[
 \Psi\in\bigcap_{k\ge0}\Dom H^k
 \quad\Longleftrightarrow\quad
 \int |E|^{2k}\dd\mu(E)<\infty\quad(k\ge0).
\]
Set \(\mathcal K_\infty=\overline{\bigcup_R\mathcal K_R}\).
Completeness of the Krylov basis amounts to the following density condition:
\[
 \mathcal K_\infty=\mathcal H_\Psi
 \quad\Longleftrightarrow\quad
 \overline{\C[E]}^{\,L^2(\mu)}=L^2(\mu).
\]
Infinite support makes the norm of every nonzero polynomial positive,
so orthogonalization can continue indefinitely. To expand arbitrary
cyclic vectors one needs density as well.

\begin{lemma}\label{lem:complete}
If \(\int e^{a|E|}\dd\mu(E)<\infty\) for some \(a>0\), all moments
are finite and polynomials are dense in \(L^2(\mu)\).
\end{lemma}
\begin{proof}
Writing \(M_a=\int e^{a|E|}\dd\mu(E)\), we have
\[
 \int|E|^k\dd\mu(E)\le\frac{k!}{a^k}M_a<\infty.
\]
Let \(g\) be square integrable with respect to \(\mu\), orthogonal to
every polynomial, and set
\[
 G(z)=\int \overline{g(E)}e^{zE}\dd\mu(E)
\]
on \(|\Re z|<a/2\). For \(0\le r<a/2\) and each \(k\ge0\),
\[
 \int |g(E)|\,|E|^k e^{r|E|}\dd\mu(E)
 \le\left(\int |g(E)|^2\dd\mu(E)\right)^{1/2}
 \left(\int |E|^{2k}e^{2r|E|}\dd\mu(E)\right)^{1/2}<\infty.
\]
This bound justifies differentiation under the integral and shows
that \(G\) is holomorphic. Orthogonality and the identity theorem give
\[
 G^{(k)}(0)=\int\overline{g(E)}E^k\dd\mu(E)=0
 \quad\Longrightarrow\quad G\equiv0.
\]
In particular, the Fourier transform of the finite complex measure
\(\overline g\mu\) vanishes. Uniqueness of the Fourier transform
then gives \(g=0\) \(\mu\)-almost everywhere, proving density.
\end{proof}

If the support consists of \(D\) points, Lagrange interpolation gives
\(\mathcal K_D=\mathcal H_\Psi\) and \(b_D=0\).

For an atom \(E_j\) of weight \(w_j=\mu(\{E_j\})>0\), the cyclic eigenvector
\(u_j=P_H(\{E_j\})\Psi/\sqrt{w_j}\) (represented by
\(\mathbf1_{\{E_j\}}/\sqrt{w_j}\) in \(L^2(\mu)\)) satisfies
\begin{equation}\label{eq:atomic-eigenvectors}
 Hu_j=E_ju_j,\qquad \braket{K_n|u_j}=\sqrt{w_j}\,p_n(E_j),
\end{equation}
as follows directly by taking its inner product with \(p_n\).

\paragraph{Tail identities.}
In \eqref{eq:tails}, Tonelli's theorem permits reversing the sums
even if \(K(t)\) is infinite; the term \(|\psi_n(t)|^2\) occurs \(n\)
times. For \(\deg P<R\), orthogonality to the projection error gives
\[
 \norm{e^{-\ii tH}\Psi-P(H)\Psi}^2
 =Q_R(t)+\norm{P_Re^{-\ii tH}\Psi-P(H)\Psi}^2.
\]
The last term vanishes for
\(P(E)=\sum_{n<R}\psi_n(t)p_n(E)\), with the sum truncated at \(D-1\)
on a finite chain. Passing to \(L^2(\mu)\) proves
\cref{eq:best-approximation}.

For the mixture \(\mu=\int\nu_y\,\dd\lambda(y)\) in
\eqref{eq:mixture-principle}, let \(P^*_{R,t}\) be its optimal polynomial.
Write \(P^{(y)}_{R,t}\) for the optimal polynomial in the component
\(\nu_y\). Applying the same orthogonality identity to each component gives
\[
 Q_R^\mu(t)-\int Q_R^{\nu_y}(t)\,\dd\lambda(y)
 =\int\dd\lambda(y)\int
   |P^{(y)}_{R,t}(E)-P^*_{R,t}(E)|^2\,\dd\nu_y(E).
\]
Equality holds precisely when \(P^*_{R,t}\) is optimal for almost
every component. For a measurable family with finite moments,
\(Q_R^{\nu_y}(t)\) is measurable in \(y\): by continuity in the coefficients
the infimum is unchanged if we restrict to the countable set of
polynomials with coefficients in \(\mathbb Q+\ii\mathbb Q\).
The nonnegative tails can therefore be summed under the integral.

\paragraph{A small spectral component at finite time.}
Let \(\mu_p=(1-p)\mu_0+p\nu\) with \(0\le p\le1\). If the two
probability measures have a common exponential moment
\(M=\max_{\rho=\mu_0,\nu}\int e^{s|E|}\dd\rho(E)<\infty\) for some
\(s>0\), then for every finite \(T\)
\begin{equation}\label{eq:mixture-compact-time}
 \lim_{p\downarrow0}\sup_{|t|\le T}
 |K_{\mu_p}(t)-K_{\mu_0}(t)|=0 .
\end{equation}
Use \(P^0_{R,t}=\sum_{n<R}\psi_n^0(t)p_n^0\), the optimal polynomial
for \(\mu_0\), as a trial polynomial for the mixture. Since
\(\sum_{n<R}|\psi_n^0(t)|^2\le1\),
\[
 \int |P^0_{R,t}(E)|^2\,\dd\nu(E)
 \le\sum_{n<R}\int |p_n^0(E)|^2\,\dd\nu(E)=:D_R^2 .
\]
The sums stop at the last site if the chain terminates. Dropping the
\(\nu\) component gives the lower bound, and the trial polynomial gives
the upper bound:
\[
 (1-p)Q_R^0(t)\le Q_R^p(t)
 \le(1-p)Q_R^0(t)+p(1+D_R)^2 .
\]
Thus for fixed \(R\), \(Q_R^p\) converges uniformly in \(t\)
to \(Q_R^0\). To sum over \(R\), apply \cref{eq:conformal-bound}
on \(|\Re z|<s/2\), where the squared norm of the evolution vector
is at most \(M\) for all \(p\). For \(|t|\le T\), the common bound
\(M\tanh^{2R}(\pi T/(2s))\) is summable in \(R\). In particular,
each \(K_{\mu_p}\) is continuous as a locally uniform sum of
continuous tail probabilities.

\subsection{Analyticity of the evolution vector}
\label{app:vector-holomorphy}

For \(M,I\) in \eqref{eq:norm-domain}, H\"older's inequality gives
\(M((1-\theta)x+\theta y)\le M(x)^{1-\theta}M(y)^\theta\)
for \(x,y\in I\) and \(0<\theta<1\). Since \(M(0)=1\), the domain
is an interval containing zero. To differentiate \(F\) in Hilbert
norm (cf.\ \cite{Nelson:1959}), fix \(z_0\) with
\(x_0=\Re z_0\in\operatorname{int}I\) and choose \(r>0\)
such that \(x_0\pm r\in I\).
In \(L^2(\mu)\), Taylor's formula gives
\[
 \left\|\frac{F(z_0+h)-F(z_0)}h+HF(z_0)\right\|^2
 \le\frac{|h|^2}{4}\int E^4 e^{-2x_0E+2|h||E|}\dd\mu(E).
\]
For \(|h|<r/2\) and any fixed \(k\ge0\),
\[
 |E|^{2k+4}e^{-2x_0E+2|h||E|}
 \le C_{k,r}\bigl(e^{-2(x_0-r)E}+e^{-2(x_0+r)E}\bigr),
\]
since \(|E|^{2k+4}e^{-r|E|}\) is bounded. Both terms are integrable.
Applying the same estimate to \((-E)^k e^{-zE}\) proves by induction
\begin{equation}\label{eq:strong-derivatives}
 F^{(k)}(z)=(-H)^kF(z),\qquad \Re z\in\operatorname{int}I,\quad k\ge0.
\end{equation}

\subsection{Conformal bounds for Krylov tails}\label{app:conformal-bounds}\label{app:envelope-growth}
Since \(H^k\Psi\in\mathcal K_R\) for \(0\le k<R\), the projected vector
\(F_R(z)=(\Id-P_R)F(z)\) satisfies
\begin{equation}\label{eq:tail-zero}
 F_R^{(k)}(0)=(-1)^k(\Id-P_R)H^k\Psi=0,\qquad 0\le k<R,
\end{equation}
so its zero of order at least \(R\) at the origin lets us
apply the following vector-valued version of the Schwarz lemma.

\begin{lemma}\label{lem:schwarz}
Let \(G:\D\to\cH\) be holomorphic, with
\(\sup_\D\norm G\le B^{1/2}\) and
\(G^{(j)}(0)=0\) for \(0\le j<R\). Then
\(\norm{G(w)}\le B^{1/2}|w|^R\).
\end{lemma}

\begin{proof}
For \(B>0\) and \(\|v\|=1\), set
\(f_v(w)=\langle v,G(w)\rangle/\sqrt B\). The quotient
\(g_v(w)=f_v(w)/w^R\) extends holomorphically across zero.
For \(|w|<r<1\), the maximum modulus principle gives
\[
 |g_v(w)|\le \max_{|\zeta|=r}|g_v(\zeta)|
 =r^{-R}\max_{|\zeta|=r}|f_v(\zeta)|\le r^{-R}.
\]
Let \(r\uparrow1\) and take the supremum over \(v\). The case \(B=0\) is immediate.
\end{proof}

For \eqref{eq:conformal-bound} take
\(G(w)=(\Id-P_R)F(\varphi^{-1}(w))\).
Retaining the unit cap \(Q_R(t)\le1\) in \eqref{eq:conformal-bound} gives,
for \(t\ne0\) and \(B\ge1\), the sharper sum
\begin{equation}\label{eq:capped-sum}
 K(t)\le\sum_{R=1}^\infty\min\{1,Bq(t)^R\}\le\frac{1+\log B}{-\log q(t)},
\end{equation}
which follows by integrating
the decreasing majorant with \(a=-\log q(t)>0\):
\[
 \sum_{R\ge1}\min\{1,Be^{-aR}\}
 \le\int_0^\infty\min\{1,Be^{-ax}\}\,\dd x
 =\frac{1+\log B}{a},\qquad B\ge1 .
\]

\begin{proposition}\label{prop:double-envelope}
Set \(B_s=\max\{M(-s),M(s)\}\), with \(M\) as in \cref{eq:norm-domain}.
Suppose \(F\) is entire and, for all \(s>0\),
\begin{equation}\label{eq:double-envelope-assumption}
 \log B_s\le c_0+c_1e^{cs},\qquad c_0\ge0,\quad c_1,c>0.
\end{equation}
Then
\begin{equation}\label{eq:stretched-upper}
 K(t)\le\frac{1+c_0+c_1}{4}
               e^{\sqrt{2\pi c|t|}},\qquad t\in\R.
\end{equation}
\end{proposition}

\begin{proof}
On \(|\Re z|<s\), log-convexity gives \(\|F(z)\|^2\le B_s\),
and the disk map \(z\mapsto\tan(\pi z/(4s))\) gives
\(q_s(t)=\tanh^2(\pi|t|/(4s))\). Thus \eqref{eq:capped-sum} yields
\begin{equation}\label{eq:symmetric-envelope}
 K(t)\le\inf_{s>0}\frac{1+\log B_s}{-2\log\tanh(\pi|t|/(4s))}
 \le\inf_{s>0}\frac{1+\log B_s}{4}e^{\pi|t|/(2s)},\qquad t\ne0 .
\end{equation}
The second inequality uses
\(-2\log\tanh x=4\operatorname{artanh}(e^{-2x})\ge4e^{-2x}\) for \(x>0\).
Taking \(s=\sqrt{\pi|t|/(2c)}\) balances \(cs\) against \(\pi|t|/(2s)\)
and gives \cref{eq:stretched-upper}. At \(t=0\) the bound is immediate.
\end{proof}

For an entire evolution vector, \cref{eq:symmetric-envelope} gives
\(\limsup_{|t|\to\infty}|t|^{-1}\log(1+K(t))\le\pi/(2s)\)
for every fixed \(s>0\). Letting \(s\to\infty\) yields
\begin{equation}\label{eq:entire-rate}
 \lim_{|t|\to\infty}\frac{\log(1+K(t))}{|t|}=0.
\end{equation}
A stronger restriction on \(B_s\) yields a power-law bound.
If \(\log B_s=O((1+s)^\rho)\) with \(\rho>0\), taking \(s=|t|\)
in \cref{eq:symmetric-envelope} gives \(K(t)=O(|t|^\rho)\).
Without a growth condition on \(B_s\), no fixed power suffices
in general (\cref{app:entire}).

\subsection{Growth bounds on a strip}\label{app:strip-map}
Choose \(u,v>0\) with \(2u<s_+\) and \(2v<s_-\), so that
\[
 A=\int e^{2uE}\dd\mu(E)<\infty,\qquad
 D_0=\int e^{-2vE}\dd\mu(E)<\infty.
\]
On the strip \(-u<\Re z<v\), a constant shift of the generator
equalizes the boundary norms while leaving the real-time probabilities
unchanged. Specifically, let
\begin{equation}\label{eq:strip-shift}
 E_{\rm sh}=\frac{\log A-\log D_0}{2(u+v)},\qquad
 B=A^{v/(u+v)}D_0^{u/(u+v)}.
\end{equation}
Since \(e^{-2uE_{\rm sh}}A=e^{2vE_{\rm sh}}D_0=B\), log-convexity
gives \(\|e^{-z(H-E_{\rm sh})}\Psi\|^2\le B\) throughout the strip.

To apply \eqref{eq:conformal-bound}, set \(W=u+v\) and
\(\theta=\pi u/W\). The maps
\[
 \zeta(z)=\exp\!\left(\frac{\ii\pi(z+u)}W\right),\qquad
 \varphi(z)=\frac{\zeta(z)-e^{\ii\theta}}
                  {\zeta(z)-e^{-\ii\theta}}
\]
send the strip to the upper half-plane and then to the unit disk, with
\(\varphi(0)=0\). Evaluating at \(z=\ii t\) gives
\[
 |\varphi(\ii t)|^2=
 \frac{\sinh^2(\pi t/2W)}{\sinh^2(\pi t/2W)+\sin^2\theta}.
\]
Substituting this expression into \cref{eq:conformal-bound} proves
the finite-time strip estimate
\begin{equation}\label{eq:strip-bound}
 K(t)\le B\frac{\sinh^2(\pi t/2W)}{\sin^2\theta},\qquad
 \theta=\frac{\pi u}{W}.
\end{equation}

\paragraph{A power-law singularity at the thermal boundary.}
Set \(\alpha=\pi/\beta\) and take \(B_p\) as in \eqref{eq:thermal-edge-tail}.
The power-law bound as \(T\downarrow0\) and reflection about \(T=\beta/2\) ensure
\(B_p<\infty\). Unlike on a narrower strip, the norm can now diverge
at the edge. We keep the full strip and isolate the angular dependence on each
circle in the disk. Under \(\zeta(w)=\ii\operatorname{artanh}(w)/\alpha\),
which maps the disk to \(|\Re\zeta|<\beta/4\), we have
\[
 \theta=\arg\frac{1+w}{1-w},\qquad
 T=\frac\beta2+2\Re\zeta=\frac\beta2-\frac{\theta}{\alpha},\qquad
 \sin(\alpha T)=\cos\theta=\frac{1-|w|^2}{|1-w^2|} .
\]
Hence, with \(r=|w|\) and \(D=|1-w^2|\),
\[
 \|F(\zeta(w))\|^2
 =\frac{G_E(\beta/2-\theta/\alpha)}{G_E(\beta/2)}
 \le B_p\left(\frac D{1-r^2}\right)^p .
\]
Choose the branch of \((1-w^2)^{p/2}\) equal to one at the origin.
Dividing by it cancels \(D^{p/2}\) in the norm without changing the
zero in \eqref{eq:tail-zero}. Thus
\[
 \sup_{|w|=r}\left\|\frac{F_R(\zeta(w))}{(1-w^2)^{p/2}}\right\|^2
 \le \frac{B_p}{(1-r^2)^p} .
\]
The physical time corresponds to \(s=\tanh(\alpha|t|)\), since
\(\zeta(s)=\ii|t|\). Applying \cref{lem:schwarz} to the quotient on a
disk of radius \(r\in(s,1)\) and restoring the factor at \(s\) gives
\[
 Q_R(t)\le B_p\left(\frac{1-s^2}{1-r^2}\right)^p
                  \left(\frac{s}{r}\right)^{2R},
\]
where we used the evenness of \(Q_R\). Taking \(r^2=(1+s^2)/2\)
keeps the first ratio equal to two, independently of time.
Then \(r\ge(1+s)/2\) and \(2s/(1+s)=1-e^{-2\alpha|t|}\),
which proves \eqref{eq:thermal-edge-tail}.
Summing the preceding geometric bound before replacing \(s/r\) gives
\(K(t)\le 2^p B_p s^2/(r^2-s^2)=2^{p+1}B_p\sinh^2(\alpha t)\),
proving \eqref{eq:thermal-power-edge}.

\subsection{A velocity bound for the Krylov chain}
\label{app:bandwidth-proof}

For compact spectral support \(\supp\mu\subset[m,m+\Lambda]\), Krylov
complexity obeys the linear bandwidth bound (cf.\ \cite{Anegawa:SYK})
\begin{equation}\label{eq:bandwidth}
 K(t)\le\Lambda|t|.
\end{equation}
To prove \eqref{eq:bandwidth}, first assume only that
\(B=\sup_n b_n<\infty\). Define the bounded position observable
\(N_R\ket{K_n}=\min(n,R)\ket{K_n}\).
The identity
\[
 N_R=R\Id-\sum_{n=0}^{R-1}(R-n)\ket{K_n}\bra{K_n}
\]
shows that \(N_R\Dom J\subset\Dom J\), since \(\ket{K_n}\in\Dom J\).
On this domain,
\[
 [J,N_R]=\sum_{n=0}^{R-1}b_{n+1}
 \bigl(\ket{K_n}\bra{K_{n+1}}
       -\ket{K_{n+1}}\bra{K_n}\bigr).
\]
This finite-rank operator has norm at most \(2B\).
Since \(e^{-\ii tJ}\) preserves \(\Dom J\) and
\(\ket{K_0}\in\Dom J\), we may differentiate to obtain
\[
 \frac{\dd}{\dd t}\braket{N_R}_t
 =\ii\braket{\psi(t),[J,N_R]\psi(t)}
 =-2\sum_{n=0}^{R-1}b_{n+1}
 \operatorname{Im}\bigl(\overline{\psi_n(t)}\psi_{n+1}(t)\bigr).
\]
Only the hopping terms contribute to this current. Since
\(2|\psi_n\psi_{n+1}|\le |\psi_n|^2+|\psi_{n+1}|^2\), its magnitude
is at most \(2B\). Integrating from zero and taking
\(\langle N_R\rangle_t\uparrow K(t)\) gives the pointwise and averaged bounds
\[
 K(t)\le 2B|t|,\qquad
 \Kbar(T)\le\frac1T\int_0^T 2Bt\,\dd t=BT .
\]
When the support lies in \([m,m+\Lambda]\), each hopping coefficient is an off-diagonal
entry of \(J-(m+\Lambda/2)\Id\), whose norm is at most \(\Lambda/2\).
For a finite chain the same argument applies with \(b_D=0\).

\subsection{Wiener identity and time-averaged projections}\label{app:projection-average}

We prove \eqref{eq:tail-average-main} first at a single site.
The kernel \(A_T(\omega)=T^{-1}\int_0^T e^{-\ii t\omega}\dd t\)
has modulus at most one and tends to \(\mathbf1_{\{\omega=0\}}\).
Since \(\int |p_n(E)|\,\dd\mu(E)\le1\), dominated convergence gives
\begin{align}
 \lim_{T\to\infty}\frac1T\int_0^T|\psi_n(t)|^2\dd t
 &=\lim_{T\to\infty}\iint p_n(E)p_n(E')A_T(E-E')\dd\mu(E)\dd\mu(E')
 \notag\\
 &=\sum_j w_j^2|p_n(E_j)|^2. \label{eq:wiener-coordinate}
\end{align}
Only the atoms contribute mass to the diagonal \(E=E'\).
Summing over the finitely many sites \(n<R\) and using
\(|\braket{K_n|u_j}|^2=w_j|p_n(E_j)|^2\) gives
\begin{equation}\label{eq:projection-average}
 \lim_{T\to\infty}\frac1T\int_0^T
 \norm{P_Re^{-\ii tH}\Psi}^2\dd t
 =\sum_jw_j\norm{P_Ru_j}^2 .
\end{equation}
Subtracting from one and using \(1-\sum_jw_j=c\) gives
\eqref{eq:tail-average-main}.

\subsection{Transport from absolutely continuous spectral weight}\label{app:ac-escape}

For \eqref{eq:ac-pointwise}, let \(\Psi_{\ac}\) be the projection of
the seed onto the absolutely continuous subspace. Then
\(\|\Psi_{\ac}\|^2=a>0\), where \(a=\int_\R w(E)\dd E\).
For each fixed site,
\[
 \int_\R |p_n|w\,\dd E
 \le \left(\int_\R |p_n|^2\,\dd\mu\right)^{1/2}\sqrt a=\sqrt a.
\]
By the Riemann--Lebesgue lemma
\(\braket{K_n|e^{-\ii tH}\Psi_{\ac}}\to0\). Thus at fixed \(R\),
\[
 \norm{P_Re^{-\ii tH}\Psi}
 \le\norm{P_Re^{-\ii tH}\Psi_{\ac}}+\sqrt{1-a}
 =o(1)+\sqrt{1-a}.
\]
It follows that \(\liminf_{|t|\to\infty}K(t)\ge Ra\) for every \(R\).

To obtain a rate we need a bound uniform in the site index. The
Fourier estimate of \cite{Last:1996} supplies it on any part of the
spectrum with bounded density. We can retain such a part even if
\(w\) diverges at a threshold. Choose \(B>0\) so that
\begin{equation}\label{eq:ac-constants}
 a_B:=\int_{\{E:w(E)\le B\}}w(E)\dd E>0.
\end{equation}
Such a choice exists because \(a_B\uparrow a>0\) as \(B\to\infty\).
One may take
\begin{equation}\label{eq:ac-explicit-constants}
 c_\mu=\frac{a_B^2}{4\pi B},\qquad
 T_\mu=\frac{2\pi B}{a_B}.
\end{equation}

Indeed, normalize the part below the cutoff in \eqref{eq:ac-constants}:
\[
 \dd\nu(E)=f(E)\dd E,\qquad
 f=a_B^{-1}w\mathbf1_{\{w\le B\}} .
\]
Since \(\mu\ge a_B\nu\), \cref{eq:comparison-principle} gives
\(Q_R^\mu(t)\ge a_B Q_R^\nu(t)\). Only the finite-degree projection
formula is needed for \(\nu\). Its real orthonormal polynomials
\(p_n^\nu\) give amplitudes with even squared modulus, so Plancherel yields
\begin{equation}\label{eq:ac-plancherel}
 \int_0^T|\psi_n^\nu(t)|^2\dd t
 \le\pi\int_\R |p_n^\nu(E)|^2 f(E)^2\dd E
 \le\frac{\pi B}{a_B}.
\end{equation}
Summing over \(n<R\) and taking the complementary probability gives
\begin{equation}\label{eq:ac-mixed-projection}
 \frac1T\int_0^T Q_R^\mu(t)\dd t
 \ge \left(a_B-\frac{\pi BR}{T}\right)_+ .
\end{equation}
For \(g(x)=(a_B-\pi Bx/T)_+\), convexity bounds the integral
on each unit interval by the trapezoidal rule. Hence
\[
 \Kbar(T)\ge\sum_{R\ge1}g(R)
 \ge\int_0^\infty g(x)\dd x-\frac{g(0)}2
 =\frac{a_B^2 T}{2\pi B}-\frac{a_B}2 .
\]
This proves \cref{eq:ac-explicit-constants} and the linear transport
lower bound \cite{Last:1996}
\begin{equation}\label{eq:ac-averaged}
 \Kbar(T)\ge c_\mu T\qquad(T\ge T_\mu).
\end{equation}
For a probability density bounded by \(B\), setting \(a_B=1\) gives
\begin{equation}\label{eq:ac-bounded-constants}
 c_\mu=\frac{1}{4\pi B},\qquad T_\mu=2\pi B.
\end{equation}

\paragraph{Finite-band examples.}
For an explicit example, impose a hard cutoff \(\Lambda>0\) on a power law:
\[
 \dd\mu(E)=\frac{\eta}{\Lambda^\eta}E^{\eta-1}\mathbf1_{[0,\Lambda]}(E)\,\dd E,
 \qquad \eta>0 .
\]
Set
\(x=2E/\Lambda-1=\cos\theta\). The Jacobi weight is proportional to
\((1+x)^{\eta-1}\). For \(t>0\), the two leading oscillatory phases are
\(-tE(\theta)\pm n\theta\). Only the minus sign admits stationary points:
\[
 \partial_\theta[-tE(\theta)-n\theta]=0
 \quad\Longleftrightarrow\quad
 \frac nt=\frac\Lambda2\sin\theta=\sqrt{E(\Lambda-E)} .
\]
The stationary points \(\theta\) and \(\pi-\theta\) have different phase
increments in \(n\), so their interference averages out in the weak
limit away from the midpoint and band edges. The wavepacket asymptotics
of \cite{Yafaev:Laguerre} thus give, for bounded continuous \(g\),
\[
 \lim_{|t|\to\infty}\sum_n g(n/|t|)|\psi_n(t)|^2
 =\int_0^\Lambda g\big(\sqrt{E(\Lambda-E)}\big)\,\dd\mu(E).
\]
One first takes smooth profiles away from these three energies, then
approximates the seed in norm. Unitarity makes the error uniform in \(t\).
For the mean, the degree-\((R-1)\) Taylor polynomial at \(E=\Lambda/2\)
gives \(Q_R(t)^{1/2}\le(\Lambda|t|/2)^R/R!\), which controls the
tail by \(Q_R(t)\le 4^{-R}\) for \(R>e\Lambda|t|\). We can therefore
take the first moment of the limiting velocity distribution:
\[
 \lim_{|t|\to\infty}\frac{K(t)}{|t|}
 =\int_0^\Lambda\sqrt{E(\Lambda-E)}\,\dd\mu(E)
 =\eta\Lambda\int_0^1 u^{\eta-1/2}(1-u)^{1/2}\,\dd u .
\]

The shifted semicircle measure \cite{Muck:2022},
\begin{equation}\label{eq:semicircle-measure}
 \dd\mu(E)=\frac{\sqrt{E(4b-E)}}{2\pi b^2}
 \mathbf1_{[0,4b]}(E)\dd E,\qquad b>0,
\end{equation}
has constant hopping \(b_n=b\) (\(n\ge1\)) and
\(\max_E w(E)=1/(\pi b)\). The hopping bound in \cref{app:bandwidth-proof}
and the transport estimate \eqref{eq:ac-bounded-constants} give the bounds
shown in \cref{fig:continuous-lower-bound}:
\[
 \frac{bT}{4}\le\Kbar(T)\le bT,\qquad T\ge 2/b .
\]
Putting \(E=2b(1+\cos\theta)\) and
\(p_n(E)=U_n(\cos\theta)\) gives
\[
 \psi_n(t)=\frac{2e^{-2\ii bt}}{\pi}\int_0^\pi
 \sin((n+1)\theta)\sin\theta\,e^{-2\ii bt\cos\theta}\dd\theta.
\]
The Bessel integral gives the exact amplitudes and complexity:
\begin{equation}\label{eq:semicircle-amplitude}
 \psi_n(t)=e^{-2\ii bt}(-\ii)^n\frac{n+1}{bt}J_{n+1}(2bt),\qquad
 K(t)=\sum_{n\ge0}n\,\frac{(n+1)^2}{(bt)^2}J_{n+1}(2bt)^2 .
\end{equation}
At \(t=0\), both expressions are understood by continuity.
\begin{figure}[!htbp]
\centering
\includegraphics[width=.88\linewidth]{figures/continuous-lower-bound.pdf}
\caption{Spreading for the shifted semicircle measure \eqref{eq:semicircle-measure}.
(a) Exact complexity \eqref{eq:semicircle-amplitude} and its time average.
(b) \(\Kbar(T)/(bT)\), compared with the hopping upper bound \(1\) (dotted)
and transport lower bound \(1/4\) for \(bT\ge2\) (dashed).}
\label{fig:continuous-lower-bound}
\end{figure}
\FloatBarrier

\section{Local-commutator norm estimates}\label{app:locality}

We use the commutator counts of \cite{Avdoshkin:2020}.
A bond that first appears in a nonvanishing nested commutator
must touch the cluster already reached. Counting these first
appearances gives a common proof for chains and graphs.

On a finite lattice with Hilbert-space dimension \(D\), define the
normalized tracial inner product and the associated norm by
\begin{equation}\label{eq:tracial-norm-definition}
 (A|B)_0=\frac1D\Tr(A^\dagger B),\qquad
 \norm A_{\mathrm{HS},0}^2=(A|A)_0,
\end{equation}
and, for a nonzero single-site operator \(O\), set
\begin{equation}\label{eq:operator-seed}
 \Psi_O=O/\norm O_{\mathrm{HS},0},\qquad
 \chi_O=\frac{\norm O_{\rm op}^2}{\norm O_{\mathrm{HS},0}^2}.
\end{equation}
Write \(\mathcal L A=[H_{\rm lat},A]\) and
\(F_O(z)=e^{-z\mathcal L}\Psi_O\). The inequality
\(\|A\|_{\mathrm{HS},0}\le\|A\|_{\rm op}\) transfers
operator-norm estimates on nested commutators to this evolution vector.

\subsection{One-dimensional commutator bounds}\label{app:chain-counting}

Consider an open chain with finite-dimensional on-site Hilbert spaces and
\begin{equation}\label{eq:local-chain}
 H_{\rm lat}=\sum_j h_{j,j+1},\qquad
 h_{j,j+1}=h_{j,j+1}^{\dagger},\qquad
 \norm{h_{j,j+1}}_{\rm op}\le J_{\rm loc},\qquad J_{\rm loc}>0 .
\end{equation}
\begin{proposition}\label{prop:one-dimensional}
For the chain in \cref{eq:local-chain}, \(F_O\) is entire. On
\(|\Re z|\le s\) its squared norm is bounded by
\begin{equation}\label{eq:local-norm-envelope}
 B_s:=\max\{\|F_O(-s)\|^2,\|F_O(s)\|^2\}
 \le\chi_O\exp[4(e^{2J_{\rm loc}s}-1)].
\end{equation}
The operator complexity obeys
\begin{equation}\label{eq:local-stretched-bound}
 K_O(t)\le\frac{5+\log\chi_O}{4}
              e^{2\sqrt{\pi J_{\rm loc}|t|}}.
\end{equation}
Both estimates are volume independent and hold for the tracial
dynamics of the infinite chain.
\end{proposition}

\begin{proof}
Expand \(\mathcal L^nO\) in nested commutators with individual bond
terms. Reading from the innermost commutator outwards gives a word
of bond labels. For the term to be nonzero, each new bond must
touch the cluster already reached from the seed. On a chain this
cluster is an interval, which each new bond extends to the left
or right (\cref{fig:locality-chain}). For \(k\) distinct bonds
there are therefore at most \(2^k\) orders of first appearance.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.95cm,y=.85cm,font=\small,
  site/.style={circle,fill=black!55,inner sep=2pt},
  reached/.style={circle,fill=blue!65!black,inner sep=2.4pt}]
\fill[blue!7,rounded corners=5pt] (-2.35,-.37) rectangle (2.35,.37);
\draw[black!35,line width=.7pt] (-5,0)--(5,0);
\draw[blue!65!black,line width=1.7pt] (-2,0)--(2,0);
\draw[orange!85!black,densely dashed,line width=1.6pt] (-3,0)--(-2,0);
\draw[orange!85!black,densely dashed,line width=1.6pt] (2,0)--(3,0);
\foreach \j in {-4,-3,3,4} \node[site] at (\j,0) {};
\foreach \j in {-2,-1,1,2} \node[reached] at (\j,0) {};
\node[circle,fill=blue!65!black,draw=white,line width=.8pt,
  inner sep=3.4pt] at (0,0) {};
\node[below=6pt] at (0,0) {\(O\)};
\draw[-{Latex[length=1.8mm]},orange!85!black]
  (-2.15,.6)--(-2.85,.6);
\draw[-{Latex[length=1.8mm]},orange!85!black]
  (2.15,.6)--(2.85,.6);
\node at (-5.35,0) {\(\cdots\)};
\node at (5.35,0) {\(\cdots\)};
\end{tikzpicture}
\caption{A one-dimensional commutator history: the blue bond cluster
can extend only through the two dashed orange bonds.}
\label{fig:locality-chain}
\end{figure}

It remains to count repeated commutators with bonds already present.
For example, the word \(a,b,a,c,b\) has first appearances \(a,b,c\)
and partitions the five positions into \(\{1,3\},\{2,5\},\{4\}\).
Conversely, once the order of first appearance is fixed, sorting the
blocks by their first positions recovers the word. There are therefore
\(\left\{\begin{smallmatrix}n\\k\end{smallmatrix}\right\}\) possibilities,
the Stirling number of the second kind.
Each commutator increases the norm by a factor of at most
\(2J_{\rm loc}\), giving
\begin{equation}\label{eq:local-touchard}
 \norm{\mathcal L^nO}_{\mathrm{op}}
 \le\norm O_{\mathrm{op}}(2J_{\rm loc})^n T_n(2),\qquad
 T_n(2)=\sum_{k=0}^n2^k
          \left\{\begin{matrix}n\\k\end{matrix}\right\}.
\end{equation}
The exponential generating function for a nonempty block of
labeled positions is \(e^x-1\). For \(k\) unordered blocks this gives
\begin{align}\label{eq:local-generating}
 \sum_{n=k}^\infty
 \left\{\begin{matrix}n\\k\end{matrix}\right\}\frac{x^n}{n!}
 &=\frac{(e^x-1)^k}{k!},\notag\\
 \sum_{n=0}^\infty T_n(2)\frac{x^n}{n!}
 &=\sum_{k=0}^\infty\frac{[2(e^x-1)]^k}{k!}
 =\exp\big[2(e^x-1)\big].
\end{align}
Thus the commutator series converges in operator norm locally
uniformly in \(z\), with
\begin{equation}\label{eq:ad-euclidean}
 \norm{e^{z\mathcal L}O}_{\mathrm{op}}
 \le\norm O_{\mathrm{op}}\exp\big[2(e^{2J_{\rm loc}|z|}-1)\big].
\end{equation}
At order \(n\) only bonds within \(n\) steps of the insertion enter.
Each coefficient therefore stabilizes, and the common majorant gives
an entire operator-norm limit. Extending a local operator by identities
leaves the normalized trace unchanged. In this common inner product,
real-time evolution preserves norms also in the limit, so
\(\|F_O(x+\ii y)\|_{\mathrm{HS},0}=\|e^{-x\mathcal L}\Psi_O\|_{\mathrm{HS},0}\).
Applying \eqref{eq:ad-euclidean} at \(z=-x\) and squaring proves
\eqref{eq:local-norm-envelope}. Now use \cref{prop:double-envelope}
with \(c_0=\log\chi_O\), \(c_1=4\), and \(c=2J_{\rm loc}\).
\end{proof}

\subsection{Interaction graphs and cluster counting}\label{app:graph-counting}
Let \(G\) be a simple graph of bounded degree \(2<D_{\rm g}=\sup_v\deg(v)<\infty\)
(\cref{fig:locality-degree}).
\begin{figure}[tbp]
\centering
\begin{minipage}[t]{.48\linewidth}\centering
\makebox[\linewidth][l]{\normalfont\small (a)}\\[2pt]
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  site/.style={circle,fill=black!50,inner sep=2.2pt}]
\path[use as bounding box] (-2.6,-2.35) rectangle (2.6,2.1);
\coordinate (v) at (0,0);
\coordinate (a) at (-1.15,.75);
\coordinate (b) at (1.15,.75);
\coordinate (c) at (-1.15,-.75);
\coordinate (d) at (1.15,-.75);
\coordinate (l) at (-2,0);
\coordinate (r) at (2,0);
\coordinate (t) at (0,1.55);
\coordinate (s) at (0,-1.55);
\foreach \p/\q in {l/a,l/c,t/a,t/b,r/b,r/d,s/c,s/d}
  \draw[black!30,line width=.7pt] (\p)--(\q);
\foreach \p in {a,b,c,d}
  \draw[blue!65!black,line width=1.5pt] (v)--(\p);
\foreach \p in {a,b,c,d,l,r,t,s} \node[site] at (\p) {};
\node[circle,fill=blue!65!black,inner sep=3pt] at (v) {};
\node[blue!65!black,below=5pt] at (v) {\(v\)};
\node[above left=3pt] at (a) {\(3\)};
\node[above right=3pt] at (b) {\(3\)};
\node[below left=3pt] at (c) {\(3\)};
\node[below right=3pt] at (d) {\(3\)};
\node[left=3pt] at (l) {\(2\)};
\node[right=3pt] at (r) {\(2\)};
\node[above=3pt] at (t) {\(2\)};
\node[below=3pt] at (s) {\(2\)};
\node at (0,-2.18) {\(\deg(v)=D_{\rm g}=4\)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}\centering
\makebox[\linewidth][l]{\normalfont\small (b)}\\[2pt]
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\path[use as bounding box] (-2.6,-2.35) rectangle (2.6,2.1);
\begin{scope}[x={(1.25cm,0cm)},y={(.65cm,.5cm)},z={(0cm,1.05cm)}]
\foreach \k in {-1,0,1} {
  \foreach \j in {-1,0,1} {
    \draw[black!12,line width=.5pt] (-1,\j,\k)--(1,\j,\k);
    \draw[black!12,line width=.5pt] (\j,-1,\k)--(\j,1,\k);
  }
}
\foreach \i in {-1,0,1}
  \foreach \j in {-1,0,1}
    \draw[black!12,line width=.5pt] (\i,\j,-1)--(\i,\j,1);
\draw[orange!85!black,line width=1.5pt] (-1,0,0)--(1,0,0);
\draw[blue!65!black,line width=1.5pt] (0,-1,0)--(0,1,0);
\draw[teal!75!black,line width=1.5pt] (0,0,-1)--(0,0,1);
\foreach \i in {-1,1} {
  \fill[orange!85!black] (\i,0,0) circle (2.5pt);
  \fill[blue!65!black] (0,\i,0) circle (2.5pt);
  \fill[teal!75!black] (0,0,\i) circle (2.5pt);
}
\fill[black] (0,0,0) circle (3pt);
\node[below right=3pt,fill=white,inner sep=1pt] at (0,0,0) {\(v\)};
\node[right=4pt,fill=white,inner sep=1pt,text=orange!85!black]
  at (1,0,0) {\(+\widehat e_1\)};
\node[left=4pt,fill=white,inner sep=1pt,text=orange!85!black]
  at (-1,0,0) {\(-\widehat e_1\)};
\node[above right=3pt,fill=white,inner sep=1pt,text=blue!65!black]
  at (0,1,0) {\(+\widehat e_2\)};
\node[below left=3pt,fill=white,inner sep=1pt,text=blue!65!black]
  at (0,-1,0) {\(-\widehat e_2\)};
\node[above=4pt,fill=white,inner sep=1pt,text=teal!75!black]
  at (0,0,1) {\(+\widehat e_3\)};
\node[below=4pt,fill=white,inner sep=1pt,text=teal!75!black]
  at (0,0,-1) {\(-\widehat e_3\)};
\end{scope}
\node at (0,-2.18) {\(D_{\rm g}=2+2+2=6\)};
\end{tikzpicture}
\end{minipage}
\caption{(a) Vertex degrees on an interaction graph with \(D_{\rm g}=4\).
(b) In a cubic lattice, each site has six neighbors at displacements
\(\pm\widehat e_1,\pm\widehat e_2,\pm\widehat e_3\);
in \(d\) dimensions, \(D_{\rm g}=2d\).}
\label{fig:locality-degree}
\end{figure}

For the edge Hamiltonian
\begin{equation}\label{eq:graph-Hamiltonian}
 H_{\rm lat}=\sum_{e\in E(G)}h_e,\qquad
 h_e=h_e^\dagger,\qquad \norm{h_e}_{\mathrm{op}}\le J_{\rm loc},
\end{equation}
each term acts on the endpoints of its edge. Define
\begin{equation}\label{eq:graph-strip-main}
 s_*=\frac1{2J_{\rm loc}}\log\frac{D_{\rm g}-1}{D_{\rm g}-2},
\end{equation}
and set
\begin{equation}\label{eq:graph-strip-parameters}
 p_{\rm g}=\frac{2D_{\rm g}}{D_{\rm g}-2},\qquad
 g(s)=1-(D_{\rm g}-2)(e^{2J_{\rm loc}s}-1).
\end{equation}
\begin{proposition}\label{prop:graph-locality}
For \eqref{eq:graph-Hamiltonian}, \(F_O\) is holomorphic on
\(|\Re z|<s_*\). Uniformly in volume,
\begin{equation}\label{eq:graph-norm-envelope}
 B_s=\sup_{\abs{\Re z}\le s}\norm{F_O(z)}_{\mathrm{HS},0}^2
 \le\chi_O g(s)^{-p_{\rm g}},\qquad 0<s<s_*,
\end{equation}
\begin{equation}\label{eq:graph-optimized-bound}
 K_O(t)\le\inf_{0<s<s_*}
 \frac{1+\log\chi_O-p_{\rm g}\log g(s)}
 {-2\log\tanh(\pi|t|/(4s))},\qquad t\ne0.
\end{equation}
In particular,
\begin{equation}\label{eq:graph-explicit-bound}
 K_O(t)\le\frac{e^{\pi/2}}4
 \left[1+\log\chi_O+p_{\rm g}\log\!\left(1+\frac{|t|}{s_*}\right)\right]
 e^{\pi|t|/(2s_*)}.
\end{equation}
\end{proposition}

\begin{proof}
We follow the coordination-number estimate of
\cite[appendix~B]{Avdoshkin:2020}, keeping track of cycles.
Suppose the first \(k\) distinct edges in a word reach \(v\)
vertices, including the seed site. The cluster is connected,
so \(v\le k+1\). The sum of the vertex degrees counts each used
edge twice. Subtracting these \(2k\) incidences bounds the
number of unused edges touching the cluster by
\begin{equation}\label{eq:graph-frontier}
 D_{\rm g}v-2k\le D_{\rm g}+(D_{\rm g}-2)k.
\end{equation}
An unused edge between two vertices of the cluster still counts
twice, so cycles only reduce the number of choices. On the chain
there were at most two choices at every step; here their number can
grow linearly with \(k\). Thus the number \(h_k\) of admissible orders
of first appearance satisfies
\begin{align}\label{eq:graph-histories}
 h_0&=1,\qquad
 h_{k+1}\le[D_{\rm g}+(D_{\rm g}-2)k]h_k,\notag\\
 h_k&\le(D_{\rm g}-2)^k
       \left(\frac{D_{\rm g}}{D_{\rm g}-2}\right)_k.
\end{align}
Here \((a)_k=a(a+1)\cdots(a+k-1)\), with \((a)_0=1\).

The same Stirling numbers as in \cref{eq:local-touchard} count the
ways in which edges can recur. Summing over these repetitions first gives
\begin{align}\label{eq:graph-generating}
 \frac{\norm{e^{z\mathcal L}O}_{\mathrm{op}}}{\norm O_{\mathrm{op}}}
 &\le\sum_{n=0}^\infty\frac{(2J_{\rm loc}|z|)^n}{n!}
       \sum_{k=0}^n h_k
           \left\{\begin{matrix}n\\k\end{matrix}\right\}\notag\\
 &=\sum_{k=0}^\infty\frac{h_k}{k!}(e^{2J_{\rm loc}|z|}-1)^k\notag\\
 &\le[1-(D_{\rm g}-2)(e^{2J_{\rm loc}|z|}-1)]^{-D_{\rm g}/(D_{\rm g}-2)}.
\end{align}
The binomial series converges when
\((D_{\rm g}-2)(e^{2J_{\rm loc}|z|}-1)<1\), i.e.\ for \(|z|<s_*\).
As for the chain, the coefficients stabilize and the series converges
uniformly on compact subsets of the disk. For \(|y|<s_*\) this gives
convergence of the finite-volume evolutions \(U_V(y)=e^{-\ii y\mathcal L_V}\)
on single-site operators, hence on their products by multiplicativity.
These operators span a dense subspace in the tracial norm. Unitarity
therefore gives strong convergence there and on its completion.
For arbitrary \(y\) take \(m>|y|/s_*\) integral and use
\(U_V(y)=U_V(y/m)^m\). The limit \(U(y)\) inherits the group law
and inverse \(U(-y)\).

We can now translate the disk along the imaginary axis:
\[
 F_O(z)=U(y)F_O(z-\ii y),\qquad |z-\ii y|<s_* .
\]
On overlapping disks the two expressions agree along the imaginary
axis by the group law, hence throughout the overlap by analyticity.
Their union is \(|\Re z|<s_*\), and unitarity gives
\[
 \norm{F_O(x+\ii y)}_{\mathrm{HS},0}^2
 =\norm{e^{-x\mathcal L}\Psi_O}_{\mathrm{HS},0}^2
 \le\chi_O g(|x|)^{-p_{\rm g}}.
\]
This proves \cref{eq:graph-norm-envelope}.

For \(0<s<s_*\), use the two bounds in \eqref{eq:symmetric-envelope}
at this fixed strip width. The first gives \eqref{eq:graph-optimized-bound}
after optimization; the second gives
\begin{equation}\label{eq:graph-strip-estimate}
 K_O(t)\le\tfrac14
       [1+\log\chi_O-p_{\rm g}\log g(s)]e^{\pi|t|/(2s)}.
\end{equation}
To retain the exponent at the edge of the strip, set
\(u=|t|/s_*\) and \(s=s_*u/(1+u)\) for \(t\ne0\).
Since \(g\) is concave on \([0,s_*]\), its graph lies above the
chord joining its endpoints:
\[
 g(s)\ge1-s/s_*=(1+u)^{-1},\qquad
 \frac{\pi|t|}{2s}=\frac\pi2(1+u).
\]
This gives \eqref{eq:graph-explicit-bound}, also valid at \(t=0\)
since \(K_O(0)=0\). In particular,
\[
 \limsup_{|t|\to\infty}\frac{\log[1+K_O(t)]}{|t|}\le\frac{\pi}{2s_*} .
\]
\end{proof}

\subsection{Spectral tails and commuting spin models}\label{app:commuting-example}

For the chain, \eqref{eq:local-norm-envelope} bounds the two
moments \(\int e^{\pm2s\omega}\dd\mu_O(\omega)\) by the same \(B_s\).
Thus \(\mu_O\{|\omega|\ge\Omega\}\le2B_s e^{-2s\Omega}\).
Choosing \(s=(2J_{\rm loc})^{-1}\log(\Omega/(4J_{\rm loc}))\) for
\(\Omega\ge4J_{\rm loc}\) gives
\begin{equation}\label{eq:local-spectral-tail}
 \mu_O\{\abs\omega\ge\Omega\}
 \le2\chi_O\exp\!\left[
 -\frac{\Omega}{J_{\rm loc}}\log\frac\Omega{4J_{\rm loc}}+\frac{\Omega}{J_{\rm loc}}-4\right].
\end{equation}
For a graph, \eqref{eq:graph-norm-envelope} likewise bounds the two
moments by \(\chi_Og(s)^{-p_{\rm g}}\) for \(0<s<s_*\).
The scalar transform \(\int e^{-z\omega}\dd\mu_O(\omega)\) is
therefore analytic on \(|\Re z|<2s_*\).

Take commuting Ising bonds \(h_{ij}=J_{\rm loc}Z_iZ_j\) and a probe
\(O=X_0\) at a site of degree \(D_{\rm g}\), with \(X,Z\) Pauli matrices.
In the \(Z\) basis, \(X_0\) flips \(s_0\) and changes the energy by
\[
 E(-s_0)-E(s_0)=-2J_{\rm loc}\sum_{j\sim0}s_0s_j,\qquad s_i=\pm1 .
\]
Conditional on \(s_0\), the products \(s_0s_j\) are independent fair
signs in the tracial state. Their distribution is the same for either
value of \(s_0\), giving
\begin{equation}\label{eq:commuting-graph-measure}
 C_O(t)=\cos(2J_{\rm loc}t)^{D_{\rm g}},\qquad
 \mu_O=2^{-D_{\rm g}}\sum_{k=0}^{D_{\rm g}}
 \binom{D_{\rm g}}k\,\delta_{\,2J_{\rm loc}(D_{\rm g}-2k)}.
\end{equation}
The standard Krawtchouk recurrence \cite{DLMF,Muck:2022} is
\[
 a_n=0,\qquad b_n=2J_{\rm loc}\sqrt{n(D_{\rm g}+1-n)},
 \quad1\le n\le D_{\rm g},\qquad b_{D_{\rm g}+1}=0.
\]
This is a spin-\(D_{\rm g}/2\) rotation. Equivalently \(n\) counts
the neighbors carrying a \(Z\) in the Pauli strings generated from
\(X_0\). The probability of \(n\) such factors is
\[
 |\psi_n(t)|^2=\binom{D_{\rm g}}n p(t)^n[1-p(t)]^{D_{\rm g}-n},
 \qquad p(t)=\sin^2(2J_{\rm loc}t).
\]
Taking the binomial mean gives \(K_O(t)=D_{\rm g}\sin^2(2J_{\rm loc}t)\).

\section{Stretched-exponential growth for an entire vector}\label{app:entire}
Consider the probability measure
\begin{equation}\label{eq:entire-example}
 \dd\mu(E)=Z^{-1}e^{-V(E)}\dd E,\qquad V(E)=|E|\log(2+|E|).
\end{equation}

For the upper bound, \((2s+1)r-V(r)\le r[1+\log(e^{2s}/r)]\le e^{2s}\)
for \(r>0\). Taking \(r=|E|\) leaves an integrable factor \(e^{-|E|}\),
so \(M(\pm s)\le (2/Z)\exp(e^{2s})\). By \cref{prop:double-envelope},
\begin{equation}\label{eq:entire-envelope}
 K_\mu(t)\le C_0 e^{2\sqrt{\pi|t|}}\qquad(t\in\R).
\end{equation}

For a lower bound we ask how well the first \(R\) sites can follow
the oscillations of \(e^{-\ii tE}\). For polynomials of degree \(<R\)
normalized by \(\int |P|^2\dd\mu=1\), set
\[
 d_R^2=\sup_P\int |P'(E)|^2\,\dd\mu(E).
\]
Integrating the phase by parts gives
\begin{equation}\label{eq:entire-projection}
 |t|\,\|P_R\ket{\Phi(t)}\|
 =\sup_P\left|\int(P'-V'P)e^{-\ii tE}\dd\mu\right|
 \le d_R+\left(\int |V'|^2\dd\mu\right)^{1/2}.
\end{equation}
The last term is independent of \(R\). We will show that
\(d_R=O(\log^2 R)\): one logarithm comes from the growth of \(V'\),
the other from taking the triangular part of a matrix. We can then
take \(\log R\) proportional to \(\sqrt{|t|}\) while keeping the projection
strictly below one.

To estimate \(d_R\), use the real orthonormal basis \(p_0,\ldots,p_{R-1}\)
and form the matrices
\[
 D_{mn}=\int p_m p_n'\dd\mu,\qquad A_{mn}=\int p_m V'p_n\dd\mu .
\]
Differentiation lowers degree, so \(d_R=\|D\|\) and \(D_{mn}=0\) for \(m\ge n\).
Integration by parts gives \(A=D+D^*\): the density is locally
absolutely continuous even at the origin and the boundary terms
at infinity vanish. Thus \(D\) is the strictly upper triangular part
of \(A\). With \(U_\theta=\operatorname{diag}(e^{\ii n\theta})_{0\le n<R}\),
\[
 D=\int_{-\pi}^{\pi} U_\theta^* A U_\theta
       \left(\sum_{k=1}^{R-1}e^{-\ii k\theta}\right)\frac{\dd\theta}{2\pi},
 \qquad \|D\|\le (1+\log R)\|A\|.
\]
Indeed, conjugation multiplies the \((m,n)\) entry by
\(e^{\ii(n-m)\theta}\), so the integral retains precisely \(n>m\).
The geometric sum has modulus at most \(\min(R,\pi/|\theta|)\), whose
angular average is \(1+\log R\).

To bound \(A\), put \(W(E)=EV'(E)\ge |E|\log 2\). Integrating by
parts once more and using \(Ep_n'=np_n+\text{lower-degree terms}\) gives
\[
 \int W p_n^2\dd\mu=1+2\int E p_n p_n'\dd\mu=2n+1 .
\]
The compression of \(W\) is positive with trace \(R^2\).
Thus every such normalized polynomial satisfies
\(\int W|P|^2\dd\mu\le R^2\). Since
\(|V'|\le1+\log(2+|E|)\), Jensen's inequality gives
\[
 \|A\|\le\sup_P\int |V'|\,|P|^2\dd\mu
 \le 1+\log(2+R^2/\log 2).
\]
Combining the two matrix estimates gives
\(d_R\le(2+o(1))\log^2 R\). For \(R=\lfloor e^{c\sqrt{|t|}}\rfloor\)
with \(0<c<1/\sqrt2\), \eqref{eq:entire-projection} now yields
\[
 \limsup_{|t|\to\infty}\|P_R\ket{\Phi(t)}\|\le 2c^2,
 \qquad \liminf_{|t|\to\infty}Q_R(t)\ge 1-4c^4>0 .
\]
Using \(K_\mu(t)\ge RQ_R(t)\) and then letting \(c\uparrow1/\sqrt2\),
we obtain, together with \eqref{eq:entire-envelope},
\[
 \frac1{\sqrt2}\le\liminf_{|t|\to\infty}\frac{\log K_\mu(t)}{\sqrt{|t|}}
 \le\limsup_{|t|\to\infty}\frac{\log K_\mu(t)}{\sqrt{|t|}}
 \le 2\sqrt\pi .
\]

For the Freud measures \(\dd\nu_a\propto e^{-|E|^a}\dd E\), \(a>1\),
the same argument needs only the weighted Markov--Bernstein inequality
\begin{equation}\label{eq:freud-markov}
 \int |P'(E)|^2\,\dd\nu_a(E)\le C_a^2 R^{2-2/a}
 \int |P(E)|^2\,\dd\nu_a(E),\qquad \deg P<R
\end{equation}
(take \(p=2\) and \(E=2^{1/a}x\) in \cite{Xie:2015}; see also
\cite{Levin:1994}). Since \(a^2\int |E|^{2a-2}\dd\nu_a(E)<\infty\),
the right-hand side of \eqref{eq:entire-projection} is at most
\(C_aR^{1-1/a}+O(1)\). Choosing \(R=\lfloor c|t|^{a/(a-1)}\rfloor\)
with \(C_ac^{1-1/a}<1\) again keeps \(Q_R(t)\) bounded away from zero:
\begin{equation}\label{eq:freud-lower}
 K_{\nu_a}(t)\ge c_a|t|^{a/(a-1)}
 \qquad (|t|\ \text{sufficiently large}).
\end{equation}
For the upper bound, \(2s|E|\le |E|^a/2+C'_a s^{a/(a-1)}\) gives
\(\log B_s=O(s^{a/(a-1)})\) as \(s\to\infty\). Taking \(s=|t|\) in
\eqref{eq:symmetric-envelope} yields the same power of time,
\(K_{\nu_a}(t)=O(|t|^{a/(a-1)})\).

\section{Discrete spectral resolution and recurrence}\label{app:discrete}

\subsection{Atomic weights and boundedness}\label{app:atomic-obstruction}
For a pure-point spectrum, the time-averaged probability on the
first \(R\) sites cannot exceed the sum of the \(R\) largest weights:
\[
 1-\overline{Q_R}=\sum_jw_j\norm{P_Ru_j}^2\le\sum_{j<R}w_j^\downarrow.
\]
The equality follows from \cref{eq:tail-average-main}. On an infinite
chain, \(0\le\|P_Ru_j\|^2\le1\) and \(\sum_j\|P_Ru_j\|^2=R\).
Under these constraints, the weighted sum is largest when the
\(R\) largest weights have coefficient one and all others zero.
For any finite \(R_*\ge1\),
\[
 \liminf_{T\to\infty}\Kbar(T)
 \ge\sum_{R=1}^{R_*}\overline{Q_R}
 \ge\sum_{R=1}^{R_*}\sum_{j\ge R}w_j^\downarrow
 =\sum_{j\ge0}\min(j,R_*)w_j^\downarrow.
\]
Monotone convergence as \(R_*\to\infty\) proves the atomic-weight lower bound
(for ordered weights \(w_0^\downarrow\ge w_1^\downarrow\ge\cdots\))
\begin{equation}\label{eq:weight-obstruction}
 \liminf_{T\to\infty}\Kbar(T)\ge\sum_{j\ge0}j\,w_j^\downarrow.
\end{equation}
For a finite chain, it suffices to
sum up to the dimension of the chain.

For example, \(E_j=1-2^{-j-1}\) and
\(w_j=1/[\zeta(2)(j+1)^2]\) give a divergent sum, although
\eqref{eq:bandwidth} bounds \(K(t)\) by \(|t|/2\).

\subsection{The close-doublet counterexample}\label{app:doublet}
Consider the pure-point doublet measure
\begin{equation}\label{eq:doublets}
 \mu=\sum_{j=0}^{\infty}v_j
 \bigl(\delta_{j}+\delta_{j+\epsilon_j}\bigr),
 \qquad v_j=\frac38\,4^{-j},\qquad
 R_j=16^{j+1},\qquad \epsilon_j=(2R_j)^{-2R_j}.
\end{equation}
For \(E_{j,0}=j\), \(E_{j,1}=j+\epsilon_j\) in \eqref{eq:doublets},
let \(u_{j,0},u_{j,1}\) be the normalized cyclic eigenvectors.
The relative phase is measured by the antisymmetric combination
\(v_j^-=(u_{j,0}-u_{j,1})/\sqrt2\):
\[
 |\langle v_j^-|\Phi(t)\rangle|^2
 =\frac{v_j}{2}|1-e^{-\ii\epsilon_j t}|^2
 =v_j(1-\cos\epsilon_j t) .
\]
By contrast, the overlap with any polynomial in the first \(R_j\)
Krylov sites is controlled by its variation across the doublet,
\[
 |\langle v_j^-,P\rangle|=\sqrt{v_j/2}\,|P(j)-P(j+\epsilon_j)| .
\]
We bound this difference uniformly for normalized \(P\) of degree
\(<R_j\), forcing most of \(v_j^-\) beyond these sites.

Fix \(R\ge2\) and let \(P\) be a polynomial with \(\deg P<R\) and
\(\int |P(E)|^2\,\dd\mu(E)=1\).
The atoms at the integers \(\ell=0,\ldots,R-1\), with weights
\(v_\ell=(3/8)4^{-\ell}\), imply
\begin{equation}
 |P(\ell)|\le\frac1{\sqrt{v_\ell}}
 \le\sqrt{8/3}\,2^{R-1}.
\end{equation}
Lagrange interpolation at these nodes gives
\begin{equation}
 P(x)=\sum_{\ell=0}^{R-1}P(\ell)L_\ell(x),\qquad
 L_\ell(x)=\prod_{\substack{0\le m<R\\m\ne\ell}}
 \frac{x-m}{\ell-m}.
\end{equation}
Differentiating the product on \(0\le x\le R-1\) and using the
binomial theorem, we find
\begin{equation}
 |L_\ell'(x)|\le
 \frac{(R-1)R^{R-2}}{\ell!(R-1-\ell)!},\qquad
 \sum_{\ell=0}^{R-1}\frac1{\ell!(R-1-\ell)!}
 =\frac{2^{R-1}}{(R-1)!}.
\end{equation}
It follows that
\begin{equation}\label{eq:lagrange-derivative}
 \sup_{[0,R-1]}|P'|
 \le\sqrt{8/3}\,
 \frac{(R-1)R^{R-2}4^{R-1}}{(R-1)!}
 \le\sqrt{8/3}\,(2R)^R.
\end{equation}
At \(R=R_j\) the interval \([j,j+\epsilon_j]\) lies in \([0,R-1]\).
Multiplying \eqref{eq:lagrange-derivative} by
\(\epsilon_j=(2R_j)^{-2R_j}\) gives
\[
 |P(E_{j,1})-P(E_{j,0})|
 \le\sqrt{8/3}\,(2R_j)^{-R_j}.
\]
Taking the supremum of the overlap over unit polynomials of degree
\(<R_j\) gives
\begin{equation}
 \norm{P_{R_j}v_j^-}^2
 \le\frac{v_j}{2}\frac83(2R_j)^{-2R_j}<\frac12.
\end{equation}
We can account for half of the full doublet weight \(2v_j\) by also
considering \(v_j^+=(u_{j,0}+u_{j,1})/\sqrt2\). Set \(R=R_j\) and form
\[
 y_R=\sum_{\ell=0}^R(-1)^\ell\binom{R}{\ell}\frac{u_{\ell,0}}{\sqrt{v_\ell}},
 \qquad \|y_R\|^2\le\frac83
 \left(\sum_{\ell=0}^R\binom{R}{\ell}2^\ell\right)^2=\frac83\,9^R .
\]
For \(\deg P<R\), the overlap \(\langle y_R,P\rangle\) is, up to sign,
the \(R\)th finite difference of \(P\) at zero and hence vanishes.
Thus \(P_Ry_R=0\). The symmetric combination has enough weight outside
the first \(R\) sites to compensate for the part of \(v_j^-\) inside:
\[
 \|(\Id-P_R)v_j^+\|^2\ge
 \frac{\binom{R}{j}^2}{2v_j\|y_R\|^2}
 \ge\frac{4^j}{2\cdot9^R}>\frac{4^{-j}\epsilon_j}{2}
 \ge\|P_Rv_j^-\|^2 .
\]
Adding the contributions of the two orthogonal combinations gives
\[
 \sum_{a=0}^1\|(\Id-P_R)u_{j,a}\|^2
 =1+\|(\Id-P_R)v_j^+\|^2-\|P_Rv_j^-\|^2\ge1 .
\]
In the time average the two eigenvectors enter separately, each
with weight \(v_j\). By \eqref{eq:tail-average-main},
\[
 \liminf_{T\to\infty}\frac1T\int_0^T K(t)\,\dd t
 \ge R_j\lim_{T\to\infty}\frac1T\int_0^T Q_{R_j}(t)\,\dd t
 \ge R_jv_j .
\]
Letting \(j\to\infty\) proves \eqref{eq:doublet-divergence}.

At \(t_j=\pi/\epsilon_j\), the phases of all integer energies
and of all shifted energies with \(k<j\) equal one, since both
\(1/\epsilon_j\) and \(\epsilon_k/\epsilon_j\) are even integers. Hence
\[
 \norm{\ket{\Phi(t_j)}-\ket{K_0}}^2
 \le 4\sum_{k\ge j}v_k=2\,4^{-j}.
\]
Despite this return in norm, the two members of the \(j\)th pair
are exactly out of phase. Splitting their antisymmetric amplitude
at \(R_j\) gives
\[
 \sqrt{2v_j}=|\langle v_j^-|\Phi(t_j)\rangle|
 \le \|P_{R_j}v_j^-\|+\sqrt{Q_{R_j}(t_j)} .
\]
Since \(\|P_{R_j}v_j^-\|^2\le 4v_j\epsilon_j/3\), we obtain
\[
 \sqrt{Q_{R_j}(t_j)}
 \ge \sqrt{2v_j}-\norm{P_{R_j}v_j^-}
 \ge \sqrt{v_j},\qquad K(t_j)\ge R_jv_j=6\cdot 4^j.
\]
Only the shifted levels above this doublet contribute to the
error in the return amplitude:
\[
 \big|\psi_0(t_j)-(1-2v_j)\big|
 \le \sum_{k>j}v_k t_j\epsilon_k
 \le \frac{\pi v_j}{3}\frac{\epsilon_{j+1}}{\epsilon_j}.
\]

The finite exponential moment also allows us to prepare
\(\ket{K_0}\) by Euclidean evolution. In the cyclic representation,
the normalized vector
\[
 \chi=\frac{e^{J/2}\ket{K_0}}{\sqrt{\int e^E\dd\mu}}
\]
is well defined, since \(1<\log4\). Applying \(e^{-J/2}\) and
normalizing recovers \(\ket{K_0}\).

\subsection{Weighted eigenvectors and Fourier filters}
\label{app:weighted-proof}\label{app:discrete-boundedness}
Write \(N=\hat n\) for the Krylov position operator, \(N\ket{K_n}=n\ket{K_n}\).
\begin{proposition}\label{prop:weighted}
If \(\mu\) is pure point and \(S<\infty\) in \eqref{eq:weighted-criterion}, the spectral
expansion of \(\ket{\Phi(t)}\) converges uniformly in \(t\) in
the graph norm \(\|u\|_{N^{1/2}}=(\|u\|^2+\|N^{1/2}u\|^2)^{1/2}\).
\end{proposition}

\begin{proof}
Let \(\Phi_M(t)=\sum_{j=0}^M\sqrt{w_j}e^{-\ii E_jt}u_j\).
Since \(\|N^{1/2}u_j\|^2=\ell_j<\infty\), for \(L>M\) we have
\[
 \|\Phi_L(t)-\Phi_M(t)\|_{N^{1/2}}
 \le\left(\sum_{j>M}w_j\right)^{1/2}
   +\sum_{j>M}\sqrt{w_j\ell_j}\longrightarrow0 ,
\]
using orthogonality for the Hilbert norm and the triangle inequality
for the weighted part. The estimate is independent of \(L,t\).
Since \(N^{1/2}\) is closed, the graph limit agrees with the Hilbert
limit \(\ket{\Phi(t)}\). In particular,
\begin{equation}\label{eq:weighted-orbit}
 X(t):=N^{1/2}\ket{\Phi(t)}
 =\sum_j\sqrt{w_j}e^{-\ii E_jt}N^{1/2}u_j,\qquad
 \sqrt{K(t)}=\|X(t)\|\le S .
\end{equation}
\end{proof}

\paragraph{Extracting an atom.}
Choose time filters \(h_j\) satisfying
\begin{equation}\label{eq:extraction-duality}
 \int_\R |h_j(t)|\,\dd t<\infty,\qquad
 \widehat h_j(E_k):=\int_\R h_j(t)e^{-\ii E_kt}\dd t=\delta_{jk}.
\end{equation}
Such a filter selects one eigenvector by averaging the evolving state,
\(\langle u_k,\int_\R h_j(t)\ket{\Phi(t)}\dd t\rangle
=\sqrt{w_k}\,\widehat h_j(E_k)=\sqrt{w_j}\,\delta_{jk}\).
Since the state has unit norm, the integral converges absolutely.
Projecting out the first \(R\) sites gives
\begin{equation}\label{eq:extraction-vector}
 \int_\R h_j(t)\ket{\Phi(t)}\dd t=\sqrt{w_j}\,u_j,\qquad
 \sqrt{w_j}\,\|(\Id-P_R)u_j\|
 \le\int_\R |h_j(t)|\sqrt{Q_R(t)}\,\dd t,
\end{equation}
or equivalently
\[
 q_{R,j}:=\|(\Id-P_R)u_j\|^2
 \le \frac{1}{w_j}\left(\int_\R |h_j(t)|\sqrt{Q_R(t)}\,\dd t\right)^2 .
\]

\paragraph{Half-line spectra.}
Order the atoms as \(0=E_0<E_1<\cdots\to\infty\), write
\(\Delta_j=E_{j+1}-E_j\), and assume the subexponential shrinking-gap criterion
\begin{align}
 M_s&:=\int e^{sE}\dd\mu(E)=\sum_j w_je^{sE_j}<\infty
           \quad\text{for some }s>0, \label{eq:discrete-moment}\\
 \frac{\log^+(1/\Delta_j)}{E_j}&\longrightarrow0,\qquad
             \log^+x=\max\{0,\log x\}. \label{eq:subexponential-gap-limit}
\end{align}
The exponential moment gives completeness by \cref{lem:complete}.
Let \(\rho_j=\min_{k\ne j}|E_k-E_j|>0\). Fix a Schwartz function \(h\)
with \(\widehat h\in C_c^\infty((-1,1))\) and \(\widehat h(0)=1\).
Then \(h_j(t)=\rho_j e^{\ii E_jt}h(\rho_jt)\) satisfies
\eqref{eq:extraction-duality}, since
\(\widehat h_j(E)=\widehat h((E-E_j)/\rho_j)\).
For \(R\ge2\), use \eqref{eq:conformal-bound} with the half-plane
map of \eqref{eq:quadratic-bound}, followed by Bernoulli's inequality:
\[
 \sqrt{Q_R(t)}\le\sqrt{M_s}
 \left(1+\frac{s^2}{t^2}\right)^{-R/2}
 \le\frac{2\sqrt{M_s}\,t^2}{s^2R},
\]
with the value at zero understood by continuity. The cost of
resolving the gap comes from the second moment of the filter:
\[
 \int_\R t^2|h_j(t)|\,\dd t=\frac{1}{\rho_j^2}
 \int_\R u^2|h(u)|\,\dd u=:\frac{C_h}{2\rho_j^2} .
\]
Substitution in \eqref{eq:extraction-vector} gives
\begin{equation}\label{eq:atom-tail}
 q_{R,j}\le\min\left\{1,\frac{C_h^2 M_s}{s^4 w_j\rho_j^4 R^2}\right\}.
\end{equation}
Using \(q_{1,j}\le1\) and
\(\int_0^\infty\min(1,A/x^2)\dd x=2\sqrt A\), we find
\begin{equation}\label{eq:atom-cost}
 \ell_j=\sum_{R\ge1}q_{R,j}
 \le 1+\frac{2C_h\sqrt{M_s}}{s^2\sqrt{w_j}\rho_j^2}.
\end{equation}

The gap condition is equivalent to
\begin{equation}\label{eq:discrete-gaps}
 \forall\varepsilon>0\quad\exists c_\varepsilon>0:\quad
 \Delta_j\ge c_\varepsilon e^{-\varepsilon E_j}\quad(j\ge0).
\end{equation}
Indeed, the limit gives the bound with \(c_\varepsilon=1\) outside
a finite set, and the converse follows by taking logarithms.
The same lower bound holds for \(\rho_j\), since the gap to the left,
when present, starts at a lower energy. Counting gaps up to \(E\) gives
\begin{equation}\label{eq:counting}
 \#\{j:E_j\le E\}\le1+\frac{E}{c_\varepsilon}e^{\varepsilon E},
 \qquad \sum_j e^{-aE_j}<\infty\quad(a>0),
\end{equation}
where the second estimate follows by summing over unit intervals
with \(\varepsilon<a\). By \eqref{eq:atom-cost},
\[
 S\le\sum_j\sqrt{w_j}+
 \frac{\sqrt{2C_h}\,M_s^{1/4}}{s}\sum_j\frac{w_j^{1/4}}{\rho_j}<\infty .
\]
Indeed, \(w_j\le M_s e^{-sE_j}\), and \(\varepsilon=s/8\) in
\eqref{eq:discrete-gaps} gives \(w_j^{1/4}/\rho_j=O(e^{-sE_j/8})\).

\subsection{Nonharmonic Fourier interpolation}
\label{app:bilateral}\label{app:separated}\label{app:cluster-extraction}

Put \(\Lambda=\{E_j\}\), fix \(E_*>0\), set
\(\delta_j=\min\{1,\inf_{k\ne j}|E_j-E_k|/E_*\}\), and assume
\(\mathcal M_s=\int e^{s|E|}\dd\mu(E)<\infty\) for some \(s>0\)
together with the two-sided criterion
\begin{equation}\label{eq:log-gap-sum}
 \sup_{x\in\R}\#\{j:E_j\in[x,x+E_*]\}<\infty,\qquad
 \sum_j\sqrt{w_j\log(1/\delta_j)}<\infty.
\end{equation}
Denote the local count bound by \(M\):
\begin{equation}\label{eq:local-count}
 \sup_x\#(\Lambda\cap[x,x+E_*])\le M<\infty.
\end{equation}
In the half-line proof a small gap forced us to use a long
filter. Here we fix the time window and allow \(\int_0^T |h_j(t)|\,\dd t\)
to grow instead. Exponential decay of the Krylov tails on this window
makes the cost in \(\ell_j\) only logarithmic in this integral.

\paragraph{Cost of a finite time window.}
Suppose \(h_j\) satisfies \eqref{eq:extraction-duality} and is
supported on \([0,T]\), \(T>0\). On \(|\Re z|<s/2\) the squared
norm of the evolution vector is at most \(\mathcal M_s\). Thus
\eqref{eq:conformal-bound} with \(\varphi(z)=\tan(\pi z/(2s))\) gives
\begin{equation}\label{eq:extraction-strip-tail}
 Q_R(t)\le\mathcal M_s e^{-c_TR},\qquad
 c_T=-2\log\tanh\left(\frac{\pi T}{2s}\right)>0,\quad 0\le t\le T .
\end{equation}
By \eqref{eq:extraction-vector} and the unit norm of \(u_j\),
\begin{equation}\label{eq:extraction-atom-tail}
 q_{R,j}\le\min(1,B_je^{-c_TR}),\qquad
 B_j=\frac{\mathcal M_s}{w_j}\left(\int_0^T |h_j(t)|\,\dd t\right)^2\ge1,
\end{equation}
since \(1=|\widehat h_j(E_j)|\le\int_0^T |h_j(t)|\,\dd t\). The two bounds cross
at \(R=(\log B_j)/c_T\). Integrating the decreasing envelope gives
\begin{equation}\label{eq:extraction-cost}
 \ell_j=\sum_{R\ge1}q_{R,j}\le
 \int_0^\infty\min(1,B_je^{-c_Tx})\dd x=\frac{1+\log B_j}{c_T}.
\end{equation}

\paragraph{Separated frequencies.}
For a set of frequencies with gaps at least \(d>0\) and any
\(T>2\pi/d\), Ingham's inequality \cite{Ingham:1936} gives
\(A_T>0\) depending only on \(T,d\) such that
\begin{equation}\label{eq:ingham}
 A_T\sum_k|a_k|^2\le
 \int_0^T\left|\sum_k a_ke^{-\ii E_kt}\right|^2\dd t
\end{equation}
for all finite sums. To see the uniformity, center the interval at
zero by rephasing the coefficients and insert the weight
\(\cos(\pi t/T)\). The weighted Gram matrix has diagonal \(2T/\pi\);
at gap \(\omega\) its entry divided by this diagonal is
\(\cos(\omega T/2)/(1-(\omega T/\pi)^2)\) by direct integration.
The sum of the absolute off-diagonal entries in each normalized row is at most
\[
 2\sum_{n\ge1}\frac{1}{(ndT/\pi)^2-1}
 <2\sum_{n\ge1}\frac{1}{4n^2-1}=1 .
\]
This gives \eqref{eq:ingham} since the weight is at most one.
In particular, for \(f(t)=\sum_k a_ke^{-\ii E_kt}\),
\[
 |a_j|^2\le\sum_k|a_k|^2
 \le \frac{1}{A_T}\int_0^T |f(t)|^2\,\dd t .
\]
Thus \(f\mapsto a_j\) extends continuously from finite sums to their
closure in \(L^2[0,T]\). The Riesz representation theorem on this
subspace gives
\[
 a_j=\int_0^T h_j(t)f(t)\,\dd t,\qquad
 \left(\int_0^T |h_j(t)|\,\dd t\right)^2
 \le T\int_0^T |h_j(t)|^2\,\dd t\le\frac{T}{A_T} .
\]
Taking \(f(t)=e^{-\ii E_kt}\) and extending \(h_j\) by zero gives
\eqref{eq:extraction-duality}. Substitution in \eqref{eq:extraction-cost} yields
\begin{equation}\label{eq:separated-cost}
 \ell_j\le\frac{1+\log(\mathcal M_s T/A_T)+\log(1/w_j)}{c_T}.
\end{equation}

\paragraph{A bounded number of frequencies per interval.}
Measure energy in units of \(E_*\) and time in units of \(E_*^{-1}\),
replacing \(s\) by \(sE_*\). Thus \(E_*=1\), and we may take \(M\)
in \eqref{eq:local-count} to be an integer. Fix any \(T>2\pi M\)
and choose \(T_0>2\pi\) and \(0<\tau\le1\) with
\(MT_0+2M\tau\le T\).

For a fixed target \(E_j\), assign the frequencies
\(\lambda\) with \(|\lambda-E_j|\ge1\) cyclically in increasing order
to \(M\) classes (start at any point and proceed in both directions).
Each class is \(1\)-separated by \eqref{eq:local-count} and remains
so after adjoining \(E_j\). The preceding construction on \([0,T_0]\)
gives a filter for each augmented class whose transform equals one
at \(E_j\) and vanishes at all other points of that class.
Call these filters \(h_{j,a}\). Since the separation and window are
fixed, \(\int_0^{T_0}|h_{j,a}(t)|\,\dd t\) is bounded independently of
\(j,a\). Their convolution removes all distant frequencies at once:
\[
 \prod_{a=1}^M\widehat h_{j,a}(E_j)=1,\qquad
 \prod_{a=1}^M\widehat h_{j,a}(E)=0
 \quad(E\in\Lambda,\ |E-E_j|\ge1).
\]
It has support in \([0,MT_0]\), leaving at least \(2M\tau\) of the
time window for the nearby frequencies.

There remain at most \(2(M-1)\) frequencies \(0<|\lambda-E_j|<1\),
by applying \eqref{eq:local-count} on either side of \(E_j\).
For each such \(\lambda\), convolve also with the two-point measure
\[
 \nu_\lambda=
 \frac{\delta_\tau-e^{-\ii\lambda\tau}\delta_0}
      {e^{-\ii E_j\tau}-e^{-\ii\lambda\tau}} .
\]
Indeed,
\[
 \widehat\nu_\lambda(E)=\frac{e^{-\ii E\tau}-e^{-\ii\lambda\tau}}
 {e^{-\ii E_j\tau}-e^{-\ii\lambda\tau}},\qquad
 \|\nu_\lambda\|_{\rm TV}=\frac{1}{|\sin[(E_j-\lambda)\tau/2]|}
 \le\frac{\pi}{\tau|E_j-\lambda|} .
\]
Each factor removes one neighbor and leaves the value at \(E_j\)
unchanged. As \(\lambda\to E_j\), the duration stays fixed while the
sum of the absolute weights grows as \(2/(\tau|E_j-\lambda|)\).
This cost enters \eqref{eq:extraction-cost} only through a logarithm.
At most \(M-1\) of these frequencies
lie within distance \(1/2\) of \(E_j\); the other factors are
bounded by \(2\pi/\tau\). By the convolution inequality, the resulting \(h_j\)
satisfies \eqref{eq:extraction-duality} and
\[
 \supp h_j\subset[0,T],\qquad
 \int_0^T|h_j(t)|\,\dd t\le C\delta_j^{-(M-1)}
\]
with \(C\ge1\) independent of \(j\). Setting \(C_0=\mathcal M_s C^2\)
in \cref{eq:extraction-atom-tail,eq:extraction-cost} gives
\begin{align}
 q_{R,j}&\le\min\left\{1,\frac{C_0}{w_j}
       \delta_j^{-2(M-1)}e^{-c_TR}\right\},
       \label{eq:bilateral-tail-main}\\
 \ell_j&\le\frac{1+\log C_0+\log(1/w_j)
                  +2(M-1)\log(1/\delta_j)}{c_T}.
       \label{eq:bilateral-cost-explicit}
\end{align}

Finally, each unit interval contains at most \(M\) atoms, so
\(\sum_j e^{-a|E_j|}\le 2M/(1-e^{-a})\) for every \(a>0\).
Since \(w_j\le\mathcal M_s e^{-s|E_j|}\) and
\(\sqrt{w(1+\log(1/w))}\le C' w^{1/4}\) for \(0<w\le1\),
\eqref{eq:bilateral-cost-explicit} gives
\[
 S\le C''\sum_j w_j^{1/4}
    +\sqrt{\frac{2(M-1)}{c_T}}\sum_j\sqrt{w_j\log(1/\delta_j)}<\infty
\]
under \eqref{eq:log-gap-sum}.

\begin{corollary}\label{cor:separated-bilateral}
Under \eqref{eq:separated-criterion}, \(S<\infty\).
\end{corollary}
\begin{proof}
Take \(E_*\) strictly smaller than the minimum separation.
Then \(M=1\), \(\delta_j=1\) for every \(j\), and the gap sum vanishes.
\end{proof}

The two gap criteria differ even for spectra made up of doublets.
Consider
\begin{equation}\label{eq:bounded-superclose-doublets}
 \Lambda=\left\{\pm3j,\,
 \pm\left(3j+\tfrac14e^{-j^2}\right):j\ge1\right\},\qquad
 w_E=\frac{e^{-\beta|E|}}{\sum_{F\in\Lambda}e^{-\beta|F|}},\qquad \beta>0 .
\end{equation}
At most two frequencies lie in any unit interval. With \(E_*=1\),
\[
 \sum_{E\in\Lambda}\sqrt{w_E\log(1/\delta_E)}
 \le C_\beta\sum_{j\ge1}(1+j)e^{-3\beta j/2}<\infty .
\]
The estimate survives restriction to \(E>0\) and renormalization.
Yet \(\log(1/\delta_E)/E\sim j/3\) along the positive doublets,
so the half-line criterion \eqref{eq:subexponential-gap-limit}
does not apply. For the doublets in \eqref{eq:doublets}, by contrast,
even the logarithmic test fails: its summands grow as
\(\sqrt{v_j\log(1/\epsilon_j)}\asymp2^j\sqrt j\).

\subsection{Recurrence and temporal fluctuations}\label{app:plateau-proof}
The finite sums in \cref{prop:weighted} are trigonometric
polynomials. Their uniform convergence in graph norm implies
almost periodicity of both the state and \(K(t)=\|X(t)\|^2\).
The Hilbert norm alone suffices for state recurrence
\cite{Bocchieri:1957}. In particular, for each \(\varepsilon>0\),
every sufficiently long time interval contains an almost period
\(\tau_\varepsilon\) such that
\begin{equation}\label{eq:almost-periodic-definition}
 \sup_{t\in\R}|K(t+\tau_\varepsilon)-K(t)|<\varepsilon.
\end{equation}
A finite late-time limit of \(K(t)\) would
have to equal every value \(K(t_0)\), by taking a sequence of
arbitrarily late almost periods in \eqref{eq:almost-periodic-definition}.
Since \(K(0)=0\), this would imply \(K\equiv0\), which is impossible
on a chain with \(b_1>0\) since \(\dot\psi_1(0)=-\ii b_1\).

\paragraph{Diagonal mean.}
Define the quadratic-form matrix elements
\(A_{jk}=\braket{N^{1/2}u_j,N^{1/2}u_k}\). Since
\(w_j>0\) and \(S<\infty\), every \(u_j\) belongs to
\(\Dom N^{1/2}\), and Cauchy--Schwarz gives
\[
 \sum_{j,k}\sqrt{w_jw_k}|A_{jk}|
 \le\sum_{j,k}\sqrt{w_j\ell_j}\sqrt{w_k\ell_k}=S^2<\infty.
\]
Thus we may average the Fourier series of \(K(t)\) term by term.
Only \(j=k\) survives, giving the diagonal plateau
\begin{equation}\label{eq:diagonal-plateau}
 K_{\diag}:=\lim_{T\to\infty}\Kbar(T)=\sum_jw_j\ell_j.
\end{equation}
For \(D\) equally weighted atoms, the \(u_j\) form a basis, so
the average is \(D^{-1}\Tr N=(D-1)/2\).

\paragraph{Fluctuations.}
To compute the fluctuations about the mean, group the terms in
the Fourier series for \(K(t)\) by energy gap. Absolute convergence
allows us to average \(|K-K_{\diag}|^2\) term by term, giving
\begin{equation}\label{eq:gap-variance}
 C_\omega=\sum_{E_j-E_k=\omega}\sqrt{w_jw_k}A_{jk},
 \qquad
 \overline{|K-K_{\diag}|^2}=\sum_{\omega\ne0}|C_\omega|^2.
\end{equation}
The overbar denotes the infinite-time mean. For \(K_{\diag}>0\)
and \(\delta>0\), Chebyshev's inequality gives
\[
 \limsup_{T\to\infty}\frac1T\int_0^T
 \mathbf1_{\{|K(t)-K_{\diag}|>\delta K_{\diag}\}}\,\dd t
 \le\frac{\overline{|K-K_{\diag}|^2}}{\delta^2K_{\diag}^2} .
\]

For a quantitative bound, set
\(d_{\eff}=(\sum_jw_j^2)^{-1}\), and suppose every nonzero gap has
multiplicity at most \(g<\infty\). Following the finite-dimensional
estimate of \cite{Short:2012}, cap the position at an integer \(L\ge1\):
\(N_L=\min(N,L)\), \(K_L(t)=\braket{N_L}_t\).
Since \(0\le N_L\le N\) as forms, the same absolute convergence
bound \(S^2\) applies to the Fourier series for \(K_L\), even for
countably many atoms. In \eqref{eq:gap-variance} only off-diagonal
entries contribute, so we may replace \(N_L\) by
\(B_L=N_L-(L/2)\Id\). Cauchy--Schwarz at each nonzero gap gives
\[
 \overline{|K_L-\overline{K_L}|^2}
 \le g\sum_{j\ne k}w_jw_k|\braket{u_j,B_Lu_k}|^2
 \le g\sum_jw_j^2\|B_Lu_j\|^2
 \le\frac{gL^2}{4d_{\eff}},
\]
where we used \(2w_jw_k\le w_j^2+w_k^2\) and \(\|B_L\|\le L/2\).

It remains to control the error due to the cap. Since
\[
 0\le K(t)-K_L(t)=\sum_{n>L}(n-L)|\psi_n(t)|^2
 \le \|(\Id-P_{L+1})X(t)\|^2,
\]
\eqref{eq:weighted-orbit} and dominated convergence give
\[
 \epsilon_L^{1/2}:=\sup_t\sqrt{K(t)-K_L(t)}
 \le\sum_j\sqrt{w_j}\,\|(\Id-P_{L+1})N^{1/2}u_j\|\longrightarrow0 .
\]
The standard deviation of \(K-K_L\) is at most \(\epsilon_L/2\),
as is seen by centering at the midpoint of \([0,\epsilon_L]\).
The triangle inequality therefore gives
\begin{equation}\label{eq:capped-variance}
 \left(\overline{|K-K_{\diag}|^2}\right)^{1/2}
 \le \frac L2\sqrt{g/d_{\eff}}+\frac{\epsilon_L}{2},
 \qquad \epsilon_L\longrightarrow0 .
\end{equation}
For \(D\ge2\) equally weighted atoms with nondegenerate nonzero gaps,
substitute \(d_{\eff}=D\), \(g=1\), \(L=D-1\) and \(\epsilon_L=0\)
in \eqref{eq:capped-variance}. Since
\(K_{\diag}=D^{-1}\sum_{n=0}^{D-1}n=(D-1)/2\), the relative fluctuation obeys
\[
 \frac{\sqrt{\overline{|K-K_{\diag}|^2}}}{K_{\diag}}\le\frac1{\sqrt D} .
\]

\section{Proofs of the propagation laws}\label{app:propagation}

\subsection{Quadratic spreading}\label{app:vacuum-ray}

\subsubsection{The projection limit and convergence of moments}
\label{app:quadratic-proof}

We assume \cref{eq:ray-upper-input,eq:ray-lower-input} and shift
the spectral edge to zero. This changes the evolving state only by
an overall phase. We write \(d\mu(x)=w(x)\,dx\) for the law of
the excess energy \(x=E-m\).

\paragraph{Propagation at \(n=vt^2\).}
Let \(P_n\) project onto polynomials of degree \(<n\) in
\(L^2(\mu)\), and let \(U_th(x)=e^{-itx}h(x)\). For integers
\(n=n(t)\) with \(n/t^2\to v>0\) as \(|t|\to\infty\), we show that
\begin{equation}\label{eq:ray-projection}
 \int\!\left|(P_nU_t1)(x)-e^{-\ii tx}\mathbf1_{x<\tau v}\right|^2
 \,\dd\mu(x)\longrightarrow0 .
\end{equation}
Set \(x_*=\tau v\), \(h_-=\mathbf1_{x<x_*}\) and \(h_+=1-h_-\).
The two terms in \(P_nU_t1-U_th_-=-(\Id-P_n)U_th_-+P_nU_th_+\)
are orthogonal. The integral in \eqref{eq:ray-projection} is therefore
\[
 \int |(\Id-P_n)U_th_-|^2\,\dd\mu
 +\int |P_nU_th_+|^2\,\dd\mu .
\]
Below \(x_*\) it suffices to find one polynomial of degree \(<n\) that
approximates the packet. Above \(x_*\) we must bound the overlap with
\emph{every} normalized polynomial of degree \(<n\). We use Laguerre
polynomials \cite{DLMF,Yafaev:Laguerre} with slightly different exponential
weights on the two sides of the cutoff.

\emph{Below the cutoff.} Take \(0<r<\tau\) and \(h\in C_c^\infty(0,rv)\).
In \(L^2(\gamma_r)\), \(d\gamma_r=re^{-rx}dx\), the polynomials
\(p_j(x)=L_j(rx)\) diagonalize
\[
 \mathcal N=-\frac1r\{x\partial_x^2+(1-rx)\partial_x\},\qquad
 U_t^*\mathcal N U_t=\frac{t^2x}{r}+D_t,\qquad
 D_t=\mathcal N+\frac{it}{r}(2x\partial_x+1-rx).
\]
The leading term singles out the relation \(j\simeq t^2x/r\) between
polynomial degree and energy. Indeed, writing
\(c_j(h)=\langle p_j,U_th\rangle_{\gamma_r}\) and integrating by parts,
\[
 j c_j(f)=\langle\mathcal N p_j,U_tf\rangle_{\gamma_r}
 =c_j\big((t^2x/r)f\big)+c_j(D_tf).
\]
If \(j-t^2x/r\) is nonzero on the support of \(h\), we may substitute
\(f=h/(j-t^2x/r)\) there to obtain
\begin{equation}\label{eq:ray-laguerre-ibp}
 c_j(h)=c_j\!\left(D_t\left[\frac{h}{j-t^2x/r}\right]\right).
\end{equation}
For \(j\ge n\) and large \(|t|\), the denominator is at least
\(c j\) on this support. Its reciprocal and all derivatives of
fixed order are \(O(j^{-1})\). Iterating \(k\) times gives
\(\left|c_j(h)\right|\le C_{h,k}[(1+|t|)/j]^k\).
The pointwise estimate \(|L_j(y)|\le e^{y/2}\) for \(y\ge0\)
gives \(\int |p_j(x)|^2\,\dd\mu(x)\le\int e^{rx}\dd\mu(x)=B_r\)
by \eqref{eq:ray-upper-input}. The Laguerre series converges locally
uniformly by the same bounds and represents \(U_th\) by completeness
for \(\gamma_r\). For \(k>2\),
\[
 \left(\int\left|\sum_{j\ge n}c_j(h)p_j(x)\right|^2\dd\mu(x)\right)^{1/2}
 \le C_{h,k}\sqrt{B_r}(1+|t|)^k\sum_{j\ge n}j^{-k}
 =O(|t|^{2-k}) .
\]
Thus the polynomial formed from the first \(n\) terms approximates
\(U_th\) with respect to \(\mu\), although we computed its coefficients
with \(\gamma_r\).

\emph{Above the cutoff.} Put \(r'=\tau+\eta\) and take the shifted exponential law
\(d\gamma=r'e^{-r'(x-\epsilon)}\mathbf1_{x>\epsilon}\,dx\).
On \(x>\epsilon\) write \(d\mu=a\,d\gamma\). Taking \(\delta=\min(\epsilon,\eta)\) in
\eqref{eq:ray-lower-input} gives \(w(x)\ge c_{\epsilon,\eta}e^{-r'(x-\epsilon)}\)
with \(c_{\epsilon,\eta}=c_\delta e^{-(\tau+\delta)\epsilon}\), so
\(d\gamma\le(r'/c_{\epsilon,\eta})\,d\mu\).
The ratio \(a\) can diverge at a particle threshold. We first cut it off:
for bounded \(h\) with compact support in \(x>\epsilon+r'v\), let
\(h_M=h\mathbf1_{a\le M}\) and \(g_M=ah_M\) on \(x>\epsilon\), and set
both functions to zero elsewhere. Then
\[
 \int_{x>\epsilon}|g_M|^2\,\dd\gamma
 =\int_{x>\epsilon}a|h_M|^2\,\dd\mu
 \le M\int_{x>\epsilon}|h|^2\,\dd\mu .
\]
Let \(P_n^\gamma\) be the polynomial projection for \(\gamma\).
Every polynomial normalized by \(\int |p|^2\dd\mu=1\) satisfies
\(\int |p|^2\dd\gamma\le r'/c_{\epsilon,\eta}\). Hence
\begin{align*}
 \int |P_nU_th_M|^2\,\dd\mu
 &=\sup_{\substack{\deg p<n\\\int |p|^2\dd\mu=1}}
 \left|\int\overline p\,U_tg_M\,\dd\gamma\right|^2\\
 &\le\frac{r'}{c_{\epsilon,\eta}}
 \int |P_n^\gamma U_tg_M|^2\,\dd\gamma .
\end{align*}
Choose a smooth \(\phi\) of compact support in \(x>\epsilon+r'v\) with
\(\int |g_M-\phi|^2\dd\gamma\) arbitrarily small. Use \eqref{eq:ray-laguerre-ibp} with
\(y=x-\epsilon\) and rate \(r'\). For \(0\le j<n\) the denominator is now negative:
\(t^2y/r'-j\ge c_\phi t^2\) on the support of \(\phi\).
Each integration by parts therefore gains a factor \(O(|t|^{-1})\), uniformly
in \(j<n\). With \(p_j^\gamma(x)=L_j(r'y)\),
\[
 \int |P_n^\gamma U_t\phi|^2\,\dd\gamma
 =\sum_{j<n}\left|\int p_j^\gamma U_t\phi\,\dd\gamma\right|^2
 \le n C_{\phi,k}|t|^{-2k}\longrightarrow0 \quad (k>1).
\]
Both projections can only decrease the integrated squared error.
Taking \(|t|\to\infty\) at fixed \(M\) and \(\phi\) therefore gives
\[
 \limsup_{|t|\to\infty}\int |P_nU_th|^2\,\dd\mu
 \le 2\int |h-h_M|^2\,\dd\mu
 +\frac{2r'}{c_{\epsilon,\eta}}\int |g_M-\phi|^2\,\dd\gamma .
\]
The second error can be made arbitrarily small at each fixed \(M\).
The first vanishes as \(M\to\infty\).

\emph{Matching the cutoffs.}
For any \(0<b<x_*\), choose \(r<\tau<r'\) and \(\epsilon>0\) with
\(x_*-b<rv\) and \(\epsilon+r'v<x_*+b\). The low-energy estimate
extends by density to all energies below \(x_*-b\). Above \(x_*+b\)
we first apply the high-energy estimate with a finite upper cutoff
and then remove it. Since both projections are contractions, the
limsup of the sum is at most \(\mu([x_*-b,x_*+b])\). This tends
to zero as \(b\downarrow0\) since \(\mu\) has a density. Thus
\(\int |P_nU_t1|^2\dd\mu\to\mu([0,\tau v])\), proving \eqref{eq:vacuum-ray-law}.

\paragraph{Convergence of moments.}
For \(0<\delta<\tau\), the half-plane estimate
\eqref{eq:conformal-bound} gives \(Q_R(t)\le B_\delta
(1+\delta^2/t^2)^{-R}\). Since \(u\log(1+\delta^2/u)\)
increases with \(u>0\), for \(Y_t=n_t/t^2\) and \(|t|\ge t_*>0\)
we obtain
\[
 \mathbb P(Y_t>v)=Q_{\lfloor vt^2\rfloor+1}(t)
 \le B_\delta e^{-a_*v},\qquad
 a_*=t_*^2\log(1+\delta^2/t_*^2)>0 .
\]
For \(p>0\) we can therefore pass to the limit under the integral in
\(\mathbb E Y_t^p=p\int_0^\infty v^{p-1}\mathbb P(Y_t>v)\,\dd v\), giving
\begin{equation}\label{eq:ray-moments}
 \lim_{|t|\to\infty}\mathbb E Y_t^p
 =p\int_0^\infty v^{p-1}\mu((\tau v,\infty))\,dv
 =\tau^{-p}\int_0^\infty x^p\,d\mu(x).
\end{equation}
The same estimate controls exponential moments of \(\tau Y_t\).
For \(0<z<\tau\) choose \(\sqrt{z\tau}<\delta<\tau\). Then
\(t_*^2\log(1+\delta^2/t_*^2)>z\tau\) for all sufficiently large
\(t_*\), so the same envelope is integrable against \(e^{z\tau v}dv\).
Thus \(\mathbb E e^{z\tau Y_t}\to\int e^{zx}\,d\mu(x)\).
With \(x=E-m\), \eqref{eq:vacuum-preparation} now gives
\eqref{eq:vacuum-packet-transform} for all \(s>-\tau\):
the test function \(e^{-sx}\) is bounded for \(s\ge0\), and for
\(-\tau<s<0\) we take \(z=-s\) above.
At short times,
\(Q_1(t)=1-|\int e^{-itx}d\mu|^2=\operatorname{Var}_\mu(x)t^2+O(t^4)\);
the half-plane estimate gives \(\sum_{R\ge2}Q_R(t)=O(t^4)\).
Together with \eqref{eq:ray-moments} at \(p=1\) this proves
\eqref{eq:vacuum-two-coefficients}.

\subsubsection{Threshold residues and gamma mixtures}
\label{app:threshold-mixtures}

Use the notation of \eqref{eq:packet-mass-transform}. In the
window \(0\le E-m\le x\), a shell of mass \(M\le m+x\) contributes
the kernel
\[
 \frac{b_d}{C(\tau)}\int_M^{m+x}
 e^{-\tau E}(E+M)^{\kappa-1}(E-M)^{\kappa-1}\,dE .
\]
For \(m>0\), the product of the first two factors tends to
\(e^{-\tau m}(2m)^{\kappa-1}\) as \(x\downarrow0\), uniformly on
\(m\le M\le E\le m+x\).
After division by \(x^\kappa\), the remaining integral is
\((1-(M-m)/x)_+^\kappa/\kappa\). It is bounded and vanishes in the
limit for every \(M>m\). The mass measure is finite on compact
intervals, so only the threshold atom survives:
\begin{equation}\label{eq:threshold-pole-residue}
 \lim_{x\downarrow0}\frac{F_\tau(x)}{x^\kappa}
 =\frac{b_d e^{-\tau m}(2m)^{\kappa-1}}{\kappa C(\tau)} Z_m .
\end{equation}
To recover the large-\(T\) coefficient of \(C(T)\), integrate
\eqref{eq:vacuum-packet-transform} by parts:
\[
 e^{sm}\frac{C(\tau+s)}{C(\tau)}
 =\int_0^\infty e^{-y} F_\tau(y/s)\,\dd y,\qquad s>0.
\]
By \eqref{eq:threshold-pole-residue} and \(F_\tau\le1\),
\(s^\kappa F_\tau(y/s)\le C y^\kappa\). Dominated convergence thus
introduces the factor \(\Gamma(1+\kappa)\).
At \(m=0\) and \(d>1\), use
\((E^2-M^2)^{(d-2)/2}\le E^{d-2}\) on \(0\le M<E\) instead:
after division by \(x^{d-1}\) only the atom at zero survives.

\paragraph{Convolutions and gamma mixtures.}
We use tensor-product superadditivity \cite{Murugan:Superadditivity}
in the following spectral form:
\begin{equation}\label{eq:convolution-bound}
 K_{\mu*\nu}(t)\ge K_\mu(t)+K_\nu(t).
\end{equation}
Indeed, in \(L^2(\mu\otimes\nu)\) a polynomial in \(x+y\) of degree
\(<R\) belongs to the span of \(p_i^\mu(x)p_j^\nu(y)\) with \(i+j<R\).
Enlarging the trial space in \eqref{eq:best-approximation} and
using \(e^{-\ii t(x+y)}=e^{-\ii tx}e^{-\ii ty}\) gives
\[
 Q_R^{\mu*\nu}(t)\ge
 \sum_{i+j\ge R}|\psi_i^\mu(t)|^2|\psi_j^\nu(t)|^2 .
\]
Summing over \(R\ge1\) counts each term \(i+j\) times, proving
\eqref{eq:convolution-bound}.

For a single mass \(M\), put
\(y=E-M,\ a=(d-2)/2\ge0\). The unprepared density on \(y>0\) is
proportional to \(y^a(y+2M)^a\). The Laplace transform of this product is
\[
 s^{-a-1}\int_0^\infty e^{-u}u^a(2M+u/s)^a\,du .
\]
The prefactor \(s^{-a-1}\) is proportional to the Laplace transform
of \(y^a\dd y\). The remaining integral must also be a Laplace transform
of a positive measure if it is to supply the other convolution factor.
For \(M=0\) it is proportional to \(s^{-a}\). For \(M>0\), put \(b=u/(2M)\)
and write
\[
 (2M+u/s)^a=(2M)^a\exp\!\left[
 a\int_0^\infty e^{-sy}\frac{1-e^{-by}}{y}\,\dd y\right].
\]
Every power of the integral is a Laplace transform of a positive
convolution measure. Since \(a\ge0\), the exponential series and the
integral over \(u\) preserve positivity. Thus \(y^a(y+2M)^a\dd y\) is
the convolution of \(y^a\dd y\) with a positive measure up to normalization.
Exponential tilting
preserves convolution. Normalizing each factor and restoring the
energy shift \(M\) gives the prepared energy law on this shell:
\begin{equation}\label{eq:prepared-shell-convolution}
 \mu_{\tau,M}=\lambda_{\tau,M}*\operatorname{Gamma}(d/2,\tau),
 \qquad \lambda_{\tau,M}([M,\infty))=1 .
\end{equation}
Here \(\lambda_{\tau,M}\) is a probability measure. The squared
mass in the prepared state has distribution
\[
 d\Pi_\tau(s)=
 \frac{Z_\tau(s)\,\rho_{\rm KL}(ds)}
      {\int Z_\tau(s')\,\rho_{\rm KL}(ds')},\qquad
 Z_\tau(s)=\int_{\sqrt{s}}^\infty e^{-\tau E}(E^2-s)^a\,dE .
\]
Averaging the first convolution factor in \eqref{eq:prepared-shell-convolution}
over \(d\Pi_\tau\) gives \(\sigma_\tau\). The gamma factor is
independent of \(s\), so \eqref{eq:convolution-bound} gives
\eqref{eq:vacuum-gamma-floor}. At \(d=2\) the first factor is a
point mass at \(\sqrt s\), hence \(\sigma_\tau=\lambda_\tau\).
For a single massive shell, the density of \(\tau(E-M)\) converges
as \(M\tau\to\infty\) to that of the unit-rate gamma law of shape
\(d/2\). The first two moments converge as well, so the short-time
coefficient rules out any larger universal constant.

In \(d=2\), attaining \(K_\tau(t)=(t/\tau)^2\) at a given
\(t\ne0\) requires equality in the mixture inequality for every tail.
In particular, the optimal constant and the optimal affine polynomial
must each be common to almost all mass components. The constant is
\(e^{-itM}\tau/(\tau+it)\), so the phases \(e^{-itM}\) must agree.
The affine minimizer is \(e^{-itM}[a(t)+b(t)(E-M)]\), with
\(b(t)=-it\tau^2/(\tau+it)^2\ne0\) from exponential moments.
Since the intercept must also be the same across components, \(M\)
is constant almost surely. Conversely, a shifted exponential attains the bound.

\paragraph{Strictness of the mixture bound for JT and BTZ.}
In \eqref{eq:btz-state-measure}, set \(\alpha=3/2\) for JT and
\(\alpha=0\) for BTZ. Expanding \(e^{a/(\beta+s)}\) in
\(Z_\alpha(\beta+s)\propto(\beta+s)^{-\alpha}e^{a/(\beta+s)}\)
gives, with \(\lambda=a/\beta\),
\begin{equation}\label{eq:jt-disk-mixture}
 \frac{Z_\alpha(\beta+s)}{Z_\alpha(\beta)}
 =e^{-\lambda}\sum_{j=0}^{\infty}\frac{\lambda^j}{j!}
          \left(\frac{\beta}{\beta+s}\right)^{\alpha+j}.
\end{equation}
The mean gamma shape is \(\alpha+\lambda\). The excess over the
mixture bound for \(Q_1\) is the variance of the return amplitudes.
Write
\(u=\beta/(\beta+it)\), \(q=1-|u|^2\) and let
\(J\) be Poisson with mean \(\lambda\). Then
\[
 K_\alpha(t)-(\alpha+\lambda)(t/\beta)^2
 \ge\mathbb E|u^{\alpha+J}|^2-|\mathbb E u^{\alpha+J}|^2
 =(1-q)^\alpha e^{-\lambda q}(1-e^{-\lambda q}).
\]
This is positive for \(t\ne0\). In both cases the first tail
accounts for the entire difference between the early- and late-time
coefficients at order \(t^2\).

\paragraph{The atom in the BTZ saddle.}
Put \(h=\beta/t^2\), \(p_j=e^{-\lambda}\lambda^j/j!\) and
\(m(x)=\lfloor x/h\rfloor+1\), so that
\(\mathbb P(hn_t>x)=Q_{m(x)}(t)\). By \eqref{eq:mixture-principle}
the BTZ tail dominates the mixture of the individual tails at every
\(x\). Their integrated absolute difference is therefore just the
difference of the means, which we know from \eqref{eq:btz-state-endpoints}:
\begin{equation}\label{eq:btz-mixture-tail}
 \int_0^\infty\left|Q^{\rm B}_{m(x)}(t)-
         \sum_{j\ge0}p_j Q^{G_j}_{m(x)}(t)\right|\dd x
 =h\left[K_{\rm B}(t)-\lambda(t/\beta)^2\right]\longrightarrow0 .
\end{equation}
For each \(j>0\), \eqref{eq:vacuum-ray-law} gives the limit \(G_j\)
for the rescaled position; the \(j=0\) packet stays at site zero.
The mixture therefore converges weakly to \(\mu_{\rm B}\).
To transfer this limit to the BTZ packet, use
\[
 \mathbb E f(X)-f(0)=\int_0^\infty f'(x)\,\mathbb P(X>x)\,\dd x
\]
for a nonnegative integrable \(X\) and a bounded test function \(f\)
with Lipschitz constant \(L\). The two expectations differ by at most
\(L\) times \eqref{eq:btz-mixture-tail}, proving \eqref{eq:btz-state-law}.

\subsubsection{The length distribution on the JT disk}
\label{app:jt-length}

Set \(C=C_{\rm Sch}\), \(E=k^2/(2C)\). With the one-sided length Hamiltonian
\cite{HarlowJafferis:JT,PeningtonWitten:JT}
\begin{equation}\label{eq:jt-length-hamiltonian}
 H_L=H_R=\frac{p_\ell^2+e^{-\ell}}{2C_{\rm Sch}},
\end{equation}
the normalized Hartle--Hawking
wavefunction is \cite{HarlowJafferis:JT,PeningtonWitten:JT,Basu:JTDisk}
\[
 \Psi_t(\ell)=\mathcal N_\beta\int_0^\infty
 k\sinh(2\pi k)\,e^{-(\beta/2+\ii t)k^2/(2C)}
 K_{2\ii k}(2e^{-\ell/2})\,\dd k .
\]
Here \(K_\nu\) is the modified Bessel function.
It suffices to consider \(t>0\) since \(\Psi_{-t}=\overline{\Psi_t}\).
On \(\ell\ge0\) the two leading terms of the Bessel expansion describe
waves with momenta \(k\) and \(-k\). It is convenient to combine them
into a free packet \(\chi_t\) on the line, used only on \(\ell\ge0\):
\begin{align*}
 \Psi_t(\ell)&=\chi_t(\ell)+R_t(\ell),\qquad
 \chi_t(\ell)=\int_\R \frac{\dd k}{\sqrt{2\pi}}\,
 A(k)e^{\ii k\ell-\ii tk^2/(2C)},\\
 A(k)&=\sqrt{\pi/2}\,\mathcal N_\beta\,
 k\sinh(2\pi k)\Gamma(2\ii k)e^{-\beta k^2/(4C)} .
\end{align*}
Indeed, the series multiplying
\(\tfrac12\Gamma(2\ii k)e^{\ii k\ell}\) differs from unity by at most
\(\sum_{j\ge1}e^{-j\ell}/(j!)^2\), since
\(\prod_{r=1}^j|r-2\ii k|\ge j!\). The conjugate term obeys the
same bound. Thus \(|R_t(\ell)|\le c_\beta e^{-\ell}\) uniformly in
\(t\). On \(\ell<0\) use
\(|K_{2\ii k}(z)|\le K_0(z)\) for \(z>0\), giving
\(|\Psi_t(\ell)|\le c'_\beta K_0(2e^{-\ell/2})\).
Both \(R_t\) on the right and \(\Psi_t\) on the left tend pointwise
to zero by Fourier decay in \(E\). The bounds above give
\[
 \int_0^\infty (1+\ell^2)|R_t(\ell)|^2\,\dd\ell
 +\int_{-\infty}^0 (1+\ell^2)|\Psi_t(\ell)|^2\,\dd\ell
 \longrightarrow0 .
\]

Along \(\ell=tv\) the phase \(t(kv-k^2/(2C))\) is stationary at
\(k=Cv\). To control the second moment as well as the probability at
fixed velocity, we complete the square in the free packet:
\[
 \sqrt{t/C}\,e^{\ii\pi/4-\ii tk^2/(2C)}\chi_t(tk/C)
 =\big(e^{-\ii C\partial_k^2/(2t)}A\big)(k)
 \longrightarrow A(k)
\]
in the Schwartz topology. Indeed, the apparent singularity of \(A\)
at zero is removable, and in Fourier space the evolution multiplies
its rapidly decreasing transform by \(e^{\ii C\xi^2/(2t)}\). With
\(\ell=tk/C\) this gives
\[
 \int_\R (1+k^2)\left|\frac{t}{C}|\chi_t(tk/C)|^2-|A(k)|^2\right|
 \,\dd k\longrightarrow0 .
\]
For \(t>0\), the half-line \(\ell>0\) selects the outgoing momenta \(k>0\).
The estimates on \(R_t\) and on \(\Psi_t\) for \(\ell<0\) allow us to replace
\(\mathbf1_{\ell>0}\chi_t\) by \(\Psi_t\) with vanishing squared error
integrated against \((1+\ell^2/t^2)\dd\ell\). Thus normalization gives
\(\int_0^\infty |A(k)|^2\dd k=1\); the auxiliary packet on the full
line has twice this weight since \(|A(-k)|=|A(k)|\). Using
\(|\Gamma(2\ii k)|^2=\pi/[2k\sinh(2\pi k)]\) gives
\(|A(k)|^2\dd k=\dd\mu_\beta(E)\) for \(k>0\).
Consequently for every continuous \(f\) of at most quadratic growth,
\begin{equation}\label{eq:jt-length-moments}
 \lim_{t\to\infty}\int_\R f(\ell/t)|\Psi_t(\ell)|^2\dd\ell
 =\int_0^\infty f(k/C)|A(k)|^2\dd k
 =\int_0^\infty f\big(\sqrt{2E/C}\big)\,\dd\mu_\beta(E).
\end{equation}
In particular, \(f(v)=v^2\) gives
\[
 \lim_{t\to\infty}\frac{C}{2\beta t^2}\langle\ell(t)^2\rangle_\beta
 =\frac{\langle E\rangle_\beta}{\beta}
 =\lim_{t\to\infty}\frac{K_{\rm JT}(t)}{t^2},
\]
where the last equality is \eqref{eq:jt-disk-endpoints}. This proves
\eqref{eq:jt-length-complexity}.

\subsubsection{Finite-time numerical checks for vacuum excitations}
\label{app:vacuum-numerics}

\Cref{fig:vacuum-coefficients}(a) uses a single
massive shell with \(z=m\tau=1\).
With \(x=\tau(E-m)\), we multiply the Gauss--Laguerre quadrature
weights for \(e^{-x}x^{1/2}dx\) by \(\sqrt{x+2z}\). Cholesky orthogonalization in
the degree-ordered Laguerre basis yields the orthonormal polynomials
for this reweighted discrete measure. We evolve the phases at the
nodes to compute \(K/u^2\), where \(u=|t|/\tau\). Increasing the node count
from 1800 to 2600 changes each plotted value by at most
\(4.2\times10^{-7}\). Independently, interval enclosures of
\(\langle\min(N,L)\rangle\), with \(L=64,225,1000\) on the three
successive time windows, bound the error of the entire plotted
polyline by \(9.65\times10^{-4}\) on \(0\le u\le10\).
For this check we bound the tail using trial polynomials for the
exponential reference measure. With \(q=u^2/(1+u^2)\) and \(D=e^zzK_1(z)\),
\[
 0\le \frac{K-\langle\min(N,L)\rangle}{u^2}
 \le \frac{q^L}{D}\,[2L+3+z-2Lq].
\]
Indeed, integrating the squared residual of the degree-\((R-1)\)
Laguerre approximation against \(e^{-x}dx\) and \(xe^{-x}dx\) gives
\(q^R\) and \(q^R[1+2R(1-q)]\), respectively. We then use
\(\sqrt{x(x+2z)}\le x+z\) and sum over \(R>L\).
The quadrature, interval tables and checks are supplied
with the figure data.

For \cref{fig:vacuum-coefficients}(b) we orthogonalize directly
in the mixture \(w(x)=[q(x)+q(x-h)]/2\), where \(x=\tau(E-2m_1)\)
and \(q(x)=xe^{-x}\mathbf1_{x>0}\).
Let \(\kappa_j\) denote the cumulants of \(x\). The first two Lanczos
hops give
\[
 \frac{K_\tau(t)}{u^2}=\kappa_2+
 \left(\frac{\kappa_4}{6}-\frac{\kappa_3^2}{4\kappa_2}\right)u^2
 +O(u^4),\qquad u=|t|/\tau .
\]
At \(h=9/4\) the coefficient of \(u^2\) is \(206469/856064>0\), so
the overshoot above \(\tau^2c_0=209/64\) already follows at short times.

The translation formula for Laguerre polynomials gives the Gram matrix
and Fourier overlaps for \(w\) without energy quadrature. Increasing the
retained basis from 1152 to 1536 sites changes \(K_\tau(t)/u^2\) by less
than \(10^{-10}\) on the plotted grid. To verify independently that
the curve falls below its late-time limit, we evaluate the first
100 site probabilities at \(u=2\) using interval arithmetic.
Since \(w\le Hq\), with \(H=(1+e^h)/2\),
\cref{eq:comparison-principle} bounds the remaining tail by
\(Q_R^w\le H r^R[1+R(1-r)]\), \(r=u^2/(1+u^2)\).
Including this tail gives
\[
 3.11953< K_\tau(2\tau)/4 <3.11954<25/8=\tau^2c_\infty .
\]
For this mixture, \(B_{\tau/2}=\int e^{x/2}w(x)\,\dd x=2(1+e^{h/2})\).
Thus \eqref{eq:quadratic-bound} with \(\delta=\tau/2\) gives the
much looser all-time bound \(K_\tau(t)/u^2\le 8(1+e^{h/2})\simeq32.64\).

For comparison, a linear combination of two free scalar fields of
masses \(M_1<M_2\) creates only one-particle states. Give the poles
equal prepared weights at \(\tau(M_2-M_1)=9/4\). In
\(x=\tau(E-M_1)\), \eqref{eq:vacuum-independent-mass} gives the same
two translates, now with \(q(x)=e^{-x}\mathbf1_{x>0}\).
Here \(\tau^2 c_0=145/64\), \(\tau^2c_\infty=17/8\), and
\begin{equation}\label{eq:pole-pair-check}
 \frac{K_\tau(t)}{u^2}=\frac{145}{64}+\frac{14661}{593920}u^2
 +O(u^4),\qquad
 1.93725<K_\tau(2\tau)/4<1.93727 .
\end{equation}
The positive fourth-order term in the complexity places the ratio
above its short-time limit for small nonzero \(u\). At \(u=2\) the ratio lies
below its late-time limit. The interval bound uses the first 100
Krylov amplitudes and the tail estimate \(Q_R\le H r^R\).

\paragraph{Numerics for \cref{fig:vacuum-cdf}.}
Set \(u=|t|/\tau\), \(y=\tau x\) and \(k=\lfloor yu^2\rfloor\).
We project \(e^{-itE}\) onto polynomials of degree at most \(k\)
using the full two-pole measure. The cutoff \(k\) limits the
projection, not the evolution.
In the Laguerre basis for the lighter shell, let \(b\) denote the
overlaps with \(e^{-itE}\) and \(T\) the triangular matrix translating
the basis by the dimensionless mass gap \(9/4\). Equal prepared weights give
\[
 G=(I+TT^*)/2,\qquad F_{\tau,t}(x)=b^*G^{-1}b .
\]
We apply \(T\) by FFT and solve \(Gz=b\) by conjugate gradients.
For residual \(r=b-Gz\), the corrected estimate satisfies
\[
 0\le F_{\tau,t}(x)-\operatorname{Re}[z^*(b+r)]
   =r^*G^{-1}r\le2\|r\|^2
\]
in exact arithmetic. The largest recorded \(2\|r\|^2\) is below
\(8\times10^{-10}\). At \(u=16\) we resolve every jump and check
against dense factorization and quadrature. At \(u=128,512\) we
join samples spaced by \(1/8\) in \(y\) (\(1/32\) on \([1.5,3]\)).
Longer FFT padding and a tighter tolerance change the value at
\(y=9/4\) by less than \(4\times10^{-11}\) at both times.
The residual bound does not account for roundoff or interpolation errors.

\subsection{Exponential spreading}
\label{app:hp-growth-coefficient}

Let \(w_0=w_{\eta,\alpha}\) be the density in \eqref{eq:sl2-density}
and \(d\mu=r\,w_0\,d\omega\) as in \eqref{eq:hp-general-comparison}
(where the spectral ratio is denoted \(\varrho=w/w_0\) in \cref{sec:thermal-spreading}).
Set \(h_t=e^{-2\alpha t}\). To compute \(\mathbb P(h_t n_t>y)\) in
\eqref{eq:best-approximation}, write
\( |e^{-\ii t\omega}-p(\omega)|=|1-e^{\ii t\omega}p(\omega)| \).
The target is now fixed. We show that the evolving polynomial space
becomes a half-line \(q\le\log y\) in a suitable coordinate \(q\),
then absorb the weight \(r\) without moving this cutoff.

\paragraph{The limiting projection.}
Let \(|n\rangle\) denote the \(n\)th orthonormal polynomial in
\(L^2(w_0\,d\omega)\), let \(J\) act by multiplication by \(\omega\),
and define \(N_0\) by \(N_0|n\rangle=n|n\rangle\). Set
\[
 L_0=N_0+\eta/2,\qquad
 L_+|n\rangle=\sqrt{(n+1)(n+\eta)}\,|n+1\rangle,\qquad
 L_-=L_+^\dagger .
\]
With \(L_2=(L_+-L_-)/(2i)\) and \(J=\alpha(L_++L_-)\), the
\(\mathfrak{su}(1,1)\) commutators give
\[
 e^{itJ}N_0e^{-itJ}=\cosh(2\alpha t)L_0+\sinh(2\alpha t)L_2-\eta/2 .
\]
This identity holds on smooth vectors of the positive discrete series.
In particular, for any finite linear combination \(u\) of the \(|n\rangle\),
\[
 B_t u:=h_t e^{\ii tJ}N_0 e^{-\ii tJ}u\longrightarrow Bu,
 \qquad B=\tfrac12(L_0+L_2).
\]
After a diagonal phase rotation, \(4B\) is the Laguerre Jacobi matrix
with entries \(2n+\eta\) and \(\sqrt{n(n+\eta-1)}\). Its spectrum is
absolutely continuous and the finite combinations form a core. To pass
from these vectors to the spectral projections, note that
\[
 (B_t+\ii)^{-1}(B+\ii)u-u=(B_t+\ii)^{-1}(B-B_t)u\longrightarrow0 .
\]
The vectors \((B+\ii)u\) are dense and the resolvents have norm at most
one. Repeating the argument with \(\ii\) replaced by \(-\ii\) gives
strong resolvent convergence. The spectral projections on \([0,y]\)
then converge strongly: continuous upper and lower approximations to
the indicator have the same limit since \(B\) has no atoms at the endpoints.
Let \(P_R^0\) project onto the reference polynomials of degree
\(<R\) and set \(R_t(y)=\lfloor y/h_t\rfloor+1\). Then for \(y>0\),
\[
 P_t(y)=e^{itJ}P_{R_t(y)}^0 e^{-itJ}
 =\mathbf1_{[0,y]}(B_t)
 \ \longrightarrow\ P(y)=\mathbf1_{[0,y]}(B)\quad\text{strongly}.
\]
Indeed, the cutoff \(n<R_t(y)\) is precisely \(h_t n\le y\).

Multiplication by \(T=\sqrt r\) implements the change of measure.
This operator is bounded, has a bounded inverse and commutes with \(e^{itJ}\).
Applying \(e^{itJ}\) to both the target and the trial polynomials gives
\[
 Q_{R_t(y)}^\mu(t)=\inf_{P_t(y)v=v}\int_\R
 |1-v(\omega)|^2 r(\omega)w_0(\omega)\,\dd\omega .
\]
In the reference measure this is the squared distance from \(T1\)
to \(T\operatorname{Ran}P_t(y)\). For any orthogonal projection \(P\),
the closest vector \(Tv\) to \(f\) with \(Pv=v\) satisfies
\[
 PT(f-Tv)=0,\qquad PT^2P v=PTf .
\]
Extending \(PT^2P\) by the identity on the orthogonal complement,
we obtain the projection onto \(T\operatorname{Ran}P\):
\[
 TP A_P^{-1}PT,\qquad A_P=PT^2P+\Id-P\ge\min(c,1)\Id .
\]
If \(P_j\to P\) strongly, then
\(A_{P_j}\to A_P\) strongly. The identity
\[
 A_{P_j}^{-1}-A_P^{-1}=A_{P_j}^{-1}(A_P-A_{P_j})A_P^{-1}
\]
and the common lower bound give strong convergence of the inverses.
Thus the limiting tail is the squared distance from \(T1\) to
\(T\operatorname{Ran}P(y)\).

\paragraph{Convergence of moments.}
By \eqref{eq:comparison-principle}, \(Q_R^\mu\le C Q_R^0\).
The generating function of the reference packet
(\cref{app:sl2-calculation}) gives, for \(t\ge0\),
\[
 \mathbb E_0 e^{h_t n_t}
 =\big[1-(e^{h_t}-1)\sinh^2(\alpha t)\big]^{-\eta}
 \le \big[1-(e-1)/4\big]^{-\eta}=:M_\eta ,
\]
since \(e^{h_t}-1\le(e-1)h_t\) and
\(h_t\sinh^2(\alpha t)=(1-h_t)^2/4\). Thus
\[
 \mathbb P_\mu(h_t n_t>y)=Q_{R_t(y)}^\mu(t)
 \le C Q_{R_t(y)}^0(t)\le C M_\eta e^{-y}.
\]
Dominated convergence against \(s y^{s-1}\,dy\) gives the limit of
every moment of order \(s>0\). At \(s=1\) the limiting mean is
\begin{equation}\label{eq:hp-prefactor}
 \mathcal A[r]=\int_0^\infty\!\inf_{v\in\operatorname{Ran}P(y)}
       \int_{\R}|1-v(\omega)|^2r(\omega)w_0(\omega)
                          \,\dd\omega\,\dd y .
\end{equation}
The bounds in \eqref{eq:mp-growth-limit} follow from
\eqref{eq:hp-general-comparison}.
The same limits hold as \(t\to-\infty\) with \(t\) replaced by \(|t|\)
in the scaling, since the site probabilities are even.

\paragraph{The wavepacket in logarithmic position.}
To evaluate the limiting tail in \eqref{eq:hp-prefactor}, we
diagonalize \(4B\) using Laguerre polynomials and write its spectral
variable as \(4e^q\). In \(L^2(\R,dq)\), the operators \(B,J\)
and the seed vector \(\chi\) take the form
\[
 B=e^q,\qquad J=-2i\alpha\partial_q,\qquad
 \chi(q)=\frac{2^\eta}{\sqrt{\Gamma(\eta)}}e^{\eta q/2-2e^q}.
\]
Indeed, \(|n\rangle\) is represented by
\((-i)^n\chi(q)L_n^{(\eta-1)}(4e^q)\sqrt{n!/(\eta)_n}\).
The three-term recurrence gives \(B\). For \(x=4e^q\) and
\(p_n(x)=L_n^{(\eta-1)}(x)\), the identity
\[
 (\eta-x)p_n+2xp_n'=(n+1)p_{n+1}-(n+\eta-1)p_{n-1},\qquad p_{-1}=0,
\]
gives the action of \(J\) by differentiation \cite{Koornwinder:1989}.
The finite span of the Laguerre basis is a core for \(J\) by Carleman's
criterion and lies in the domain of \(-2\ii\alpha\partial_q\).
The two self-adjoint operators therefore agree. Time evolution
translates \(\chi(q)\) to \(\chi(q-2\alpha t)\), while \(P(y)\) restricts
\(q\) to \(q\le\log y\). With Fourier kernel \(e^{-\ii kq}/\sqrt{2\pi}\),
\(r(J)\) acts by multiplication by \(r(2\alpha k)\). The limiting tail is
\[
 \inf_{f|_{q>\log y}=0}\int_\R r(2\alpha k)
       |\widehat\chi(k)-\widehat f(k)|^2\,\dd k .
\]
Multiplying by \(\sqrt r\) would remove the weight but could spread
\(f\) across the cutoff. We can instead choose a phase that preserves
its support on the half-line. Take the analytic outer factor \(H\)
in the upper half-plane with \(|H(k)|^2=r(2\alpha k)\) on the real axis.
Its log modulus is the harmonic extension of the boundary data:
\[
 \log |H(k+iv)|^2=(P_v*\log r(2\alpha\,\cdot))(k),\qquad
 P_v(u)=\frac{v}{\pi(u^2+v^2)},\quad v>0 .
\]
If \(U\) denotes this Poisson integral and \(V\) a harmonic conjugate,
then \(H=\exp[(U+\ii V)/2]\) has the required boundary modulus almost
everywhere. Since \(0<c\le r\le C\), we have \(c\le |H|^2\le C\)
throughout the upper half-plane.

To see how analyticity preserves the cutoff, first take \(f\) supported on
\(q\le0\), the Fourier transform extends to \(v>0\) with
\[
 \widehat f(k+\ii v)=\mathcal F[e^{vq}f](k),\qquad
 \int_\R |\widehat f(k+\ii v)|^2\,\dd k
 =\int_{-\infty}^0 e^{2vq}|f(q)|^2\,\dd q .
\]
Conversely, suppose \(F\) is analytic with uniformly bounded horizontal
square integrals. For \(f_v=\mathcal F^{-1}F(\cdot+\ii v)\), the
Cauchy--Riemann equations give \(\partial_v f_v=qf_v\) in distributions.
Thus \(f_0(q):=e^{-vq}f_v(q)\) is independent of \(v\), and
\[
 \int_\R|f_0|^2\,\dd q\le\liminf_{v\downarrow0}\int_\R|f_v|^2\,\dd q<\infty .
\]
For \(0<v<v_0\), the bound \(|f_v|\le |f_0|+|f_{v_0}|\) gives
\(\int_\R|f_v-f_0|^2\,\dd q\to0\) as \(v\downarrow0\). This argument
also works on a finite strip. On the full upper half-plane the bound
as \(v\to\infty\) forces \(f_0=0\) for \(q>0\) \cite{Camara:2017}.
Both \(H\) and \(1/H\) preserve the horizontal integral bound, so
multiplication by \(H\) maps the Fourier transforms of the trial space
onto themselves. Translation moves the cutoff from \(0\) to \(\log y\).
With \(\widehat g=H\widehat\chi\), we obtain
\[
 \lim_{t\to\infty} Q_{R_t(y)}^\mu(t)
 =\inf_{f|_{q>\log y}=0}\int_\R|g(q)-f(q)|^2\,\dd q
 =\int_{\log y}^\infty |g(q)|^2\,dq .
\]
Since \(\int_\R |g(q)|^2\dd q=\int_\R r w_0\,\dd\omega=1\), this proves
\eqref{eq:mp-position-law}: \(\log Y_r\) has density \(|g(q)|^2\).
For \(r=1\) we can take \(H=1\); changing variables from \(q\) to
\(4e^q\) in \(|\chi(q)|^2\,dq\) gives the stated gamma law.

For any \(s>0\), choose \(V>s/2\). The Fourier transform
\(\widehat\chi(k)=2^{\eta/2+ik}\Gamma(\eta/2-ik)/\sqrt{2\pi\Gamma(\eta)}\)
satisfies
\[
 \int_\R|\widehat\chi(k+\ii v)|^2\,\dd k
 =\int_\R e^{2vq}|\chi(q)|^2\,\dd q
 =\frac{\Gamma(\eta+2v)}{4^{2v}\Gamma(\eta)} .
\]
This is uniformly bounded for \(0\le v\le V\), and the same holds
with \(\widehat\chi\) replaced by \(H\widehat\chi\).
Applying the same relation \(f_v=e^{vq}f_0\) on this strip gives
\((H\widehat\chi)(k+\ii s/2)=\mathcal F[e^{sq/2}g](k)\). Hence
\[
 \mathbb E Y_r^s=\int_\R e^{sq}|g(q)|^2\,dq
   =\int_\R |H(k+is/2)\widehat\chi(k+is/2)|^2\,dk .
\]
The shift changes the gamma-function parameter from \(\eta\) to
\(\eta+s\). With \(\omega=2\alpha k\),
\[
 |\widehat\chi(k+is/2)|^2\,\dd k
 =\frac{\Gamma(\eta+s)}{4^s\Gamma(\eta)}
   w_{\eta+s,\alpha}(\omega)\,\dd\omega,\qquad
 \log|H(k+is/2)|^2=(P_{\alpha s}*\log r)(\omega).
\]
These two factors give \eqref{eq:mp-mellin-law}.

These moments determine the distribution: tilting \(|g(q)|^2\,dq\)
by \(e^{q/2}\) gives a finite measure whose bilateral Laplace
transform is known in a neighborhood of zero. At \(s=1\) we recover
\eqref{eq:hp-poisson-prefactor}.

\paragraph{Response to spectral perturbations.}
For real bounded \(h\), the normalized perturbation in
\eqref{eq:thermal-log-response} is
\[
 w_\epsilon(\omega)=\frac{e^{\epsilon h(\omega)}w(\omega)}
 {\int_\R e^{\epsilon h(u)}w(u)\,\dd u},\qquad
 r_\epsilon=\frac{w_\epsilon}{w_{\eta,\alpha}},\qquad
 \left.\partial_\epsilon\log r_\epsilon\right|_0=h-\int_\R h w\,\dd\omega .
\]
The integrand in \eqref{eq:hp-poisson-prefactor}, divided by its
integral, is the probability density
\[
 q_r(\omega)=\frac{\eta}{4\mathcal A[r]}w_{\eta+1,\alpha}(\omega)
   \exp\!\big[(P_\alpha*\log r)(\omega)\big].
\]
Since \(h\) is bounded, we can differentiate under the integral.
The symmetry of the Poisson kernel allows us to move the convolution
from the perturbation to the density:
\[
 \left.\partial_\epsilon\log\mathcal A[r_\epsilon]\right|_0
 =\int_\R q_r(P_\alpha*h)\,\dd\omega-\int_\R h w\,\dd\omega
 =\int_\R h\big[(P_\alpha*q_r)-w\big]\,\dd\omega .
\]
Thus the response kernel is
\begin{equation}\label{eq:hp-prefactor-response}
 D_r(\omega)=(P_\alpha*q_r)(\omega)-w(\omega).
\end{equation}
Since \(q_r\) is bounded by a constant times \(w_{\eta+1,\alpha}\),
it decays exponentially. Splitting the integral of
\(P_\alpha(\omega-u)q_r(u)\) at \(|u|=|\omega|/2\) then gives
\((P_\alpha*q_r)(\omega)\sim\alpha/(\pi\omega^2)\).
The contribution from \(|u|>|\omega|/2\) is exponentially small.
On the remaining interval, \(\omega^2P_\alpha(\omega-u)\) is
uniformly bounded and tends to \(\alpha/\pi\) for each fixed \(u\).
For the early-time coefficient, \(c_0(\epsilon)=\operatorname{Var}_{w_\epsilon}(\omega)\).
The unperturbed density is even, so the squared mean has zero derivative
at \(\epsilon=0\). Differentiating the second moment gives
\[
 c_0'(0)=\int_\R (\omega^2-c_0)h(\omega)w(\omega)\,\dd\omega ,
\]
which yields the first line of \eqref{eq:thermal-log-response}.

\subsection{All-time bounds for a single mass shell}
\label{app:bessel-sandwich}

For one mass \(m>0\) in \(d\) spatial dimensions, set
\[
 a=\frac{d-2}{2},\qquad c=2m\tau>0,\qquad x=\tau(E-m),\qquad
 u=t/\tau,\qquad Q(x)=x(x+c).
\]
By \eqref{eq:vacuum-kl-density}, \(x\) has normalized density
\(w(x)\propto e^{-x}Q(x)^a\) on the positive half-line.
Write \(\langle h\rangle_w=\int_0^\infty h(x)w(x)\,\dd x\). At fixed
\(x\) and \(m\), only \(c\) and the normalization depend on \(\tau\), so
\[
 \partial_{\log\tau}\log w(x)=\frac{ac}{x+c}
 -\left\langle\frac{ac}{x+c}\right\rangle_w .
\]
Since \(\langle x\rangle_w=\tau(\langle E\rangle_\tau-m)\),
\eqref{eq:vacuum-two-coefficients} gives
\[
 \tau^2(c_\infty-c_0)=\partial_{\log\tau}\langle x\rangle_w
 =ac\,\operatorname{Cov}_w\!\left(x,\frac1{x+c}\right).
\]
The covariance is strictly negative because \(1/(x+c)\) decreases with
\(x\). Thus the sign of \(a\) fixes the order of the two coefficients.

Let \(p_n\) be the orthonormal polynomials with positive leading
coefficients and define \(Np_n=np_n\).
The phase \(f_u(x)=e^{-\ii ux}\) has \(|f_u'|^2=u^2\). Thus a comparison
of \(N\) with \(A_h f=-(hw f')'/w\) gives a quadratic bound, since
\[
 \langle f,A_h f\rangle_w=\langle h|f'|^2\rangle_w,\qquad
 \langle h|f_u'|^2\rangle_w=u^2\langle h\rangle_w
\]
when the boundary term vanishes. For the late-time coefficient we take
\(h=x\), since \(\langle x\rangle_w=\tau^2 c_\infty\). For the early-time
coefficient we choose \(h=\sigma\) with
\[
 \sigma(x)w(x)=\int_x^\infty (y-\langle x\rangle_w)w(y)\,dy .
\]
Writing the same integral as \(\int_0^x(\langle x\rangle_w-y)w(y)\,\dd y\)
shows that \(\sigma w\), like \(xw\), is \(O(x^{a+1})\) at zero. Both
decay exponentially at infinity, so integration by parts on polynomials
is valid even for \(d=1\). The operators \(A_\sigma\) and \(N\) agree on
constants and linear polynomials:
\(A_\sigma x=x-\langle x\rangle_w=Nx\). In particular,
\(\langle\sigma\rangle_w=\langle x,A_\sigma x\rangle_w=\Var_w(x)=\tau^2c_0\).
We will prove on polynomials that
\begin{equation}\label{eq:bessel-derivative-forms}
 \langle x|f'|^2\rangle_w\ \le\ \|N^{1/2}f\|^2
 \le\ \langle \sigma|f'|^2\rangle_w,\qquad
 (\sigma w)'=(\langle x\rangle_w-x)w .
\end{equation}
The displayed order holds for \(a>0\); both inequalities reverse
for \(a=-1/2\). Applied to \(f_u\), the three terms become
\(t^2 c_\infty\), \(K_\tau(t)\) and \(t^2 c_0\), respectively.

\paragraph{A positive matrix for the two comparisons.}
For \(a\ne0\) we will obtain the two differences in the form
\[
 N-A_x=ac\,G^{(1)}(c),\qquad
 A_\sigma-N=B\int_0^\infty k(r)T^{(2)}(r)\,\dd r ,
\]
where \(k>0\) and \(B\) has the sign of \(a\). The first difference
annihilates constants and the second also annihilates linear functions.
This accounts for the first and second derivatives in the matrices below.
We prove their positivity together. Let \(J\) act by multiplication by
\(x\) in \(L^2(w\dd x)\). Write
\(R(s)=(J+s)^{-1}\), and \(\Pi_k\) the orthogonal projection onto
\(\operatorname{span}\{p_0,\ldots,p_{k-1}\}^{\perp}\). For \(j=1,2\),
\(s>0\), and \(\ell=\min(i,n),\,h=\max(i,n)\), put
\[
 T^{(j)}_{in}(r)=(-1)^j\langle e^{-rx}p_\ell^{(j)}p_h\rangle_w,\qquad
 G^{(j)}_{in}(s)=\int_0^\infty e^{-sr}T^{(j)}_{in}(r)\dd r .
\]
We always differentiate the polynomial of lower degree. This makes
the matrices symmetric and allows the same division in both cases:
\[
 \frac{p_\ell^{(j)}(x)}{x+s}
 =\frac{p_\ell^{(j)}(-s)}{x+s}+\text{a polynomial of degree }<h .
\]
Only the first term survives the inner product with \(p_h\).
Writing \(v_h(s)=\langle p_h/(x+s)\rangle_w\) and also taking \(j=0\)
for the resolvent, we find
\[
 R_{in}(s)=p_\ell(-s)v_h(s),\qquad
 G^{(j)}_{in}(s)=(-1)^jp_\ell^{(j)}(-s)v_h(s).
\]
Thus, with \(g_n(s)=(-1)^jp_n^{(j)}(-s)/p_n(-s)\) and \(g_{-1}=0\),
we have the identity of forms on polynomials
\begin{equation}\label{eq:bessel-positive-form}
 G^{(j)}(s)=\sum_{k\ge j}(g_k-g_{k-1})(s)\,\Pi_k R(s)\Pi_k .
\end{equation}
Indeed, for each matrix element the sum terminates at \(k=\ell\) and telescopes.

We need positivity both for \(G^{(j)}(s)\) and for its inverse
Laplace transform \(T^{(j)}(r)\). We first use interlacing to
control the scalar factors in \eqref{eq:bessel-positive-form}.
Denote the zeros of \(p_n\) in increasing order by \(\lambda_{n,b}\). Then
\(g_n=j!\,e_j((s+\lambda_{n,b})^{-1}:1\le b\le n)\), where
\(e_j\) is the elementary symmetric polynomial (\(g_n=0\) for \(n<j\)).
Each \(g_k-g_{k-1}\) is the Laplace transform of a nonnegative measure:
interlacing gives \(\lambda_{k,b}<\lambda_{k-1,b}\), and
\((s+\lambda_{k,b})^{-1}-(s+\lambda_{k-1,b})^{-1}\) is the transform
of \(e^{-r\lambda_{k,b}}-e^{-r\lambda_{k-1,b}}\ge0\).
To subtract the two elementary symmetric polynomials, we expand
each difference of products on a common index set as a telescoping
sum, then add the products containing the new index.
Every resulting term is a product of Laplace transforms, hence the transform of
a convolution of nonnegative measures. In particular \(G^{(j)}(s)\ge0\).
Further, \(R(s)\) is the Laplace transform of the positive operator
\(e^{-rJ}\). For each polynomial the right-hand side of
\eqref{eq:bessel-positive-form} is a finite sum; uniqueness of the
Laplace transform identifies its inverse with the continuous quadratic
form of \(T^{(j)}(r)\). Hence \(T^{(j)}(r)\ge0\) for \(r>0\).

To establish strict positivity, consider the \(k=j\) summand. The inverse transform of
\(g_j=j!\prod_{b=1}^j(s+\lambda_{j,b})^{-1}\) has a density \(h_j\)
strictly positive on \(r>0\), since it is a convolution of exponentials.
Keeping only that summand gives, as quadratic forms on polynomials,
\[
 G^{(j)}(s)\ge g_j(s)\Pi_jR(s)\Pi_j,\qquad
 T^{(j)}(r)\ge\int_0^r h_j(v)\Pi_j e^{-(r-v)J}\Pi_j\,\dd v .
\]
Both right-hand sides are strictly positive whenever \(\Pi_jf\) is nonzero.

\paragraph{Comparison with the late-time coefficient.}
The logarithmic derivative \(Qw'/w=a(2x+c)-Q\) gives
\[
 A_xp_n=-xp_n''+
 \left(x-1-2a+\frac{ac}{x+c}\right)p_n'.
\]
The polynomial terms have leading part \(np_n\). Taking the inner
product with \(p_i\) for \(i\ge n\) eliminates all lower degrees:
\[
 \langle p_i,A_xp_n\rangle_w=n\delta_{in}
 +ac\left\langle\frac{p_i p_n'}{x+c}\right\rangle_w
 =n\delta_{in}-ac\,G^{(1)}_{in}(c).
\]
By symmetry this proves \(N-A_x=ac\,G^{(1)}(c)\).
For \(a=0\) the two forms coincide: \(w=e^{-x}\) and, by the
polynomial approximation below, \(K_\tau(t)=u^2\).
For \(a\ne0\) the sign of \(a\) determines the direction of the inequality.

\paragraph{Comparison with the early-time coefficient.}
For \(a\ne0\), compare the two first-derivative coefficients:
\[
 \frac{(xw)'}{w}=1+2a-x-\frac{ac}{x+c},\qquad
 \frac{(\sigma w)'}{w}=\langle x\rangle_w-x .
\]
We need a correction to \(x\) that cancels the pole at \(-c\). To use
positivity of \(T^{(2)}\), we seek \(\sigma=x+B S\) with
\[
 S(x)=I(0)-I(x),\qquad I(x)=\int_0^\infty e^{-rx}k(r)\,\dd r,
 \qquad k(r)>0 .
\]
The subtraction ensures \(S(0)=0\). Since \(Q=x(x+c)\), it suffices to
make \(Q(I'+Iw'/w)\) affine in \(x\): its constant term \(acI(0)\)
then cancels in \(Q(S'+Sw'/w)\), leaving only the denominator \(x+c\).

To find \(k\), write \(v=1+r\) and integrate by parts using
\(xe^{-rx}=-\partial_r e^{-rx}\). For a smooth, rapidly decreasing kernel,
\[
 \begin{aligned}
 Q(I'+Iw'/w)&=\int_0^\infty e^{-rx}\{a(2x+c)-Qv\}k(r)\,\dd r\\
 &=-k(0)x+C_* -\int_0^\infty e^{-rx}
 \big[vk''+(2-2a+cv)k'+c(1-a)k\big]\,\dd r ,
 \end{aligned}
\]
where \(C_*\) is independent of \(x\). Setting the bracket to zero and
writing \(b=c/2\), \(k=e^{-bv}F(v)\), gives
\(vF''+(2-2a)F'-b^2vF=0\). A positive decaying solution is
\[
 k(r)=e^{-bv}F(v),\qquad
 F(v)=\int_0^\infty f_v(y)\dd y,\qquad
 f_v(y)=y^{a-3/2}\exp\!\left(-y-\frac{b^2v^2}{4y}\right).
\]
For \(v\ge1\) the exponential suppresses both endpoints, so \(k\)
and its derivatives decay exponentially up to powers of \(v\).
Differentiation under the integral gives
\[
 vF''+(2-2a)F'-b^2vF=b^2v\int_0^\infty\partial_y f_v(y)\dd y=0,
\]
which verifies the equation. Evaluating at \(x=0\) now fixes
\(C_*=acI(0)\). With \(D=k(0)+2aI(0)\) we obtain
\[
 Q(I'+Iw'/w)=-k(0)x+ac I(0),\qquad
 \frac{(S w)'}{w}=\frac{D}{x+c}-I(0).
\]
Since \(S=O(x)\) at zero and \(S\) is bounded at infinity, both
\(Sw\) and \(xw\) vanish at the endpoints. Integration gives
\(D\langle(x+c)^{-1}\rangle_w=I(0)>0\). Hence \(B=ac/D\)
has the sign of \(a\). Adding \(B S\) to \(x\) cancels the rational
term in \((xw)'/w\):
\[
 \frac{[(x+B S)w]'}{w}=1+2a-BI(0)-x .
\]
Integrating once more gives \(1+2a-BI(0)=\langle x\rangle_w\),
so \(\sigma=x+B S\) by its defining integral. This integral is
positive for \(x>0\): below the mean one can write it as minus
the integral from zero to \(x\).

It follows that
\(A_\sigma p_n=-\sigma p_n''+(x-\langle x\rangle_w)p_n'\).
Omitting \(BI(x)p_n''\) leaves \(np_n\) up to terms of lower
degree. By symmetry, the remaining matrix elements give
\[
 A_\sigma-N=B\int_0^\infty k(r)T^{(2)}(r)\dd r .
\]
This proves the second polynomial comparison with the required sign.
Moreover, the positive form \(\int kT^{(2)}\) dominates a positive
constant times \(\Pi_2e^{-2J}\Pi_2\): in the lower bound for \(T^{(2)}\)
restrict the integrations to \(1\le r\le2\) and \(1/4\le v\le1/2\).
Since \(\Pi_2e^{-2J}\Pi_2\) is bounded, this estimate passes to the
limit in the polynomial approximation below.

\paragraph{Passage to the time-evolved state.}
To extend \eqref{eq:bessel-derivative-forms} to \(f_u\), we approximate
both the phase and its derivative. Set \(H(x)=\max(x,\sigma(x))\),
with \(\sigma=x\) for \(a=0\). We seek polynomials \(P_j\) such that
\[
 \int_0^\infty\!\left(|P_j-f_u|^2+H(x)|P_j'-f_u'|^2\right)w(x)\,\dd x
 \longrightarrow0 .
\]
This integral is the squared norm of the error in the pair \((f_u,f_u')\).
Since \(H=O(1+x)\), the map \(z\mapsto(e^{zx},ze^{zx})\) is holomorphic
in this norm for \(\Re z<1/2\). Its derivatives
at zero are the polynomial pairs \((x^n,(x^n)')\). Any vector
orthogonal to all polynomial pairs is therefore orthogonal to the
whole family by the identity theorem. At \(z=-\ii u\) this gives the
required approximation. Applying the upper bound in the appropriate
ordering of \eqref{eq:bessel-derivative-forms} to differences gives
\[
 \|N^{1/2}(P_j-P_k)\|^2\le
 \int_0^\infty H(x)|P_j'-P_k'|^2w(x)\,\dd x\longrightarrow0 .
\]
Since \(N^{1/2}\) is closed, \(N^{1/2}P_j\to N^{1/2}f_u\), and both
form bounds pass to \(f_u\). For \(u\ne0\), neither \(\Pi_1 f_u\) nor
\(\Pi_2 f_u\) vanishes.
The lower bounds involving the bounded positive operators
\(\Pi_1R(c)\Pi_1\) and \(\Pi_2e^{-2J}\Pi_2\) therefore make
both inequalities strict whenever \(a\ne0\).
This proves \eqref{eq:single-shell-endpoint-bounds}, in particular
\eqref{eq:vacuum-bessel-sandwich} for \(d=3\).

\section{Field-theory measures and exact examples}\label{app:fields}

\subsection{Distributional smearing of local fields}\label{app:local-fields}
For the insertion in \cref{sec:local-scalar} we use the Wightman
formulation: \(\mathcal O\) is a local operator-valued tempered
distribution on a common invariant dense domain containing \(\Omega\).
For CFTs see \cite{Kravchuk:2021}. We take \(p^2=(p^0)^2-|\bm p|^2\)
and \(\langle\Omega|\mathcal O|\Omega\rangle=0\).
For a Schwartz function \(f\) with \(\mathcal O(f)\Omega\ne0\), set
\begin{equation}
 \mathcal O(f)=\int f(X)\mathcal O(X)\dd^{d+1}X,\qquad
 Z_f=\norm{\mathcal O(f)\Omega}^2,\qquad
 \Psi_f=Z_f^{-1/2}\mathcal O(f)\Omega .
\end{equation}
Let \(\mu_f(B)=\langle\Psi_f,P_H(B)\Psi_f\rangle\) and use
\[
 \widehat f(p)=\int e^{\ii p\cdot X}f(X)\dd^{d+1}X.
\]
The positive Fourier measure of the two-point function satisfies
\begin{align}
 W(X)&=\braket{\Omega,\mathcal O(X)\mathcal O(0)\Omega}
 =\int e^{-\ii p\cdot X}\dd\sigma_{\mathcal O}(p),\\
 \dd\sigma_{\mathcal O}(p)
 &=\int_{[0,\infty)}\rho_{\mathrm{KL}}(\dd s)
 \frac{\dd^{d+1}p}{(2\pi)^d}\theta(p^0)\delta(p^2-s).
\end{align}
The second formula is the K\"all\'en--Lehmann representation
\cite{Zwicky:2016}, understood as an identity of positive measures
under integration against test functions. It gives
\begin{equation}
 Z_f=\int|\widehat f(p)|^2\dd\sigma_{\mathcal O}(p),\qquad
 \mu_f(B)=\frac1{Z_f}\int\mathbf1_B(p^0)
 |\widehat f(p)|^2\dd\sigma_{\mathcal O}(p).
\end{equation}

On a mass shell, write \(\bm p=r\bm u\) and
\(E=\sqrt{r^2+s}\), so that \(r\dd r=E\dd E\).
Radial integration gives, almost everywhere for \(E>0\),
\begin{align}\label{eq:smeared-density}
 \frac{\dd\mu_f}{\dd E}(E)
 =\frac1{2(2\pi)^d Z_f}
 \int_{[0,E^2)} &(E^2-s)^{(d-2)/2}\rho_{\mathrm{KL}}(\dd s)
 \notag\\[-2pt]
 &\times\int_{S^{d-1}}
 |\widehat f(E,\sqrt{E^2-s}\,\bm u)|^2\dd\bm u.
\end{align}
In \(d=1\) a fixed massive pole contributes at most an integrable
\((E-\sqrt{s})^{-1/2}\) singularity. Its coefficient is nonzero precisely
when \(\widehat f(\sqrt{s},\bm 0)\ne0\).

In \(d=1\), setting \(E=\sqrt{s}\cosh u\) gives
\[
 C(T)=\frac1{2\pi}\int K_0(T\sqrt{s})\,\rho_{\rm KL}(ds),\qquad
 K_0(0)=+\infty .
\]
Since \(K_0(z)\sim-\log z\) at zero \cite{DLMF}, the infrared
condition at any fixed \(s_0>0\) is
\[
 \int_{[0,s_0]}[1+\log(s_0/s)]\,\rho_{\rm KL}(ds)<\infty .
\]
A continuum may extend to zero, but a massless pole is excluded.

\paragraph{The local limit at fixed Euclidean separation.}
Temperedness of the positive measure means that, for some \(q_0\),
\begin{equation}
 \int (1+|p|^2)^{-q_0}\dd\sigma_{\mathcal O}(p)<\infty,
\end{equation}
where \(|p|\) is the Euclidean norm. On the forward cone
\(|p|^2\le 2(p^0)^2\), so the point correlator at \(T>0\) satisfies
\[
 C(T)=\int e^{-Tp^0}\dd\sigma_{\mathcal O}(p)
 \le \sup_{u\ge0}\bigl[e^{-Tu}(1+2u^2)^{q_0}\bigr]
       \int(1+|p|^2)^{-q_0}\dd\sigma_{\mathcal O}(p)<\infty .
\]
The correlator is positive if the connected measure is nonzero.
For fixed \(\tau>0\), choose Schwartz functions with
\(\widehat f_\epsilon\to1\) pointwise and \(|\widehat f_\epsilon|\le1\).
The integrable majorant \(4e^{-\tau p^0}\) gives
\[
 \bigl\|e^{-\tau H/2}\mathcal O(f_\epsilon-f_{\epsilon'})\Omega\bigr\|^2
 =\int e^{-\tau p^0}|\widehat f_\epsilon-\widehat f_{\epsilon'}|^2\,\dd\sigma_{\mathcal O}
 \xrightarrow[\epsilon,\epsilon'\to0]{}0.
\]
Denote the limit by \(\Phi_\tau\). The same estimate compares any
two smearing families. Inserting a bounded function of the energy gives
\[
 \langle\Phi_\tau|g(H)|\Phi_\tau\rangle
 =\int g(p^0)e^{-\tau p^0}\dd\sigma_{\mathcal O}(p)
 =\int g(E)e^{-\tau E}\dd\nu(E).
\]
Taking \(g=1\) gives the squared norm \(C(\tau)\); taking
\(g=\mathbf1_B\) and dividing by this norm squared gives
\(\mu_\tau(B)\) in \eqref{eq:vacuum-preparation}.
The same limit holds after applying \(H^n\) for any fixed \(n\): the
integrand in the squared difference is bounded by
\(4(p^0)^{2n}e^{-\tau p^0}\le C_{n,\tau}e^{-\tau p^0/2}\), and \(H^n\)
is closed.

Schwartz smearing alone need not give the exponential moment
used in \cref{lem:complete}. For a free massless scalar in
four spacetime dimensions take \(\Lambda>0\), \(0<a<1\) and
\(\widehat f(p)=\exp[-(1+((p^0)^2+|\bm p|^2)/\Lambda^2)^{a/2}]\).
On the light cone, \eqref{eq:smeared-density} gives
\[
 \frac{\dd\mu_f}{\dd E}
 =\frac{E}{4\pi^2 Z_f}
 \exp\!\left[-2\left(1+\frac{2E^2}{\Lambda^2}\right)^{a/2}\right]
 \mathbf1_{E>0},
\]
which has all polynomial moments but no positive exponential moment.

\subsection{Singularities of the vacuum wavepacket}\label{app:packet-singularities}

Before proving the general \(d\)-dimensional finite-difference formula
\eqref{eq:packet-atom}, we record three direct reconstructions of the
mass distribution available in \(d=2\) and \(d=1\). In \(d=2\), a shell
at \(M\le m+x\) contributes \(1-e^{-\tau(m+x-M)}\) to the conditional
cumulative probability, giving
\begin{equation}\label{eq:packet-mass-inversion}
 \lambda_\tau([m,m+x])=F_\tau(x)+\frac{F_\tau'(x^+)}{\tau},
 \qquad F_\tau'(x_M^+)-F_\tau'(x_M^-)=\tau\lambda_\tau(\{M\}).
\end{equation}
Indeed, taking the right derivative of the conditional probability in \(d=2\) gives
\[
 F_\tau'(x^+)=\tau\int_{[m,m+x]}e^{-\tau(m+x-M)}\,\dd\lambda_\tau(M).
\]
Adding \(F_\tau(x)\) to \(F_\tau'(x^+)/\tau\) cancels the exponential, while
the left derivative omits the mass at \(m+x\).

Without differentiating, let \(P_\pm=\pm[F_\tau(x_M\pm h)-F_\tau(x_M)]\) be the
probabilities in adjacent windows of width \(h\); subtracting the exponential
kinetic background defines the mass-window estimator
\begin{equation}\label{eq:packet-window}
 D_h(M)=\frac{P_+-e^{-\tau h}P_-}{1-e^{-\tau h}},\qquad
 \lambda_\tau(\{M\})\le D_h(M)\le\lambda_\tau((M-h,M+h)).
\end{equation}
To prove \eqref{eq:packet-window} for any mass measure in \(d=2\),
evaluate the single-shell probability from \eqref{eq:vacuum-independent-mass}
at \(E=M,M\pm h\). This gives
\[
 D_h(M)=\int W_h(q-M)\,\dd\lambda_\tau(q),\qquad
 W_h(v)=e^{\tau v/2}\,
 \frac{\sinh[\tau(h-|v|)_+/2]}{\sinh(\tau h/2)} .
\]
Since \(W_h(0)=1\) and \(0\le W_h(v)\le\mathbf1_{\{|v|<h\}}\),
the bounds follow.

In \(d=1\) the inverse square root in the phase-space measure can be
removed by a second Abel integration with the same kernel:
\begin{equation}\label{eq:packet-abel-inverse}
 \frac{\rho_{\rm KL}([m^2,M^2))}{C(\tau)}
 =4\int_{[0,M-m)}
  \frac{(m+x)e^{\tau(m+x)}}{\sqrt{M^2-(m+x)^2}}\,\dd F_\tau(x),
 \qquad M>m.
\end{equation}
Indeed, substitute
\eqref{eq:packet-mass-transform} with \(b_1=1/(2\pi)\) into
\eqref{eq:packet-abel-inverse}, put \(u=(m+x)^2\) and interchange
the nonnegative integrals. This gives
\[
 \frac{1}{\pi C(\tau)}\int_{[m^2,M^2)}\rho_{\rm KL}(\dd s)
 \int_s^{M^2}\frac{\dd u}{\sqrt{(u-s)(M^2-u)}}
 =\frac{\rho_{\rm KL}([m^2,M^2))}{C(\tau)} .
\]
Indeed, \(u=s+(M^2-s)\sin^2\theta\) reduces the inner integral to
\(2\int_0^{\pi/2}\dd\theta=\pi\), independent of \(s<M^2\).
The endpoint is excluded because a shell at \(M\) contributes only
for \(E>M\).

\paragraph{Isolating a mass shell.}
With \(q=\sqrt{s}\) and \(E=m+x\), integrate
\eqref{eq:packet-mass-transform} to obtain
\begin{equation}\label{eq:packet-shell-kernel}
 F_\tau(x)=\int L_\tau(E,\sqrt s)\,\rho_{\rm KL}(\dd s),\qquad
 L_\tau(E,q)=\frac{b_d}{C(\tau)}\int_q^E
 e^{-\tau u}(u^2-q^2)^{\kappa-1}\dd u
\end{equation}
for \(0<q<E\), with \(L_\tau=0\) for \(q\ge E\). The massless kernel is
understood by a limit for \(d>1\); in \(d=1\) a massless atom is excluded
by finiteness of \(C(\tau)\). Near \(E=q=M>0\),
substitution of \(u=q+v(E-q)\) gives
\(L_\tau(E,q)=(E-q)_+^\kappa a_\tau(E,q)\), where
\[
 a_\tau(E,q)=\frac{b_d}{C(\tau)}\int_0^1
 v^{\kappa-1}e^{-\tau[q+v(E-q)]}[2q+v(E-q)]^{\kappa-1}\dd v .
\]
The amplitude \(a_\tau\) is smooth there. For \(k>\kappa\), the difference
\eqref{eq:packet-difference} suppresses any fixed lighter shell.
To allow a continuum or poles accumulating at \(M\), we need the
following bound uniform in \(q\):
\[
 |\Delta_h^k L_\tau(M,q)|\le C_M
 \begin{cases}
 h^\kappa,&|M-q|\le 2kh,\\
 h^k(M-q)^{\kappa-k},&q<M-2kh,\\
 0,&q>M+2kh .
 \end{cases}
\]
Within \(2kh\) of \(M\), each term is \(O(h^\kappa)\). For \(q<M-2kh\)
all sampled energies lie above the shell, and
\[
 \Delta_h^k L_\tau(M,q)=\int_{[0,h]^k}
 \partial_E^k L_\tau(M+h-u_1-\cdots-u_k,q)\,\dd^k u .
\]
The derivative is \(O((M-q)^{\kappa-k})\) near \(M\) and uniformly bounded
away from \(M\) by \eqref{eq:packet-shell-kernel}. Thus the rescaled
difference is bounded on a fixed compact mass interval. Its limit is
\[
 \lim_{h\downarrow0}h^{-\kappa}\Delta_h^k L_\tau(M,q)
 =a_\tau(M,M)\mathbf1_{q=M},
\]
since at \(q=M\) only the term evaluated at \(M+h\) survives. Integrating
against the locally finite mass measure gives \eqref{eq:packet-atom}.

Summing the absolute binomial coefficients bounds the finite-time
discrepancy before sending \(h\downarrow0\):
\begin{equation}\label{eq:packet-finite-time}
 \frac{\big|\Delta_h^k(F_{\tau,t}-F_\tau)(x_M)\big|}{h^\kappa}
 \le \frac{2^k}{h^\kappa}\sup_x|F_{\tau,t}(x)-F_\tau(x)|.
\end{equation}
The convergence of \(F_{\tau,t}\) to \(F_\tau\) is
uniform in \(x\) since the limiting distribution is continuous.

For a channel with density \(c(s-M^2)^\eta[1+o(1)]\), \(\eta>-1\),
put \(D=E^2-M^2\) and \(s=M^2+vD\) in \eqref{eq:vacuum-kl-density}.
The threshold power comes from
\[
 \int_{M^2}^{E^2}(s-M^2)^\eta(E^2-s)^{\kappa-1}\,\dd s
 =D^{\eta+\kappa}\int_0^1 v^\eta(1-v)^{\kappa-1}\,\dd v .
\]
Using \(D\sim2M(E-M)\) and integrating once in \(E\) gives the
coefficient in \eqref{eq:packet-onset}:
\[
 B_{M,\eta}=\frac{b_d c\,e^{-\tau M}(2M)^{\kappa+\eta}}
 {C(\tau)(\kappa+\eta+1)}\,\mathrm B(\eta+1,\kappa).
\]

\paragraph{Continuation through the cut.}
Write \(E_R=M_R-\ii\Gamma/2=m+x_R\), so \(s_R=E_R^2\).
In the convention of \cref{sec:packet-poles}, the jump of \(D\) across
a cut with analytic density \(r\) is \(-2\pi\ii r\) \cite{Zwicky:2016}.
Polynomial subtractions in the dispersion relation have no jump.
If the continuation has an isolated simple pole at \(s_R\), regularity
of \(D_{\rm I}\) there gives
\[
 r^{\rm an}(s)=\frac{\mathcal R}{s-s_R}+r_0(s),\qquad
 \mathcal R=-\frac{1}{2\pi\ii}\operatorname*{Res}_{s=s_R}D_{\rm II}(s).
\]

Put \(u=(m+x)^2\) and \(w=u-s_R\). Under the no-pinch assumption
of \cref{sec:packet-poles}, we split the continued mass contour at
a fixed \(a\ne s_R\) near the pole, keeping the initial arc away from
the moving endpoint. On the final arc the regular part gives a
holomorphic function of \(u\), as one sees by setting
\(s=a+v(u-a)\). Up to holomorphic terms, \(F_\tau'(x)\) is therefore
\(b_d e^{-\tau(m+x)}\mathcal R J_\kappa(u)/C(\tau)\), where
\begin{align*}
 J_\kappa(u)&=\int_a^u\frac{(u-s)^{\kappa-1}}{s-s_R}\dd s,\\
 J_{\kappa+1}(u)&=wJ_\kappa(u)-\frac{(u-a)^\kappa}{\kappa}.
\end{align*}
The recursion follows by writing \(u-s=w-(s-s_R)\). It leaves two
starting cases. For \(d=1\), the substitution \(s=u-y^2\) gives
\(J_{1/2}=2\int_0^{\sqrt{u-a}}(w-y^2)^{-1}\dd y\); for \(d=2\) the
integrand is simply \(1/(s-s_R)\). On the chosen branch,
\[
 J_1=\log\frac{w}{a-s_R},\qquad
 J_{1/2}=\frac1{\sqrt w}
 \log\frac{\sqrt w+\sqrt{u-a}}{\sqrt w-\sqrt{u-a}} .
\]
As \(w\to0\) the logarithm in \(J_{1/2}\) tends to an odd multiple
of \(\ii\pi\), since its argument tends to \(-1\). The remainder is odd
in \(\sqrt w\). Thus, up to holomorphic terms, the two starting
singularities of \(F_\tau'\) are proportional to \(w^{-1/2}\) and
\(\log w\), respectively. Each increase \(d\mapsto d+2\) multiplies
the singular part of \(J_\kappa\) by \(w\). Since \(w=z(2E_R+z)\) for
\(z=x-x_R\), one integration in \(x\) gives \eqref{eq:packet-resonance}
with a nonzero leading coefficient.

\paragraph{The Ising energy density.}
In the interval \([L,U]\) of \cref{fig:e8-embedded-pole}, set
\(E=m_1+x\). With states normalized to \(2\pi\delta(\theta-\theta')\)
in rapidity, the form factors \(f_j,f_{ab}\) of
\cite{DelfinoSimonetti:MagneticIsing} give the cumulative weight
\begin{align*}
 J(M;E)&=\int_0^{\operatorname{arcosh}(E/M)}e^{-\tau M\cosh y}\dd y
 \quad (E>M),\qquad J(M;E)=0\quad(E\le M),\\
 W(E)&=\sum_{j=1}^4\frac{|f_j|^2}{\pi}J(m_j;E)
 +\sum_{ab\in\{11,12\}}\int_0^\infty
 \frac{|f_{ab}(v)|^2 J(M_{ab}(v);E)}{\pi^2(1+\delta_{ab})}\dd v,\\
 M_{ab}(v)^2&=m_a^2+m_b^2+2m_a m_b\cosh v .
\end{align*}
In the two-particle term the variables are fixed by
\[
 v=\theta_a-\theta_b,\qquad p_a+p_b=M_{ab}(v)(\cosh y,\sinh y),
 \qquad \dd\theta_a\,\dd\theta_b=\dd y\,\dd v .
\]
A common boost shifts \(y\) and leaves \(v\) unchanged, so the Jacobian
is one. The energy cut imposes \(M_{ab}(v)\cosh y\le E\); integrating
over both signs of \(y\) gives \(2J\). Parity supplies the same factor
of two for the two signs of \(v\).
For \(L\le E\le U\), the conditional cumulative probability is
\(\widehat F_\tau(x)=[W(E)-W(L)]/D\),
where \(D=W(U)-W(L)\). The normalization of the full state cancels.
Comparing the \(j=4\) term with \eqref{eq:packet-shell-kernel}
at \(d=1\) gives \(Z_{m_4}=2|f_4|^2\).
The leading coefficients in \eqref{eq:ising-onsets} follow from
\(J(M;M+h)\sim e^{-\tau M}\sqrt{2h/M}\) and
\(M_{12}(v)=m_1+m_2+m_1m_2v^2/[2(m_1+m_2)]+O(v^4)\).
In the second integral, the remaining phase-space factor is
\(\int_0^1\sqrt{1-z^2}\,\dd z=\pi/4\).
In units \(m_1=\tau=1\) the form factors give \(|f_4|=2.26841\),
\(|f_{12}(0)|=4.70524\) and \(D=0.609623\) in the same normalization.
Increasing the quadrature order from 64 to 88 and the Chebyshev degree
for \(|f_{ab}|^2\) from 96 to 144 changes the plotted differences by
less than \(3\times10^{-11}\) in relative terms at fixed input data.

\paragraph{Narrow-width limit of the Ising profile.}
In the mass variable \(q=\sqrt s\) centered at the shifted resonance
mass \(M_4(\lambda)\) in units of \(\gamma=\Gamma_4/2\), assume the
local Breit--Wigner weak limit on bounded \(u\)-intervals (with
\(C_\lambda(\tau)\to C_0(\tau)\)),
\begin{equation}\label{eq:ising-narrow-input}
 u_\lambda(q)=\frac{q-M_4(\lambda)}{\gamma},\qquad
 (u_\lambda)_*\rho_{M,\lambda}
 \ \xrightarrow[\lambda\to0]{}\
 Z_{m_4}\frac{\dd u}{\pi(1+u^2)}.
\end{equation}
A sufficient condition for \eqref{eq:ising-narrow-input} is that
on the upper rim near \(M_4^2\) the two-point function has the form
\[
 D_\lambda(s+\ii0)=\frac{Z_\lambda}{s-s_4}+D_{{\rm reg},\lambda}(s),
 \quad Z_\lambda\to Z_{m_4},\quad
 \gamma D_{{\rm reg},\lambda}\big((M_4+\gamma u)^2\big)\to0
\]
locally uniformly in real \(u\). Indeed, for \(q=M_4+\gamma u\) and
\(s_4=(M_4-\ii\gamma)^2\),
\[
 q^2-s_4=\gamma(u+\ii)[2M_4+\gamma(u-\ii)],\qquad
 \dd(q^2)=2q\gamma\,\dd u .
\]
Including this Jacobian in the discontinuity gives the mass density
in the scaled variable \(u\):
\[
 -\frac{2q\gamma}{\pi}\Im D_\lambda(q^2+\ii0)
 \longrightarrow -\frac{Z_{m_4}}{\pi}\Im\frac{1}{u+\ii}
 =\frac{Z_{m_4}}{\pi(1+u^2)} .
\]

Use \eqref{eq:packet-shell-kernel} with \(C_\lambda(\tau)\) in place
of \(C(\tau)\). On compact \(u\)-intervals,
\[
 \frac{L_{\tau,\lambda}(M_4+\gamma v,q)
       -L_{\tau,\lambda}(M_4,q)}{\sqrt\gamma}
 \longrightarrow a_\tau(m_4,m_4)
 \left[\sqrt{(v-u)_+}-\sqrt{(-u)_+}\right]
\]
uniformly. Subtracting the value at the center is essential here:
for \(u\to-\infty\), the bracket is
\(v/(2\sqrt{-u})+O_v(|u|^{-3/2})\). Even before taking the limit, the
left-hand side vanishes for \(u>L>2|v|\) and is \(O(|v|/\sqrt L)\)
for \(u<-L\) by the first-difference estimate above. Only masses in a
fixed interval \([0,Q]\) contribute, and the representation in
\cref{app:local-fields} gives
\[
 \rho_{M,\lambda}([0,Q])\le\frac{2\pi C_\lambda(\tau)}{K_0(\tau Q)} .
\]
Thus the tails vanish uniformly as \(L\to\infty\), and the local limit
\eqref{eq:ising-narrow-input} suffices on \([-L,L]\).
After dividing by \(B_4=Z_{m_4}a_\tau(m_4,m_4)\) we are left with
\[
 \int_\R\frac{\sqrt{(v-u)_+}-\sqrt{(-u)_+}}{\pi(1+u^2)}\,\dd u
 =\Re\sqrt{v+\ii}-\Re\sqrt{\ii} .
\]
This is the Poisson integral at height one of the boundary value
\(\Re\sqrt{v+\ii0}=\sqrt{v_+}\), with its value at \(v=0\) subtracted.
It gives \eqref{eq:ising-rounded}. Taking \(v=y,-y\) and adding proves
\eqref{eq:ising-resolution}, since
\(\Re\sqrt{y+\ii}+\Re\sqrt{-y+\ii}=\sqrt{1+\sqrt{1+y^2}}\).

\subsubsection{The logarithmic branch in \texorpdfstring{\(2+1\)}{2+1} dimensions}
\label{app:boundary-check}
For an explicit check of the even-dimensional case of
\eqref{eq:packet-resonance}, consider a free bulk field \(\Phi\)
of mass \(m>0\) and its boundary value \(\sqrt{g}\,\phi\)
(cf.~\cite{Dvali:Scales}). With \(M_0>m\), take
\[
 S_E=\frac12\int_{u>0}\dd^3X\,\dd u\,
 \big[(\partial\Phi)^2+m^2\Phi^2\big]
 +\frac12\int_{u=0}\dd^3X\,
 \big[(\partial\phi)^2+M_0^2\phi^2\big],\qquad
 \Phi(X,0)=\sqrt g\,\phi(X).
\]
With a boundary source \(J\), the bulk solution and boundary equation are
\[
 \Phi(p,u)=\sqrt g\,\phi(p)e^{-u\sqrt{p^2+m^2}},\qquad
 (p^2+M_0^2)\phi(p)-\sqrt g\,\partial_u\Phi(p,0)=J(p).
\]
A bulk mode with normal momentum \(k_\perp\) has invariant mass
squared \(s=m^2+k_\perp^2\) along the boundary. For \(g>0\) the boundary
propagator \(D_E(p^2)=\phi(p)/J(p)\) has a cut starting at \(m^2\):
\[
 D_E(p^2)=\frac{1}{p^2+M_0^2+g\sqrt{p^2+m^2}} .
\]
At \(g=0\) the probe creates a stable particle of mass \(M_0\).
For \(0<g<2\sqrt{M_0^2-m^2}\) its pole moves to the second sheet,
\[
 s_R=m^2+\left(\sqrt{M_0^2-m^2-g^2/4}-\ii g/2\right)^2,
 \qquad \frac{\Gamma}{2}\sim\gamma_0:=
 \frac{g\sqrt{M_0^2-m^2}}{2M_0}\quad(g\downarrow0).
\]

On the upper rim of the cut,
\(D(s+\ii0)=-D_E(-s-\ii0)=(s-M_0^2+\ii g\sqrt{s-m^2})^{-1}\).
Continuing \(\sqrt{s-m^2}\) from positive real values into the lower
half-plane gives the pole \(s_R\). The discontinuity gives, for \(s>m^2\),
\[
 r(s)=\frac{g\sqrt{s-m^2}}{\pi[(s-M_0^2)^2+g^2(s-m^2)]},\qquad
 Z_\tau=\int_{m^2}^\infty e^{-\tau\sqrt{s}}r(s)\dd s .
\]
In \(d=2\), \eqref{eq:packet-shell-kernel} reduces to
\begin{equation}\label{eq:boundary-cdf}
 F_\tau(E-m)=\frac{1}{Z_\tau}\int_{m^2}^{E^2}
 \big(e^{-\tau\sqrt s}-e^{-\tau E}\big)r(s)\dd s .
\end{equation}
For \(g=0\), the mass window \eqref{eq:packet-window} gives
\(D_h(M_0)=1\) at every resolution. To quantify the effect of a
small width, set \(q=M_0+\gamma_0 u\). For fixed \(u\), as \(g\downarrow0\),
\[
 2q\gamma_0 r(q^2)\longrightarrow\frac{1}{\pi(1+u^2)} .
\]
Write \(p_g(u)\) for the density on the left, extended by zero for
\(q<m\), and \(p(u)=1/[\pi(1+u^2)]\). The large-\(p^2\) asymptotics of
\(D_E\) and the absence of a bound state give \(\int p_g\,\dd u=1\).
Since \(\min(p_g,p)\to p\) and \(\int p\,\dd u=1\),
\[
 \int_\R |p_g(u)-p(u)|\,\dd u
 =2-2\int_\R\min\{p_g(u),p(u)\}\,\dd u\longrightarrow0 .
\]
Weighting by \(e^{-\tau q}\) and normalizing leaves the limiting density
unchanged. Since
\(W_{y\gamma_0}(\gamma_0 u)\to(1-|u|/y)_+\), we obtain
\begin{equation}\label{eq:packet-resolution}
 \lim_{g\downarrow0}D_{y\gamma_0}(M_0)
 =\frac{2}{\pi}\int_0^y\frac{1-u/y}{1+u^2}\,\dd u
 =\frac{2}{\pi}\arctan y-\frac{\log(1+y^2)}{\pi y}.
\end{equation}
We compare the different spectra at the same physical energy \(M_0\).
At \(g=0\) the probe couples only to the stable shell, so its threshold
is \(M_0\) rather than \(m\).

In \cref{fig:packet-log}(a) we use \eqref{eq:boundary-cdf} at three
energies, integrating in \(q=M_0+\gamma_0\sinh v\). Direct integration
of \(W_h\) with \(q=M_0+\gamma_0\tan\theta\) agrees to within
\(3\times10^{-11}\) in absolute value over the plotted range.

At \(E=E_R+z\), the residue of the integrand gives, modulo a
holomorphic function,
\[
 F_\tau^{\rm an}(x_R+z)=\frac{\mathcal R e^{-\tau E_R}}{Z_\tau}
 (1-e^{-\tau z})\log(z/m),\qquad
 \mathcal R=\operatorname*{Res}_{s=s_R} r^{\rm an}(s).
\]
Thus the coefficient of \(z\log(z/m)\) is
\(A(0)=\tau\mathcal R e^{-\tau E_R}/Z_\tau\).
To extract it in \cref{fig:packet-log}(b), we use the secant
\begin{equation}\label{eq:packet-secant}
 S(h)=\frac{F_\tau^{\rm an}(x_R+2h)-F_\tau^{\rm an}(x_R+h)}{h}
 =A(0)\log(h/m)+O(1),\qquad h\downarrow0 .
\end{equation}
We evaluate \eqref{eq:boundary-cdf} by continuing its endpoint
from the real axis to a point to the right of \(E_R\), then
approaching \(E_R\) horizontally. The slope of \(-\Im S(h)\)
against \(\log_{10}(m/h)\) tends to \(\Im A(0)\log 10\).
A fit over \(10^{-9}\le h/m\le10^{-5}\) gives \(0.382005\), compared
with \(0.382001\) from the residue. We used Gauss--Legendre quadrature
on successively smaller panels near the pole. Increasing the order
from 20 to 36 and the precision from 34 to 46 digits changed
\([S(h)-S(h/2)]/\log 2\) by less than \(10^{-12}\) over the plotted range.

A different logarithm appears if we keep \(E=M_0\) real and let
\(g\downarrow0\) at fixed \(M_0>m>0\) and \(\tau\). With
\(q=M_0-y\) and \(\gamma_0=g\sqrt{M_0^2-m^2}/(2M_0)\),
\[
 2q r(q^2)=\frac{\gamma_0}{\pi(y^2+\gamma_0^2)}[1+O(y/m)],
 \qquad e^{\tau y}-1=\tau y+O(\tau^2y^2)
\]
uniformly for small positive \(y\). The contribution to the numerator
of \eqref{eq:boundary-cdf} from outside this region is \(O(g/m)\).
Using the normalization of \(r\) and the density estimate
on both sides of \(M_0\) gives
\(Z_\tau=e^{-\tau M_0}+O((g/m)\log(m/g))\). Hence
\begin{equation}\label{eq:packet-width-limit}
 \frac{F_\tau(M_0-m)}{\tau\gamma_0}
 =\frac1\pi\log\frac{m}{\gamma_0}+O(1).
\end{equation}
Fitting the real integral over \(10^{-8}\le g/m\le10^{-5}\) gives
slope \(0.732932\) per decade, compared with \((\log 10)/\pi=0.732936\).

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.90\linewidth,trim=0 4pt 0 6pt,clip]{figures/direct-log.pdf}
 \caption{Boundary scalar at \(m\tau=1\), \(M_0=2m\) (\cref{eq:boundary-cdf}).
 (a) The real-axis signal \(D_h(M_0)\) as the energy window narrows.
 The broader resonance is resolved first.
 (b) Analytic continuation towards \(x_R/m\simeq0.998875-0.051960\ii\)
 at \(g=0.12m\). The pole residue fixes the slope of the dashed line.}
 \label{fig:packet-log}
\end{figure}

\FloatBarrier

\subsection{An all-time lower bound in one spatial dimension}
\label{app:qft-quadratic}

In \(1+1\) dimensions we condition on the mass \(M=\sqrt s\).
With \(\rho_M\) as in \eqref{eq:vacuum-independent-mass}, the shell
integral in \cref{app:local-fields} gives the prepared mass law
and the conditional energy law:
\[
 \dd\lambda_{\tau,1}(M)=\frac{K_0(\tau M)}{Z_\tau}\rho_M(\dd M),
 \qquad
 \dd\mu_{\tau,M}(E)=
 \frac{e^{-\tau E}\mathbf1_{E>M}}{K_0(\tau M)\sqrt{E^2-M^2}}\,\dd E ,
\]
where \(Z_\tau=2\pi C(\tau)\). For \(M>0\), differentiation
gives \(\Var(E\mid M)=\partial_\tau^2\log K_0(\tau M)\).
Applying \eqref{eq:mixture-principle} and then the single-shell
bound \eqref{eq:single-shell-endpoint-bounds} gives, for \(t\ne0\),
\begin{equation}\label{eq:qft-lower-d1}
 \frac{K_\tau(t)}{t^2}
 \ge \int\frac{K_{\mu_{\tau,M}}(t)}{t^2}\,\dd\lambda_{\tau,1}(M)
 > \int\Var(E\mid M)\,\dd\lambda_{\tau,1}(M)>0 .
\end{equation}
The last integral is finite by the law of total variance.
For any \(M_*>0\), it is at least
\(e^{1-2\tau M_*}\rho_M([0,M_*])/(8Z_\tau\tau^2)\):
for \(M\le M_*\), restrict the integral in
\(\Var(E\mid M)=\inf_{b\in\R}\int(E-b)^2\dd\mu_{\tau,M}\) to
\(E>M_*\), use \(e^{\tau E}/\sqrt{E^2-M^2}\ge e\tau\),
and take the variance of the shifted exponential of rate \(2\tau\).

For a single shell \(C(T)\propto K_0(mT)\), so with \(z=m\tau\),
\[
 \tau^2 c_\infty=z\left[\frac{K_1(z)}{K_0(z)}-1\right]
 \sim\frac1{\log(1/z)}\longrightarrow0 \qquad(z\downarrow0).
\]

\subsection{Thermal pairings and the vacuum limit}\label{app:vacuum-thermal}
To relate Euclidean preparation to the thermal Wightman pairing
\cite{Dymarsky:2021,Muck:2022}, we allow the two imaginary-time
separations to differ. For \(Z_\beta=\Tr e^{-\beta H_{\rm phys}}<\infty\)
and \(0<\tau<\beta\), define
\begin{equation}\label{eq:thermal-pairing}
 (A|B)_{\beta,\tau}=Z_\beta^{-1}\Tr\!\left(
 e^{-(\beta-\tau)H_{\rm phys}}A^\dagger
 e^{-\tau H_{\rm phys}}B\right).
\end{equation}
In an energy basis, the unnormalized spectral weights of a seed \(\mathcal O\) are
\(e^{-(\beta-\tau)E_a-\tau E_b}|\mathcal O_{ba}|^2\) at the
frequency \(E_b-E_a\). On finite linear combinations of energy
matrix units, \(\mathcal L=[H_{\rm phys},\cdot]\) acts diagonally
with these real eigenvalues. Its closure is self-adjoint in the
Hilbert space obtained by completion in the norm of this pairing.
For a connected correlator, first replace \(\mathcal O\) by
\(\mathcal O-\langle\mathcal O\rangle_\beta\Id\). Assume
\(0<G_E(T)=(\mathcal O|\mathcal O)_{\beta,T}<\infty\) for \(0<T<\beta\).
Normalizing the weights at separation \(\tau\) gives a probability
measure \(\mu_{\beta,\tau}\) with
\begin{equation}\label{eq:thermal-norm-ratio}
 \int e^{-z\omega}\dd\mu_{\beta,\tau}(\omega)
 =\frac{G_E(\tau+z)}{G_E(\tau)},\qquad
 M_{\beta,\tau}(x)
 =\frac{G_E(\tau+2x)}{G_E(\tau)}.
\end{equation}
The scalar transform converges absolutely for
\(-\tau<\Re z<\beta-\tau\). The squared norm involves twice the real
part of the complex time, so the operator vector is holomorphic on
\(-\tau/2<\Re z<(\beta-\tau)/2\).

In the vacuum limit we keep \(\tau\) fixed as \(\beta\to\infty\).
Only the Euclidean interval \(\beta-\tau\) projects onto the vacuum;
the other interval prepares the state. Subtract the ground-state energy
from \(H_{\rm phys}\) and use the shifted Hamiltonian \(H\) also in
\(Z_\beta=\Tr e^{-\beta H}\); the shift cancels in \eqref{eq:thermal-pairing}.
Suppose \(H\ge0\), \(H\Omega=0\), the vacuum is unique, and
\(e^{-\beta_0 H}\) is trace class for some \(\beta_0>0\).
At fixed \(\tau>0\), the excited-state weights satisfy
\(e^{-(\beta-\tau)E_a}\le e^{-\beta_0E_a}\) once
\(\beta\ge\beta_0+\tau\). Their sum tends to zero by dominated
convergence, while \(Z_\beta\to1\), giving
\begin{equation}
 \frac{e^{-(\beta-\tau)H}}{Z_\beta}
 \longrightarrow |\Omega\rangle\langle\Omega|
 \quad\text{in trace norm as }\beta\to\infty.
\end{equation}
For bounded insertions \(A,B\) it follows that
\begin{equation}\label{eq:vacuum-pairing}
 \lim_{\beta\to\infty}(A|B)_{\beta,\tau}
 =(A|B)_{\infty,\tau}:=\braket{\Omega,A^\dagger e^{-\tau H}B\Omega}.
\end{equation}
For unbounded insertions the same proof requires an integrable
majorant for the trace sum. Without a Gibbs trace we use the
vacuum pairing directly.

On a common invariant domain of \(H\) and the insertions, the map
\(T_\tau A=e^{-\tau H/2}A\Omega\) obeys
\begin{equation}\label{eq:intertwiner}
 \braket{T_\tau A,T_\tau B}=(A|B)_{\infty,\tau},\qquad
 T_\tau[H,A]=HT_\tau A
 \quad(H\Omega=0).
\end{equation}
Iterating gives \(T_\tau\mathcal L^n A=H^nT_\tau A\). Thus the two
sequences have identical Gram matrices at every order and hence
identical Lanczos coefficients. After quotienting out null vectors
and completing the spaces, \(T_\tau\) identifies the two cyclic spaces.
For a point insertion, convergence of every \(H^n\) applied to the
prepared vectors (\cref{app:local-fields}) carries the Gram matrix
identity to the local limit.

\subsection{Energy filters and the preparation scale}\label{app:filters}
Let \(\nu\) be the unfiltered energy measure in \cref{eq:vacuum-preparation}.
Replacing Euclidean evolution by an energy filter \(r(H)\) gives
\begin{equation}\label{eq:filter-preparation}
 \dd\mu_r(E)=Z_r^{-1}|r(E)|^2\dd\nu(E),\qquad
 Z_r=\int |r(E)|^2\dd\nu(E)\in(0,\infty).
\end{equation}
For \(\dd\nu(E)\propto E^{\eta-1}\mathbf1_{E>0}\dd E\), \(\eta>0\), a
power-law filter \(r(E)=(1+E/\Lambda)^{-\kappa}\), \(\Lambda>0\), gives
\[
 \int E^k|r(E)|^2\dd\nu(E)<\infty
 \quad\Longleftrightarrow\quad 2\kappa>\eta+k.
\]
The case \(k=0\) gives the normalization condition. No fixed
\(\kappa\) yields moments of all orders.

For the same power-law density, Gaussian filtering gives
\begin{equation}\label{eq:half-gaussian}
 \dd\mu(E)=\frac{2E^{\eta-1}e^{-E^2/\Lambda^2}}
 {\Lambda^\eta\Gamma(\eta/2)}\mathbf1_{E>0}\dd E,\qquad
 \braket{E^k}=\Lambda^k
 \frac{\Gamma((\eta+k)/2)}{\Gamma(\eta/2)}.
\end{equation}
The substitution \(y=E^2/\Lambda^2\) reduces both normalization and
moments to the gamma integral. In particular,
\begin{align}
 a_0&=\Lambda\frac{\Gamma((\eta+1)/2)}{\Gamma(\eta/2)},&
 b_1^2&=\Lambda^2\left[
 \frac\eta2-\frac{\Gamma((\eta+1)/2)^2}{\Gamma(\eta/2)^2}\right],
 \notag\\
 K(t)&\le t^2\inf_{\delta>0}\frac{B_\delta}{\delta^2},&
 B_\delta&=\int e^{\delta E}\dd\mu(E).
 \label{eq:gaussian-bound}
\end{align}
All these exponential moments are finite. For \(\eta=2\), set
\(u=\Lambda\delta\). Completing the square in
\(B_\delta=2\int_0^\infty x e^{-x^2+ux}\dd x\) yields
\[
 B_\delta=1+\frac{\sqrt\pi}{2}u e^{u^2/4}\erfc(-u/2).
\]
For comparison, on the full line a centered Gaussian of variance
\(\sigma^2\) gives the Hermite chain with \(a_n=0\),
\(b_n=\sigma\sqrt n\) \cite{Muck:2022}. Its probabilities
\(e^{-\sigma^2t^2}(\sigma^2t^2)^n/n!\) give \(K(t)=\sigma^2t^2\).

If \(C(\tau)\to\infty\) as the preparation scale \(\tau\downarrow0\),
the probability of finding the prepared state in any bounded energy
interval tends to zero. Indeed, \(\nu([0,E_*])\le e^{TE_*}C(T)<\infty\) at any
fixed \(T>0\), so
\begin{equation}
 \norm{P_H([0,E_*])\Psi_\tau}^2
 \le\frac{\nu([0,E_*])}{C(\tau)}
 \longrightarrow0.
\end{equation}
Any strong limit would therefore have zero projection on every
bounded energy interval and hence be zero. This contradicts
\(\norm{\Psi_\tau}=1\), so the family has no strong limit.

\subsection{The gamma measure and its Laguerre polynomials}\label{app:gamma-calculation}

For the gamma measure
\begin{equation}\label{eq:gamma-measure}
 \dd\mu_\tau(E)=\frac{\tau^\eta}{\Gamma(\eta)}
 E^{\eta-1}e^{-\tau E}\mathbf1_{E>0}\dd E,\qquad \eta,\tau>0,
\end{equation}
put \(x=\tau E\); Laguerre orthogonality \cite{DLMF} gives the
orthonormal polynomials for \eqref{eq:gamma-measure}:
\begin{equation}\label{eq:gamma-polynomials}
 p_n(E)=(-1)^n\sqrt{\frac{n!}{(\eta)_n}}
 L_n^{(\eta-1)}(\tau E),\qquad
 (\eta)_n=\frac{\Gamma(\eta+n)}{\Gamma(\eta)}.
\end{equation}
The sign makes the leading coefficient positive. The Laguerre
three-term relation then gives the recurrence in \cref{eq:gamma-complexity}.
To compute the amplitudes, integrate the generating function
\[
 \sum_{n=0}^\infty L_n^{(\eta-1)}(x)u^n
 =(1-u)^{-\eta}\exp\!\left(-\frac{ux}{1-u}\right)
\]
against \(x^{\eta-1}e^{-\xi x}\dd x\), with \(\Re\xi>0\).
For \(|u/(1-u)|<\Re\xi/2\) the integrand is dominated near
\(u=0\) by a constant times \(x^{\eta-1}e^{-(\Re\xi)x/2}\).
The resulting integral is
\[
 \Gamma(\eta)[\xi+(1-\xi)u]^{-\eta}
 =\Gamma(\eta)\xi^{-\eta}
   \sum_{n=0}^\infty\frac{(\eta)_n}{n!}
      \left(\frac{\xi-1}{\xi}\right)^nu^n.
\]
Reading off the coefficient of \(u^n\) at \(\xi=1+\ii t/\tau\)
gives the spectral amplitudes \cite{Muck:2022,Caputa:Geometry}:
\begin{equation}\label{eq:gamma-amplitudes}
 \psi_n(t)=\sqrt{\frac{(\eta)_n}{n!}}
 \frac{(-\ii t/\tau)^n}{(1+\ii t/\tau)^{n+\eta}},\qquad
 |\psi_n(t)|^2=\frac{(\eta)_n}{n!}(1-q)^\eta q^n,
 \quad q=\frac{t^2}{t^2+\tau^2}.
\end{equation}
Differentiating \(\sum_n(\eta)_nq^n/n!=(1-q)^{-\eta}\) gives
\(K=\eta q/(1-q)=\eta t^2/\tau^2\).

\subsection{The \texorpdfstring{\(\mathfrak{sl}(2,\R)\)}{sl(2,R)} solution and its tilt}
\label{app:sl2-calculation}\label{app:tilt-calculation}

In the positive discrete series with lowest weight \(\eta/2\), the
generators \(\mathsf K_0,\mathsf K_\pm\) act on the Krylov basis as
\[
 \mathsf K_0\ket{K_n}=(n+\eta/2)\ket{K_n},\qquad
 \mathsf K_+\ket{K_n}=\sqrt{(n+1)(n+\eta)}\,\ket{K_{n+1}},
 \qquad \mathsf K_-=\mathsf K_+^\dagger,
\]
and satisfy \([\mathsf K_0,\mathsf K_\pm]=\pm\mathsf K_\pm\),
\([\mathsf K_-,\mathsf K_+]=2\mathsf K_0\). For
\(H=\alpha(\mathsf K_++\mathsf K_-)\), the number
operator is \(N=\mathsf K_0-\eta/2\), and the recurrence is
\cref{eq:sl2-recurrence}. The ansatz
\(\psi_n=A(t)\sqrt{(\eta)_n/n!}\,u(t)^n\) reduces the
Schr\"odinger equation to
\[
 \ii u'=\alpha(1+u^2),\qquad
 \ii A'/A=\alpha\eta u,
 \qquad u(0)=0,\quad A(0)=1.
\]
Solving gives
\[
 u(t)=-\ii\tanh(\alpha t),\qquad
 A(t)=\sech^\eta(\alpha t).
\]
The same negative-binomial sum as in the Laguerre case gives
\(K=\eta|u|^2/(1-|u|^2)=\eta\sinh^2(\alpha t)\)
\cite{Muck:2022,Caputa:Geometry}.

The Fourier identity
\[
 \int_\R e^{-\ii qx}|\Gamma(h+\ii x)|^2\dd x
 =\frac{2\pi\Gamma(2h)}{2^{2h}\cosh^{2h}(q/2)},\qquad h>0,
\]
follows from the beta integral and fixes both the normalization
of \cref{eq:sl2-density} and its return amplitude
\(\sech^\eta(\alpha t)\). Stirling's formula yields
\begin{equation}
 w_{\eta,\alpha}(E)=\frac{|E|^{\eta-1}}{\alpha^\eta\Gamma(\eta)}
 e^{-\pi|E|/(2\alpha)}[1+O(E^{-2})].
\end{equation}
The scalar Laplace transform of the density is
\(\int e^{-zE}w_{\eta,\alpha}(E)\dd E=\sec^\eta(\alpha z)\) on
\(|\Re z|<\pi/(2\alpha)\), with the branch fixed to equal one
at \(z=0\).
Taking the Laplace argument to be twice the real part of the
evolution parameter gives the norm domain of width \(\pi/(2\alpha)\),
\begin{equation}\label{eq:sl2-norm-domain}
 \norm{F(z)}^2=\sec^\eta(2\alpha\Re z),\qquad |\Re z|<\frac{\pi}{4\alpha}.
\end{equation}

\paragraph{Exponential tilt.}
For \(\phi=\alpha\tau\in(0,\pi)\), the normalized tilt is
\begin{equation}\label{eq:tilted-measure}
 \dd\mu_{\alpha,\tau}(E)=
 \sin^\eta(\alpha\tau)e^{[\pi/(2\alpha)-\tau]E}w_{\eta,\alpha}(E)\dd E.
\end{equation}
Normalization follows by evaluating the preceding Laplace transform
at \(\tau-\pi/(2\alpha)\). In the convention of \cite{DLMF},
the polynomials are proportional to
\(P_n^{(\eta/2)}(E/(2\alpha);\pi-\phi)\). Their recurrence gives
\begin{equation}\label{eq:tilted-recurrence}
 a_n=\alpha\cot\phi\,(2n+\eta),\qquad
 b_n=\alpha\csc\phi\sqrt{n(n+\eta-1)}.
\end{equation}
Equivalently, in the same discrete-series representation the
generator is \(H=2c\mathsf K_0+d(\mathsf K_++\mathsf K_-)\), where
\(c=\alpha\cot\phi\), \(d=\alpha\csc\phi\), and
\(d^2-c^2=\alpha^2\). The amplitude equations become
\[
 \ii u'=d(1+u^2)+2cu,\qquad
 \ii A'/A=\eta(c+du).
\]
Their solution is
\[
 u(t)=\frac{-\ii d\sinh(\alpha t)}
              {\alpha\cosh(\alpha t)+\ii c\sinh(\alpha t)},
 \qquad
 A(t)=\left[\cosh(\alpha t)
       +\ii\frac c\alpha\sinh(\alpha t)\right]^{-\eta}.
\]
Substituting \(u(t)\) into \(\eta|u|^2/(1-|u|^2)\) gives the tilted
complexity in \cref{sec:upper}. The return amplitude \(A(t)\)
continues to
\begin{equation}\label{eq:interpolation}
 \int e^{-zE}\dd\mu_{\alpha,\tau}(E)=
 \left[\frac{\sin(\alpha\tau)}{\sin(\alpha(\tau+z))}\right]^\eta,
 \qquad -\tau<\Re z<\pi/\alpha-\tau .
\end{equation}
At fixed \(\tau\) this tends to the gamma transform
\([\tau/(\tau+z)]^\eta\) as \(\alpha\downarrow0\).

\subsection{Krylov evolution on the CFT cylinder}\label{app:cylinder}
For a scalar primary of dimension \(\Delta=\eta/2>0\) in a two-dimensional
CFT on a circle of circumference \(L\), mapping the cylinder
\(w=T+\ii x\) (\(x\sim x+L\)) to the plane via \(z=e^{2\pi w/L}\) gives
the Euclidean two-point function at coincident spatial points \cite{Caputa:Quenches}:
\begin{equation}\label{eq:cylinder-correlator}
 C_L(T)=A\left[\frac{\pi/L}{\sinh(\pi T/L)}\right]^\eta,\qquad T>0.
\end{equation}
With \(\omega=2\pi/L\) and \(E_0=\eta\omega/2\), expanding
\((1-e^{-\omega T})^{-\eta}\) in \eqref{eq:cylinder-correlator} gives
\[
 C_L(T)=A\omega^\eta\sum_{j=0}^{\infty}
 \frac{(\eta)_j}{j!}\,e^{-(E_0+\omega j)T},
\]
so for \(q=e^{-\omega\tau}\) the normalized prepared state has discrete
energies and weights
\begin{equation}\label{eq:cylinder-atoms}
 E_j=E_0+\omega j,\qquad
 w_j=(1-q)^\eta\frac{(\eta)_j}{j!}q^j,\qquad j=0,1,\ldots.
\end{equation}
The Meixner recurrence for the prepared weights
\eqref{eq:cylinder-atoms} is \cite{Muck:2022,DLMF}
\begin{equation}\label{eq:cylinder-recurrence}
 a_n=\frac\pi L\coth(\pi\tau/L)(2n+\eta),\qquad
 b_n=\frac\pi{L\sinh(\pi\tau/L)}\sqrt{n(n+\eta-1)}.
\end{equation}
The discrete-series solution in \cref{app:sl2-calculation}
applies with \(c=A_L=(\pi/L)\coth(\pi\tau/L)\) and
\(d=B_L=(\pi/L)\operatorname{csch}(\pi\tau/L)\).
Now \(A_L^2-B_L^2=\Omega_L^2\), \(\Omega_L=\pi/L\), so
replacing \(\alpha\) in the solution by \(\ii\Omega_L\) gives
\[
 u(t)=\frac{-\ii(B_L/\Omega_L)\sin(\Omega_L t)}
 {\cos(\Omega_L t)+\ii(A_L/\Omega_L)\sin(\Omega_L t)}.
\]
The negative-binomial mean \(\eta|u|^2/(1-|u|^2)\) gives
\cite{Caputa:Modular,Caputa:Quenches}
\begin{equation}\label{eq:cylinder-complexity}
 K_L(t)=\eta\frac{\sin^2(\pi t/L)}{\sinh^2(\pi\tau/L)},\qquad
 K_{L,\diag}=\frac{\eta}{2\sinh^2(\pi\tau/L)}.
\end{equation}
For \(s\ge0\) the generating function gives
\begin{equation}\label{eq:cylinder-packet-transform}
 \mathbb E\exp[-s\tau n_t/t^2]
 =\left[1+\frac{K_L(t)}{\eta}(1-e^{-s\tau/t^2})\right]^{-\eta},
 \qquad t\ne0 .
\end{equation}
At fixed \(\tau\), let \(L,|t|\to\infty\) with \(|t|/L\to a\).
By \eqref{eq:cylinder-limit} the transform tends to
\([1+(s/\tau)(\sin(\pi a)/(\pi a))^2]^{-\eta}\), with the sine
ratio understood as one at \(a=0\). This is the Laplace
transform of the scaled gamma law in \cref{sec:finite-cft}.

At fixed \(\tau\) and \(s\ge0\), the Laplace transform of the
energy measure has the following limit as \(L\to\infty\):
\[
 \int e^{-sE}\dd\mu_{L,\tau}(E)=e^{-sE_0}
 \left(\frac{1-e^{-\tau\omega}}
 {1-e^{-(\tau+s)\omega}}\right)^\eta
 \longrightarrow\left(\frac\tau{\tau+s}\right)^\eta.
\]
The means \(a_0\) tend to \(\eta/\tau\), so the measures are
tight on \([0,\infty)\). Every weak limit has this Laplace
transform, which uniquely identifies the plane gamma limit
(\cref{fig:finite-volume-cft})
\begin{equation}\label{eq:cylinder-measure-limit}
 \sum_{j\ge0}w_j\delta_{E_j}\xrightarrow[L\to\infty]{\rm weak}
 \mu_{\infty,\tau}=\operatorname{Gamma}(\eta,\tau).
\end{equation}
For the local density comparison,
write \(h_E=\tau\omega\), \(x_j=\tau E_j=\eta h_E/2+jh_E\).
If \(x_j\to x>0\), then \(j\to\infty\), and
\[
 \frac{w_j}{h_E}
 =\frac{(1-e^{-h_E})^\eta}{h_E}
   \frac{(\eta)_j}{j!}e^{-jh_E}
 \sim\frac{h_E^{\eta-1}j^{\eta-1}e^{-jh_E}}{\Gamma(\eta)}
 \longrightarrow\frac{x^{\eta-1}e^{-x}}{\Gamma(\eta)}.
\]
\begin{figure}[!htbp]
\centering
\includegraphics[width=0.80\linewidth]{figures/finite-volume-cft.pdf}
\caption{Local excitation of the CFT vacuum on a circle, \(\eta=2\).
(a) As \(L\) increases, \(w_j/(\tau\Delta E)\) approaches the plane density
\(xe^{-x}\), with \(x=\tau E\) and \(\Delta E=2\pi/L\).
(b) \(K_L(t)/\eta\) at the same three circumferences compared with the plane limit (dashed).}
\label{fig:finite-volume-cft}
\end{figure}
\FloatBarrier

\section{Thermal spectra at finite \texorpdfstring{\(N\)}{N} and in black-hole backgrounds}
\label{app:hp-spectrum}

\subsection{Spectral lines at finite \texorpdfstring{$N$}{N}}
\label{app:orbifold-lines}

To evaluate \eqref{eq:orbifold-trace}, set \(b=\beta/R\).
On a cycle of length \(l\), a state
$a=(p,w,\{r_j,\bar r_j\}_{j\ge1})$ has integer momentum and winding
numbers $p,w$ and oscillator levels $u=\sum_j j r_j$,
$v=\sum_j j\bar r_j$. The cyclic projection requires invariance
under translation by $L$. With the vacuum energy of $l$ separate
copies subtracted, the projection condition and energy are
\begin{equation}\label{eq:orb-cycle-energy}
 pw+u-v=0\bmod l,\qquad
 e_{la}=R E_{la}=
 \frac{\Delta p^2+w^2/(4\Delta)+u+v+(l^2-1)/12}{l}.
\end{equation}
Cycles of the same length obey Bose statistics in the ordinary
permutation orbifold. The vacuum-subtracted partition functions thus satisfy
\begin{equation}
 \sum_{N\ge0}z^N\widehat Z_N
 =\prod_{l\ge1}\prod_{a}(1-z^l e^{-b e_{la}})^{-1},
\end{equation}
where all state sums and products impose the cyclic projection.

The vertex $V_+$ raises the momentum by one and preserves winding:
$p'=p+1$, $w'=w$.
The squared oscillator matrix element $B_{a'a}$ is the product
over modes and both chiralities of the factors
\begin{equation}
 B_j(r,r')=\frac{\min(r,r')!}{\max(r,r')!}
 \left(\frac{\Delta}{j}\right)^{|r-r'|}
 \left[L_{\min(r,r')}^{(|r-r'|)}(\Delta/j)\right]^2 .
\end{equation}
Indeed, expanding the normal-ordered factor
$\exp(\sqrt{\Delta/j}\,c^\dagger)\exp(-\sqrt{\Delta/j}\,c)$
between number states of a normalized oscillator $c$ gives the
associated Laguerre polynomial. The cylinder contributes $(Rl)^{-\Delta}$
to the amplitude, and the $l$ insertions along the cycle add coherently
between projected states.

Let \(n_a\) count the length-\(l\) cycles in state \(a\).
The squared matrix element for a transition \(a\to a'\)
contains the occupation factor \(n_a(n_{a'}+1)\).
Its grand canonical mean is \(y_a/[(1-y_a)(1-y_{a'})]\), with
\(y_a=z^l e^{-b e_{la}}\). Multiplying by the partition function
and the midpoint factor \(e^{-b\xi/2}\), where \(\xi=R\omega\),
and extracting the coefficient of \(z^N\) gives the unnormalized sum
\begin{align}\label{eq:orb-transition-sum}
 U_N(\xi)={}&\sum_{l=1}^N l^{2-2\Delta}
 \sum_{\substack{a,a':\,p'=p+1,\,w'=w\\e_{la'}-e_{la}=\xi}}
 B_{a'a}
 \sum_{\substack{m,n\ge0\\l(1+m+n)\le N}}
 \widehat Z_{N-l(1+m+n)}
 \notag\\
 &\hspace{25mm}\times
 e^{-b[(m+1/2)e_{la}+(n+1/2)e_{la'}]} .
\end{align}
Charge reflection makes the two vertex contributions equal at fixed
$\xi$. Interchanging initial and final states then gives
$U_N(-\xi)=U_N(\xi)$. Hence
\begin{equation}\label{eq:orb-line-weights}
 G_{E,N}(\beta/2,0)=\frac{\sum_\xi U_N(\xi)}
 {N R^{2\Delta}\widehat Z_N},\qquad
 \mu_N(\{\xi/R\})=\frac{U_N(\xi)}{\sum_{\xi'}U_N(\xi')}.
\end{equation}

Subtracting the energies in \eqref{eq:orb-cycle-energy} gives
\eqref{eq:orbifold-atoms} with \(k=u'+v'-u-v\).
To see that every \(l,p,k\) occurs, choose $w=0$ or $1$ with
$w=k\bmod 2$ and set
$u-v=-pw$, $u'-v'=-(p+1)w$. Take $u+v=M$ and $u'+v'=M+k$,
with $M=pw\bmod 2$ sufficiently large that all four levels exceed
one. Both states have zero spin. In the initial state put all quanta
of both chiralities in mode one. In the final state put one quantum
in mode $u'$ of the first chirality and one in mode $v'$ of the other.
The two states share no occupied mode, so every oscillator factor
is nonzero. Vacuum cycles of length one fill the remaining
$N-l$ copies.

\paragraph{Exact returns.}
At an exact return write \(z\) for the common phase of all atoms.
For \(N\ge2\), the \(l=1\) frequency in \eqref{eq:orbifold-atoms}
is twice the \(l=2\) frequency at the same \(p,k\). Thus \(z=z^2=1\).
For each \(l\), comparing consecutive values of \(k\) and then
setting \(p=k=0\) gives
\[
 \frac{t}{lL}\in\mathbb Z,\qquad
 \frac{\Delta t}{lL}\in\mathbb Z
 \quad (l=1,\ldots,N).
\]
Sufficiency follows by substitution in \eqref{eq:orbifold-atoms}.
For \(\Delta=a/q\) in lowest terms, \(t\) must therefore be a
multiple of \(q\,lL\) for every \(l\). For \(N=1\), varying \(k,p\)
independently imposes only \(t/L,2\Delta t/L\in\mathbb Z\).
Taking the least positive solutions proves \eqref{eq:orbifold-first-return}.
For irrational \(\Delta\) the fractional parts of \(2p\Delta\)
are dense in \([0,1]\), so even the \(l=1\) lines cannot rephase.

\subsection{The two image sums from the symmetric orbifold}
\label{app:orbifold-covers}

For the covering sum in \cref{sec:hp-btz} \cite{Belin:Orbifold},
fix \(\Delta>0\) and \(\beta\ne L\). Use \(a=\min(L,\beta)\) as the unit of
length and rotate it onto the real axis. The base lattice is then
\(\Lambda_0=\mathbb Z+iB\mathbb Z\), \(B=\max(L,\beta)/a>1\), and
\[
 G_{E,N}(s,x)=a^{-2\Delta}f_N(u),\qquad
 u=\begin{cases}(x+is)/L,&L<\beta,\\
                 (s-ix)/\beta,&\beta<L.
   \end{cases}
\]
The estimates below are locally uniform in real Euclidean coordinates
away from coincidence modulo the periods.

Each connected degree-\(n\) cover corresponds to a sublattice
\(\Lambda=\langle d,r+imB\rangle\), \(dm=n\), \(0\le r<d\), with
\(d,m\) positive integers. Denote the seed partition function and
normalized pair correlator on this cover by \(Z_\Lambda,g_\Lambda\).
With the Casimir energy included in the orbifold partition function
\(Z_N=e^{\beta N/(12R)}\widehat Z_N\), the generating functions are
\begin{align}
 P(q)&=\sum_{N\ge0}q^N Z_N
 =\exp\!\left(\sum_\Lambda q^n Z_\Lambda/n\right),\nonumber\\
 \sum_{N\ge1}q^N N Z_N f_N(u)&=P(q)M(q,u),\qquad
 M(q,u)=\sum_\Lambda q^n Z_\Lambda
       \sum_{v\in\Lambda_0/\Lambda}g_\Lambda(u+v).
 \label{eq:orb-cover-generators}
\end{align}
Indeed, a transitive pair of commuting permutations acts by translations
on the \(n\) cosets and has \(n\) automorphisms. Summing over unordered
collections of components gives the exponential, with \(Z_0=1\).
Integration over the independent boson zero modes forces the two
vertices onto the same component. The \(n\) choices for the first
lift cancel the factor \(1/n\); the relative position of the second
lift gives the sum over cosets. The factor \(N\) on the left cancels
the normalization of the two insertions.

\paragraph{Bounds on a single cover.}
Choose a shortest lattice vector \(e\), of length \(\ell\), and
complete it to a reduced oriented basis \(e,e\tau\). Then
\(|\Re\tau|\le1/2\), \(Y=\Im\tau=nB/\ell^2\ge\sqrt3/2\), and
\(g_\Lambda(v)=\ell^{-2\Delta}g_\tau(v/e)\).
Dropping the spin phases in the trace gives
\[
 |Z_\Lambda|\le C e^{\pi Y/6},\qquad
 Z_{iY}=e^{\pi Y/6}\big(1+O(e^{-2\pi Y\delta})\big),
 \qquad \delta=\min\{\Delta,1/(4\Delta)\}.
\]
Here the vacuum is unique, \(\delta\) is the seed gap, and the
vacuum-subtracted trace is finite at \(Y=\sqrt3/2\).

Write \(z=\xi+\tau\eta=x'+iy\). For a \(2\pi\)-periodic field
\(\vartheta\) with action \((8\pi\Delta)^{-1}\int|\nabla\vartheta|^2
\dd^2z\), the probe is the plane-normalized sum of the two unit
momentum vertices divided by \(\sqrt2\). Its pair correlator is
\begin{align*}
 g_\tau(z)&=\left(\left|\frac{\theta_1(z|\tau)}{\theta_1'(0|\tau)}\right|
             e^{-\pi y^2/Y}\right)^{-2\Delta}W_\tau(\xi,\eta),\\
 W_\tau&=\frac{\sum_{p,k\in\mathbb Z}
       e^{-\pi|k-p\tau|^2/(2\Delta Y)}\cos[2\pi(p\xi+k\eta)]}
      {\sum_{p,k\in\mathbb Z}e^{-\pi|k-p\tau|^2/(2\Delta Y)}} .
\end{align*}
The ratio \(W_\tau\) averages the phases of the oppositely charged
vertices over harmonic fields
\(2\pi(p\xi+k\eta)\), so \(|W_\tau|\le1\). The periodic fluctuation
has covariance \(-2\Delta\log|\theta_1(z|\tau)|+2\pi\Delta y^2/Y\)
up to a constant: its negative Laplacian is
\(4\pi\Delta(\delta_0-1/Y)\). The short-distance normalization fixes
the factor of \(\theta_1'(0|\tau)\), with theta periods \(1,\tau\).

Choose a representative with \(|x'|\le1/2,\ |y|\le Y/2\).
The Jacobi product gives
\(\theta_1(z|\tau)/\theta_1'(0|\tau)=(\sin\pi z)/\pi\) times a
product bounded above and away from zero in modulus, equal to
\(1+O(e^{-\pi Y})\) as \(Y\to\infty\). Indeed, the numerator factors
are \(1-e^{2\pi i(j\tau\pm z)}\), \(j\ge1\), with deviations from
one bounded by \(e^{-2\pi(j-1/2)Y}\); the denominator uses \(z=0\).
For \(|y|\ge1\), the exponential growth of the sine and
\(y^2/Y\le|y|/2\) give \(|g_\tau(z)|\le C e^{-\pi\Delta|y|}\).
For \(|y|\le1\), the simple zero of \(\sin\pi z\) at the origin gives
\(|g_\tau(z)|\le C |z|^{-2\Delta}\). Rescaling, every lift satisfies
\[
 |g_\Lambda(u+v)|\le C\,\operatorname{dist}(u+v,\Lambda)^{-2\Delta}
 \le C\,\operatorname{dist}(u,\Lambda_0)^{-2\Delta}.
\]

\paragraph{Extraction of the pole.}
The dominant covers preserve the short cycle of the original torus.
Indeed, with \(A=\pi B/6\), \(\zeta=q e^A\) and \(Y=nB/\ell^2\),
\[
 e^{-An}|Z_\Lambda|\le C e^{-An+\pi Y/6}
 =C\exp[-An(1-\ell^{-2})] .
\]
For \(d\ge2\) a horizontal period has length at least two, while
any other period has vertical component of magnitude at least \(B\).
Thus \(\ell\ge\min(2,B)>1\). The exponential suppression outweighs
the at most \(n^2\) covers and \(n\) lifts per cover, so these terms in
\(\log P\) and \(M\) are analytic in \(|\zeta|<1+\epsilon\).

The remaining cover at each degree has \(d=1\) and \(\tau=inB=iY\).
For \(|y|\le Y/4\), Poisson summation in \(k\) gives
\[
 W_{iY}=
 \frac{\sum_p e^{-\pi Yp^2/(2\Delta)}\cos(2\pi p x')}
      {\sum_p e^{-\pi Yp^2/(2\Delta)}}
 \frac{\sum_j e^{-2\pi\Delta Y(j-y/Y)^2}}
      {\sum_j e^{-2\pi\Delta Yj^2}}
 =e^{-2\pi\Delta y^2/Y}\big(1+O(e^{-cY})\big)
\]
with \(c>0\), since \(j^2-2jy/Y\ge j^2-|j|/2\). This Gaussian
cancels the fluctuation factor \(e^{2\pi\Delta y^2/Y}\), leaving
\(|\pi/\sin\pi z|^{2\Delta}\) up to exponentially small relative
error. Choose the lifts \(z=u+ijB\) in \(-Y/2\le y<Y/2\).
Those outside the central region and the omitted cylinder images
are exponentially small in total by the decay estimates. Hence
\[
 e^{-An} Z_{inB}\sum_{j\bmod n}g_{inB}(u+ijB)
 =S(u)+O(e^{-c'n}),\qquad
 S(u)=\sum_{j\in\mathbb Z}\left|\frac{\pi}{\sin\pi(u+ijB)}\right|^{2\Delta}.
\]
Together with the partition function estimate this gives
\[
 P(e^{-A}\zeta)=\frac{H(\zeta)}{1-\zeta},\qquad
 M(e^{-A}\zeta,u)=S(u)\frac{\zeta}{1-\zeta}+D(\zeta,u),
\]
where \(H,D\) are analytic for \(|\zeta|<1+\epsilon\) after reducing
\(\epsilon>0\) if necessary. In particular \(H(1)\ne0\), since
\(H\) is the exponential of the regular part of \(\log P\).
The simple pole of \(P\) and double pole of \(PM\) give, by
\eqref{eq:orb-cover-generators},
\[
 \begin{aligned}
 e^{-AN}Z_N&=H(1)+O(e^{-c''N}),\\
 e^{-AN}N Z_N f_N(u)&=N H(1)S(u)+H(1)D(1,u)-H'(1)S(u)
                     +O(e^{-c''N}).
 \end{aligned}
\]
Here \([\zeta^N]\zeta/(1-\zeta)^2=N\); after subtraction of the polar parts,
Cauchy's estimate gives the exponentially small remainders. Dividing
the second line by \(N\) times the first yields
\begin{equation}\label{eq:orb-cover-expansion}
 a^{2\Delta}G_{E,N}(s,x)=S(u)
 +\frac{D(1,u)-S(u)H'(1)/H(1)}{N}+O(e^{-c''N}),\qquad c''>0 .
\end{equation}
Restoring the two choices of \(u\) gives \eqref{eq:orbifold-images}.
The exponential suppression for \(d\ge2\) uses \(\min(2,B)>1\)
and degenerates as \(B\downarrow1\).

\subsection{Order of the large-\texorpdfstring{\(N\)}{N} and late-time limits}
\label{app:thermal-limits}

\paragraph{Large \(N\) on a fixed time interval.}
To prove \eqref{eq:orbifold-K}, set \(x=0\), suppress the spatial
argument, and define the Laplace transform
\[
 F_N(z)=\frac{G_{E,N}(\beta/2+z)}{G_{E,N}(\beta/2)}
       =\int e^{-z\omega}\,\dd\mu_N(\omega).
\]
Suppose $F_N$ converges pointwise on a real neighborhood of zero to the
Laplace transform $F$ of a probability measure $\mu$ with infinite support.
Choose $a>0$ with $[-a,a]$ in this neighborhood. Then
\[
 \sup_N\int e^{a|\omega|}\,\dd\mu_N
 \le \sup_N[F_N(a)+F_N(-a)]=B<\infty .
\]
The same bound holds for $\mu$. On $|\Re z|<a$ the transforms
are holomorphic and uniformly bounded. Vitali's theorem and Cauchy's
formula give locally uniform convergence of the transforms and all
their derivatives. On the imaginary axis, convergence of the
characteristic functions gives weak convergence \(\mu_N\Rightarrow\mu\).

For polynomials of degree less than a fixed $m$, the Gram matrix
and the overlaps with the time-evolved seed are
\[
 (\Gamma_N)_{jk}=(-1)^{j+k}F_N^{(j+k)}(0),\qquad
 v_{j,N}(t)=(-1)^j F_N^{(j)}(\ii t),\qquad 0\le j,k<m .
\]
The limiting Gram matrix is positive definite because no nonzero
polynomial vanishes on the infinite support of \(\mu\). Hence
\(\Gamma_N^{-1}\to\Gamma^{-1}\), and \eqref{eq:best-approximation} gives
\[
 Q_{m,N}(t)=1-v_N(t)^\dagger\Gamma_N^{-1}v_N(t)
 \longrightarrow Q_m(t)\qquad\text{uniformly on }|t|\le T .
\]
At fixed \(T<\infty\), \eqref{eq:conformal-bound} on \(|\Re z|<a/2\)
bounds both tails by \(Bq^m\), where \(q=\tanh^2(\pi T/(2a))<1\). Thus
\[
 \sup_{|t|\le T}|K_N(t)-K(t)|
 \le\sum_{m=1}^M\sup_{|t|\le T}|Q_{m,N}(t)-Q_m(t)|
      +\frac{2Bq^{M+1}}{1-q} .
\]
Taking \(N\to\infty\) and then \(M\to\infty\) proves uniform
convergence on \([-T,T]\). For the orbifold at fixed \(L,\beta\)
with \(\beta\ne L\), the expansion \eqref{eq:orb-cover-expansion}
gives the required convergence near the midpoint. Both limiting
measures have infinite support, as shown in \cref{app:hp-images}.

\paragraph{Late times at fixed \(N\).}
At fixed \(N\) we can approximate the evolving state uniformly in time
by retaining finitely many frequencies. Let \(F\) be such a set,
with weights \(w_\omega\) and normalized eigenvectors \(u_\omega\).
The omitted part has squared norm \(\mu_N(\R\setminus F)\) at all times.
Projecting the retained terms separately gives
\[
 \sup_t\sqrt{Q_{m,N}(t)}\le\sqrt{\mu_N(\R\setminus F)}
 +\sum_{\omega\in F}\sqrt{w_\omega}\,\|(\Id-P_m)u_\omega\| .
\]
First choose \(F\) to make the omitted mass small. With \(F\) fixed,
the sum tends to zero by polynomial completeness (\cref{lem:complete}).
This proves the first part of \eqref{eq:finite-rank-prefactor}:
\(\epsilon_m=\sup_t Q_{m,N}(t)\to0\).

To sum over the infinite chain we also need decay in \(j\). For
\(j\ge m\), bound \(Q_{j,N}\) by the geometric mean of \(\epsilon_m\)
and \eqref{eq:thermal-edge-tail}. With \(y=e^{-2\pi|t|/\beta}\) this gives
\[
 yK_N(t)\le y(m-1)+y\sqrt{2^pB_p\epsilon_m}
 \sum_{j=m}^\infty(1-y)^j
 \le y(m-1)+\sqrt{2^pB_p\epsilon_m}.
\]
The two limits, first \(|t|\to\infty\) and then \(m\to\infty\), give zero.

In finite volume, $Z_\beta<\infty$ implies that $e^{-\beta H_{\rm phys}}$
is compact and injective. Its eigenvectors form an energy eigenbasis,
so the thermal measure is concentrated on a countable set of energy
differences. For a local scalar primary of dimension $\Delta>0$,
the identity term in the short-distance OPE gives
$G_E(s)=O(s^{-2\Delta})$ as $s\downarrow0$
\cite{Iliesiu:Thermal}. On a homogeneous sphere this bound also
holds after projection onto a fixed real harmonic \(Y\). For
\(0<s<\beta\) the spatial two-point function is a positive kernel with
constant diagonal \(G_E(s)\). Thus for the smeared operator
\(\mathcal O_Y=\int Y(\Omega)\mathcal O(\Omega)\,\dd\Omega\),
\[
 |\langle \mathcal O_Y(s)\mathcal O_Y(0)\rangle_\beta|
 \le G_E(s)\left(\int |Y(\Omega)|\,\dd\Omega\right)^2 .
\]
Subtracting the thermal mean gives the same bound for the connected correlator.

\subsubsection{A logarithmic bound for the compact boson}\label{app:orb-log}

Constants in the proof of \eqref{eq:orb-log-bound} may depend on
\(N,\Delta,L,\beta\). For rational \(\Delta\), use periodicity
and \eqref{eq:thermal-power-edge} on one period. For irrational
\(\Delta\), put \(M=M_N\), \(T_0=LM\) and \(z=e^{-2\pi\ii\Delta}\).
Group the transitions in \eqref{eq:orbifold-atoms} by their phase:
\[
 e^{-\ii T_0\omega}=z^h,\qquad h=(2p+1)M/l\in\mathbb Z .
\]
Let \(\pi_h\) be the total normalized weight of the transitions with
this integer \(h\). The momentum energy in \eqref{eq:orb-cycle-energy}
gives
\[
 e_{la}+e_{la'}\ge\frac{\Delta(2p+1)^2}{2l}
 \ge\frac{\Delta h^2}{2M^2},
 \qquad
 \sum_h\pi_h\exp\!\left(\frac{b\Delta h^2}{8M^2}\right)<\infty .
\]
Indeed, extracting the Gaussian from half the Boltzmann factor
in \eqref{eq:orb-transition-sum} leaves a sum bounded by the
unnormalized midpoint correlator at \(b/2\), up to a fixed factor.
The spectator energies are nonnegative and the latter sum is finite
by \eqref{eq:orb-line-weights}.

\paragraph{Interpolation in the return phase.}
By time reversal take \(t=mT_0+s\) with \(m\ge0\) integral and
\(0\le s<T_0\). For an integer \(H\ge1\), set \(D=2H+1\) and
interpolate \(X^m\) on the full set of \(D\) nodes:
\[
 I(X)=\sum_{j=0}^{D-1}a_jX^j,\qquad
 I(z^h)=z^{hm}\quad(-H\le h\le H).
\]
The coefficients \(a_j\) multiply Krylov tails at the earlier times
\(s+jT_0\), whereas the discarded charges probe the values \(I(z^h)\).
For the latter we need a bound independent of \(m\). This is why we
interpolate on consecutive powers of \(z\), even those carrying no
spectral weight. For the coefficients we use Newton interpolation,
which here gives a bound independent of the node separation:
\begin{equation}\label{eq:orb-newton}
 A:=\sum_{j<D}|a_j|\le\sum_{j<D}2^j\binom mj
 \le \exp[CH\log(2+m)] .
\end{equation}
The divided difference of order \(j\le m\) of \(X^m\) is the sum
of all monomials of degree \(m-j\) in the \(j+1\) nodes, as follows
by taking the divided difference of \((1-uX)^{-1}\) and extracting
the coefficient of \(u^m\). Each of the \(\binom mj\) monomials has
modulus one. The Newton basis polynomial has coefficient norm at
most \(2^j\), and differences of order \(j>m\) vanish.

For the discarded charges, set \(g_n=I(z^{\pm(n-H)})\), \(n\ge0\).
Summing each monomial as a geometric series gives
\[
 \sum_{n\ge0}g_n u^n=\sum_{j<D}\frac{a_j z^{\mp Hj}}{1-z^{\pm j}u}
 =\frac{B(u)}{\prod_{j<D}(1-z^{\pm j}u)},\qquad \deg B<D .
\]
Thus \(B\) is determined by the first \(D\) values of \(g_n\), all of
modulus one by interpolation. Multiplying the series by the denominator
gives \(\sum_j|B_j|\le D2^D\), independently of \(m\). The reciprocal
denominator has coefficients bounded in modulus by those of \((1-u)^{-D}\).
Taking \(n=|h|+H\) thus gives
\[
 |I(z^h)|\le D2^D\binom{|h|+H+D-1}{D-1}\le e^{C|h|}
 \qquad (|h|>H).
\]
This is where interpolating on consecutive powers of \(z\) matters:
the large coefficient norm in \eqref{eq:orb-newton} never multiplies
the Gaussian tail.

\paragraph{From phases to the Krylov tail.}
Write \(\Phi(t)(\omega)=e^{-\ii t\omega}\) and
\(\widetilde\Phi=\sum_{j<D}a_j\Phi(s+jT_0)\). On the sector with
return phase \(z^h\), the two amplitudes are simply
\[
 \Phi(t)(\omega)=e^{-\ii s\omega}z^{hm},\qquad
 \widetilde\Phi(\omega)=e^{-\ii s\omega}I(z^h) .
\]
They agree for \(|h|\le H\). The remaining charges give
\[
 \int |\Phi(t)-\widetilde\Phi|^2\dd\mu_N
 =\sum_{|h|>H}\pi_h|z^{hm}-I(z^h)|^2
 \le\sum_{|h|>H}\pi_h(1+e^{C|h|})^2\le Ce^{-cH^2}.
\]
Projecting onto the tail beyond the first \(J\) sites gives
\[
 \sqrt{Q_{J,N}(t)}\le \sqrt{C}\,e^{-cH^2/2}
 +A\max_{0\le j<D}\sqrt{Q_{J,N}(s+jT_0)} .
\]
Since \(s+jT_0<DT_0\), \eqref{eq:thermal-edge-tail} gives, after
adjusting the constants,
\begin{equation}\label{eq:orb-log-tail}
 \sqrt{Q_{J,N}(t)}
 \le Ce^{-cH^2}+CA\exp[-J e^{-2\pi DT_0/\beta}] .
\end{equation}
Increasing \(H\) reduces the discarded spectral weight but lengthens
the time window \(DT_0\). Take \(H=\lceil B\sqrt{\log J}\rceil\), with
\(B\) just large enough for the first term to be \(O(J^{-2})\).
The second term remains small if \(\log A\) grows more slowly than
\(Je^{-2\pi DT_0/\beta}\). Indeed, given \(\varepsilon>0\), for
\(J\ge [\log(2+m)]^{1+\varepsilon}\) we have
\[
 \log A\le C\sqrt{\log J}\,J^{1/(1+\varepsilon)},\qquad
 J e^{-2\pi DT_0/\beta}=J^{1-o(1)} .
\]
Since \(1/(1+\varepsilon)<1\), the second term in
\eqref{eq:orb-log-tail} then decays faster than any inverse power
of \(J\). Above this cutoff, \(Q_{J,N}(t)=O(J^{-4})\) uniformly in
\(m\) for sufficiently large \(J\). Below it we use \(Q_{J,N}\le1\).
Summing gives \eqref{eq:orb-log-bound}.

\paragraph{Bounded motion and exceptional dimensions.}
Under \eqref{eq:orb-diophantine}, distinct nodes are separated by at
least \(cH^{-\nu}\). Lagrange interpolation now gives
\[
 A\le\sum_{h=-H}^H\prod_{\substack{|k|\le H\\k\ne h}}
 \frac{2}{|z^h-z^k|}\le D(CH^\nu)^{D-1}
\]
independently of \(m\). In \eqref{eq:orb-log-tail} we can take
\(H=\lfloor\delta\log J\rfloor\) with \(0<4\pi\delta T_0/\beta<1\).
The second term then decays faster than the first, since
\(\log A=O(H\log H)\) while \(J e^{-2\pi DT_0/\beta}\) grows as a
positive power of \(J\). The resulting tail is summable uniformly
in \(t\) against every power of \(J\). Each site amplitude is an
absolutely convergent sum of exponentials
(\(\int|p_n|\,\dd\mu_N\le1\)), so the moments are uniform limits
of almost periodic functions.

For contrast, choose an irrational \(\Delta>0\) with
\(0<|q\Delta-a|<\exp[-\exp(q^3)]\) for infinitely many positive
integers \(q,a\). Such numbers exist by choosing arbitrarily large
partial quotients in the continued fraction. Put \(\xi=R\omega\),
\(x_j=\Delta+2j\), \(y_q=\Delta+2(q\Delta-a)\) and
\(w(x)=\mu_N(\{x/R\})\). The \(l=1\) terms alone give
\[
 w(x_0)>0,\qquad w(x_j)\ge c j^{-2}e^{-bj}\quad(j\ge1),\qquad
 w(y_q)\ge c a^{-2} e^{-b[\Delta(q^2+q+1/2)+a]}\ge e^{-Cq^2}.
\]
Indeed, for \(x_j\) start from the vacuum and excite mode \(j\)
once in each chirality. For \(y_q\) start at charge \(q\) with mode
\(a\) occupied once in each chirality and end in the oscillator
vacuum at charge \(q+1\). The two squared oscillator factors are
\((\Delta/j)^2\) and \((\Delta/a)^2\), respectively.

Set \(J=\lfloor\exp(q^3/2)\rfloor\) and let \(P\) be a polynomial of
degree \(<J\) satisfying
\[
 \int |P(R\omega)|^2\,\dd\mu_N(\omega)\le1 .
\]
Each atom contributes at most one to the integral, so
\(|P(x_j)|\le w(x_j)^{-1/2}\le e^{CJ}\) for \(0\le j<J\).
Interpolating at these \(J\) points gives
\[
 \sup_{|\xi-x_0|\le1}|P'(\xi)|\le e^{C'J\log J},\qquad
 |P(y_q)-P(x_0)|=o(1).
\]
In fact each differentiated Lagrange numerator is bounded by
\(J(2J)^{J-2}\) there and each denominator has modulus at least one.
Let \(P_t(R\omega)\) be the orthogonal projection of \(e^{-\ii t\omega}\)
onto polynomials of degree \(<J\). The estimate applies since
\[
 \int |P_t(R\omega)|^2\,\dd\mu_N(\omega)=1-Q_{J,N}(t)\le1 .
\]
Whenever
\(|1-e^{-\ii t(y_q-x_0)/R}|\ge1\), the approximation
error at one of the two points is at least \(1/3\) for all large \(q\).
These times occupy a fixed positive fraction of each beat period.
Thus, taking \(T\to\infty\) at fixed \(q\) first,
\[
 \liminf_{T\to\infty}\frac1T\int_0^T K_N(t)\,\dd t
 \ge c J\min\{w(x_0),w(y_q)\}\ge c J e^{-Cq^2}.
\]
The right-hand side diverges along the chosen sequence.

\subsection{Normal modes and the BTZ image sum}\label{app:hp-images}

\paragraph{Thermal AdS.}
At coincident spatial points and Euclidean time separation \(s>0\)
on the boundary circle, the vacuum cylinder correlator has the
following expansion, up to an overall factor \(R^{-2\Delta}\):
\[
 [2\sinh(s/(2R))]^{-2\Delta}
 =\sum_{j\ge0}\frac{(2\Delta)_j}{j!}\,
                    e^{-(\Delta+j)s/R}.
\]
At the thermal midpoint, pair the images \(k\) and \(-k-1\),
\(k\ge0\). With \(\Omega_j=(\Delta+j)/R\), their sum over \(k\) is
\[
 \sum_{k\ge0}e^{-(k+1/2)\beta\Omega_j}
       (e^{-\ii\Omega_jt}+e^{\ii\Omega_jt})
 =\frac{e^{-\ii\Omega_jt}+e^{\ii\Omega_jt}}{2\sinh(\beta\Omega_j/2)} .
\]
Normalizing at \(t=0\) gives the weights in \eqref{eq:hp-thermal-towers}
with \(\Omega_j\) and \(c_j\) as in \eqref{eq:hp-circle-lines}.

At fixed \(b=\beta/R>2\pi\), the normalized weights are independent
of \(R\), while all frequencies scale as \(R^{-1}\). Thus
\[
 K_{\rm A}(t;R,bR)=K_{\rm A}(t/R;1,b)\xrightarrow[R\to\infty]{}0
 \qquad(t\text{ fixed}).
\]
This limit stays in the low-temperature phase, unlike the
fixed-\(\beta\) limit in \eqref{eq:hp-btz-line-limit}.

In global thermal AdS\(_5\) of unit radius, let \(0<\rho<\pi/2\)
be the global radial angle. At fixed \(\ell\) the regular normal modes are
\[
 R_j(\rho)\propto (\sin\rho)^\ell(\cos\rho)^\Delta\,
 P_j^{(\ell+1,\Delta-2)}(\cos 2\rho),
 \qquad \Omega_j=\Delta+\ell+2j.
\]
To obtain the residues, we square the boundary coefficient
\(P_j^{(\ell+1,\Delta-2)}(-1)\) and divide by the Klein--Gordon norm
\(2\Omega_j\int_0^{\pi/2}|R_j(\rho)|^2\tan^3\rho\,d\rho\).
Jacobi orthogonality then gives, up to a common factor,
\begin{equation}\label{eq:hp-ads5-lines}
 c_{j\ell}=
 \frac{\Gamma(j+\Delta-1)\Gamma(j+\Delta+\ell)}
      {\Gamma(j+1)\Gamma(j+\ell+2)},\qquad
 w_\ell(\pm\Omega_j)\ \propto\
 \frac{c_{j\ell}}{2\sinh(\beta\Omega_j/2)} .
\end{equation}
The two gamma ratios each grow as \(j^{\Delta-2}\) at fixed \(\ell\).

\paragraph{Thermal AdS round trips and compact BTZ vs.\ the covering line.}
In thermal AdS on the circle (\(\Omega_j=(\Delta+j)/R\)), splitting
\(\ket{K_0}=\Psi_++\Psi_-\) into its positive- and negative-frequency
towers gives \(\ket{\Phi(kL)}=e^{-2\pi\ii k\Delta}\Psi_++e^{2\pi\ii k\Delta}\Psi_-\)
at integer multiples of \(L=2\pi R\). Only \(\Psi_+-\Psi_-\) has support away
from site zero, yielding the round-trip complexity
\begin{equation}\label{eq:hp-thermal-roundtrip}
 K_{\rm A}(kL)=\sin^2(2\pi k\Delta)
 \sum_{n\ge1} n\,|\langle K_n|\Psi_+-\Psi_-\rangle|^2.
\end{equation}

Above the transition, for each chiral factor in \eqref{eq:hp-btz-images}, the substitution
\(v=e^{2y}\) reduces the Fourier transform to a beta integral:
\[
 \int_{\mathbb R}\frac{e^{iky}}{(2\cosh y)^{2h}}\,dy
 =\frac{\Gamma(h+ik/2)\Gamma(h-ik/2)}{2\Gamma(2h)},
 \qquad h>0 .
\]
Taking \(h=\Delta/2\) and \(k=\beta(\omega\pm u)/(2\pi)\) gives the joint
frequency-momentum kernel
\begin{equation}\label{eq:hp-btz-kernel}
 F_\omega(u)=G(\omega+u)G(\omega-u),\qquad
 G(x)=\left|\Gamma\!\left(\frac{\Delta}{2}+\frac{\ii\beta x}{4\pi}\right)\right|^2.
\end{equation}
In the momentum integral, Poisson summation
\(\sum_j e^{2\pi\ii jRu}=R^{-1}\sum_\ell\delta(u-\ell/R)\) gives the
circle and covering-line frequency measures \cite{KeskiVakkuri1999,Avdoshkin:QFT}
\begin{equation}\label{eq:hp-btz-measure}
 \begin{gathered}
 S_R(\omega)=\frac1R\sum_{\ell\in\mathbb Z} F_\omega(\ell/R),
 \qquad S_\infty(\omega)=\int_\R F_\omega(u)\,\dd u,\\
 \dd\mu_{{\rm BTZ},R}=\frac{S_R(\omega)\,\dd\omega}{\int_\R S_R\,\dd\omega},
 \qquad \dd\mu_{\rm line}=\frac{S_\infty(\omega)\,\dd\omega}{\int_\R S_\infty\,\dd\omega}.
 \end{gathered}
\end{equation}
On each momentum cell \(|u-\ell/R|\le 1/(2R)\), \(|\log[F_\omega(u)/F_\omega(\ell/R)]|\le\kappa_G/(2R)\),
bounding \(\dd\mu_{{\rm BTZ},R}/\dd\mu_{\rm line}\) uniformly between
\(e^{-\kappa_G/R}\) and \(e^{\kappa_G/R}\), where the Lipschitz constant is
\[
 \kappa_G=2\sup_x|(\log G)'(x)|
 =\frac{\beta}{\pi}\sup_{y\in\mathbb R}
      |\operatorname{Im}\psi(h+iy)|<\infty .
\]
The digamma function is continuous along the line \(h+iy\), and
its imaginary part tends to \(\pm\pi/2\) as \(y\to\pm\infty\).
For \(\Delta\ge1\), the digamma series gives the explicit estimate
\[
 |\operatorname{Im}\psi(h+iy)|
 \le \sum_{n\ge0}\frac{|y|}{(n+1/2)^2+y^2}
 =\frac{\pi}{2}\tanh(\pi|y|),\qquad \kappa_G\le\frac{\beta}{2}.
\]

\paragraph{Finite-size corrections.}
We now use dimensionless time \(y=\alpha t\) and frequency
\(k=\omega/\alpha\), with \(\alpha=\pi/\beta\). A spatial image
at \(a=\alpha |x|\) is a positively weighted superposition of
translates of the line correlator \(h(y)=\operatorname{sech}^{2\Delta}y\).
To see this, combine the two denominators of \(g_\beta(t,x)\)
using a beta-distributed variable \(U\sim{\rm Beta}(\Delta,\Delta)\):
\[
 g_a(y):=[\cosh(y+a)\cosh(y-a)]^{-\Delta}
   =\mathbb E[D^{-2\Delta}h(y+b)] .
\]
Here \(\tanh b=(2U-1)\tanh a\) and \(D\cosh b=\cosh a\), since
\(U\cosh(y+a)+(1-U)\cosh(y-a)=D\cosh(y+b)\).
By symmetry under \(U\mapsto1-U\), the ratio of the Fourier
transform of \(g_a\) to that of \(h\) is
\(H_a(k)=\mathbb E[D^{-2\Delta}\cos(kb)]\).
With \(a_j=j\alpha L\) and \(q_j=h(a_j)\), the ratio of the
\emph{normalized} spectral densities on the circle and the line is
\[
 r(\alpha k)=\frac{1+2\sum_{j\ge1}H_{a_j}(k)}{Z},\qquad
 Z=1+2\sum_{j\ge1}q_j .
\]
The cosine representation gives \(|H_a(k)|\le H_a(0)\) for all \(k\).
To bound \(H_a(0)=\int g_a(y)\,dy/\int h(y)\,dy\), use
\(g_a(y)\le 4^\Delta e^{-2\Delta\max(a,|y|)}\) and
\(\int h=B(1/2,\Delta)\). This yields
\begin{equation}\label{eq:hp-image-mass}
 H_a(0)\le\frac{4^\Delta(2a+1/\Delta)e^{-2\Delta a}}{B(1/2,\Delta)},
 \qquad
 \sup_\omega|r(\omega)-1|\le\frac{2}{Z}\sum_{j\ge1}(H_{a_j}(0)+q_j).
\end{equation}
The winding sums converge absolutely. Write \(u_j=\tanh a_j\).
Differentiating the normalized image sum twice at zero gives
\[
 d_0=1-\lim_{t\to0}\frac{K_{{\rm BTZ},R}(t)}{K_{\rm line}(t)}
     =\frac{2}{Z}\sum_{j\ge1}q_j u_j^2
     \sim 2^{2\Delta+1}e^{-2\Delta\alpha L}.
\]

\paragraph{Sign of the correction at all times.}
Let \(\langle\cdot\rangle_0\) denote integration against the line
measure \(w_{\eta,1}(k)\,\dd k\), where \(\eta=2\Delta\), and put
\(b(k)=r(\alpha k)-1\). Write \(P_m^0\) for projection onto the
polynomials of degree \(<m\) in this measure. The residual
\(f_m=(\Id-P_m^0)e^{-\ii ky}\) satisfies
\(\int_\R |f_m(k)|^2w_{\eta,1}(k)\,\dd k=Q_m^0\).
Using the line minimizers as trial polynomials for BTZ in
\eqref{eq:best-approximation} gives
\begin{equation}\label{eq:btz-trial}
 K_{\rm line}-K_{{\rm BTZ},R}=\mathcal D+\mathcal R,\qquad
 \mathcal D=-\sum_{m\ge1}\langle b|f_m|^2\rangle_0,\qquad
 \mathcal R\ge0 .
\end{equation}
Reoptimizing the trial polynomials in the circle measure can only
reduce their error, hence \(\mathcal R\ge0\). The sign of \(\mathcal D\)
is less apparent, since \(b\) changes sign. We sum the tails before
integrating against \(b\). The identity
\[
 \frac{e^{\ii n\theta}-1}{e^{\ii\theta}-1}
 =\sum_{m=1}^ne^{\ii(m-1)\theta}
\]
places the \(m\)th tail in the \((m-1)\)st Fourier mode of a single
difference quotient. For the line polynomials \(p_n\) and amplitudes
\(\psi_n\), the generating function follows from \cref{app:sl2-calculation}:
\[
 F_\theta(k)=\sum_{n\ge0}\psi_n p_n(k)e^{\ii n\theta}
 =\frac{\sech^\eta y}{(1-z^2)^{\eta/2}}\,
 e^{-\ii k\operatorname{artanh}z},\qquad z=e^{\ii\theta}\tanh y .
\]
Indeed, at \(\theta=0\) this is \(F_0=e^{-\ii ky}\). After division by
\(\sech^\eta y\) both sides are analytic in \(z\) in the unit disk
with values in the line \(L^2\) space: the squared coefficients on
the left sum to \((1-|z|^2)^{-\eta}\), and
\(|\Im\operatorname{artanh}z|<\pi/4\) on the right.
Denote the angular average by \(\langle\cdot\rangle_\theta\).
Since \((F_\theta-F_0)/(e^{\ii\theta}-1)
=\sum_{m\ge1}f_m e^{\ii(m-1)\theta}\), Parseval's identity yields
\[
 \sum_{m\ge1}|f_m|^2
 =\left\langle\frac{|F_\theta-F_0|^2}{2(1-\cos\theta)}
   \right\rangle_\theta .
\]
In expanding the square we first average over \(\theta\) and
\(-\theta\). The cross term uses
\(\langle(1-\cos n\theta)/(1-\cos\theta)\rangle_\theta=n\), so
\[
 \sum_{m\ge1}|f_m|^2=
 \Re\!\left[-\ii\overline{F_0}\,\partial_\theta F_\theta
 \big|_{\theta=0}\right]
 +\left\langle\frac{|F_\theta|^2+|F_{-\theta}|^2-2}
                         {4(1-\cos\theta)}\right\rangle_\theta .
\]
Differentiating the generating function gives
\[
 -\ii\,\partial_\theta\log F_\theta\big|_{\theta=0}
 =\eta\sinh^2 y-\ii k\sinh y\cosh y .
\]
Its real part is independent of \(k\), so the first term drops out
on integration against \(b\), since \(\langle b\rangle_0=0\).
At each finite \(y\),
\(\sum_n(1+n^2)|\psi_n|<\infty\); together with boundedness of \(b\)
this justifies the integrations in the symmetrized series.

For \(\tan\phi=\sinh(2y)\sin\theta\), \(|\phi|<\pi/2\), we have
\[
 2\Im\operatorname{artanh}z=\arg\frac{1+z}{1-z}=\phi,\qquad
 \frac{\sech^2 y}{|1-z^2|}=\cos\phi .
\]
Hence \(|F_\theta|^2=e^{\phi k}\cos^\eta\phi\). Since
\(\langle |F_\theta|^2\rangle_0=1\),
\[
 \langle b|F_\theta|^2\rangle_0
 =\cos^\eta\phi\,\langle r(\alpha k)e^{\phi k}\rangle_0-1 .
\]
The average on the right is the BTZ correlator at imaginary time
\(y=\ii\phi\). Its image sum \eqref{eq:hp-btz-images} gives
\[
 \langle b|F_\theta|^2\rangle_0
 =\frac{2}{Z}\sum_{j\ge1}q_j
  \big[(1+u_j^2\tan^2\phi)^{-\Delta}-1\big] .
\]
Averaging the kernel at \(\theta\) and \(\pi-\theta\) replaces
\(1/(1-\cos\theta)\) by \(1/\sin^2\theta\). Thus
\begin{equation}\label{eq:btz-trial-sign}
 \mathcal D=\frac1Z\sum_{j\ge1}q_j \mathcal I(u_j^2\sinh^2(2y)),\qquad
 \mathcal I(X)=\left\langle
 \frac{1-(1+X\sin^2\theta)^{-\Delta}}{\sin^2\theta}
 \right\rangle_\theta .
\end{equation}
Every summand is strictly positive for \(y\ne0\), proving the
strict upper bound in \eqref{eq:hp-btz-comparison} for any finite circle.

\paragraph{Largest relative correction.}
Set \(s=\sinh^2 y\), \(u=u_1\) and \(\varepsilon=\sup_k|b(k)|\).
The contribution of the \(m\)th tail to \(\mathcal R\) is the decrease in
squared error obtained by minimizing again with the circle weight:
\[
 \mathcal R_m=\langle(1+b)|f_m|^2\rangle_0
 -\min_{\deg P<m}\langle(1+b)|f_m-P|^2\rangle_0 .
\]
Since \(P_m^0 f_m=0\), only \(P_m^0(bf_m)\) contributes to the cross term.
For \(\varepsilon<1\), using \(1+b\ge1-\varepsilon\) in the quadratic term
and completing the square gives
\[
 0\le\mathcal R_m\le\frac{1}{1-\varepsilon}\int_\R
 |P_m^0(bf_m)(k)|^2 w_{\eta,1}(k)\,\dd k .
\]
For \(m=1\), \(P_1^0(bp_1)=0\) by parity, so we can replace \(f_1\)
by \(f_2\) in this estimate. The negative binomial law on the line
then gives
\[
 0\le\mathcal R\le\frac{\varepsilon^2}{1-\varepsilon}
 \min\left\{\eta s,\, Q_2^0+\sum_{m\ge2}Q_m^0\right\}
 \le\frac{\varepsilon^2}{1-\varepsilon}
 \min\{\eta s,\,\eta(\eta+1)s^2\}.
\]
Indeed, the second entry in the first minimum is
\(\sum_{n\ge2}n|\psi_n|^2\le\langle N(N-1)\rangle\).

To compare \(\mathcal D\) with \(d_0K_{\rm line}\), write
\(W=\sqrt{1+X}\), \(m_\Delta=\min(1,\Delta)\). In the integral
for \(\mathcal I'(X)\), rescale \(\tan\theta\) by \(W\) to obtain
\[
 \mathcal I'(X)=\frac{\Delta}{W}\left\langle
 [1-(1-W^{-2})\sin^2\theta]^\Delta\right\rangle_\theta
 \le\frac{\Delta}{W}\left[1-\frac{m_\Delta}{2}(1-W^{-2})\right].
\]
Integration gives \(\mathcal I(X)\le2\Delta(W-1)
[1-\tfrac12m_\Delta(1-1/W)]\).
For \(X=4s(1+s)u_j^2\), we have \(1+2su^2\le W\le1+2s\) and
\[
 \frac{W-1}{2su_j^2}-1
 =\frac{(W-1)(1-u_j^2)}{u_j^2(1+2s+W)}
 \le\frac{1-u^2}{2u^2}(1-1/W).
\]
Consequently, if \(b_\Delta=m_\Delta-(1-u^2)/u^2>0\), then
\[
 \frac{\mathcal D}{K_{\rm line}}
 \le d_0\left(1-\frac{b_\Delta}{2}\frac{2su^2}{1+2su^2}\right).
\]
Using \(\min\{1,(\eta+1)s\}\le[1+(\eta+1)/(2u^2)]\,2su^2/(1+2su^2)\)
in the remainder bound, we conclude that
\begin{equation}\label{eq:btz-curvature-test}
 \varepsilon<1,\qquad
 \frac{\varepsilon^2}{1-\varepsilon}
 \left(1+\frac{\eta+1}{2u^2}\right)<\frac{d_0 b_\Delta}{2}
 \quad\Longrightarrow\quad
 0<1-\frac{K_{{\rm BTZ},R}(t)}{K_{\rm line}(t)}<d_0
 \quad(t\ne0).
\end{equation}
At fixed \(\Delta>0\), \eqref{eq:hp-image-mass} gives
\(\varepsilon^2=o(d_0)\) as \(L/\beta\to\infty\), while
\(b_\Delta\to m_\Delta>0\). Since the relative correction tends to
\(d_0\) at zero, this proves \eqref{eq:hp-btz-line-limit}.
For \(\Delta=\sqrt2\), summing \eqref{eq:hp-image-mass} with
\(q_j\le4^\Delta e^{-2\Delta a_j}\) gives
\[
 \varepsilon\le\frac{2\cdot4^\Delta p}{1-p}
 \left[1+\frac{2a_1/(1-p)+1/\Delta}{B(1/2,\Delta)}\right],
 \qquad p=e^{-2\Delta a_1},
\]
where \(B(1/2,\Delta)\) is the beta function. For the three curves
at \(\beta/L=0.95,0.75,0.50\) this gives respectively
\(0.0068,0.00067,2.5\times10^{-6}\) as upper bounds.
With these bounds the left side of the strict inequality in
\eqref{eq:btz-curvature-test} is less than \(0.23\) times the
right side in all three cases.

\paragraph{Late-time prefactor.}
Apply \eqref{eq:hp-poisson-prefactor} in the variable \(k\), with
\(\eta=2\Delta\).
The probability density \(\nu=P_1*w_{\eta+1,1}\) has characteristic
function \(e^{-|b|}\operatorname{sech}^{\eta+1}b
=h(b)(1-\tanh|b|)\). Jensen's inequality gives
\(\exp(P_1*\log r)\le P_1*r\), where \(r\) in both convolutions
stands for \(k\mapsto r(\alpha k)\). Hence
\begin{equation}\label{eq:btz-prefactor-reduction}
 d_\infty\ge 1-\int r(\alpha k)\nu(k)\,dk
   =\frac{2\kappa_\Delta}{Z}\sum_{j\ge1}q_j\tanh a_j>0 .
\end{equation}
The equality uses \(D^{-2\Delta}h(b)=h(a)\) for every \(U\) and
\(\tanh|b|=|2U-1|\tanh a\), with
\(\kappa_\Delta=\mathbb E|2U-1|
=\Gamma(\Delta+1/2)/[\sqrt\pi\,\Gamma(\Delta+1)]\). If
\(\varepsilon=\sup_\omega|r(\omega)-1|<1\), then
\(\log r\ge r-1-(r-1)^2/[2(1-\varepsilon)^2]\) and \(e^x\ge1+x\).
Thus \(d_\infty\) exceeds the lower bound by at most
\(\varepsilon^2/[2(1-\varepsilon)^2]\). For \(\Delta=\sqrt2\) at
\(\beta/L=0.95\), these bounds place the late-time reduction
between \(0.0531\%\) and \(0.0555\%\) without spectral quadrature.
By \eqref{eq:hp-image-mass}, the error is of lower order than the
first winding contribution \(q_1\sim 2^{2\Delta}e^{-2\Delta\alpha L}\)
as \(L/\beta\to\infty\). This proves
\eqref{eq:hp-btz-winding-prefactor}.

For \cref{fig:hp-btz-comparison}, we construct separate orthogonal
polynomial bases for the thermal-AdS and compact BTZ measures.
With 110 sites, the thermal-AdS calculation reproduces all six
round-trip values in \eqref{eq:hp-thermal-roundtrip} to within
\(2\times10^{-10}\). For BTZ, we sum the angular modes in
\eqref{eq:hp-btz-kernel} before projecting the real-time phases onto
the Krylov basis. When we refine the frequency grid and increase
the basis size from 5000 to 7200 sites, \(K\) changes by less than
\(6\times10^{-9}(1+K)\) at every plotted time. The return amplitude
agrees with the independent position-space image sum to within
\(3\times10^{-15}\).

\subsection{The scalar spectral density in global AdS\texorpdfstring{\(_5\)}{5}--Schwarzschild}\label{app:hp-absorption}

At fixed \(\ell\), the comparison in \eqref{eq:hp-general-comparison}
requires a positive continuous density with the same high-frequency
decay as the reference spectrum. At zero frequency we must also exclude
a possible delta function, which the absorption flux cannot detect.

Use the tortoise coordinate \(x=r_*(r)\) of \cref{sec:hp-ads5}, with
\(x=0\) at the boundary and \(x\to\infty\) at the horizon. At fixed
\(\ell\), write \(\psi_\omega(x)=\psi_{\omega\ell}(x)=r^{3/2}R_\ell(r)\).
With \(M=r_h^2(1+r_h^2)\), \(\nu=\Delta-2>0\) and primes denoting
\(x\)-derivatives, the radial Klein--Gordon equation is
\begin{equation}\label{eq:hp-radial-equation}
 -\psi''+V\psi=\omega^2\psi,\qquad
 V=f\left(\nu^2-\tfrac14+
   \frac{\ell(\ell+2)+3/4}{r^2}+\frac{9M}{4r^4}\right).
\end{equation}
For real \(\omega\), the radial potential is real, so the Klein--Gordon
flux is constant. Evaluating it at the horizon using \eqref{eq:hp-ads5-source} gives
\(\Im(\overline{\psi_\omega}\,\partial_x\psi_\omega)=\omega\).
If \(S_\ell(\omega)=0\), the boundary behavior
\(\psi_\omega=O(x^{1/2+\nu})\) forces this flux to vanish.
Thus only \(\omega=0\) needs a separate argument.

\paragraph{The source at zero frequency.}
For \(\omega=0\) write \(U=r^2R_\ell\). In the radial variable \(r\),
\[
 \frac{\dd}{\dd r}\left(\frac{f}{r}\frac{\dd U}{\dd r}\right)
 =\left(\frac{\nu^2}{r}+\frac{\ell(\ell+2)}{r^3}+\frac{4M}{r^5}\right)U .
\]
If \(S_\ell(0)=0\), the horizon-regular solution would obey
\(U=O(r^{-\nu})\) at infinity. Multiplying by \(\overline U\) and
integrating by parts gives
\[
 0=\int_{r_h}^{\infty}\left[\frac{f}{r}|U'|^2+
 \left(\frac{\nu^2}{r}+\frac{\ell(\ell+2)}{r^3}
             +\frac{4M}{r^5}\right)|U|^2\right]dr .
\]
The boundary terms vanish by the horizon and boundary conditions.
Since \(\nu>0\), the integral can vanish only for \(U=0\), contrary
to the unit horizon amplitude. Hence \(S_\ell(0)\ne0\).
At the horizon \(V\) decays exponentially. Since the integral kernel
\(\sin[\omega(x'-x)]/\omega\) is bounded by \(x'-x\) for \(x'\ge x\),
the ingoing solution and hence \(S_\ell\) are continuous at zero.
The density in \eqref{eq:hp-ads5-density} therefore extends to
\(w_\ell(0)=1/(\mathcal Z_\ell\beta |S_\ell(0)|^2)>0\).

\paragraph{Absence of a zero-frequency atom.}
Let \(G_E(s;x,x')\) denote the connected Euclidean covariance of the
radial field \(\psi\) at fixed \(\ell\), and write its spectral representation as
\[
 G_E(s;x,x')=\int_\R e^{-(s-\beta/2)\omega}\,\dd\sigma_{xx'}(\omega),
 \qquad A(x,x')=\sigma_{xx'}(\{0\}) .
\]
The commutator measure \(2\sinh(\beta\omega/2)\,\dd\sigma_{xx'}\) is
insensitive to \(A\). By contrast, the Euclidean time average counts
this atom with unit weight and all other diagonal contributions with
positive weights:
\[
 0\le A(x,x)\le\int_\R\frac{2\sinh(\beta\omega/2)}{\beta\omega}
 \,\dd\sigma_{xx}(\omega)=\frac1\beta\int_0^\beta G_E(s;x,x)\,\dd s .
\]
On the smooth Euclidean saddle this average is proportional to the
static radial Green function. Its diagonal gives
\[
 0\le A(x,x)\le {\rm const.}\,
 \frac{u_{\rm reg}(0,x)\psi_0(x)}{2\nu S_\ell(0)}=O(x)
 \quad(x\downarrow0\ \text{or}\ x\to\infty).
\]
Here \(u_{\rm reg}(\omega,x)\sim x^{1/2+\nu}\) at the boundary and
\(\psi_0\to1\) at the horizon. Their Wronskian gives
\(\partial_x u_{\rm reg}(0,x)\to2\nu S_\ell(0)\) at the horizon.
For fixed \(x'\), positivity gives
\[
 |A(x,x')|^2\le A(x,x)A(x',x')=O(x)
 \qquad (x\downarrow0\ \text{or}\ x\to\infty).
\]
Unlike the Euclidean Green function, \(A(\cdot,x')\) solves the
\emph{homogeneous} static equation: it is the zero-frequency projection
of a Wightman function, with no time-ordering contact term. The bound
\(A(\cdot,x')=O(\sqrt{x})\) excludes the source branch \(x^{1/2-\nu}\) at
the boundary. The remaining solution \(u_{\rm reg}(0,x)\) grows linearly
at the horizon, violating the same bound there. Thus \(A=0\).

Finally let \(B_x=x^{-1/2-\nu}\psi(x)\) and
\(C_{xx'}=(xx')^{-1/2-\nu}G_E(\beta/2;x,x')\). The boundary two-point
function is the joint limit of \(C_{xx'}\) at this nonzero Euclidean
separation. Hence in the thermal inner product
\[
 (B_x-B_{x'}|B_x-B_{x'})_\beta
 =C_{xx}+C_{x'x'}-2\Re C_{xx'}\longrightarrow0 .
\]
The zero-frequency projection is bounded, so it also annihilates the
boundary field.

\paragraph{High-frequency absorption.}
Separate the inverse-square term by writing \(V(x)=(\nu^2-1/4)/x^2+q(x)\).
At the boundary \(q(x)=O(1)\), since \(x=r^{-1}+O(r^{-3})\).
At the horizon \(V(x)=O(e^{-4\pi x/\beta})\), so
\(q(x)=-(\nu^2-1/4)/x^2+O(e^{-4\pi x/\beta})\).
Write \(u_{\rm reg}=u_{\rm reg}(\omega,\cdot)\).
With the convention \(W(f,g)=fg'-f'g\), we have
\(W(\psi_\omega,u_{\rm reg})=2\nu S_\ell(\omega)\), even when
subleading logarithms occur at integer \(\nu\).
For comparison, let \(\psi_{\rm B},u_{\rm B}\) denote the solutions
for \(q=0\), with the same unit ingoing amplitude and unit coefficient
of \(x^{1/2+\nu}\), respectively. Since \(xq\) is integrable at zero and
\(q\) at infinity, the real-axis Jost asymptotics
\cite[eq.~(5.15)]{KostenkoTeschl2013} give
\[
 \frac{2\nu|S_\ell(\omega)|}{|W(\psi_{\rm B},u_{\rm B})|}
 =\left|\frac{W(\psi_\omega,u_{\rm reg})}{W(\psi_{\rm B},u_{\rm B})}\right|
 \longrightarrow1\qquad(\omega\to+\infty).
\]
For \(q=0\) the effective angular momentum is \(\nu-1/2>-1/2\).
Up to a phase, \(\psi_{\rm B}\) is a Hankel wave of order \(\nu\),
with source
\[
 \lim_{x\downarrow0} x^{\nu-1/2}
 \sqrt{\frac{\pi\omega x}{2}} H_\nu^{(1)}(\omega x)
 =-\ii\,\frac{2^{\nu-1/2}\Gamma(\nu)}{\sqrt\pi}\,
 \omega^{1/2-\nu} .
\]
The radial equation is real, so \(S_\ell(-\omega)=\overline{S_\ell(\omega)}\)
for real \(\omega\). Thus
\[
 |S_\ell(\omega)|\sim c_\nu|\omega|^{1/2-\nu},\qquad
 w_\ell(\omega)\sim
 \frac{|\omega|^{2\nu}e^{-\beta|\omega|/2}}{\mathcal Z_\ell c_\nu^2}
 \quad (|\omega|\to\infty)
\]
with \(c_\nu=2^{\nu-1/2}\Gamma(\nu)/\sqrt{\pi}\).

\paragraph{Point insertion on \(S^3\).}
Let \(G_{E,\ell}\) be the Euclidean correlator of a single normalized
spherical harmonic. Since \(\sum_a|Y_{\ell a}(\Omega)|^2=(\ell+1)^2/(2\pi^2)\),
normalization at the thermal midpoint gives
\[
 p_\ell=\frac{(\ell+1)^2G_{E,\ell}(\beta/2)}
 {\sum_{j\ge0}(j+1)^2G_{E,j}(\beta/2)},\qquad
 K_{\rm loc}(t)\ge\sum_{\ell\ge0}p_\ell K_{\Delta,\ell}(t)
 \ge p_0 K_{\Delta,0}(t).
\]
The first inequality follows from \eqref{eq:mixture-principle}.
Since \(p_0>0\), the lowest harmonic gives the exponential lower bound
at late times. At the origin its quadratic coefficient is positive,
and at every other time its continuous spectrum precludes an exact
return. Continuity then gives the lower bound in \eqref{eq:local-black-hole-envelope}
for all times. For the upper bound, the identity term in the local
operator product expansion \cite{FitzpatrickHuang:2019} gives
\(p=2\Delta\) in \eqref{eq:thermal-power-edge}.
For \(Y_t=e^{-2\pi t/\beta}n_t\) at \(t\ge0\), \eqref{eq:local-black-hole-envelope}
gives \(\liminf_{t\to\infty}\mathbb E Y_t>0\), while
\eqref{eq:thermal-edge-tail} gives \(\mathbb P(Y_t>v)\le C e^{-2v}\).
Integrating the latter bound above \(b\) gives, for \(0<a<b\),
\[
 b\,\mathbb P(a\le Y_t\le b)
 \ge \mathbb E Y_t-a-C(b+1/2)e^{-2b}.
\]
The right-hand side has a positive lower limit for sufficiently
small \(a\) and large \(b\).

\paragraph{Radial integration and spectral quadrature.}
For the numerical comparison at \(\Delta=4,\ell=0\), put
\(\alpha=\pi/\beta\), \(y=|\omega|/\alpha\) and \(z=\pi y/2\).
The gamma recurrence in \eqref{eq:sl2-density} at \(\eta=5\)
gives \(w_{5,\alpha}(\omega)/w_{5,\alpha}(0)
=(1+y^2)(9+y^2)/(9\cosh z)\).
Dividing the corresponding ratio for \eqref{eq:hp-ads5-density}
by this expression gives the quantity in \cref{fig:hp-ads5-absorption}:
\begin{equation}\label{eq:ads5-quadrature}
 \mathcal R(\omega)=
 \frac{9z\coth z}{(1+y^2)(9+y^2)}
 \left|\frac{S_0(0)}{S_0(\omega)}\right|^2 .
\end{equation}
The static scalar solution is constant. Normalizing the
Schr\"odinger wave to unit amplitude at the horizon gives
\(S_0(0)=r_h^{-3/2}\). For the unit-amplitude Bessel wave, the
source coefficient has modulus \(\sqrt{8/\pi}\,|\omega|^{-3/2}\),
so \(\mathcal R(\infty)=(9\pi^2/16)(\alpha/r_h)^3\).
For \(r_h=1.2\) and \(2\), the values at the highest frequency
shown (\(y=128\)) are \(13.5655\) and \(7.8994\), respectively.
The corresponding ultraviolet limits are \(13.5750\) and \(7.9046\).

The short-time coefficient \(b_1^2=K_\ell''(0)/2\) is the second
moment of the even frequency measure:
\[
 \frac{b_1^2}{\alpha^2}
 =\frac{\int y^2\mathcal R(\omega)w_{5,\alpha}(\omega)\,d\omega}
        {\int \mathcal R(\omega)w_{5,\alpha}(\omega)\,d\omega}
 \simeq9.63245880265\quad(r_h=2),\qquad
 \frac{(b_1^{\rm ref})^2}{\alpha^2}=5 .
\]
When we raise the frequency cutoff from \(y=30\) to \(40\) and
refine the radial integration, the result changes by \(7.0\times10^{-12}\)
(\texttt{anc/ads5\_physics/check.json}).

For the late-time coefficient, we use \eqref{eq:hp-poisson-prefactor}.
The reference density decays exponentially, but the convolution of
the logarithmic absorption ratio involves the algebraically decaying
kernel \(1/[\pi(1+y^2)]\). We therefore integrate the contribution
of the known constant \(\log\mathcal R(\infty)\) exactly.
At cutoffs \(y=64,128,192\), we compare two extrapolations beyond
the cutoff: a constant and the ultraviolet limit plus a \(y^{-2}\)
correction matched at the cutoff. We also refine
the numerical integration of the radial equation and the spectral
quadrature. At the largest cutoff, the two extrapolations give
values of \(\mathcal A\) that differ by less than \(6\times10^{-7}\)
for each radius.

As an independent check, we integrate the real normalizable mode
from the boundary. Its Wronskian with the ingoing wave of unit
amplitude relates the modulus of the source coefficient to the
standing-wave amplitude at the horizon:
\[
 2\nu |S_\ell(\omega)|=\lim_{x\to\infty}
 \sqrt{(u'_{\rm reg})^2+\omega^2u_{\rm reg}^2}.
\]
With the substitution \(u=y+\tan\theta\) in the Poisson integral,
this calculation reproduces the growth coefficient to four decimal
places for both radii.

\section{Jacobi forms and confinement estimates}\label{app:jacobi}

Write \(N=\hat n\) for the Krylov position operator, \(N\ket{K_n}=n\ket{K_n}\).
The assumption \(b_n=O(n)\) implies \(\sum_{n\ge1}b_n^{-1}=\infty\).
By Carleman's criterion the Jacobi operator is essentially self-adjoint
on finitely supported sequences \cite{Teschl:Jacobi}. These sequences
therefore form an operator core for \(A=UJU^\dagger\) and, when \(A\)
is bounded below, a core for its closed quadratic form. We denote this
form by \(\mathfrak a\) and its domain by \(\mathcal Q(A)\).

\subsection{Asymptotic slope constraints}
\label{app:jacobi-slopes}\label{app:jacobi-subleading}

We use a single potential test for both slope constraints:
\begin{equation}\label{eq:jacobi-potential-test}
 \begin{aligned}
 V_n\to-\infty &\quad\Longrightarrow\quad \inf\sigma(A)=-\infty,\\
 V_n\to+\infty &\quad\Longrightarrow\quad A\text{ has compact resolvent}.
 \end{aligned}
\end{equation}
For \(V_n\to-\infty\) we need a packet far down the chain whose
kinetic energy stays bounded despite \(b_n=O(n)\). Take a sine wave
on \(\ell=\lfloor\sqrt R\rfloor\) sites and set it to zero elsewhere:
\[
 u_{R+j}=\sqrt{\frac{2}{\ell+1}}\sin\frac{\pi(j+1)}{\ell+1},
 \quad 0\le j<\ell,\qquad
 \sum_{n\ge0}|u_{n+1}-u_n|^2=4\sin^2\frac{\pi}{2(\ell+1)} .
\]
The packet has unit norm. Its kinetic energy in
\eqref{eq:kinetic-potential} is \(O(R/\ell^2)=O(1)\), whereas its
potential energy is at most \(\sup_{n\ge R}V_n\to-\infty\).

For the second implication, put \(V_*=\inf_n V_n>-\infty\).
The nonnegative kinetic term gives \(A\ge V_*\Id\). Approximating
\(u\in\mathcal Q(A)\) in form norm by finitely supported sequences
and applying Fatou's lemma gives
\[
 \sum_{n\ge0}(V_n-V_*)|u_n|^2\le\mathfrak a[u]-V_*\|u\|^2 .
\]
For finite \(E\), choose \(R\) so that \(\inf_{n\ge R}V_n>E\).
Every \(u\) in the spectral subspace for \((-\infty,E]\) belongs to
\(\Dom A\) and satisfies \(\mathfrak a[u]\le E\|u\|^2\).
A state supported entirely on \(n\ge R\) would have energy above
\(E\). Explicitly, if \(P_Ru=0\) then
\[
 E\|u\|^2\ge\mathfrak a[u]\ge\big(\inf_{n\ge R}V_n\big)\|u\|^2,
\]
so \(u=0\). Hence projection onto the first \(R\) sites is injective
on the spectral subspace, which has dimension at most \(R\).

Applying \eqref{eq:jacobi-potential-test} to
\(V_n=(\gamma-2\alpha)n+o(n)\) (when \(b_n/n\to\alpha>0\) and \(a_n/n\to\gamma\)) proves
\begin{equation}\label{eq:leading-slope-constraint}
 J\ge m\Id \implies \gamma\ge 2\alpha,\qquad
 J\ge m\Id,\ (\mu_{\ac}+\mu_{\scs})(\R)>0 \implies \gamma=2\alpha.
\end{equation}
For \(\gamma>2\alpha\) we have \(V_n\ge\kappa n-C\) for some
\(\kappa>0\), so the preceding form estimate gives
\(A\ge\kappa N-C\Id\). Since \(U\) commutes with \(N\) and fixes
\(\ket{K_0}\), energy conservation yields
\begin{equation}\label{eq:leading-confinement-bound}
 UJU^\dagger\ge\kappa N-C\Id
 \quad\Longrightarrow\quad
 K(t)\le\frac{\bra{K_0}J\ket{K_0}+C}{\kappa}=\frac{a_0+C}{\kappa}.
\end{equation}

Similarly, under the subleading expansion
\begin{equation}\label{eq:subleading-ansatz}
 a_n=2\alpha n+A_rn^r+o(n^r),\qquad
 b_n=\alpha n+B_rn^r+o(n^r),\qquad \alpha>0,\quad 0<r<1,
\end{equation}
\((n+1)^r=n^r+o(n^r)\) and
the constant from shifting the linear term is also \(o(n^r)\).
Thus the same test applies with leading potential
\((A_r-2B_r)n^r+o(n^r)\), giving \eqref{eq:subleading-cancellation}.

\subsection{Confinement by a subleading diagonal potential}
\label{app:jacobi-confinement}\label{app:jacobi-powers}

\paragraph{An explicit second-moment bound.}
Consider the family of chains sharing identical leading slopes,
\begin{equation}\label{eq:confining-chain}
 b_n=\alpha n,\qquad a_n=\alpha(2n+1)+v\sqrt{n+1},\qquad \alpha>0,\quad v\ge0.
\end{equation}
At \(v=0\) this reduces to the Laguerre chain with \(K(t)=\alpha^2t^2\).
For \(v>0\), we consider more generally \(V_n=v(n+1)^r\), \(0<r<1\),
keeping \(b_n=\alpha n\). Writing \(A=L+V\) as in \eqref{eq:kinetic-potential},
we have \(A\ge v\Id\), and \(V_n\to\infty\) implies compact resolvent
by \eqref{eq:jacobi-potential-test}. Cyclicity of \(\ket{K_0}\) makes the eigenvalues simple
and their spectral weights strictly positive.

For \(r=1/2\) the conserved energy controls only
\(\langle\sqrt{N+\Id}\rangle_t\), whereas \(V^2=v^2(N+\Id)\) would
control the complexity itself. Since \(L\) and \(V\) do not commute,
we cannot simply square \(A\ge V\). Instead we bound the cross term in
\[
 \|Au\|^2=\|Lu\|^2+\|Vu\|^2+2\Re\braket{Lu,Vu} .
\]
For finitely supported vectors, summation by parts gives
\begin{align}
 2\Re\braket{Lu,Vu}
 &=\sum_{n\ge0}\alpha(n+1)(V_n+V_{n+1})|u_{n+1}-u_n|^2
   +\sum_{n\ge0}\mathcal R_n|u_n|^2,\label{eq:cross-form}\\
 \mathcal R_n
 &=\alpha n(V_n-V_{n-1})
   -\alpha(n+1)(V_{n+1}-V_n).\notag
\end{align}
Indeed, on each bond,
\[
 \begin{aligned}
 2\Re\bigl[(u_{n+1}-u_n)
   (V_{n+1}\overline u_{n+1}-V_n\overline u_n)\bigr]
 &= (V_{n+1}+V_n)|u_{n+1}-u_n|^2\\
 &\quad +(V_{n+1}-V_n)(|u_{n+1}|^2-|u_n|^2).
 \end{aligned}
\]
Multiplying by \(\alpha(n+1)\) and summing over bonds gives
\cref{eq:cross-form} after an index shift in the last sum. At the
left endpoint only the forward difference contributes:
\(\mathcal R_0=-\alpha(V_1-V_0)\).

The increments \(V_{n+1}-V_n\) are positive and decreasing, so
\[
 \mathcal R_n\ge-\alpha(V_{n+1}-V_n)
 \ge-\alpha v(2^r-1)=:-C_v .
\]
Discarding \(\|Lu\|^2\) and the nonnegative gradient term yields
\begin{equation}\label{eq:graph-confinement}
 v^2\sum_{n\ge0}(n+1)^{2r}|u_n|^2
 \le\norm{Au}^2+C_v\norm u^2 .
\end{equation}
For \(u\in\Dom A\), choose finitely supported \(u^{(k)}\to u\)
with \(Au^{(k)}\to Au\). Fatou's lemma on the left extends
\eqref{eq:graph-confinement} to \(u\).
For \(u(t)=e^{-\ii t A}\ket{K_0}\) we have
\[
 A\ket{K_0}=(\alpha+v)\ket{K_0}-\alpha\ket{K_1},\qquad
 \|Au(t)\|^2=(\alpha+v)^2+\alpha^2 .
\]
For \(r\ge1/2\), substituting this in \eqref{eq:graph-confinement}
and using \(n+1\le(n+1)^{2r}\) gives
\(\sup_t K_v(t)\le 2(\alpha/v)^2+(1+2^r)\alpha/v\),
which at \(r=1/2\) yields (\cref{fig:subleading-confinement})
\begin{equation}\label{eq:confinement-bound}
 K_0(t)=\alpha^2t^2,\qquad
 \sup_t K_v(t)\le 2\left(\frac{\alpha}{v}\right)^2
 +(1+\sqrt2)\frac{\alpha}{v}\quad(v>0).
\end{equation}
At \(v=\alpha/2\) the upper bound is \(10+2\sqrt2\simeq 12.83\),
compared with a numerical maximum of \(10.40\) on a 4096-site chain.
\begin{figure}[!htbp]
\centering
\includegraphics[width=0.80\linewidth]{figures/subleading-confinement.pdf}
\caption{Confinement by a subleading diagonal potential \eqref{eq:confining-chain}
with \(b_n=\alpha n\). (a) Relative diagonal correction
\(v\sqrt{n+1}/[\alpha(2n+1)]\). (b) Complexity on 4096-site chains
compared with the exact \(K_0(t)=\alpha^2t^2\) (dashed).}
\label{fig:subleading-confinement}
\end{figure}

\paragraph{Confinement by a power-law potential.}
For \(r<1/2\) the preceding estimate controls only a fractional
moment. We now use higher powers of the Hamiltonian, assuming only
\(b_{n+1}\le b_*(n+1)\) and \(V_n\ge v(n+1)^r-C\) for
\(v>0\) and \(0<r\le1\).
Write \(A=UJU^\dagger+C\Id\) for the shifted operator. To keep the
weights bounded during the proof, set, for integers \(M\ge1\),
\[
 D_M=\min(N+\Id,M\Id),\qquad X_{j,M}(u)=\|D_M^{jr}u\| .
\]
Fix an integer \(k\ge1\) and \(u\in\Dom A\). For \(W=D_M^s\), we
choose \(2s+r=2kr\) so that the potential controls \(X_{k,M}(u)\).
Indeed, \(A\ge vD_M^r\) gives
\[
 \langle Wu,AWu\rangle\ge v\langle u,D_M^{2s+r}u\rangle
 =v X_{k,M}(u)^2,\qquad s=(k-\tfrac12)r .
\]
The cost of varying \(W\) across a bond involves only the preceding
moment, since \(2s-1=2(k-1)r+(r-1)\le2(k-1)r\).
Expanding the kinetic term bond by bond gives the weighted energy
identity (cf.\ the discrete Green formula in \cite{KellerPogorzelski:Agmon}):
\[
 \langle Wu,AWu\rangle=\Re\langle Au,W^2u\rangle+
 \sum_{n\ge0} b_{n+1}(W_{n+1}-W_n)^2
                      \Re(\overline u_n u_{n+1}).
\]
Here \(W_n\) is the value of \(W\) at site \(n\). Since \(W\) is
constant outside a finite set, it preserves \(\Dom A\) and is
continuous in the graph norm. The identity thus extends from
finitely supported sequences to \(\Dom A\). On bonds below the cutoff,
\(|W_{n+1}-W_n|\le c_s(n+1)^{s-1}\), with
\(c_s=s\,2^{\max(s-1,0)}\); above it the difference is zero.
Use \(2s-1\le2(k-1)r\) and
\(2|u_nu_{n+1}|\le |u_n|^2+|u_{n+1}|^2\) in the bond sum.
Since \(W^2=D_M^{kr}D_M^{(k-1)r}\), the identity gives
\[
 vX_{k,M}(u)^2\le X_{k,M}(u)X_{k-1,M}(Au)
                        + b_*c_s^2 X_{k-1,M}(u)^2.
\]
Solving for \(X_{k,M}(u)\) yields
\[
 X_{k,M}(u)\le v^{-1}X_{k-1,M}(Au)
        +c_s\sqrt{b_*/v}\,X_{k-1,M}(u).
\]
For \(u\in\Dom A^k\), we have \(A^ju\in\Dom A\) for \(0\le j<k\).
We can therefore iterate down to \(X_{0,M}(A^ju)=\|A^ju\|\).
All constants are independent of \(M\), so monotone convergence gives
\begin{equation}\label{eq:power-confinement-bootstrap}
 \|(N+\Id)^{kr}u\|\le C_k\sum_{j=0}^k\|A^ju\|,
 \qquad u\in\Dom A^k .
\end{equation}
Choose an integer \(k\) with \(2kr>1\). For \(u(t)=e^{-\ii tA}\ket{K_0}\),
each term on the right of \eqref{eq:power-confinement-bootstrap}
satisfies \(\|A^ju(t)\|=\|A^j\ket{K_0}\|<\infty\) by unitarity and
tridiagonality. Hence
\[
 \sup_t K(t)<\infty,\qquad
 \sup_t\sum_{n\ge R}n|u_n(t)|^2
 \le R^{1-2kr}\sup_t\|(N+\Id)^{kr}u(t)\|^2
 \xrightarrow[R\to\infty]{}0 .
\]
By \eqref{eq:jacobi-potential-test}, \(A\) has compact resolvent.
Truncating the eigenstate expansion of \(u(t)\) approximates it
uniformly in time by trigonometric polynomials. Thus each finite
sum \(\sum_{n<R}n|u_n(t)|^2\) is almost periodic, and the uniform
tail estimate extends this property to \(K(t)\). In particular, this
applies to \cref{eq:subleading-ansatz} when \(A_r>2B_r\).
\FloatBarrier

\subsection{Confinement by staggered hopping}\label{app:staggered-hopping}

Consider \(a_n=0\) and \(b_n=\alpha n+(-1)^n v n^r\), with
\(0<r<1\) and \(0<v<\alpha\). The alternating terms nearly cancel in the potential of \eqref{eq:kinetic-potential}:
\[
 V_n=-\alpha(2n+1)+(-1)^n v\big[(n+1)^r-n^r\big]
    =-\alpha(2n+1)+O(n^{r-1}).
\]
Since \(a_n=0\), \(J\) exchanges even and odd sites. Thus \(J^2\)
generates two independent Krylov chains, one on each sublattice:
\[
 \ket{K_0}\longleftrightarrow\ket{K_2}\longleftrightarrow
 \ket{K_4}\longleftrightarrow\cdots,\qquad
 \ket{K_1}\longleftrightarrow\ket{K_3}\longleftrightarrow
 \ket{K_5}\longleftrightarrow\cdots .
\]
On either chain the hopping amplitude from \(n\) to \(n+2\) is
\(b_{n+1}b_{n+2}\). Applying \eqref{eq:kinetic-potential} to each
chain gives, for finitely supported \(u\),
\begin{align}
 \|Ju\|^2
 &=\sum_{n\ge0} b_{n+1}b_{n+2}|u_n+u_{n+2}|^2
   +\sum_{n\ge0} W_n|u_n|^2,\label{eq:staggered-square}\\
 W_n&=b_n^2+b_{n+1}^2-b_{n-1}b_n-b_{n+1}b_{n+2},\qquad b_{-1}=b_0=0.\notag
\end{align}
Set \(f_n=n^r\), \(f_{-1}=0\) and \(d_n=n(f_{n+1}-f_{n-1})\).
The terms linear in \(v\) involve only differences of \(f_n\), whereas
the quadratic terms add on both sublattices:
\[
 \begin{aligned}
 W_n&=-\alpha^2-(-1)^n\alpha v(d_n+d_{n+1})
  +v^2\big(f_n^2+f_{n+1}^2+f_nf_{n-1}+f_{n+1}f_{n+2}\big)\\
 &=4v^2n^{2r}+O(n^r).
 \end{aligned}
\]
Here \(d_n=O(n^r)\) and \(2r-1<r\). Dropping the nonnegative first
term in \eqref{eq:staggered-square} and absorbing finitely many sites
into the constant gives
\begin{equation}\label{eq:staggered-graph}
 \|(N+\Id)^r u\|\le C\big(\|Ju\|+\|u\|\big),\qquad u\in\Dom J .
\end{equation}
The extension to \(\Dom J\) follows by the same core approximation as
in \eqref{eq:graph-confinement}.

For \(r<1/2\), conservation of \(\|Ju(t)\|^2\) bounds only the
moment of order \(2r\). To control \(K_v(t)\), take
\(D_M=\min(N+\Id,M\Id)\) as in \cref{app:jacobi-confinement}.
For \(s\ge0\), the weight \(D_M^s\) preserves \(\Dom J\) since it is
constant beyond the cutoff. Writing \(q_n=\min(n+1,M)^s\), we have
\[
 b_{n+1}|q_{n+1}-q_n|\le C_s q_n,\qquad
 \|[J,D_M^s]u\|\le 2C_s\|D_M^s u\| .
\]
Indeed, the difference vanishes above the cutoff and is
\(O_s((n+1)^{s-1})\) below it, while \(b_{n+1}=O(n+1)\).
Applying \eqref{eq:staggered-graph} to \(D_M^s u\) thus gives
\[
 \|D_M^{s+r}u\|\le C'_s\big(\|D_M^s Ju\|+\|D_M^s u\|\big)
\]
uniformly in \(M\). Iterating with \(s=(k-1)r,\ldots,r,0\) and letting
\(M\to\infty\) by monotone convergence yields
\[
 \|(N+\Id)^{kr}u\|\le C_k\sum_{j=0}^k\|J^ju\|,\qquad u\in\Dom J^k .
\]
For \(u(t)=e^{-\ii tJ}\ket{K_0}\), each norm on the right equals
\(\|J^j\ket{K_0}\|<\infty\). Choosing \(2kr>1\) gives
\(\sup_t K_v(t)<\infty\) and the same uniform tail estimate as in
\cref{app:jacobi-confinement}. Moreover, \eqref{eq:staggered-graph}
bounds the norm of the tail beyond site \(R\) by \(O(R^{-r})\) on the
unit ball of \(\Dom J\) in the graph norm. Hence \(J\) has compact
resolvent, and the same truncation argument proves that \(K_v(t)\)
is almost periodic.

\paragraph{The square-root case.}
For \(r=1/2\), the estimate can be made explicit. We have
\(f_nf_{n-1}\ge n-1\) and, for \(n\ge1\),
\(d_n=2n/(\sqrt{n+1}+\sqrt{n-1})\le\sqrt{n+1}\).
Since \(d_0=0\), we obtain for all \(n\ge0\)
\[
 W_n\ge (4n+1)v^2-\alpha^2-2\alpha v\sqrt{n+2}
     \ge 3v^2n-2\alpha^2-v^2 .
\]
Using \eqref{eq:staggered-square} and the same core approximation as
above, we find
\[
 3v^2K_v(t)\le \|Ju(t)\|^2+2\alpha^2+v^2
 = (\alpha-v)^2+2\alpha^2+v^2\le 3\alpha^2 .
\]

\Cref{fig:staggered-hopping} compares the dynamics at \(r=1/2\) with
the unstaggered chain. For \(v/\alpha=1/4\) and \(1/2\), the respective
grid maxima of \(K_v\) are \(4.088\) and \(0.565\), compared with the
bounds \(16\) and \(4\).
\begin{figure}[!htbp]
\centering
\includegraphics[width=0.80\linewidth]{figures/staggered-hopping.pdf}
\caption{Confinement for \(a_n=0\) and \(b_n=\alpha n+(-1)^n v\sqrt n\).
(a) Even and odd bonds approach the same slope from above and below.
(b) Complexity on open 4096-site chains and the exact infinite-chain
result for \(v=0\) (dashed). On the grid \(0\le\alpha t\le30\) with
step \(0.025\), the 2048- and 4096-site values differ by less than
\(10^{-9}\) for both nonzero couplings.}
\label{fig:staggered-hopping}
\end{figure}
\FloatBarrier

\addtocontents{toc}{\protect\setcounter{tocdepth}{\number\value{tocdepth}}}
\bibliographystyle{JHEP}
\bibliography{references,vacuum-references,hp-references}
\end{document}